\documentclass[11pt]{amsart}

\usepackage[OT2,T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{
  pdftitle={The Tate Conjecture for Every Member of Families of Cyclic Covers, and the Birch and Swinnerton-Dyer Conjecture over Some Function Fields (Version 3)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{introthm}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\kbar}{\bar{k}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cE}{\mathcal{E}}
\newcommand{\bV}{\mathbb{V}}
\newcommand{\bW}{\mathbb{W}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\crys}{\mathrm{crys}}
\newcommand{\per}{\mathrm{per}}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\im}{im}
\DeclareSymbolFont{cyrletters}{OT2}{wncyr}{m}{n}
\DeclareMathSymbol{\Sha}{\mathalpha}{cyrletters}{"58}

\title[Tate for every member of families of cyclic covers]{The Tate Conjecture
for Every Member of Families of Cyclic Covers, and the Birch and
Swinnerton-Dyer Conjecture over Some Function Fields}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 3 (\versiondate)}


\begin{document}

\begin{abstract}
Let $k$ be a finite field of characteristic $p$.  We prove the Tate
conjecture for divisors for \emph{every} smooth member of several families of
surfaces that are cyclic covers of the projective plane or of a ruled
surface, with explicit ranges of characteristics, and we deduce cases of the
conjecture of Birch and Swinnerton-Dyer over function fields.  These
divisor Tate and Birch--Swinnerton-Dyer conclusions are special cases of
more general results proved by OpenAI on 19 December 2026
\cite{OpenAITate}; the arguments given here are independent of that
work.  The
fixed-characteristic arguments use integral $p$-adic Hodge theory and the
extension of abelian schemes over regular bases, in the form stated in
Section~2.  In characteristic $2$, every smooth triple plane
$w^3=f_6(x,y,z)$ satisfies the conjecture, and the same argument proves it in
characteristic at least $5$.  For $p\ge 7$ and $p\ne 29$, the primitive order-six summand of
every smooth cyclic sextic surface $w^6=f_6(x,y,z)$ satisfies it, and for
$p=29$ that of every one whose branch curve lies outside an explicit closed
subset of codimension at least five.  For octic branch curves
$ax^8+x^4b_4(y,z)+c_8(y,z)$, every smooth double cover satisfies it when $p$
is odd and every smooth fourth cover when $p=5$ or $p\ge 11$.  At $p=7$,
the fourth-cover result holds when $b_4$ has no zero of order at least
two in common with $c_8$ over an algebraic closure.  Assuming
properties of integral models of orthogonal Shimura varieties that we state
as a hypothesis, we prove the conjecture for every member of a family of
cyclic fourth covers of a ruled surface over an elliptic curve, of geometric
genus $144$, and the Birch and Swinnerton-Dyer conjecture for the Jacobians
of associated genus-one fibrations.  Finally, for a non-isotrivial elliptic
curve over the function fields of the genus-two curves
$u^3=z^2(z-1)^2(z-s)(z-t)$, we prove the Birch and Swinnerton-Dyer
conjecture for all $(s,t)$ in a nonempty Zariski open set and all
sufficiently large $p$, by a structural theorem for unitary summands of
surface cohomology with $h^{2,0}>1$.  For families with $h^{2,0}=1$, Hamacher, Yang and Zhao obtained
an every-fibre result under variation hypotheses for sufficiently
large primes.  Here we study fixed primes and also summands with
higher-dimensional spaces of holomorphic two-forms.
\end{abstract}

\maketitle

\begin{center}
\textbf{Version 3 (\versiondate)}
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{The conjecture}

Let $X$ be a smooth projective geometrically connected surface over a
finite field $k$ of characteristic $p$, let $\ell\ne p$ be a prime, and let
$F$ be the geometric Frobenius acting on
$H_X=H^2_\et(X_{\kbar},\Ql(1))$.  The Tate conjecture for divisors on $X$
asserts that the classes fixed by some power of $F$ are algebraic:
\begin{equation}\label{eq:tate}
\bigcup_{e\ge 1}\ker\bigl(F^e-1\mid H_X\bigr)
 =\NS(X_{\kbar})\otimes\Ql .
\end{equation}
This geometric form implies the arithmetic form over $k$ and over every
finite extension of $k$, by taking invariants and averaging divisor classes.

Version~1 of this paper appeared on 14 December 2026, as did
Version~1.1.  Version~1.2 appeared on 16 December 2026.
Version~2 appeared on 21 December 2026.  On
19 December 2026, OpenAI \cite[Main Theorem, \S1.1]{OpenAITate}
proved the Tate conjecture for divisors on smooth proper varieties
over finitely generated fields of positive characteristic, with
$\Ql$ coefficients for $\ell\ne p$.  For smooth projective surfaces
over finite fields, the relevant specialization is
\cite[Theorem~1.1]{OpenAITate}.  Applying it over each finite extension
of the base field gives~\eqref{eq:tate}, since each geometric divisor is
defined over a finite extension.  An algebraic projector preserves the
span of divisor classes and commutes with a power of Frobenius, giving
the corresponding statements for summands.

For the homomorphism condition in Theorems~\ref{thm:triple2}
and~\ref{thm:sextic} and Proposition~\ref{thm:triple5}, the Main
Theorem of \cite{OpenAITate} gives the condition with
$\Ql$-coefficients, and that form already gives the conclusion of
Proposition~\ref{prop:reduction} (Remark~\ref{rem:OAIhom}).

The same work \cite[Theorem~1.2]{OpenAITate} proves the full
Birch--Swinnerton-Dyer formula for every abelian variety over a global
function field, including finiteness of $\Sha$, and applies after every
finite extension of the constants.  The divisor Tate and BSD conclusions
below are special cases of these later, more general results.  The
arguments given here are independent of that work and use the explicit
families and geometric calculations of this paper.
Tate proved the analogous statement for homomorphisms of abelian varieties
\cite{Tate66}; it implies~\eqref{eq:tate} for products of curves
\cite[Theorem~4, p.~143]{Tate66}, applied over every finite extension of
$k$, and hence for every smooth projective surface admitting a dominant
rational map from a product of curves
\cite[Lecture~2, Theorem~12.1 and Propositions~11.1 and~13.1]{Ulm11}.
For K3 surfaces~\eqref{eq:tate} is known in
every characteristic.  In characteristic two the first complete proof is
due to Ito, Ito and Koshikawa, as recorded in \cite[p.~1]{MP20},
the erratum to \cite[Appendix~A]{KMP16}.  See
\cite[Remark~1.12, Proposition~6.5 and Remarks~6.9--6.10]{IIK21}
for their repair.  The earlier stages are recalled in
Section~\ref{sec:related}.
For an elliptic surface with section, the comparison of Artin and
Tate relates arithmetic divisor Tate over a fixed finite field to
finiteness of the prime-to-characteristic $\ell$-primary part of
the Tate--Shafarevich group of the generic fibre
\cite[Theorems~3.1 and~5.2]{Tate66b}.  See also
\cite[Theorems~4.1 and~6.1]{Mil75} in odd characteristic.
Kato and Trihan \cite[Introduction, p.~537]{KT03} deduce full BSD
from finiteness of one primary part.  For~\eqref{eq:tate} we apply
these statements over every finite extension of the constants.

Hamacher, Yang and Zhao \cite[arXiv:2207.11904v4, Theorem~B]{HYZ}
consider a smooth projective morphism $f:\cX\to S$ with geometrically connected
fibres over a connected separated scheme $S$ smooth of finite type over $\Z$.
Suppose that in characteristic zero $h^{2,0}=1$ on every
geometric fibre of $f$ and that the Kodaira--Spencer map on $S_\Q$
from the tangent bundle to
$\mathcal{H}om(R^1f_*\Omega^1_{\cX/S},R^2f_*\cO_{\cX})$ is nonzero.
Then for all sufficiently large $p$ every fibre over a point of
the base in characteristic $p$ satisfies divisor Tate for every
$\ell\ne p$.  Guo and Yang \cite[arXiv:2501.18541v2, Introduction]{GY25}
study surfaces of geometric genus one whose natural models may be
singular.  Here the
fixed-prime arguments for cyclic planes include summands with
$h^{2,0}$ as large as $10$.  The family in Theorem~\ref{thm:D}
has geometric genus $144$, and our argument there uses
Hypothesis~\ref{hyp:shimura}.

\subsection{Results on cyclic planes}

Fix a finite field $k$ of characteristic $p$.  For a form
$f\in k[x,y,z]$ of degree $N=rb$ defining a smooth plane curve, with
$p\nmid r$, the equation $w^r=f$ in the weighted projective space
$\PP(1,1,1,b)$ defines a smooth projective surface $X_f$, the simple cyclic
cover of $\PP^2$ of degree $r$ branched along $f=0$.  Two inputs of the proof
concern a fixed prime $p$: an extension property for abelian schemes over
regular bases smooth over an unramified discrete valuation ring
(Theorem~\ref{hyp:ext}), and the recovery of the integral crystalline
realization of smooth proper good-reduction cohomology from its integral
$p$-adic \'etale lattice, in cohomological degree three
(Proposition~\ref{hyp:comp}).  Theorem~\ref{hyp:ext} is the unramified
case of the extension theorem of Vasiu and Zink
\cite[Definition~1 and Corollary~5]{VZ10}.  The comparison is deduced
in Section~\ref{sec:inputs} from theorems of Bhatt, Morrow and Scholze
and of Kisin.

\begin{introthm}[Triple sextic planes in characteristic two]\label{thm:A}
Let $k$ be a finite field of characteristic $2$ and let $f\in k[x,y,z]$ be a
sextic form defining a smooth plane curve.  Then the triple plane
$w^3=f(x,y,z)$ satisfies the Tate conjecture~\eqref{eq:tate}.
\end{introthm}

The divisor assertion is a special case of \cite[Theorem~1.1]{OpenAITate}.

For $p\ge 5$ the same method gives the same conclusion
(Proposition~\ref{thm:triple5} in Section~\ref{subsec:triple5}).  The prime
$3$ is wild for a triple cover and is not considered.

Section~\ref{subsec:cyclic-covers} defines the primitive summands for
cyclic covers.

\begin{introthm}[Cyclic sextic surfaces]\label{thm:B}
Let $k$ be a finite field of characteristic $p\ge 7$, let $f\in k[x,y,z]$ be
a sextic form defining a smooth plane curve, and let $X$ be the surface
$w^6=f(x,y,z)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $p\ne 29$, the primitive order-six summand of $H^2(X)$ satisfies
the Tate conjecture.
\item If $p=29$, the same holds whenever $f$ lies outside the Zariski
closure $\Sigma_{29}$ of the set of sextics that are projectively equivalent,
after a finite extension of $k$, to a form
$yz^5+xy^5+x^2Q_4(x,y,z)$.  The closed set $\Sigma_{29}$ has codimension at
least five in the space of sextic forms.
\end{enumerate}
\end{introthm}

The divisor assertions follow from \cite[Theorem~1.1]{OpenAITate}
by applying the primitive projector.

The invariant, order-two and order-three summands of $H^2(X)$
come by pullback from $\PP^2$, the K3 double sextic $w'^2=f$
and the triple plane $w''^3=f$, respectively
(Section~\ref{sec:sextic}).  They satisfy the
Tate conjecture by~\ref{S:K3} and Proposition~\ref{thm:triple5}.
Combining them with the primitive order-six summand in
Theorem~\ref{thm:B}\textup{(i)--(ii)}, our argument therefore gives
the Tate conjecture for the whole surface $X$ for $p\ge7$,
with the additional requirement $f\notin\Sigma_{29}$ when $p=29$.

\begin{introthm}[Octics with a projective symmetry of order four]\label{thm:C}
Let $k$ be a finite field of odd characteristic $p$, let $a\in k^\times$, and
let $b_4,c_8\in k[y,z]$ be binary forms of degrees $4$ and $8$ such that
\[
f=ax^8+x^4b_4(y,z)+c_8(y,z)
\]
defines a smooth plane octic.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The double plane $w^2=f$ satisfies the Tate conjecture.
\item If $p=5$ or $p\ge 11$, the fourth cover $w^4=f$ satisfies the Tate
conjecture.
\item If $p=7$, the fourth cover $w^4=f$ satisfies the Tate conjecture
provided there is no point of $\PP^1_{\kbar}$ at which $c_8$ vanishes and
$b_4$ vanishes to order at least two.
\end{enumerate}
\end{introthm}

The divisor assertions for the double and fourth covers are special
cases of \cite[Theorem~1.1]{OpenAITate}.

The equation of Theorem~\ref{thm:C} is the normal form of a smooth octic
invariant under a projective homology of order four, $x\mapsto ix$; any
smooth plane octic with such a symmetry can be brought to it after a finite
extension of $k$ (Section~\ref{sec:octic}).  We also record (Proposition~\ref{prop:sign}) that every
smooth double octic $w^2=g_4(x^2,y^2,z^2)$ satisfies the Tate conjecture
when $p$ is odd; this follows from the Tate conjecture for K3 surfaces by a
quotient argument.

\subsection{A family of geometric genus 144, and BSD}

Let $E_0$ be an elliptic curve with origin $O$ over $k$, with $p\ge 5$, put
$R=\PP^1\times E_0$, $L=\cO_{\PP^1}(2)\boxtimes\cO_{E_0}(O)$, and let
$s\in H^0(R,L^{2})$ have smooth zero divisor.  Let $X\to R$ be the double
cover $w^2=s$, let $X_6=X\times_{E_0,[6]}E_0$ be its pullback along
multiplication by $6$, and let $Y$ be the cyclic fourth cover $z^4=[6]^*s$
formed with the line bundle
$L'=\cO_{\PP^1}(1)\boxtimes\cO_{E_0}(18\,O)$, whose square is the defining
bundle of $X_6$ (Section~\ref{sec:144}).  A third input,
Hypothesis~\ref{hyp:shimura}, collects the good-reduction properties of
integral models of orthogonal and spin Shimura varieties and their special
endomorphisms that the proof uses.

\begin{introthm}[Geometric genus $144$]\label{thm:D}
Assume $p\ge 5$ and Hypothesis~\ref{hyp:shimura} at $p$.  For every $s$ as
above:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item the surfaces $X$ and $X_6$ satisfy the Tate conjecture, and
$p_g(X_6)=36$;
\item the surface $Y$ satisfies the Tate conjecture, and $p_g(Y)=144$;
\item the Jacobian of the genus-one generic fibre of $X\to E_0$, and that of
$X_6\to E_0$, satisfy the conjecture of Birch and Swinnerton-Dyer over
$k(E_0)$ and over $k'(E_0)$ for every finite extension $k'$ of $k$.
\end{enumerate}
\end{introthm}

The divisor Tate and Birch--Swinnerton-Dyer assertions also follow from
\cite[Theorems~1.1 and~1.2]{OpenAITate}, while the geometric genera
are computed in Section~\ref{sec:144}.

\subsection{BSD on an open set of a family with \texorpdfstring{$p_g=2$}{pg = 2}}

\begin{introthm}\label{thm:E}
There are an integer $p_0$ and a nonzero polynomial $P\in\Z[s,t]$ with the
following property.  Let $k$ be a finite field of characteristic $p>p_0$
and let $s,t\in k$ with $P(s,t)\ne 0$.  Put $D=z(z-1)$, let $C_{s,t}$ be the
smooth projective curve $u^3=D^2(z-s)(z-t)$, let $K=k(C_{s,t})$, and let
$E/K$ be the elliptic curve $y^2=x^3+D^2x+D^2$.  Then $T_p\Sha(E/K)=0$, and
the conjecture of Birch and Swinnerton-Dyer holds for $E/K$ and for
$E/k'(C_{s,t})$ for every finite extension $k'$ of $k$.  No bound on the
analytic or Selmer rank is assumed.  The associated elliptic surface
$X=X_{s,t}$ has $p_g=2$ and irregularity $2$.  The variable summand
of $H^2_\et(X_{\kbar},\Ql(1))$, the kernel of averaging over the
cubic deck group, has dimension $12$ over $\Ql$ for $\ell\ne p$.
The geometric Mordell--Weil rank is at least four.  The set
of $(s,t)$ in the statement contains members of geometric Mordell--Weil
rank at least six, in arbitrarily large characteristic.
\end{introthm}

The Birch--Swinnerton-Dyer and $T_p\Sha$ assertions follow from
\cite[Theorem~1.2]{OpenAITate}, including over finite constant extensions.

Theorem~\ref{thm:E} holds on a nonempty Zariski open set of the parameter
space for sufficiently large $p$.  Theorem~\ref{thm:U} proves the Tate
conjecture for a unitary summand with full monodromy and enough variation,
allowing $h^{2,0}>1$.  Corollary~\ref{cor:UBSD} combines this result with
the complementary divisor classes in the proof of Theorem~\ref{thm:E}.

\subsection{Method}

The unitary arguments for the cyclic planes and for Theorem~\ref{thm:E}
begin with a half-twist.  A summand of the cohomology of a surface on which
an imaginary quadratic field $E$ acts, with all holomorphic two-forms
in one embedding of $E$ (\emph{one-sided}), becomes of weight one after a
Tate twist and tensoring over $E$ with the first cohomology of a CM elliptic
curve $B$ of the opposite type
\cite[\S 1.4]{vG01}.  Van Geemen and Izadi \cite[arXiv:math/0008170v1, \S 4.4, pp.~11--12]{vGI02} computed
the complex sextic eigenspaces, and Moonen \cite[\S 4.5, case $d=6$]{MooFam17} used
the half-twist for the order-three and order-six pieces of the sextic motive.
In the fixed-prime arguments for cyclic planes, the half-twist over a level
cover of the parameter space is the first cohomology of an abelian scheme
$\cA$, and a Tate
class on a member becomes, by Tate's theorem, an $\cO_E$-linear
homomorphism $\cA_x\to B_x$.  Such a homomorphism deforms over the
mixed-characteristic base subject to $m=h^{2,0}$ equations, so it lifts to
characteristic zero, where it is a divisor by the Lefschetz $(1,1)$ theorem,
unless it lies on an excessive component of the special fibre, of
codimension at most $m-1$.

For the cyclic planes we analyse excessive components at a
\emph{fixed} prime.  Proposition~\ref{prop:reduction} reduces the
problem on each such component to finding divisor classes that
account for the homomorphisms at its geometric generic point.  On such a
component the saturated image of the homomorphism gives a horizontal
subbundle of the de Rham bundle of $\cA$, and with the integral comparison of
Proposition~\ref{hyp:comp} this becomes a polynomial identity in the Jacobian
ring of the branch curve.  Differentiating it along the component gives a
trace identity for a linear vector field on the plane
(Proposition~\ref{prop:trace}), which forces the branch curve to have a
restriction to an auxiliary line or conic that is invariant under a binary
vector field.  The auxiliary curve lives in a fixed projective space, so only
finitely many types occur: a smooth conic, two lines, a double line, and
finitely many eigenvalue patterns.
The exclusions use dimension, smoothness and, in two cases,
crystalline Frobenius.  On a splitting curve the components
above it supply the algebraic classes needed to exhaust the
possible homomorphisms.  At $p=2$ the two Frobenius maps of
a supersingular elliptic quotient give a reciprocity law between
two Cartier pairings (Section~\ref{sec:triple2}).  At $p=5$
the binary cubic in Section~\ref{subsec:fourth} would put the
line of an ordinary elliptic quotient in the bottom conjugate
step, which its Frobenius excludes.  Some primes
survive the eigenvalue calculations.  In the cyclic sextic case the identity
$6\cdot(-5)+1=-29$ leaves the prime $29$, and Theorem~\ref{thm:B} specifies
the closed set excluded by this argument in that characteristic.

For the family of genus $144$, the order-two quotient decomposes, under a
generalized dihedral group of automorphisms, into K3-type summands with
nonconstant period, and a sweep by divisors at finitely many fibres makes the
Kuga--Satake comparison arithmetic without an absolute Hodge seed
(Section~\ref{sec:144}).  After a finite extension of the function field,
the primitive order-four Jacobian factor is isogenous to a constant factor,
and Tate's theorem applies after that base change.  For
Theorem~\ref{thm:E}, the Ax--Schanuel theorem of Bakker and Tsimerman
\cite{BT19} in characteristic zero bounds, through finitely many jets, the
dimension of the characteristic-$p$ loci of special homomorphisms, and this
bound is one less than the dimension forced by deformation theory
(Section~\ref{sec:bsd}).  The same comparison of dimensions appears in
the work of Urbanik and Yang \cite[\S 1.3]{UY26Line} on lifting line bundles.  In
Theorem~\ref{thm:E} it is a special homomorphism on the unitary half-twist
that is lifted and used to obtain a divisor class.

\subsection*{Changes from Version 2}
Version~3 writes out several arguments in full, adds exact locators, and
corrects a sentence in the proof of Theorem~\ref{thm:E} at $p=109$; no
theorem changes.  The arguments written out include the Kodaira--Spencer
maps of the cyclic planes in every characteristic prime to the covering
degree (Lemma~\ref{lem:KS}), with an algebraic Leibniz rule for the
Gauss--Manin connection (Lemma~\ref{lem:GMcup}); the extension of
homomorphisms of abelian schemes, and good reduction, over discrete
valuation rings whose residue field need not be perfect
(Lemmas~\ref{lem:homext} and~\ref{lem:goodred}); an equivariant form of the
obstruction to lifting homomorphisms (Lemma~\ref{lem:obsequi}), which
avoids crystalline deformation theory; the Kuga--Satake period map of
Section~\ref{sec:144}; the trace identities for the octic family; the weak
Mumford--Tate step in Lemma~\ref{lem:AS}; and the invariants in
characteristic $p$ of the surfaces of Theorem~\ref{thm:E}.  In the proof of
Theorem~\ref{thm:E}, Version~2 stated that the four sections of the rational
elliptic surface remain independent in characteristic $p$; this fails at
$p=109$, where the Mordell--Weil rank of that surface is three.  The proof
now takes $p_0\ge109$, which the statement allows.
Lemma~\ref{lem:hodgecyc} proves the torsion freeness of Hodge cohomology
that the proofs of Lemmas~\ref{lem:connection} and~\ref{lem:KS} use, for
every smooth simple cyclic plane with $p\nmid r$.

\subsection*{Changes from Version 1.2}
The entry for the row $a_0=0$ of table~\eqref{eq:rowtable} was wrong
($n=10$ in place of $n=8$), and the rank bound derived from it did not
follow; the table is corrected and that rank bound is now proved by a
different argument (Section~\ref{subsec:fourth}).  Theorems~\ref{thm:A}--\ref{thm:D}
retain their statements.  Theorem~\ref{thm:E} now gives the dimension
in geometric \'etale cohomology over $\Ql$, with the same range and
numerical conclusions.  The integral comparison of
Section~\ref{sec:inputs} is now Proposition~\ref{hyp:comp}, with a proof from
the cited results; the proof of Proposition~\ref{thm:triple5} and the steps of
Section~\ref{sec:triple2} that were compressed (the tangent space of the
nilpotent case, the first-order constancy of the binary field, and the
reciprocity law~\eqref{eq:reciprocity}) are written out; locators are added to
most of the citations used in proofs.  The freeness criterion for
Breuil--Kisin modules used in Proposition~\ref{hyp:comp} is proved in the
text, the torsion freeness of the octic family is verified in
Section~\ref{sec:octic}, and the proof of Theorem~\ref{thm:ruled2} now writes
out the Kodaira--Spencer computation and the local computation at the nodes
of the pencil; it also corrects the number of nodes acquired at a general
point of the resultant component, which is two, not one (the conclusion is
unchanged).
This version also records the relation to \cite{OpenAITate}.

\section{Conventions and inputs}
\label{sec:inputs}

\subsection{The Tate conjecture for a summand}
Throughout, $k$ is a finite field of characteristic $p$, $\ell\ne p$ is a
prime, and for a smooth projective surface $X/k$ we write $H_X$ and $F$ as
in~\eqref{eq:tate}, and $H_X^{\per}$ for the left side of~\eqref{eq:tate}.
If $e$ is an idempotent of the rational algebra of correspondences of
$X_{\kbar}$ that commutes with a power of $F$, we say that the image $eH_X$
\emph{satisfies the Tate conjecture} if $eH_X^{\per}$ is spanned by classes
of divisors on $X_{\kbar}$.  When $H_X=\bigoplus_i e_iH_X$ for orthogonal
idempotents $e_i$ and every $e_iH_X$ satisfies the Tate conjecture, so does
$X$.

\begin{remark}\label{rem:basic}
(a) Since the intersection form is nondegenerate on $\NS(X_{\kbar})_\Q$ by
the Hodge index theorem, its orthogonal complement in $H_X$ is $F$-stable,
and~\eqref{eq:tate} excludes a nontrivial generalized eigenspace of $F$ at a
root of unity outside the algebraic part.

(b) For a smooth projective geometrically connected surface, the Tate
conjecture in codimension $0$ is trivial and in codimension $2$ it follows
from the degree map, since $H^4_\et(X_{\kbar},\Ql(2))=\Ql$.  Hence every
surface for which we prove~\eqref{eq:tate} satisfies the Tate conjecture in
all codimensions.

(c) Statement~\eqref{eq:tate} for $X$ is unchanged by a finite extension of
$k$, and it implies the arithmetic statement over every finite extension of
$k$, since a Frobenius-invariant class that is a combination of divisor
classes over $\kbar$ is a combination of Frobenius-invariant ones, by
averaging over a finite Galois orbit.
\end{remark}

\subsection{Cyclic covers}
\label{subsec:cyclic-covers}
Let $r\ge 2$ with $p\nmid r$, and let $f\in k[x,y,z]$ be a form of degree
$N=rb$ whose zero locus $D\subset\PP^2$ is a smooth curve.  The surface
$X_f:\ w^r=f$ in $\PP(1,1,1,b)$ is smooth: away from $D$ the derivative in $w$
is invertible, and along $D$ smoothness follows from $df\ne 0$.  This holds
also when $p\mid N$ (for example $p=2$, $r=3$, $N=6$).  The group $\mu_r$
acts by $w\mapsto\zeta w$, and $H^2(X_f)$ decomposes by characters of
$\mu_r$; the invariant part is $H^2(\PP^2)$.  For $r\in\{3,4,6\}$ the
characters of exact order $r$ form one rational summand, with coefficient
field the imaginary quadratic field $E=\Q(\zeta_r)$.
If instead $p\mid r$, the hypersurface $w^r=f$ is smooth at points
over a smooth zero curve of $f$, since there a base derivative is
nonzero.  The derivative in $w$ vanishes identically, so any
critical point of $f$ off the curve gives a singularity above it
over the algebraic closure.  For example, in
characteristic two the conic $xy+z^2=0$ is smooth, but
$w^2=xy+z^2$ is singular at $[x:y:z:w]=[0:0:1:1]$.
The cyclic-plane arguments here assume $p\nmid r$.

We use the following transfer.  Let $H$ be a finite group acting on a
variety $X$ over an algebraically closed field, and let $\pi:X\to Y$ be a
finite surjective morphism, constant on $H$-orbits, whose geometric fibres
are single $H$-orbits.  Since $\pi$ is finite, the stalk of $\pi_*\Ql$ at a
geometric point of $Y$ is the space of $\Ql$-valued functions on its fibre,
so $(\pi_*\Ql)^H=\Ql$.  As $\pi_*$ is exact and taking $H$-invariants is
exact on $\Ql[H]$-modules, pullback gives isomorphisms
\begin{equation}\label{eq:transfer}
\pi^*:\ H^i(Y,\Ql)\xrightarrow{\ \sim\ }H^i(X,\Ql)^H ,
\end{equation}
compatible with Frobenius when the data are defined over a finite field.
For $X_f$ and the map $(x,y,z,w)\mapsto(x,y,z)$ the fibres are the
$\mu_r$-orbits, which gives the description of the invariant part above.

Over $\kbar$, a connected tame cyclic cover of $\PP^2$ with smooth nonempty
branch locus is a simple cyclic cover $w^r=f$ with $\deg f$ divisible by
$r$.  Indeed, let
$Z\to\PP^2$ be finite, with $Z$ normal and connected, Galois with cyclic
group of order $r$, $p\nmid r$, and \'etale outside a smooth curve $D$ of
degree $N$ with equation $f$.  The curve $D$ is irreducible, since two of its
components would meet, at a point where $D$ is singular.  Put
$K=\kbar(\PP^2)$.  By Kummer theory the function field of $Z$ is
$K(g^{1/r})$ for some $g\in K^\times$, and the ramification index over a
prime divisor $Q$ of $\PP^2$ is $r/\gcd(r,v_Q(g))$.  So $\dv g=aD+rM$ for an
integer $a$ and a divisor $M$.  Let $e=\gcd(a,r)$.  Then $\dv g$ is $e$ times
a divisor of degree zero, which is principal as $\Pic\PP^2=\Z$; so $g$ is an
$e$-th power in $K$, $\kbar$ being algebraically closed, and
$[K(g^{1/r}):K]\le r/e$.  Hence $e=1$, and since $\dv g$ has degree zero,
$r$ divides $N$; write $N=rb$.  Choose $c$ with $ac\equiv1\pmod r$ and a
linear form $l$.  Then $\dv(g^c)-\dv(f/l^N)$ is $r$ times a divisor of
degree zero, so $g^c=\lambda h^rf/l^N$ with $h\in K^\times$ and
$\lambda\in\kbar^\times$, and $K(g^{1/r})=K(g^{c/r})=K\bigl((f/l^N)^{1/r}\bigr)$.
This is the function field of $X_f$, which is normal and finite over
$\PP^2$; so $Z$ and $X_f$ are both the normalization of $\PP^2$ in it, and
$Z\simeq X_f$ over $\PP^2$.  The theorems of this paper fix $r$ and the
branch degree $N$.

\subsection{Standard results used}
\label{subsec:standard}
We use the following theorems, cited at their sources.
\begin{enumerate}[label=(S\arabic*)]
\item\label{S:tate} For abelian varieties $A_1,A_2$ over a finitely
generated field $K$ of characteristic $p>0$ and $\ell\ne p$,
\[
\Hom_K(A_1,A_2)\otimes\Ql
 \simeq \Hom_{\Gal(\bar K/K)}(V_\ell A_1,V_\ell A_2).
\]
For finite fields see Tate \cite[Main Theorem~(1) and Lemma~1(2)]{Tate66}.
For Zarhin's results with restrictions on transcendence degree and
characteristic see \cite[\S\S 1.0--1.1]{Zar75}.  For the general
statement, including $p=2$, see Moret-Bailly
\cite[Ch.~XII, \S\S 0.1--0.2 and Theorem~2.5(i)]{Mor85}.
\item\label{S:lef} The Lefschetz $(1,1)$ theorem: on a smooth complex
projective variety every rational Hodge class in degree two is a rational
linear combination of classes of divisors, and every integral one is $c_1$
of a holomorphic line bundle \cite[\S 2.2, Conjecture~1 and the two
paragraphs following it]{Voi05}.  Smooth proper base change
\cite[Exp.~XVI, Corollaire~2.2]{SGA4}.  Specialization of divisor classes
in a smooth proper family over a trait: the total space is regular, so a
divisor on the generic fibre extends by closure; the Kummer class $c_1$ is
natural for pullback; and the specialization map is restriction to the
geometric generic fibre composed with the inverse of the isomorphism of
\cite[Exp.~XVI, Corollaire~2.2]{SGA4}.  Rational maps from a regular
two-dimensional noetherian scheme to a proper scheme are resolved by
finitely many blow-ups in closed points (Stacks Project, Lemma~54.4.3,
Tag~\texttt{0C5H}), and each blow-up is regular with exceptional curve
$\PP^1$ (Stacks Project, Lemmas~54.3.1 and~54.3.2, Tags~\texttt{0AGQ}
and~\texttt{0AGR}).  For a generically finite proper map $g$ of smooth
projective surfaces, $g_*g^*=\deg g$ on $H^2$: by the projection formula
\cite[Remark~24.2(a),(e)]{MilLEC}, $g_*g^*x=g_*(1)\cup x$, and
$g_*(1)=\deg g$ because over a dense open set on which $g$ is finite and
flat the fibre over a point is a zero-cycle of degree $\deg g$, inseparable
degree included.
\item\label{S:hodge} Hodge classes on abelian varieties are
absolute Hodge \cite[Main Theorem~2.11]{Del82}.  For abelian
varieties over $\overline{\Q}$ their $p$-adic \'etale and de Rham
realizations agree under de Rham comparison for each prime and
each embedding \cite[preprint, (0.2) and Theorem~(0.3)]{Bla94}.
For the formulation for abelian motives over a field with a
discrete valuation of perfect residue field of characteristic $p$,
see \cite[\S\S 1.6--1.8]{MP15}.
For smooth proper families on smooth connected separated complex
algebraic bases we use global invariant cycles, the fixed part
and propagation of Hodge type for a global flat class
\cite[Theorem~4.1.1(ii), Corollary~4.1.2 and (4.1.3.1)]{Del71}.
These apply also to the geometric tensor constructions here by
products, duality, twists and direct summands.
On smooth complex quasi-projective bases the polarizable integral
variations of types $(1,0),(0,1)$ on lattices used here are realized
as first cohomology of abelian schemes by
\cite[Rappel~(4.4.3), p.~51]{Del71} applied to the dual variation.
At sufficiently fine level the Siegel quotient has torsion-free
arithmetic group, so Borel's algebraicity theorem \cite{Bor72}
in the form of \cite[Theorem~3.14, p.~39]{MilSV} applies to
the holomorphic period map.

On fibres, a rational Hodge map
on first cohomology comes contravariantly from a homomorphism
up to isogeny.  Indeed, on dual homology clear denominators to
obtain a complex-linear map preserving lattices, and the resulting
map of projective complex tori is algebraic.
\item\label{S:hom} For abelian schemes $\cA,\mathcal B$ over a base $T$,
homomorphisms $\cA\to\mathcal B$ are represented, through their graphs, by
a $T$-scheme that is separated and locally of finite type
\cite[\S 4(c)]{Gro61}.  For a small extension $R'\to R$ of local Artin
rings with kernel $I$, $\mathfrak m_{R'}I=0$, and closed point $x$, the
obstruction to lifting a morphism $a$ over $R'$ lies in
$H^1(\cA_x,a^*T_{\mathcal B_x})\otimes I$, and the lifts, when they exist,
form a torsor under $H^0(\cA_x,a^*T_{\mathcal B_x})\otimes I$
\cite[Exp.~III, Corollaire~5.2]{SGA1}.  As $\cA_x$ is proper and connected
this group is $\Lie(\mathcal B_x)\otimes I$, acting by infinitesimal
translations, so a homomorphism has at most one lift preserving the zero
section, and such a lift is a homomorphism (apply the same uniqueness to
$(u_1,u_2)\mapsto h(u_1+u_2)-h(u_1)-h(u_2)$).  Hence the homomorphism
scheme is unramified, and homomorphisms over a connected Artinian base are
determined by their special fibre.  Lemma~\ref{lem:obsequi} below gives the
equivariant form of the obstruction directly, without crystalline
deformation theory.  By Grothendieck--Messing theory
\cite[Ch.~V, Theorem~1.6]{Mes72}, in the form
\cite[(2.2), (2.3), (2.4) and (2.7)]{CO09}, this obstruction is the failure
of the crystalline realization of $a$ to carry the lifted Hodge filtrations
into each other; we use only the dimension of the obstruction space, which
Lemma~\ref{lem:obsequi} gives.  Poincar\'e reducibility over an
algebraically closed field \cite[Proposition~10.1 and its proof]{MilAV}.
For an exact sequence $0\to\cA'\to\cA\to\cA''\to0$ of abelian varieties over
a perfect field, the invariant differentials and the groups $H^1(\cO)$ form
exact sequences, and $H^1_\dR$ is an extension of the second by the first
\cite[Corollary~5.11]{Oda69}; so the sequence of $H^1_\dR$ is exact and
strict for the Hodge filtration.
\item\label{S:cartier} Let $\mathcal Y/W(k')$ be smooth proper,
with $k'$ perfect of characteristic $p$, with torsion-free
crystalline cohomology of the special fibre and torsion-free
Hodge cohomology of the lift.  Put
\[
 H=H^j_\crys(\mathcal Y_{k'}/W(k')),\qquad
 \bar H=H/pH,\qquad M^i=\{x\in H:\varphi x\in p^iH\}
 \quad(i\ge0).
\]
Here $\varphi$ is semilinear for Witt Frobenius $\sigma$.
Hodge cohomology commutes with reduction by the exact sequence
for multiplication by $p$.  Degeneration in characteristic zero
and freeness give degeneration on the lift and on the special
fibre by equality of dimensions, using crystalline base change.
Write $C_i$ for the increasing conjugate filtration in degree $j$,
with $C_{-1}=0$.  Mazur's theorem gives, for $i\ge0$,
\[
 \Fil^i\bar H=\im(M^i\to\bar H),\qquad
 C_i\bar H=\im(p^{-i}\varphi(M^i)\to\bar H).
\]
We use the constant $F$-span with trivial log structures.
Crystalline cohomology is torsion-free in degrees $j$ and $j+1$,
and Hodge degeneration at $E_1$ gives conjugate degeneration at $E_2$
\cite[Theorem~5.2.13 and Corollary~7.4.4]{Ogu94}.
In Ogus's notation $A^i$ on $\sigma^*H$ induces the twisted
Hodge step, and $N^{-i}H=H\cap p^{-i}\varphi(H)$ induces
$C_i\bar H$, of decreasing spectral sequence index $j-i$
\cite[p.~4, (5.1.1.1) on p.~94, Proposition~7.4.2 and
Theorem~7.4.3(2) on pp.~148--151]{Ogu94}.
For $0\le i\le j$, $x\mapsto p^{-i}\varphi(x)$ on $M^i$
induces the inverse Cartier isomorphism
\[
 \sigma^*\gr_F^i\bar H\xrightarrow{\ \sim\ }
 C_i\bar H/C_{i-1}\bar H .
\]
The twist linearizes Frobenius.  For the normalization and direction
see \cite[proof of Lemma~7.2.4, p.~138, and
Corollary~7.3.5(1), pp.~144--145]{Ogu94}.
For $i\ge1$ the lifts of a given class in $\Fil^i\bar H$
on which division is integral are exactly $x+pM^{i-1}$
for any one such lift $x$, since $M^i\cap pH=pM^{i-1}$.
In particular for $i=1$ every lift works.

Put $d(n)=\min_{r\ge n}\{r-\ord_p(r!)\}$ for $n\ge0$
\cite[Definition~4.2.2]{Ogu94}.  For the integral Hodge
filtration of the lift and every $i\ge0$ one has
\[
 \sum_{a=0}^i p^{d(i-a)}\Fil^a H
   =\sum_{a=0}^i p^{d(i-a)}M^a .
\]
Both sides describe the $i$-th crystalline divided-power step
$A^i$ on $\sigma^*H$, written semilinearly.  On the twisted lift
the filtered de Rham complex at this step has degree-$q$ term
$p^{d(\max(i-q,0))}\Omega^q$.  Restriction from the formal lift
to the special fibre commutes with the direct image in degree $j$
and saturates the Hodge filtration by the divided powers of $(p)$,
giving the left side
\cite[Lemma~2.3.1, Theorem~6.1.1 and Theorem~6.3.2
with its proof on p.~126]{Ogu94}.
The right side is Ogus's Frobenius formula
\cite[Theorem~7.4.3(2), final display of the proof on p.~151]{Ogu94}.
Thus $\varphi(\Fil^iH)\subset p^{d(i)}H$, since
$d(i)\le a+d(i-a)$ for $0\le a\le i$.
Here $d(i)=i$ for $0\le i<p$
\cite[proof of Proposition~6.2.3, p.~123]{Ogu94}.
For $p=2$ and $i\ge1$ one has $d(i)=1$
(Stacks Project, Example~23.2.3, Tag~\texttt{07GN}, with
$r=2^m\ge i$ in the factorial valuation formula).
Crystalline Poincar\'e duality is compatible with $\varphi$, and the
crystalline--de Rham comparison with cup products.
\item\label{S:dR} For the analytifications of our smooth proper
families over smooth bases over finite extensions of $\Q_p$, we
use relative $p$-adic de Rham comparison for constant coefficients
with lisse higher direct images
\cite[Theorem~8.8(ii), Remark~8.9 and Theorem~9.3]{Sch13}.
The association to a de Rham local system of its filtered bundle
with integrable connection is functorial and compatible with
pullback
\cite[Theorem~3.9(ii)--(v)]{LZ17}.
\item\label{S:nos} The N\'eron--Ogg--Shafarevich criterion
\cite[\S 1, Theorem~1]{ST68}: let $K$ be a field with a discrete valuation
whose residue field is perfect, and let $\ell$ be a prime different from the
residue characteristic; an abelian variety over $K$ whose $\ell$-adic Tate
module is unramified has good reduction.  Lemma~\ref{lem:goodred} below
deduces the same conclusion, for the polarized abelian varieties with level
structure used here, over an absolutely unramified discrete valuation ring
of mixed characteristic whose residue field need not be perfect; that is
the case met at the generic points of a special fibre.
\item\label{S:K3} The Tate conjecture for surfaces over finite fields that
admit a dominant rational map from a product of two curves
\cite[Lecture~2, Proposition~13.1, with Proposition~11.1 and \S 11]{Ulm11},
applied over every finite extension; this includes rational and ruled
surfaces, which are birational to $C\times\PP^1$.  Under blowing up a closed
point, $\NS\otimes\Ql$ and the Tate classes in $H^2$ both acquire exactly
the class of the exceptional curve
\cite[Lecture~2, Example~8.5 and \S 11]{Ulm11}; for the cohomological half
see the blow-up sequence of the Stacks Project (Lemma~59.105.2,
Tag~\texttt{0EW3}), with Lemma~54.3.1 (Tag~\texttt{0AGQ}) there.  The Tate
conjecture for K3 surfaces over finite fields of every characteristic.  For
K3 surfaces over finitely generated fields of odd characteristic see
\cite[arXiv:1301.6326v3, Theorem~1]{MP15}; applied over every finite
extension of a finite field it gives~\eqref{eq:tate}.  In characteristic
two we use
\cite[Appendix~A, Theorem~A.1]{KMP16} with the corrected proof of
Proposition~A.12 in \cite[\S 1]{MP20}.  For the first complete
proof see the credit in \cite[p.~1]{MP20} and the repair of the
\'etaleness argument in
\cite[Remark~1.12, Proposition~6.5 and Remarks~6.9--6.10]{IIK21}.
\item\label{S:BSD} Let $\cE\to C$ be a regular relatively minimal
elliptic surface with section over a finite field $k$, with $C$ smooth
projective and geometrically connected and generic fibre $E$.
Over each finite extension $k'/k$, arithmetic divisor Tate for
$\cE_{k'}$ is equivalent to finiteness of the $\ell$-primary part of
$\Sha(E/k'(C))$ for one (equivalently every) $\ell\ne p$,
by the Brauer group comparison and the surface criterion
\cite[Theorems~3.1 and~5.2]{Tate66b}.  For the stronger Artin--Tate
results in odd characteristic see \cite[Theorems~4.1 and~6.1]{Mil75}.
For any abelian variety over a global function field, finiteness of
one primary part of $\Sha$ implies full BSD
\cite[Introduction, Theorem, p.~537]{KT03}.  Thus~\eqref{eq:tate}
gives BSD over every finite extension of the constants.
\end{enumerate}

\subsection{Inputs at a fixed prime}
\label{subsec:hyp}
The proofs at a fixed prime $p$ use the following two results, in the form
stated here.

\begin{theorem}[Extension of abelian schemes]\label{hyp:ext}
Let $\cO$ be a complete discrete valuation ring, unramified over $\Z_p$,
with perfect residue field, and let $\cT$ be a regular scheme, smooth over
$\cO$.  Let $\mathcal U\subset\cT$ be an open subscheme containing the
generic fibre and every point of codimension one of $\cT$.  Then every
abelian scheme over $\mathcal U$ extends to an abelian scheme over $\cT$.
\end{theorem}

If the special fibre is empty, $\mathcal U=\cT$.
Otherwise $\cT$ is faithfully flat over $\Z_{(p)}$.
Indeed it is flat by smoothness over the discrete valuation
ring and flatness of that ring over $\Z_{(p)}$, and its image
contains the closed point and hence also its generization.
Smoothness implies formal smoothness over a discrete valuation
ring of absolute ramification index $1\le p-1$.  Thus
\cite[Corollary~5]{VZ10} gives healthy regularity, including at
$p=2$.  Since $p$ is a non-zero-divisor, the generic points of
the special fibre have codimension one.  The open therefore
contains these points and the entire characteristic-zero fibre,
so \cite[Definition~1]{VZ10} gives the asserted extension,
uniquely.  The further assertion in that corollary for
$p$-divisible groups when $\dim\cT=2$ is not needed.

\begin{proposition}[Integral comparison in degree three]\label{hyp:comp}
Let $k'$ be a perfect field of characteristic $p$, $\cO=W(k')$,
$K=\cO[1/p]$, and let $Y_1,Y_2$ be smooth proper $\cO$-schemes.  For $i=1,2$
let $\Gamma_i$ be a finite monoid of $\cO$-endomorphisms of $Y_i$, and let
$e_i$ be an idempotent of the monoid ring $\Z_{(p)}[\Gamma_i]$, acting on every
cohomology of $Y_i$ below through pull-back.  Suppose that
$e_iH^j_\crys(Y_{i,k'}/\cO)$ is torsion free for $j=3,4$, and that the Hodge
cohomology $H^b(Y_i,\Omega^a_{Y_i/\cO})$, $a+b=3$, is torsion free, for
$i=1,2$.  Then every $\Gal(\bar K/K)$-equivariant isomorphism
\[
\varphi:\ e_1H^3_\et(Y_{1,\bar K},\Z_p)\xrightarrow{\ \sim\ }
           e_2H^3_\et(Y_{2,\bar K},\Z_p)
\]
induces an isomorphism $e_1H^3_\crys(Y_{1,k'}/\cO)\to
e_2H^3_\crys(Y_{2,k'}/\cO)$ that commutes with the crystalline Frobenius,
preserves the Hodge filtrations under the crystalline--de Rham comparison,
and becomes, after inverting $p$, the map induced by $\varphi$ under the
$p$-adic crystalline comparison.
\end{proposition}

\begin{proof}
Write $\mathfrak S=\cO[[u]]$, with the Frobenius $\sigma$ on $\cO$ extended by
$u\mapsto u^p$, and $E(u)=u-p$; fix a compatible system $\pi_n$ of $p^n$-th
roots of $p$ and put $K_\infty=\bigcup_nK(\pi_n)$.

(a) \emph{Breuil--Kisin cohomology and specialization.}
Write $F$ for module Frobenius, reserving $\varphi$ for the
given isomorphism, and still write $\sigma$ for Frobenius on
$\mathfrak S$.  For the $p$-adic completion of $Y_i$ take the
functorial perfect complex $R\Gamma_{\mathfrak S}(Y_i)$ of
\cite[Definition~1.1, Theorems~1.2 and~11.2, Remark~1.3]{BMS19}.
It has semilinear Frobenius whose linearization becomes invertible
after inverting $E$.  Frobenius on $\mathfrak S$ is finite flat
with basis $1,u,\ldots,u^{p-1}$ over its image, so this assertion
passes to cohomology.  Put
\[
 P_i=e_iR\Gamma_{\mathfrak S}(Y_i),\qquad M_i^j=H^j(P_i),
 \qquad D_i^j=e_iH^j_\crys(Y_{i,k'}/\cO).
\]
Pullback reverses products but still sends an idempotent to
an idempotent.  Its coefficients are Frobenius-fixed and
$p$-integral.  The idempotent splits in perfect complexes, and
all the functorial comparisons restrict to this summand.
For $s_0:\mathfrak S\to\cO$ given by $u\mapsto0$ and
$s_0|_{\cO}=\sigma$, crystalline specialization gives
\[
 P_i\otimes^{\mathbb L}_{\mathfrak S,s_0}\cO
   \simeq e_iR\Gamma_\crys(Y_{i,k'}/\cO)
\]
compatibly with Frobenius.  Write
$\sigma^*Q=Q\otimes_{\cO,\sigma}\cO$ for $\cO$-modules $Q$.

A Breuil--Kisin module $M$ (a finitely generated $\mathfrak S$-module with
$\sigma^*M[1/E]\simeq M[1/E]$) such that $M/uM$ is torsion free over $\cO$ is
free over $\mathfrak S$.  Indeed, localize at the prime $(u)$, at which $p$ and
$E$ are units: $\sigma$ induces a map of discrete valuation rings with
$u\mapsto u^p$, so the torsion of $(\sigma^*M)_{(u)}$ has $p$ times the length
of that of $M_{(u)}$, and the Frobenius isomorphism forces both to vanish.
Hence $M[u]$, a finitely generated $\cO$-module with $M[u][1/p]=0$, has finite
length, and so does the $u$-torsion of $M'=M/N$, where $N$ is the largest
submodule of finite length; as $M'$ has none, $M'[u]=0$, and the snake lemma
for multiplication by $u$ embeds $N/uN$ in $M/uM$.  Since $N/uN$ has finite
length and $M/uM$ is torsion free, $N=uN$, so $N=0$ and $M[u]=0$.  Lifting a
basis of the free $\cO$-module $M/uM$ then gives $M\simeq\mathfrak S^r$, by
Nakayama's lemma and $\operatorname{Tor}_1^{\mathfrak S}(M,\mathfrak S/u)=M[u]=0$.
The resolution by multiplication by $u$, followed by the exact
pullback by $\sigma$, gives
\[
 0\longrightarrow\sigma^*(M_i^j/uM_i^j)
 \longrightarrow D_i^j
 \longrightarrow\sigma^*(M_i^{j+1}[u])\longrightarrow0,
 \qquad M[u]=\ker(u:M\to M).
\]
Indeed the last term before pullback is
$\operatorname{Tor}_1^{\mathfrak S}(M_i^{j+1},\mathfrak S/u)$.
Since $\sigma$ on $\cO$ is an automorphism, torsion freeness
of $D_i^4$ gives torsion freeness of $M_i^4/uM_i^4$.
The criterion just proved makes $M_i^4$ free, so $M_i^4[u]=0$.
Thus
\[
 \sigma^*(M_i^3/uM_i^3)\simeq D_i^3
\]
by the Frobenius-compatible base-change map.  The hypothesis
on $D_i^3$ and the same criterion now give freeness of $M_i^3$.

Let $C=\widehat{\bar K}$, $A_{\rm inf}=W(\cO_C^\flat)$,
$W'=W(\overline{k'})$ and $D_i=D_i^3$.  Set
$T_i=e_iH^3_\et(Y_{i,\bar K},\Z_p)$.
Write $\pi^\flat$ for the chosen system of roots and
$\mu=[\epsilon]-1$ for a compatible system of primitive
$p$-power roots of unity $\epsilon$.  Use the flat map
\[
 \iota:\mathfrak S\longrightarrow A_{\rm inf},\qquad
 \iota|_{\cO}=\sigma,\qquad u\longmapsto[\pi^\flat]^p
 \qquad\text{\cite[Lemma~4.30]{BMS18}}.
\]
By \cite[Theorem~1.2(1)]{BMS19}, $P_i\otimes_{\mathfrak S,\iota}
A_{\rm inf}$ is the projected $A_{\rm inf}$-complex $Q_i$
of the completed base change to $\cO_C$.
Theorem~14.3 of \cite{BMS18} applies before projection, with
all comparisons compatible with pullbacks.  In particular
\[
 N_i=H^3(Q_i)=M_i^3\otimes_{\mathfrak S,\iota} A_{\rm inf}
\]
is a finite free Breuil--Kisin--Fargues module.  We have
\[
 \begin{aligned}
 N_i[1/\mu]&\simeq T_i\otimes_{\Z_p}A_{\rm inf}[1/\mu],\\
 N_i\otimes_{A_{\rm inf}}W'&\simeq D_i\otimes_{\cO}W'.
 \end{aligned}
\]
The first comparison is Theorem~14.3(iv), using proper
algebraic--analytic comparison.  It gives
$T_i=(N_i\otimes_{A_{\rm inf}}W(C^\flat))^{F=1}$
by \cite[Lemma~4.26]{BMS18}, in particular $T_i$ is free.
For the second use Theorem~14.3(i) and crystalline base change.
Indeed the composite $\mathfrak S\to A_{\rm inf}\to W'$ is
$s_0$ followed by $\cO\to W'$, so the edge map on degree three
is an isomorphism by the same Tor calculation as above.  In
particular this specialization has source
$\sigma^*(M_i^3/uM_i^3)\otimes_{\cO}W'$.

We specify how the second comparison sits in the rational one.
Write $B^+_{\crys}=A_{\crys}[1/p]$.  There is a natural
isomorphism
\[
 c_i^+:\quad N_i\otimes_{A_{\rm inf}}B^+_{\crys}
        \xrightarrow{\ \sim\ } D_i\otimes_{\cO}B^+_{\crys}.
\]
Indeed, use \cite[Theorem~14.3(iii) and Proposition~13.21]{BMS18}.
Here the scheme over $\cO_C/p$ is already the base change of
$Y_{i,k'}$ along $k'\to\cO_C/p$, because $\cO=W(k')$.
Consequently one can use crystalline base change along
$\cO\to A_{\crys}$, compatible with the divided powers of $p$.
Passage from complexes to cohomology over $B^+_{\crys}$ is
legitimate because in every degree the cohomology of the full
$A_{\rm inf}$-complex becomes free after inverting $p$
\cite[Theorem~14.3 and its proof]{BMS18}, hence its summand
becomes projective.  On the crystalline side one is extending
vector spaces after inverting $p$.  All higher Tor terms
therefore vanish in these rational base changes.

Under $B^+_{\crys}\to W'[1/p]$, $c_i^+$ specializes to the
second comparison above with $p$ inverted, since the residue
comparison is obtained by base change from the $A_{\crys}$
comparison \cite[proof of Theorem~14.1, (iii) to (i)]{BMS18}.
On extending instead to $B_{\crys}$ and using the first
comparison, $c_i^+$ gives exactly the crystalline comparison
\[
 T_i\otimes_{\Z_p}B_{\crys}
     \simeq D_i\otimes_{\cO}B_{\crys}
\]
by \cite[discussion after Theorem~1.8 and proofs of
Theorems~14.5(i) and~14.6(i)]{BMS18}.
In particular $D_i[1/p]=D_\crys(T_i[1/p])$ under this
identification.

(b) \emph{Full faithfulness and the integral map.}
The linearized Frobenius of $M_i^3$ is injective with cokernel
killed by $E^3$.  Indeed, in the prismatic description
\cite[Example~1.9(3) and Theorem~1.8(6)]{BS22} there is a reverse
map with both composites multiplication by $E^3$, using flatness
of $\sigma$ on $\mathfrak S$.  Project the reverse map on both
sides, since the forward map intertwines the two idempotents.
The source is free and $E$ is a non-zero-divisor.
Thus the modules are effective of height at most three.

Extension to \'{e}tale Frobenius modules over the $p$-adic
completion of $\mathfrak S[1/E]$ is fully faithful
\cite[Proposition~2.1.12]{Kis06}.
Compose with the equivalence with $\Gal(\bar K/K_\infty)$-lattices
as in \cite[Theorem~7.2 and proof of Corollary~7.10]{BS23}.
We use the covariant realization
\[
 M\longmapsto (M\otimes_{\mathfrak S,\iota} W(C^\flat))^{F=1},
\]
dual to the contravariant Hom convention.  Using $\iota$ in
place of the embedding $u\mapsto[\pi^\flat]$ with untwisted
coefficients gives the same functor because Witt Frobenius on
$W(C^\flat)$ intertwines the embeddings and commutes with
the Galois action.  For $M_i^3$ the result is $T_i$ restricted
to $\Gal(\bar K/K_\infty)$ by (a).  Indeed that group fixes
the chosen roots, so the base change to $A_{\rm inf}$ and the
\'{e}tale comparison are equivariant.  Equivalently use
functorial prismatic base change with $u\mapsto[\pi^\flat]$
followed by Frobenius pullback
\cite[Theorem~1.8(4)--(5) and Example~1.9(2)--(3)]{BS22}.
These statements include $p=2$.

Full faithfulness applied to $\varphi$ and its inverse gives
inverse maps of Breuil--Kisin modules.  Write $h:M_1^3\to M_2^3$
for the first and $h_A:N_1\to N_2$ for its base change.
By \cite[Lemma~4.26]{BMS18} the latter is $\varphi$ after
inverting $\mu$ under the first comparison of (a).
On the Witt specializations of (a) the map is
$\sigma^*(h\bmod u)$ extended to $W'$.

Put $d=D_\crys(\varphi[1/p])$, defined since $\varphi$ is
equivariant for the full group $\Gal(\bar K/K)$.
One can also obtain the needed $h_A$ directly, independently of
the descent to $\mathfrak S$.  Under
\cite[Theorem~4.28 and Remark~4.29]{BMS18} the pair for $N_i$
consists of $T_i$ and the lattice $N_i\otimes B^+_{\dR}$
inside $T_i\otimes B_{\dR}$.  Via $c_i^+$ extended along
$B^+_{\crys}\to B^+_{\dR}$ this is
$D_i\otimes B^+_{\dR}$ in the rational comparison of (a).
Hence $\varphi$ carries the first lattice to the second by
$d\otimes1$.  Full faithfulness for pairs gives the unique
isomorphism $N_1\to N_2$ inducing $\varphi$, as required.

Over $B_{\crys}$ the equality
\[
 c_2^+\circ(h_A\otimes1)=(d\otimes1)\circ c_1^+
\]
holds by the rational comparison of (a).  It already holds over
$B^+_{\crys}$ by injectivity into $B_{\crys}$ and freeness.
Now apply $B^+_{\crys}\to W'[1/p]$.  By the compatibility in
(a), $d$ over $W'[1/p]$ is the rationalization of the integral
isomorphism $h_A\otimes W'$ on the indicated crystalline
lattices.  As $W'/\cO$ is faithfully flat, $d$ and $d^{-1}$
carry the original lattices into one another.  Indeed, each
matrix entry in $K$ which lies in $W'$ belongs to
$\cO$, since both valuation rings have uniformizer $p$.
This gives the required integral isomorphism, commuting with
Frobenius because it does so rationally and the target is
torsion free.

(c) \emph{Hodge filtrations.}  Since $K$ is unramified over $\Q_p$, the
crystalline--de Rham comparison $H^3_\crys(Y_{i,k'}/\cO)\simeq
H^3_\dR(Y_i/\cO)$ \cite[Summary~7.26, (7.26.3)]{BO78} identifies the map of (b) with an
isomorphism of the integral de Rham modules which, after inverting $p$, is
$D_\dR(\varphi)$, and $D_\dR(\varphi)$ preserves the Hodge filtrations of
$H^3_\dR(Y_{i,K}/K)$.
It remains to see that the integral Hodge filtration
$\Fil^aH^3_\dR(Y_i/\cO)$, the image of $H^3(Y_i,\Omega^{\ge a})$, is the
intersection of $H^3_\dR(Y_i/\cO)$ with its rational span.  In the
Hodge--de Rham spectral sequence of $Y_i/\cO$ the terms of total degree three
are torsion free by hypothesis.  A differential into such a term vanishes,
because it vanishes after inverting $p$ (degeneration in characteristic zero)
and its target is torsion free; inductively, every term of total degree three
on every page, and in particular $\gr^a_F H^3_\dR=E_\infty^{a,3-a}$, is a
submodule of a torsion-free module.  So $H^3_\dR/\Fil^a$, which is filtered
with the torsion-free graded pieces $\gr^b_F$, $b<a$, is torsion free, that
is, $\Fil^a$ is saturated.  A saturated submodule of a torsion-free module is
the intersection with its rational span, and an isomorphism preserving the
rational spans of two saturated submodules preserves the submodules.  The
idempotents preserve the Hodge filtrations, so the same holds on the
$e_i$-parts.
\end{proof}

The two idempotents used in Lemma~\ref{lem:fixedprime} have this
form.  On $\cX\times B$ we use the product of the surface
idempotent, the complement of averaging over the cyclic action
on $B$, and the matching projector~\eqref{eq:projector}.
On $\cA\times\PP^1$ we use $1-g^*$ for $g(a,t)=(a,t_0)$.

For $p\ge5$, degree three lies in the range $i\le p-2$ of
the classical Fontaine--Messing comparison with $\Z/p^n\Z$
coefficients, as stated in
\cite[arXiv:2012.04013v2, Theorem~1.2(2)]{LMP}.

The third input concerns orthogonal Shimura varieties and is used only for
Theorem~\ref{thm:D}; we state it as a hypothesis.  Let $L$ be a
quadratic lattice of signature $(n,2)$ over $\Z$, self-dual at $p\ge 5$,
and consider the orthogonal and spin Shimura varieties attached to $L$ with
hyperspecial level at $p$ and sufficiently small level away from $p$.

\begin{hypothesis}[Orthogonal Shimura varieties at $p$]\label{hyp:shimura}
For every such $L$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the orthogonal and spin Shimura varieties have smooth integral
canonical models over $\Z_{(p)}$; at compatible levels the spin-to-orthogonal
map is finite \'etale and surjective after allowing the necessary components;
the spin model carries the Kuga--Satake abelian scheme with its special
$\ell$-adic and crystalline realizations; and the tower with full prime-to-$p$
level has the extension property for regular schemes smooth over an
unramified discrete valuation ring of residue characteristic $p$;
\item at a special endomorphism of nonzero norm of the Kuga--Satake abelian
scheme over a point of characteristic $p$, the locus to which it deforms is
unramified over the integral spin model and defined locally by at most one
equation; in characteristic zero a special endomorphism is an endomorphism
whose Hodge realization lies in the special subspace, and over a finite field
its realizations lie in the special $\ell$-adic and crystalline subspaces;
\item at a point over a finite field of the integral spin model, after a
finite extension of the constants, the special endomorphisms span the
eventually Frobenius-invariant part of the special $\ell$-adic realization,
provided the dimension of that invariant part is the same for every
$\ell\ne p$ and for the crystalline realization.
\end{enumerate}
\end{hypothesis}

In these citations the spin similitude group is $\operatorname{GSpin}(L_\Q)$,
mapping to $\operatorname{SO}(L_\Q)$.  Take $n\ge1$, sufficiently
small level away from $p$ and its image on the orthogonal side, with
the corresponding components.  For the Hodge-type tower see
\cite[Theorem~2.3.8]{Kis10}.  For both towers at an odd self-dual
prime see \cite[arXiv:1212.1243v6, \S\S 3.2, 4.2--4.3 and Theorem~4.4]{MP16}.
The extension property applies to our test schemes by
\cite[arXiv:1212.1243v6, Theorem~2.14(2)]{MP16}, since at points above $p$ one has
$p\notin\mathfrak m^2$.  The integral finite \'etale cover is
described in \cite[arXiv:1212.1243v6, \S 5.24]{MP16}.  For the Kuga--Satake scheme and
special realizations see \cite[arXiv:1212.1243v6, \S\S 4.5 and 5.2--5.11]{MP16}.
For~(b) see in particular \cite[arXiv:1212.1243v6, Lemma~5.4, Proposition~5.6,
\S\S 5.14--5.20 and 7.17]{MP16}.  Hypothesis~\ref{hyp:shimura}(b)
asserts that the deformation ideal of a single special endomorphism of
nonzero norm is locally principal.

For~(c), \cite[\S 5.1, Assumption~5.2 and Theorem~5.4]{MP15}
identifies the rational special endomorphisms, after extension of
scalars, with the stabilized invariant spaces, including the
crystalline one.  That section also assumes
the condition of \cite[\S 3.5]{MP15} that at every odd prime $q$
the lattice is maximal locally or the
$q$-primary part of its discriminant group is cyclic.  Self-duality
at our chosen $p$ alone does not impose this at the other primes.
For the centralizer input compare \cite[Proposition~5.10]{MP15}
and \cite[Corollary~2.3.2]{Kis17}.  Our argument for
Theorem~\ref{thm:D} remains conditional on
Hypothesis~\ref{hyp:shimura} as stated.

\section{Half-twists and homomorphism loci at a fixed prime}
\label{sec:machine}

\subsection{Setting}\label{subsec:setting}
Let $\Lambda$ be a localization of the ring of integers of a number field
$L_0$ in which $p$ is unramified, and let $S$ be a smooth $\Lambda$-scheme
with geometrically connected fibres of relative dimension $d$.  Let
$\cX\to S$ be a smooth projective family of surfaces with an action of
$\mu_r$, $r\in\{3,4,6\}$, $p\nmid r$, and possibly a second finite group of
automorphisms of order prime to $p$ commuting with it.  Let $\bV\subset
R^2f_*\Q(1)$ (on the complex fibre, and its $\ell$-adic and de Rham
counterparts) be the image of an idempotent $e$ of the group ring over
$\Z_{(p)}$ of the finite group generated by $\mu_r$ and the second group (so
that Proposition~\ref{hyp:comp} applies to it), on which $\mu_r$ acts through
characters of exact order $r$.
Then $\bV$ is a module over the imaginary quadratic field $E=\Q(\zeta_r)$
(or $E=\Q(i)$ for the octic family of Section~\ref{sec:octic}), and we write
$\bV_+,\bV_-$ for its two embedding components.  We say $\bV$ is
\emph{one-sided} if its Hodge numbers are
\begin{equation}\label{eq:onesided}
\begin{array}{c|ccc}
 & h^{2,0} & h^{1,1} & h^{0,2}\\ \hline
\bV_+ & m & n & 0\\
\bV_- & 0 & n & m
\end{array}
\end{equation}
with $m\ge 1$.  The surface families of this paper and their one-sided
summands are listed in the sections where they are used.

Choose an elliptic curve $B$ over $\Lambda$ (after enlarging $L_0$ and
inverting finitely many primes other than $p$) with an action of $\cO_E$,
with good reduction at $p$, whose holomorphic differential lies in the minus
embedding.  For $E=\Q(\zeta_3)$ one can take $Y^2+Y=X^3$ with its order-three
automorphism, which has good reduction away from $3$; for $E=\Q(i)$ one can
take $Y^2=X^3-X$, which has good reduction away from $2$.  The
\emph{half-twist} is
\begin{equation}\label{eq:halftwist}
\bW=\bV\otimes_E H^1(B).
\end{equation}
It is a polarizable variation of Hodge structure of weight one, with
\[
\bW_+:\ (1,0)^m,\ (0,1)^n,\qquad \bW_-:\ (1,0)^n,\ (0,1)^m .
\]
We use the integral lattice given by the image of the matching-character
projector
\begin{equation}\label{eq:projector}
P=\frac1r\sum_{i=0}^{r-1}(\tau^i)^*\otimes(\sigma^{-i})^*
\end{equation}
on the integral tensor product $e H^2(\cX,\Z)\otimes H^1(B,\Z)$, where $\tau$
generates $\mu_r$ and $\sigma$ is the corresponding automorphism of $B$; at
$p$ its denominators are units.  After a finite \'etale level cover $T\to S$
of level prime to $p$, the variation $\bW$ is the first cohomology of a
polarized abelian scheme $\cA\to T_\CC$ with $\cO_E$-action (by~\ref{S:hodge}),
and there is an isomorphism of $E$-local systems
\begin{equation}\label{eq:beta}
\beta:\ \underline{\Hom}_E\bigl(H^1(B),H^1(\cA)\bigr)\xrightarrow{\ \sim\ }
\bV .
\end{equation}
An $\cO_E$-linear homomorphism $a:\cA_x\to B_x$ induces
$a^*\in\Hom_E(H^1(B),H^1(\cA_x))$, and we write $\beta(a)$ for its image.
In terms of $\cA$, the \emph{small Hodge space} is $F^1H^1(\cA)_+$, of rank
$m$, and the \emph{big Hodge space} is $F^1H^1(\cA)_-$, of rank $n$; under
$\beta$ they correspond to $H^{2,0}(\bV_+)$ and $H^{1,1}(\bV_-)$, and the
quotients $H^1(\cA)_\pm/F^1$ correspond to $H^{1,1}(\bV_+)$ and
$H^{0,2}(\bV_-)$.

\subsection{Calibration}

\begin{lemma}\label{lem:calib}
Suppose that some complex fibre of $\cX\to S$ is dominated by a product of
curves, and choose the lattice~\eqref{eq:projector}.  Then, with a full level
structure compatible with the lattice, the abelian scheme $\cA$ and the
comparison~\eqref{eq:beta} descend to the number field over which $S$, the
group actions and $B$ are defined; the descended comparison is compatible
with the Betti, $\ell$-adic and de Rham realizations, and its $\ell$-adic
realization is an isomorphism of lisse sheaves on $T$ over that field.
\end{lemma}

\begin{proof}
The integral lattice and its polarization define a map from $T_\CC$ to a fine
moduli scheme of polarized abelian varieties with level, with the level prime
to the polarization degree and larger than $6^gd_\lambda\sqrt{g!}$, where $g$
is the relative dimension and $d_\lambda^2$ the degree of the polarization;
for such levels the fine moduli scheme exists
\cite[Proposition~7.6 and Theorem~7.9]{MFK94}, as stated in
\cite[Definition~2.5 and Theorem~2.11(i), pp.~5 and~10]{Tang12}, where the
level and the degree are written $n$ and $d$.  The local system on the surface side, with all
its integral \'etale lattices, is defined over the number field.  Let
$\gamma\in\Aut(\CC)$ fix that field, and consider the conjugate abelian
scheme and the conjugates of the \'etale comparisons.  Each component of the
level cover contains a point over a fibre dominated by a product of curves.
At such a point the comparison is a Hodge tensor on a variety whose relevant
cohomology is a summand of the cohomology of products of abelian varieties
(Jacobians, $B$, and the fibre of $\cA$), after resolving the domination;
by~\ref{S:hodge} it is absolute Hodge.  Its $\gamma$-conjugate is therefore a
rational Hodge comparison at the conjugate point, and it is integral, being
integral at every finite prime.  Transport it over the component: it is
invariant under monodromy, by the \'etale comparison and the Betti--\'etale
comparison, and a global flat tensor that is Hodge at one point is Hodge
everywhere, by the theorem of the fixed part.  Thus the transported
comparison is an integral Hodge isomorphism compatible with the polarization,
the actions and the level.  The conjugate map to the fine moduli scheme
therefore equals the original map, and the isomorphism of abelian schemes
carrying the prescribed comparison is unique.  This proves descent and the
compatibility of the \'etale comparisons.

Here the descended comparison in characteristic zero includes
the \'etale realization at every finite prime $q$, in particular
$q=p$.  Indeed at the chosen fibre the absolute Hodge comparison
identifies all these realizations of the conjugate tensor with
those of the same rational Betti tensor.  Equality with the
transported comparison at that point gives equality on the
component for each $q$ by lissity.

For the de Rham comparison, apply
the same descent to the algebraic de Rham bundles with their Gauss--Manin
connections: the complex comparison is the horizontal isomorphism induced by
the Betti one, and its $\gamma$-conjugate is horizontal; at a fibre dominated
by a product of curves the comparison is the de Rham component of an absolute
Hodge class, by~\ref{S:hodge}, so there its $\gamma$-conjugate is the de Rham
comparison at the conjugate point; and two horizontal maps that agree at one
point of a connected component agree on it.  This gives the de Rham
comparison in characteristic zero.
\end{proof}

Each cyclic-plane family of Sections~5--7 has in characteristic
zero the member $w^s=x^N+y^N+z^N$, where $s$ denotes the covering
degree.  It is dominated by the degree-$N$ Fermat surface
$U^N=x^N+y^N+z^N$ via $w=U^{N/s}$, hence by a product of curves
\cite[Theorem~I and \S 1, Theorem~1.7, (1.25) with both indices one]{SK79}.
Every geometric component of the finite \'etale level cover
contains a point above this member, since its image is open and
closed in the connected geometric base.

Moonen starts at a Fermat fibre in constructing the abelian motive
for the complex cyclic quintic and extends the argument to the sextic
\cite[Theorem~4.5.1, Lemma~4.5.2 and the degree-six case in \S 4.5]{MooFam17}.
Here the comparison calibrated at the Fermat fibre is used to study
homomorphisms of abelian varieties at a specified prime.

\subsection{Extension and integral comparison at \texorpdfstring{$p$}{p}}
\label{subsec:extcomp}

Write $\cT$ for the level cover of the smooth model of the parameter space
over $\Lambda_{(p)}$, $\cT_k$ for its special fibre over $\kbar$, and fix a
fibre $X=\cX_x$.  We say that the family is \emph{torsion free at $p$} if
for every geometric point $x$ of characteristic $p$ the groups
$H^j_\crys(\cX_x/W)$ are torsion free for all $j$, the Hodge cohomology of a
lift of $\cX_x$ over $W(\kbar)$ is torsion free, and the Hodge numbers of
$\cX_x$ on the summand are those of~\eqref{eq:onesided}; this is checked in
each application from $H^1(\cX_x,\cO)=0$, $H^0(\cX_x,\Omega^1)=0$, and
explicit Hodge dimensions, which by Serre duality give the matching upper
degrees and by the equality of special and generic de Rham dimensions and
crystalline base change give torsion freeness.  The K\"unneth formula with
$B$ or with an abelian variety preserves the hypotheses.

In the next lemma the tensor summand is understood with the
twist $(1)$ of~\eqref{eq:halftwist}.  Its filtration in degree
$a$ is the untwisted $\Fil^{a+1}$, and on the crystalline lattice
its Frobenius is the untwisted one divided by $p$.  Integrality of
this division will follow from~\eqref{eq:deg3}.

\begin{lemma}\label{lem:homext}
Let $R$ be a discrete valuation ring with fraction field $K$, and let $A$ and
$B$ be abelian schemes over $R$.  Then every homomorphism $h_K:A_K\to B_K$
extends uniquely to a homomorphism $h:A\to B$.  If $B=A^\vee$ and $h_K$ is a
polarization, then $h$ is a polarization.
\end{lemma}

\begin{proof}
\emph{Uniqueness.}  Two morphisms $A\to B$ that agree on $A_K$ have a closed
equalizer, since $B$ is separated, and its ideal sheaf vanishes on $A_K$.  A
local section of that ideal is therefore killed by a power of a uniformizer
$\pi$.  Since $A$ is flat over $R$, multiplication by $\pi$ is injective on
$\cO_A$, so the ideal is zero and the equalizer is $A$.  The same argument
applies to any $R$-flat source.

\emph{Existence.}  The special fibre $A_s$ is an abelian variety, hence
irreducible; let $\xi$ be its generic point.  Since $A$ is smooth over $R$ and
$A_s=V(\pi)$ is reduced at $\xi$, the local ring $\cO_{A,\xi}$ is a discrete
valuation ring with uniformizer $\pi$, whose fraction field is the function
field of $A_K$.  The proper scheme $B$ satisfies the valuative criterion
(Stacks Project, Lemma~29.43.1, Tag~\texttt{0BX5}), so $h_K$, restricted to
the generic point, extends to $\Spec\cO_{A,\xi}\to B$.  By finite
presentation and separatedness this gives a morphism $h$ on an open
$V\subset A$ that contains $A_K$ and $\xi$ and agrees with $h_K$ on $A_K$.
The subtraction map $\sigma:V\times_RV\to A$, $(u_1,u_2)\mapsto u_1-u_2$, is
smooth and surjective, since on each geometrically integral fibre any two
translates of a nonempty open subset meet.  Put
$\varphi(u_1,u_2)=h(u_1)-h(u_2)$.  On the fibre product
$Z=(V\times_RV)\times_A(V\times_RV)$ the two pullbacks of $\varphi$ agree over
$K$, because $h_K$ is a homomorphism.  The scheme $Z$ is smooth over $A$,
hence flat over $R$, so they agree on $Z$ by the uniqueness argument above.
Since a smooth surjection is a covering for the fpqc topology and $B$ is a
sheaf for it, $\varphi$ descends to $h':A\to B$ with $h'\circ\sigma=\varphi$.
Over $K$, $h'(u_1-u_2)=h_K(u_1)-h_K(u_2)=h_K(u_1-u_2)$, so $h'$ extends $h_K$.
The morphisms $(u_1,u_2)\mapsto h'(u_1+u_2)$ and
$(u_1,u_2)\mapsto h'(u_1)+h'(u_2)$ extend the same morphism over $K$; by
uniqueness on the flat scheme $A\times_RA$ they are equal, so $h'$ is a
homomorphism.

\emph{Polarizations.}  For a homomorphism of abelian schemes to the dual over
a connected base, the locus of points where it is a polarization is open and
closed \cite[proof of Theorem~1.5, p.~4]{ConCM}.  For $h$ it contains the
generic point of the connected scheme $\Spec R$, so it is everything.
\end{proof}

This is the N\'eron mapping property for homomorphisms between abelian
schemes, in the form ``the valuative criterion for properness and Weil's
extension lemma'' \cite[proof of Theorem~1.5, p.~4]{ConCM}.  It needs no
hypothesis on the residue field.  The existence argument is the one in the
proof of Lemma~\ref{lem:eqbound}(c), which also works over any discrete
valuation ring.

\begin{lemma}\label{lem:goodred}
Let $R$ be a discrete valuation ring whose maximal ideal is generated by a
prime number $p$, with fraction field $K$ and residue field $\kappa$; $\kappa$
need not be perfect.  Let $A$ be an abelian variety of dimension $g$ over $K$
with a polarization $\lambda$ of degree $d_\lambda^2$ and a full level-$\nu$
structure $\alpha$, where $p\nmid\nu$ and $\nu>6^g\,d_\lambda\sqrt{g!}$.  Suppose
that for one prime $\ell\ne p$ the action of $\Gal(\bar K/K)$ on $T_\ell A$
factors through $\pi_1(\Spec R)$.  Then $(A,\lambda,\alpha)$ extends to an
abelian scheme over $R$ with a polarization and a level-$\nu$ structure,
uniquely up to unique isomorphism.
\end{lemma}

\begin{proof}
\emph{Step 1: a discrete valuation ring with perfect residue field.}  The
$p$-adic completion $\hat R$ is a complete noetherian local ring with maximal
ideal $p\hat R$, and $p$ is a nonzerodivisor on it, since $R\to\hat R$ is flat
(Stacks Project, Lemma~10.97.2, Tag~\texttt{00MB}).  So $\hat R$ is a complete
discrete valuation ring with uniformizer $p$, as in the proof of
(Stacks Project, Lemma~10.160.6, Tag~\texttt{0328}), that is, a Cohen ring
(Stacks Project, Definition~10.160.5, Tag~\texttt{0327}).  Let $R'$ be a Cohen
ring with residue field the perfect closure $\kappa^{\rm perf}$ of $\kappa$
(Stacks Project, Lemma~10.160.6, Tag~\texttt{0328}), and let $K'$ be its
fraction field.  We build ring maps $\varphi_j:\hat R/p^j\to R'/p^j$,
compatible under reduction, with $\varphi_1$ the inclusion
$\kappa\subset\kappa^{\rm perf}$.  Given $\varphi_j$, the composite
$\hat R/p^{j+1}\to\hat R/p^j\to R'/p^j$ lifts along the surjection
$R'/p^{j+1}\to R'/p^j$, whose kernel has square zero, to a
$\Z/p^{j+1}$-algebra map $\varphi_{j+1}$, because $\Z/p^{j+1}\to\hat R/p^{j+1}$
is formally smooth (Stacks Project, Lemma~10.160.7, Tag~\texttt{0329}, and
Definition~10.138.1, Tag~\texttt{00TI}).  Since $R'$ is $p$-adically complete,
the limit is a ring map $\hat R\to R'$; composing with $R\to\hat R$ gives a
local homomorphism $\iota:R\to R'$ with $\iota(p)=p$ that induces
$\kappa\subset\kappa^{\rm perf}$.  Every $x\in K^\times$ is $p^ku$ with
$u\in R^\times$, and $\iota(u)\in R'^\times$, so the valuation of $\iota(x)$ is
$k$.  Hence $\iota$ is injective, extends to $K\to K'$, and
\begin{equation}\label{eq:RcapK}
R'\cap K=R .
\end{equation}

\emph{Step 2: good reduction over $R'$.}  The composite
$\Gal(\bar K'/K')\to\Gal(\bar K/K)\to\pi_1(\Spec R)$ factors through
$\pi_1(\Spec R')$, by functoriality of $\pi_1$ for
$\Spec K'\to\Spec R'\to\Spec R$.  So the inertia group of $K'$ acts trivially
on $T_\ell(A_{K'})$.  The residue field of $R'$ is perfect, so
\cite[\S 1, Theorem~1]{ST68} gives an abelian scheme $\cA'$ over $R'$ with
generic fibre $A_{K'}$.  By Lemma~\ref{lem:homext}, $\lambda_{K'}$ extends to
a polarization $\lambda'$ of $\cA'$, of degree $d_\lambda^2$ since the degree
of its finite flat kernel is locally constant.  As $p\nmid\nu$, the group
scheme $\cA'[\nu]$ is finite \'etale over $R'$.  Each $K'$-point of $A[\nu]$
extends to an $R'$-point, since its coordinate ring maps to elements of $K'$
integral over the normal ring $R'$.  So $\alpha$ extends to a homomorphism
$\alpha':(\Z/\nu)^{2g}_{R'}\to\cA'[\nu]$ of finite \'etale group schemes of
the same degree.  Its kernel is finite \'etale over the connected scheme
$\Spec R'$ with trivial generic fibre, hence trivial, and a monomorphism of
finite \'etale schemes of the same degree is an isomorphism.  Finally $\cA'$
is projective over $R'$: the pullback of the Poincar\'e bundle by
$(1,\lambda')$ induces $\lambda'+\lambda'^\vee=2\lambda'$ on each geometric
fibre, a polarization, so it is ample there, hence relatively ample
(Stacks Project, Lemma~30.21.4, Tag~\texttt{0D2N}).

\emph{Step 3: descent through the fine moduli scheme.}  Let $M$ be the fine
moduli scheme over $\Z[1/\nu]$ of projective abelian schemes of relative
dimension $g$ with a polarization of degree $d_\lambda^2$ and a level-$\nu$
structure.  It exists because $\nu>6^gd_\lambda\sqrt{g!}$
\cite[Proposition~7.6 and Theorem~7.9]{MFK94}, as stated in
\cite[Definition~2.5 and Theorem~2.11(i), pp.~5 and~10]{Tang12} (where the
level and the degree are written $n$ and $d$).  Since $p\nmid\nu$, the rings
$R$ and $R'$ are $\Z[1/\nu]$-algebras.  Let $x\in M(K)$ be the point of
$(A,\lambda,\alpha)$ and $x'\in M(R')$ that of $(\cA',\lambda',\alpha')$; then
$x'|_{K'}=x|_{K'}$.  Choose an affine open $V=\Spec C\subset M$ containing the
image of the closed point of $\Spec R'$.  As $\Spec R'$ is local, $x'$ factors
through $V$, by a ring map $\beta':C\to R'$.  The image of $\Spec K'\to\Spec K$
is the unique point, and $x$ sends it to the image of the generic point of
$\Spec R'$, which lies in $V$.  So $x$ factors through $V$, by a ring map
$\beta:C\to K$, and $\beta$ and $\beta'$ agree as maps to $K'$.  Hence
$\beta(C)\subset R'\cap K=R$ by~\eqref{eq:RcapK}, and $x$ extends to a point
$\Spec R\to V\subset M$.  The pullback of the universal object is a projective
abelian scheme over $R$ with a polarization and a level-$\nu$ structure whose
generic fibre is isomorphic to $(A,\lambda,\alpha)$.  Uniqueness up to unique
isomorphism follows from Lemma~\ref{lem:homext}.
\end{proof}

\begin{lemma}\label{lem:fixedprime}
Assume the conclusion
of Lemma~\ref{lem:calib}, and that the family is torsion free at $p$.  Then
$\cA$ extends to an abelian scheme over $\cT$, with its $\cO_E$-action and
polarization, and over $\cT_k$ the filtered de Rham bundle
$H^1_\dR(\cA/\cT_k)$ with its Gauss--Manin connection is identified with the
summand $P\bigl(eH^2_\dR(\cX/\cT_k)\otimes H^1_\dR(B)\bigr)$, compatibly
with the filtrations and the connections.  At every $\kbar$-point the
identification is compatible with the integral crystalline Frobenius.
\end{lemma}

\begin{proof}
Since $H^1(B)$ has rank one over $E$, evaluation after
$\beta^{-1}$ identifies $\bV\otimes_E H^1(B)$ with $H^1(\cA)$
in the descended realizations.
At a generic point $\eta$ of the special fibre, the local ring
$R=\cO_{\cT,\eta}$ is a discrete valuation ring with uniformizer $p$, since
$p$ is unramified in $\Lambda$ and the special fibre of the smooth scheme
$\cT$ is reduced.  Its residue field is a function field over a finite
field, which is imperfect when $d\ge1$.  The prime-to-$p$ $\ell$-adic
realizations of the surface family, and that of $B$, are lisse on
$\cT[1/\ell]$, by smooth proper base change.  By~\eqref{eq:beta} the
$\ell$-adic Tate module of the generic fibre of $\cA$ is isomorphic to a
sheaf built from them, so the Galois action on it factors through
$\pi_1(\Spec R)$.  The polarization, of degree $d_\lambda^2$ say, and the full
level-$\nu$ structure of Lemma~\ref{lem:calib} are defined over the fraction
field of $R$, with $p\nmid\nu$, and we take $\nu>6^gd_\lambda\sqrt{g!}$, where
$g$ is the relative dimension of $\cA$.  This is allowed: $d_\lambda$ is fixed
by the lattice~\eqref{eq:projector} and its polarization, and the level of
the cover $T\to S$ in Section~\ref{subsec:setting} may be taken as large as
we like, prime to $p$.  Lemma~\ref{lem:goodred} then gives good reduction at
$R$, together with the polarization and the level structure.
The abelian scheme thus spreads to an open containing the generic
fibre and the generic points of the special fibre, by finite
presentation and uniqueness on overlaps.  Apply the proof of
Theorem~\ref{hyp:ext} at each place above $p$ directly over the
unramified local discrete valuation ring.  Corollary~5 of
\cite{VZ10} does not require completeness.  The extensions glue
by uniqueness.  At the codimension-one points the action and
the polarization extend as maps by Lemma~\ref{lem:homext}, which holds over
any discrete valuation ring.
Spread these maps out as well, using finitely many generators
for the action.  Across the remaining set a homomorphism
$f:A\to B'$ between such abelian schemes extends by applying
uniqueness of extension to the automorphism
$(a,b)\mapsto(a,b+f(a))$ of the product, then taking its
off-diagonal component.  The action identities extend by
separatedness.  The extended map to the dual is a polarization
since its polarization locus is open and closed
\cite[proof of Theorem~1.5, p.~4]{ConCM} and contains the dense
generic fibre.

We make the comparison in degree three.
\begin{equation}\label{eq:deg3}
 H^1(\cA)(-1)\ \longleftrightarrow\
 P\bigl(eH^2(\cX)\otimes H^1(B)\bigr).
\end{equation}
On $\cA\times\PP^1$ take $1-g^*$, where $g(a,t)=(a,t_0)$ for a
fixed section $t_0$ of $\PP^1$.  This kills the $\PP^1$-degree
zero part and keeps $H^1(\cA)\otimes H^2(\PP^1)$.
On $\cX\times B$ put
\[
 N_X=\frac1r\sum_{i=0}^{r-1}(\tau^i)^*,\qquad
 N_B=\frac1r\sum_{i=0}^{r-1}(\sigma^i)^*,\qquad
 \Pi=P\bigl(e\otimes(1-N_B)\bigr).
\]
We write elements of the group ring in pullback notation.
Each average, including $P$, squares to itself since each
element of the cyclic indexing group occurs $r$ times in the
double sum.  The generator $\tau$
commutes with the second group, so $e\otimes1$ commutes with $P$,
as does $1\otimes N_B$.  In fact, reindexing the double sums gives
\[
 P(1\otimes N_B)=N_X\otimes N_B=P(N_X\otimes1),\qquad
 \Pi=P\bigl(e(1-N_X)\otimes1\bigr).
\]
Thus $\Pi$ belongs to $\Z_{(p)}[\Gamma]$ and is idempotent,
where $\Gamma$ is the finite group generated by the surface
group and $1\times\sigma$.  Here $p\nmid r$ and $e$ is already
$p$-integral.
On the other product the monoid is $\{1,g\}$.

On $H^0(B)$ and $H^2(B)$ the average $N_B$ is the identity,
since the automorphisms fix the unit and the class of the origin.
On $H^1(B)$ it is zero.  Indeed, for addition $m_B$ on $B$,
K\"unneth in degree one and restriction to the two axes give
$m_B^*v=\operatorname{pr}_1^*v+\operatorname{pr}_2^*v$.
Consequently pullback on $H^1$ is additive in endomorphisms.
The sum $\sum_{i=0}^{r-1}\sigma^i$ in $\End(B)$ is the zero
endomorphism, by the CM action of the primitive $r$-th root,
and this endomorphism factors through the base.
Hence, on the three K\"unneth terms
\[
 H^3(\cX)\otimes H^0(B),\quad
 H^2(\cX)\otimes H^1(B),\quad
 H^1(\cX)\otimes H^2(B)
\]
the restrictions of $\Pi$ are respectively $0$, $P(e\otimes1)$
and $0$.  This proves the required image identity integrally at
$p$ in \'etale, crystalline and de Rham cohomology.  The curve
factor is free, so there are no K\"unneth Tor terms.  On this
image $\tau^*\otimes1=1\otimes\sigma^*$ by~\eqref{eq:projector}.

Work at a place above $p$ and complete the unramified base.
For each closed special point $x$ with residue field $k_x$ choose
a lift to $W(k_x)$ by smoothness.  We check freeness on these
lifts.  Over a geometric special point the lift in the definition
of torsion freeness has free Hodge cohomology.  Reduction of its
Hodge groups is therefore exact, and in every degree $j$ the sum
of the special Hodge numbers is the rank of $H^j_\crys$, by
degeneration in characteristic zero and crystalline--de Rham
comparison.  For any chosen lift the generic Hodge numbers
are bounded above term by term by the special ones and have the
same sum in each degree, hence agree term by term.  Indeed, for
$D^{a,b}=H^b(\widetilde X,\Omega^a_{\widetilde X/W(k_x)})$
on this lift the reduction sequence is
\[
 0\longrightarrow D^{a,b}/p\longrightarrow H^b(X_x,\Omega^a_{X_x/k_x})
 \longrightarrow D^{a,b+1}[p]\longrightarrow0 .
\]
Equality of dimensions with the generic ranks forces all
$D^{a,b}$ to be free.  These comparisons may be checked after
extending residue and Witt scalars.

By crystalline freeness in consecutive degrees, special de Rham
dimensions also equal these sums.  Thus the Hodge spectral
sequence degenerates on the fibres.  The dimensions are locally
constant.  Indeed, on a connected smooth affine chart meeting
the special fibre the generic fibre is connected by regularity
and flatness.  Its Hodge numbers are constant, and every closed
special point lifts.  Semicontinuity and density of closed points
in each locally closed subset of the special fibre give the
same dimensions everywhere.  For an abelian scheme of relative
dimension $g$ the Hodge numbers are $\binom{g}{a}\binom{g}{b}$ on
each fibre, by invariant forms and the exterior algebra formula
for $H^*(\cO)$.  The same freeness and degeneration conclusions
follow on its lifts by reduction and degeneration in characteristic
zero.  They hold also for $\PP^1$, hence for both products by
K\"unneth.

The relative Hodge and de Rham groups are therefore vector bundles
with base change and the filtrations have locally free quotients.
Indeed, for each smooth proper family $f:X\to S$ here,
$Rf_*\Omega^a_{X/S}$ for $a\ge0$ and $Rf_*\Omega^\bullet_{X/S}$
are perfect and commute with arbitrary base change in the derived
category (Stacks Project, Lemma~50.3.5, Tag~\texttt{0FM0}).  Locally their
differentials have constant rank by the fibre dimensions, so
split onto their images over the reduced base.  The Hodge
differentials vanish by fibrewise degeneration, successively
on each page.  Exterior products identify the filtrations by
the Hodge K\"unneth formula on graded pieces and are horizontal
by the product rule.

In particular both products at the lifts have torsion-free
crystalline cohomology in degrees three and four and free Hodge
cohomology in total degree three.  Their full degree-three
$p$-adic \'etale groups are torsion free by
\cite[Theorem~14.6(ii)]{BMS18}.  Thus the lattice chosen in
\eqref{eq:projector} gives precisely the integral image of $\Pi$
at $p$, by Betti--\'etale comparison and the image calculation
above.  Indeed the Betti map identifies the chosen lattices,
and at $p$ the image of an integral idempotent is already a
direct summand.  The descended $p$-adic form of~\eqref{eq:deg3} is
therefore an isomorphism of Galois lattices at each such lift.

On the analytification of the algebraic generic fibre apply
\ref{S:dR} to the rational \'etale isomorphism and its inverse.
This gives inverse filtered horizontal maps on the projected
bundles.  At each chosen lift, functoriality under pullback
identifies their values with the de Rham maps in
Proposition~\ref{hyp:comp}(c)
\cite[proof of Theorem~14.6(i), Theorems~13.1 and~5.1]{BMS18}.
The proposition therefore identifies these values with inverse
integral crystalline isomorphisms commuting with Frobenius.

On an affine formal chart $\operatorname{Spf}\widehat R$
trivializing the bundles and their filtration steps, the entries
of both maps on the affinoid generic fibre lie in $\widehat R[1/p]$.
If one is $p^{-a}b$ with $a>0$ minimal, then $b\bmod p$ is
nonzero at some closed point, since $R/p=\widehat R/p$ is
reduced of finite type over a finite field.  At a lift of this
point $b$ is a unit, contradicting integrality.  Thus both maps
extend.  They glue, are inverse, preserve the filtrations,
intertwine the $\cO_E$-actions and commute with the connections.
Indeed all these identities hold after inverting $p$ and the
bundles, filtration quotients and relative differentials are
$p$-torsion free.  Reduction gives algebraic maps since
$\widehat R/p=R/p$.  Every $\kbar$-point lies over a closed
special point, so its map is the reduction of the integral
crystalline identification above after extending Witt scalars.

Finally $h=c_1(\cO_{\PP^1}(1))$ generates $H^2(\PP^1)$,
is horizontal of filtration degree one and satisfies $Fh=ph$.
Writing $u(v)$ for the image of $v\otimes h$ in~\eqref{eq:deg3},
we obtain on the crystalline lattices
\[
 (F_X\otimes F_B)u(v)=p\,u(F_{\cA}v).
\]
Since $u$ is an integral isomorphism, $(F_X\otimes F_B)/p$
on the right-hand summand of~\eqref{eq:deg3} is integral
before reduction.  Cancelling $h$ gives precisely the asserted
filtration shift, connection and Frobenius.

For the cyclic planes of Sections~5--7 the rational analytic
comparisons in degree three also agree with the algebraic comparisons of Lemma~\ref{lem:calib}.
After a finite number-field extension choose, on each geometric
component, a point over the Fermat member of Section~3.2.
All the domination data may be taken over $\overline{\Q}$.
Resolving the domination, pullback is split by pushforward divided by the
degree.  The blow-ups contribute Tate classes: if $\pi:X'\to X$ is the
blow-up of a smooth projective complex surface at a point $x$, with
exceptional curve $E\cong\PP^1$, then $\pi$ induces a homeomorphism
$X'/E\to X/\{x\}$, so $H^k(X',E;\Q)\cong H^k(X,\{x\};\Q)=H^k(X,\Q)$ for
$k\ge1$, and $\pi^*$ is injective since $\pi_*\pi^*=1$.  As $H^1(E)=H^3(E)=0$
and $[E]$ restricts to $E\cdot E=-1\neq0$ on $E$, the long exact sequence of
the pair $(X',E)$ gives
$H^*(X',\Q)=\pi^*H^*(X,\Q)\oplus\Q[E]$, with $[E]$ in degree two.  The two
projectors, $\pi^*\pi_*$ and $c\mapsto -(c\cdot E)[E]$, are given by
algebraic correspondences, so the decomposition holds in every realization
and as Hodge structures, with $\Q[E]\cong\Q(-1)$; in the
\'etale realization it is the blow-up sequence of the Stacks Project
(Lemma~59.105.2, Tag~\texttt{0EW3}) with \cite[Theorem~21.1]{MilLEC}.  The degree-one cohomologies of the curves of the dominating product are those of
their Jacobians.  Thus the comparison tensor there is a Hodge
tensor on abelian varieties with Tate factors, to which
Blasius's theorem in~\ref{S:hodge} applies.  The two maps agree
there without a good-reduction condition on this member.
The smooth connected algebraic components are irreducible and
remain irreducible on analytification
\cite[third version, Theorem~2.3.1, p.~16]{Con99}.  A horizontal
difference vanishing at one point has zero Taylor expansion
there by the connection equation in characteristic zero, hence
vanishes on that component by analytic continuation.  This
argument takes place on the full analytification before
restriction to the formal charts.
\end{proof}

\subsection{The equation bound}

Let $\cI=\underline{\Hom}_{\cO_E}(\cA,B_\cT)$ be the scheme of
$\cO_E$-linear homomorphisms; it is unramified over $\cT$ by~\ref{S:hom}.

\begin{lemma}\label{lem:obsequi}
Let $R'\to R$ be a surjection of local Artin rings with kernel $I$ and
$\mathfrak m_{R'}I=0$, and let $k$ be the residue field.  Let $\cA$ and
$\mathcal B$ be abelian schemes over $R'$ on which a ring $O$ acts, write $x$
for the closed point, and let $a:\cA_R\to\mathcal B_R$ be an $O$-linear
homomorphism.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a class
\[
o(a)\in H^1(\cA_x,\cO)\otimes_k\Lie(\mathcal B_x)\otimes_kI
\]
that vanishes if and only if $a$ lifts to a homomorphism $\cA\to\mathcal B$.
Such a lift is unique and $O$-linear.
\item $o(a)$ lies in $W\otimes_kI$, where $W\subset H^1(\cA_x,\cO)\otimes_k
\Lie(\mathcal B_x)$ is the subspace on which, for every $c\in O$, the
operators $[c]^*\otimes1$ and $1\otimes\Lie([c])$ agree.
\item If $I'\subset I$ is an ideal of $R'$, the class of $a$ for $R'/I'\to R$
is the image of $o(a)$ under $I\to I/I'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $Y=\cA$, $Y_0=\cA_R$ and $X=\mathcal B$, which is smooth over
$S=\Spec R'$.  The ideal $\mathcal J=I\cO_{\cA}$ of $Y_0$ has square zero, and
by flatness of $\cA$ and $\mathfrak m_{R'}I=0$ it is $I\otimes_k\cO_{\cA_x}$.
By \cite[Exp.~III, Proposition~5.1 and Corollaire~5.2]{SGA1} the local lifts
of $a$ to $S$-morphisms form a torsor under
$\mathcal G=a^*T_{\mathcal B/S}\otimes_{\cO_{Y_0}}\mathcal J$; its class in
$H^1(Y_0,\mathcal G)$ vanishes if and only if a global lift exists, and the
lifts then form a principal homogeneous set under $H^0(Y_0,\mathcal G)$.  By
(Stacks Project, Lemma~39.6.3, Tag~\texttt{047I}) the tangent sheaf of
$\mathcal B$ is the pullback of $\Lie(\mathcal B)$, so
$\mathcal G=\cO_{\cA_x}\otimes_k\Lie(\mathcal B_x)\otimes_kI$.  This gives the
class $o(a)$ of (a).  As $\cA_x$ is proper and connected,
$H^0(Y_0,\mathcal G)=\Lie(\mathcal B_x)\otimes_kI$, the constants.

Pulling the torsor back along a section of $\cA$ gives the torsor of lifts of
a point of $\mathcal B_R$, and on the groups it is evaluation, which is the
identity on constants.  So two lifts that agree at one section of $\cA$ are
equal.  If $g$ is a lift, then $g-g(e)$ is a lift sending $e$ to $e$.  The
morphism $(u_1,u_2)\mapsto g(u_1+u_2)-g(u_1)-g(u_2)$ lifts the zero morphism
on $(\cA\times\cA)_R$, as does the zero morphism, and both send $(e,e)$ to
$e$; so they are equal and $g$ is a homomorphism.  Two homomorphisms lifting
$a$ agree at $e$, hence are equal.  For $c\in O$, $[c]\circ g$ and $g\circ[c]$
both lift $[c]\circ a=a\circ[c]$, so they are equal.  This proves (a).

For (b), let $c\in O$.  Composing local lifts of $a$ with $[c]$ on $\cA$ gives
local lifts of $a\circ[c]$, and the differences pull back.  So the class of
$a\circ[c]$ is $([c]^*\otimes1)\,o(a)$.  Composing with $[c]$ on $\mathcal B$
gives local lifts of $[c]\circ a$, and the differences are pushed forward by
the differential of $[c]$, which is $\Lie([c])$ in the translation-invariant
trivialization.  So the class of $[c]\circ a$ is $(1\otimes\Lie([c]))\,o(a)$.
The two morphisms are equal, so the two classes agree.  For (c), local lifts
over $R'$ reduce to local lifts over $R'/I'$, and their differences map
through $I\to I/I'$.
\end{proof}

The proof uses no divided powers and holds in every residue characteristic.
If $O\otimes k$ is a product of copies of $k$, indexed by the embeddings
$\sigma$, then
$W=\bigoplus_\sigma H^1(\cA_x,\cO)_\sigma\otimes\Lie(\mathcal B_x)_\sigma$.
Otherwise this holds after extending scalars to $\kbar$, which does not
change $\dim_kW$.

\begin{lemma}\label{lem:eqbound}
Let $x\in\cT_k(\kbar)$ and let $a:\cA_x\to B_x$ be a nonzero $\cO_E$-linear
homomorphism.  Write $R_0=W(\kbar)[[t_1,\dots,t_d]]$ for the completed local
ring of $\cT$ at $x$ and $R_0/J$ for that of $\cI$ at $a$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ideal $J$ is generated by at most $m$ elements; hence every
irreducible component of $\Spec R_0/J$ has dimension at least $d+1-m$.
\item If every irreducible component of the special fibre $\cI_k$ through
$a$ has dimension at most $d-m$, then $a$ lifts, over a finite extension of
$W(\kbar)$, to a homomorphism over a trait of mixed characteristic, and
$\beta(a)$ is the class of a divisor on $X_{\kbar}$.
\item Otherwise there is an irreducible component $Z$ of $\cI_k$ through $a$
of dimension at least $d+1-m$; its image $Y\subset\cT_k$ is closed,
irreducible, of codimension $c\le m-1$, and $Z\to Y$ is unramified and
generically finite.
\item In the situation of \textup{(c)}, if the class $\beta$ of the
universal homomorphism over $Z$ is the class of a divisor at the geometric
generic point of $Z$, then $\beta(a)$ is the class of a divisor on
$X_{\kbar}$.
\end{enumerate}
\end{lemma}

Once $a$ and its realization descend to a finite field, the divisor-span
conclusions of (b) and (d) also follow from \cite[Theorem~1.1]{OpenAITate}.

\begin{proof}
(a) Let $R'\to R$ be a small extension of local Artin $W(\kbar)$-algebras
with kernel $I$, $\mathfrak m_{R'}I=0$, over $\cT$.  By
Lemma~\ref{lem:obsequi}, with $O=\cO_E$, the obstruction to lifting $a$ over
$R'$ is a class in $H^1(\cA_x,\cO)\otimes\Lie(B_x)\otimes I$ lying in the
subspace on which the two $\cO_E$-actions agree.  As $p\nmid r$, the prime
$p$ is unramified in $E$, and that subspace is the sum over the two
embeddings of $H^1(\cA_x,\cO)_\pm\otimes\Lie(B_x)_\pm$.  The line
$\Lie(B_x)=(F^1H^1(B_x))^\vee$ carries the minus embedding, since the
holomorphic differential of $B$ does, so only the minus term survives.  Its
first factor is $H^1(\cA_x,\cO)_-=H^1(\cA_x)_-/F^1$, of rank $m$.  So the
obstruction lies in
\begin{equation}\label{eq:obsdim}
\Hom_{\cO_E}\bigl(F^1H^1(B),H^1(\cA_x)/F^1\bigr)\otimes I,\qquad
\dim\Hom_{\cO_E}\bigl(F^1H^1(B),H^1(\cA_x)/F^1\bigr)=m .
\end{equation}
This argument avoids crystalline deformation theory and applies for every
$p$.  A lift is unique and $\cO_E$-linear, by Lemma~\ref{lem:obsequi}(a).
To pass from the obstruction space to generators, choose $a'$ so large that
$J\cap\mathfrak m^{a'}\subset\mathfrak mJ$ and consider the small extension
$R_0/(\mathfrak mJ+\mathfrak m^{a'})\to R_0/(J+\mathfrak m^{a'})$, whose
kernel is $J/\mathfrak mJ$.  The universal truncated homomorphism over the
target has its obstruction in $(J/\mathfrak mJ)^{m}$.  If the $m$ coordinates
of this obstruction did not span $J/\mathfrak mJ$, the homomorphism would
lift over the quotient by their span, by Lemma~\ref{lem:obsequi}(c), and by
the universal property the map
from $R_0$ would factor through $R_0/J$, which forces the image of
$J/\mathfrak mJ$ there to vanish.  Hence they span, and Nakayama's lemma
gives at most $m$ generators.  Krull's principal ideal theorem gives the
dimension bound, since $R_0$ is regular of dimension $d+1$.

(b) If $\dim R_0/(J,p)\le d-m<\dim R_0/J$, then $p$ is not nilpotent on
some irreducible component of $\Spec R_0/J$, which therefore has a point in
characteristic zero.  Let $R_1$ be the quotient of $R_0/J$ by the minimal
prime of such a component, a complete local domain in which $p\ne0$, of
dimension $\delta\ge1$.  Choose $t'_1,\dots,t'_{\delta-1}$ in $R_1$ that,
together with $p$, form a system of parameters.  The quotient
$R_1/(t'_1,\dots,t'_{\delta-1})$ has dimension one and has finite length
modulo $p$, so $p$ is not nilpotent in it, and its quotient $R_2$ by a
minimal prime not containing $p$ is a one-dimensional complete local
domain, finite over $W(\kbar)$.  The normalization of $R_2$ is a discrete
valuation ring, finite over $W(\kbar)$, over which $a$ and the point $x$
lift.  Over the fraction field, embedded in
$\CC$ through a finitely generated subfield, the lifted homomorphism gives a
rational Hodge class of type $(0,0)$ in $\bV$ under~\eqref{eq:beta}, hence
the class of a divisor by the Lefschetz theorem.  Its specialization is a
divisor on $X_{\kbar}$ whose class is $\beta(a)$, by the compatibility of
the $\ell$-adic comparison of Lemma~\ref{lem:calib} with specialization.

(c) Put $T_0=\cT_k$.  Fix the product of relatively ample
bundles on $\cA_{T_0}$ and $B_{T_0}$.  For a polarization
$\lambda$ one may pull the Poincar\'e bundle back by
$(1,\lambda)$, which on each geometric fibre induces
$\lambda+\lambda^\vee=2\lambda$ and is ample.
The graph of a homomorphism is isomorphic to its source,
so its Hilbert polynomial is locally constant in families.
For each polynomial $P$ the resulting open and closed stratum
$\cI_{k,P}$ is of finite type over $T_0$.  Indeed graphs of
morphisms form an open in the relative Hilbert scheme, of
finite type for fixed $P$ \cite[\S 4(c)]{Gro61}.
The group law and compatibility with finitely many generators
of $\cO_E$ impose closed conditions, by taking equalizers in
the separated schemes of morphisms from $\cA\times\cA$ or
$\cA$ to $B$, all over $T_0$.

To check properness of this stratum, let $R$ be a discrete
valuation ring over $T_0$ and let $h_K:A_K\to B_K$ be such
a homomorphism over its fraction field, using $A,B$ for the
two abelian schemes over $R$.  Properness of $B$ extends $h_K$
at the generic point of the special fibre of $A$, whose local
ring is a discrete valuation ring by smoothness.  By finite
presentation and separatedness we get a morphism $h$ on an
open $V\subset A$ containing the generic fibre and meeting
the special fibre.  Subtraction $V\times_R V\to A$ is smooth
and surjective, since on each geometrically integral fibre
any two translates of the nonempty open meet.  The map
$(x,y)\mapsto h(x)-h(y)$ descends along this cover.  Indeed
on its double overlap the two pullbacks agree generically
over $R$, hence everywhere by flatness over $R$ and
separatedness of $B$.  The resulting extension to $A$ is
unique and satisfies the homomorphism and action identities
by the same density argument.  Its graph is flat over $R$,
so the polynomial is still $P$.

The valuative criterion now gives properness, since the base
is locally noetherian and the stratum is separated of finite
type.  It is quasi-finite by~\ref{S:hom}, hence finite.
Failure of the dimension hypothesis in (b) gives an irreducible
component $Z$ through $a$ of dimension at least $d+1-m$.
With its reduced structure it is closed in one such stratum.
Its reduced image $Y$ is therefore closed and irreducible,
and $Z\to Y$ is finite surjective and unramified (factor
through the closed image, or base change to $Y$).  Thus
$\dim Y=\dim Z$ and $c=d-\dim Y\le m-1$.

(d) Extend a finite set of divisors representing the class at the generic
point of $Z$ over a trait in $Z$ ending at $a$, after a finite extension of
its fraction field, and specialize.
\end{proof}

We call a component $Z$ as in (c), and its image $Y$, \emph{excessive}.

In comparing $Y$ with incidences in the original parameter
space we use its reduced image $Y_0$ under the finite \'etale
level map.  It is closed of dimension $\dim Y$.  If its generic
point lies in an irreducible incidence image of dimension at
most $\dim Y$, then $Y_0$ is the closure of that image.  Upstairs
$Y$ is a component of the inverse image dominating $Y_0$.
Over the smooth locus of $Y_0$ the components are disjoint
and the level map identifies the corresponding geometric
tangent spaces.  Thus derivatives of families in the incidence
give tangent directions on $Y$ at general points.  This uses
no separability of the incidence projection.

\subsection{Saturated quotients and horizontal subbundles}

\begin{lemma}\label{lem:saturate}
Let $\eta$ be a geometric point of characteristic $p$ of $\cT$, with
function field of finite type over $\kbar$, and let
$a_1,\dots,a_t:\cA_\eta\to B$ be $\cO_E$-linear homomorphisms that are
linearly independent over $E$.  Then the map $(a_i):\cA_\eta\to B^t$ factors
as $\cA_\eta\xrightarrow{u}C\xrightarrow{v}B^t$, with $u$ surjective with
smooth connected kernel and $v$ an isogeny, and $C$, $u$, $v$ and the
$\cO_E$-actions are defined over a finite \emph{separable} extension of the
field of definition of $\eta$.  On a smooth dense open of the corresponding
finite separable cover of the closure of the image of $\eta$, the image of
$H^1_\dR(C)$ is a horizontal subbundle $U\subset H^1_\dR(\cA)$ with the
induced filtration, and $U_+$ and $U_-$ have rank $t$.
\end{lemma}

\begin{proof}
The equality $\End^0_E(B)=E$ holds since the centralizer of $E$ injects into
the endomorphisms of the rank-one $E\otimes\Ql$-module $H^1_\ell(B)$; the
same holds for supersingular reductions.  Hence $E$-independence gives a
map to $B^t$ that is surjective up to isogeny, by Poincar\'e reducibility in
the category with $E$-action.  Over the algebraic closure, take the quotient
by the reduced identity component of the kernel; this component is an
abelian subvariety, the image of a rational idempotent of
$\End^0(\cA_\eta)$ by Poincar\'e reducibility with a polarization, and after
clearing denominators the image of an actual endomorphism.  Since the
homomorphism scheme is unramified, geometric homomorphisms are defined over
finite separable extensions; taking the image and the quotient gives the
separable field of definition, and the map to $B^t$ descends by the quotient
property.  The first de Rham cohomology of an exact sequence of abelian
varieties with smooth connected kernel is strict for the Hodge filtration
(\ref{S:hom}), and the maps are horizontal.  Finally the rational crystalline
cohomology of $C$ is that of $B^t$, and the unramified algebra
$\cO_E\otimes W(\kbar)$ splits into the two embedding factors, each of rank
$t$; the same ranks hold integrally and after reduction.
\end{proof}

The separability is essential: replacing the parameter field by a purely
inseparable extension would destroy the tangent-space arguments below.

For a point $y$ of $\cT_k$ and a vector $u$ in $F^1H^1(\cA_y)_\pm$, write
$\theta(u):T_{\cT_k,y}\to H^1(\cA_y)_\pm/F^1$ for the Kodaira--Spencer map
$\delta\mapsto\nabla_\delta u\bmod F^1$.  By Lemma~\ref{lem:fixedprime} it is
the infinitesimal variation of Hodge structure of the surface on the
corresponding summand.

\begin{lemma}\label{lem:horizontal}
In the situation of Lemma~\ref{lem:eqbound}\textup{(c)}, suppose that at the
geometric generic point $\eta$ of $Z$ there are $t\ge 1$ $E$-independent
$\cO_E$-linear homomorphisms $\cA_\eta\to B$, and let $U$ be the subbundle of
Lemma~\ref{lem:saturate}.  If $\rk\theta(u)\ge c+t$ for every nonzero $u$ in
the small Hodge space at the generic point of $Y$, then $U_-\subset
F^1H^1(\cA)_-$, and $\theta(v)$ vanishes on $T_Y$ for every $v\in U_-$.
\end{lemma}

\begin{proof}
Suppose $0\ne u\in F^1U_+$.  Its restriction $\theta(u)|_{T_Y}$ has rank at
least $\rk\theta(u)-c\ge t$, since $T_Y$ has codimension $c$.  By
horizontality of $U$, $\theta(u)(T_Y)$ lies in $U_+/F^1U_+$, of dimension at
most $t-1$.  This contradiction shows $F^1U_+=0$.  Since the total rank of
$F^1$ on $U$ is $\dim C=t$, we get $F^1U_-=U_-$.  For $v\in U_-$ and
$\delta\in T_Y$, $\nabla_\delta v\in U_-=F^1U_-$, so $\theta(v)(\delta)=0$.
\end{proof}

In particular, for $t=1$ there is a nonzero horizontal line in the big Hodge
space along $Y$, and for $t>1$ a horizontal subbundle of rank $t$, even if
the individual homomorphisms have zero differential.

\subsection{The reduction principle}

\begin{proposition}\label{prop:reduction}
Assume the conclusions of Lemmas~\ref{lem:calib} and~\ref{lem:fixedprime}.
Let $x\in\cT_k(\kbar)$.  Suppose that for every excessive component $Z$
through a nonzero homomorphism at $x$, the $E$-vector space
$\Hom_{\cO_E}(\cA_\eta,B)\otimes\Q$ at the geometric generic point $\eta$ of
$Z$ is spanned by homomorphisms whose classes under $\beta$ are classes of
divisors.  Then the summand $eH_{\cX_x}$ satisfies the Tate conjecture.
\end{proposition}

The asserted Tate conclusion for the projected summand also follows from
\cite[Theorem~1.1]{OpenAITate}.

\begin{proof}
By~\eqref{eq:beta} and Tate's theorem~\ref{S:tate}, after a finite
extension of the constants every periodic class in $eH_{\cX_x}$ is a
$\Ql$-linear combination of classes $\beta(a)$ of $\cO_E$-linear
homomorphisms $a:\cA_x\to B_x$.  For each such $a$, either
Lemma~\ref{lem:eqbound}(b) applies, or there is an excessive component $Z$
through $a$.  In the second case the universal homomorphism at $\eta$ is, up
to a nonzero integer, an $E$-combination of homomorphisms with algebraic
classes, so its class is algebraic at $\eta$ and Lemma~\ref{lem:eqbound}(d)
applies.  The invariant summands are treated separately in each application.
\end{proof}

\begin{remark}\label{rem:OAIhom}
Say that the \emph{$\Ql$-form} of the hypothesis of
Proposition~\ref{prop:reduction} holds at $x$ if, for every excessive
component $Z$ through a nonzero homomorphism at $x$, with geometric generic
point $\eta$, the image of $\Hom_{\cO_E}(\cA_\eta,B)$ under $\beta$ lies in
the $\Ql$-span of the classes of divisors on $\cX_\eta$.

\textup{(i)} \emph{The $\Ql$-form holds at every $x$, by
\cite[Main Theorem, \S 1.1]{OpenAITate}.}  Let $Z$ be such a component.  It is
of finite type over $\kbar$, so it and the data over it (the abelian schemes
$\cA$ and $B$ with their $\cO_E$-actions, the universal homomorphism, the
family $\cX$ and the idempotent $e$) are the base change of data over a scheme
$Z_0$ of finite type over a finite field $\F$, mapping to the special fibre of
$\cT$.  The function field $K_0$ of $Z_0$ is finitely generated over $\F_p$,
and $\eta$ is a geometric point over $K_0$ with $\kappa(\eta)=\bar K_0$.  The
group $\Hom_{\cO_E}(\cA_\eta,B)$ is finitely generated, and each of its
elements is defined over a finite separable extension of $K_0$, since the
scheme of homomorphisms is unramified~\ref{S:hom}.  Choose a finite extension
$K_1\subset\bar K_0$ of $K_0$ over which all of them are defined, and let
$a\in\Hom_{\cO_E}(\cA_{K_1},B_{K_1})$.  The induced map
$a^*\in\Hom_E(H^1_\ell(B),H^1_\ell(\cA_\eta))$ is invariant under
$\Gal(\bar K_0/K_1)$, because $a$ is a morphism over $K_1$.  The $\ell$-adic
comparison~\eqref{eq:beta} is an isomorphism of lisse sheaves on the generic
fibre of $\cT$ (Lemma~\ref{lem:calib}), and both of its sides are lisse on
$\cT$, on which $\ell$ is invertible, by smooth proper base change applied to
$\cX$ and to the abelian scheme of Lemma~\ref{lem:fixedprime}.  Each connected
component of $\cT$ is normal, so the fundamental group of its generic fibre
surjects onto its own, and the comparison extends uniquely to an isomorphism
of lisse sheaves on $\cT$; this is the form in which it is used at points of
characteristic $p$ in Lemma~\ref{lem:eqbound}(b).  Its stalk at the geometric
point $\eta$ over $\Spec K_1$ is therefore $\Gal(\bar K_0/K_1)$-equivariant.
Hence
\[
\beta(a)\in eH^2_\et(\cX_\eta,\Ql(1))^{\Gal(\bar K_0/K_1)}
\subset H^2_\et(\cX_\eta,\Ql(1))^{\Gal(\bar K_0/K_1)} .
\]
The surface $\cX_{K_1}$ is smooth and projective over the finitely generated
field $K_1$, of characteristic $p>0$, and $\ell\ne p$.  By the Main Theorem of
\cite{OpenAITate} the class $\beta(a)$ is a $\Ql$-linear combination of
classes of divisors on $\cX_{K_1}$, hence of divisors on $\cX_\eta$.  As $a$
was an arbitrary element of $\Hom_{\cO_E}(\cA_\eta,B)$, the $\Ql$-form holds.

\textup{(ii)} \emph{The $\Ql$-form suffices.}  Lemma~\ref{lem:eqbound}(d)
holds with ``the class of a divisor'' replaced by ``an element of the
$\Ql$-span of classes of divisors'', with the same proof: if
$\beta(a_\eta)=\sum_i\lambda_i[D_i]$ at $\eta$, with $\lambda_i\in\Ql$ and
divisors $D_i$, extend the $D_i$ over a trait in $Z$ ending at $a$, after a
finite extension of its fraction field, and specialize; specialization is
$\Ql$-linear, compatible with cycle classes, and compatible with $\beta$,
since $\beta$ is a morphism of lisse sheaves and the universal homomorphism
specializes to $a$.  So $\beta(a)=\sum_i\lambda_i[D_{i,a}]$.  The proof of
Proposition~\ref{prop:reduction} then runs as written.  Every periodic class
of $eH_{\cX_x}$ is a $\Ql$-combination of classes $\beta(a)$; for each $a$,
either Lemma~\ref{lem:eqbound}(b) makes $\beta(a)$ a divisor class, or $a$
lies on an excessive component, and then $\beta(a)$ lies in the $\Ql$-span of
divisor classes by the $\Ql$-form and the modified
Lemma~\ref{lem:eqbound}(d).  The conclusion of
Proposition~\ref{prop:reduction} asks only for this, since a summand
satisfies the Tate conjecture when its periodic part is spanned over $\Ql$
by classes of divisors (Section~\ref{sec:inputs}).
\end{remark}

The applications verify the hypothesis of Proposition~\ref{prop:reduction}
by showing that an excessive component $Y$ lies, generically, in an
explicit incidence of plane curves with an auxiliary line or conic, on which
a known divisor exhausts the homomorphisms.  The auxiliary curve lives in a
fixed projective space, and only finitely many geometric types of it occur;
no bound on the degrees of divisors is used.

\section{Infinitesimal calculations on cyclic planes}
\label{sec:infinitesimal}

\subsection{Logarithmic description}
Let $P=k[x,y,z]$, $P_j$ its degree-$j$ part, and let $D=(f=0)\subset\PP^2$ be
a smooth curve of degree $N=rb$, $p\nmid r$.  Put $\cT=T_{\PP^2}(-\log D)$.
There is a normal sequence
\begin{equation}\label{eq:normal}
0\to\cT(e)\to T_{\PP^2}(e)\to\cO_D(N+e)\to 0,
\end{equation}
and contraction with a logarithmic volume form gives
$\Omega^1_{\PP^2}(\log D)\simeq\cT(N-3)$.  For the cyclic cover $w^r=f$ with
$\deg w=b$, the eigencomponent of the differentials on which $\mu_r$ acts
like $w^j$, $1\le j<r$, is the logarithmic one twisted by $-jb$ (the tame
description of Esnault and Viehweg \cite[Lemma~3.16(d)]{EV92};
it holds over $k$ and over any ring in which $r$ is invertible, since its
proof is local and uses only that $r$ is a unit).  Combining~\eqref{eq:normal} with the
Euler sequence gives, for $e\ge -2$,
\begin{equation}\label{eq:H1T}
H^1(\cT(e))=P_{N+e}\big/\bigl(fP_e+P_{e+1}\,\partial f\bigr),
\qquad \partial f=\langle f_x,f_y,f_z\rangle .
\end{equation}
When $p\nmid N$, Euler's relation puts $f$ in $P_1\partial f$, and
$H^1(\cT(e))$ is the graded piece $R_{N+e}$ of the Jacobian ring
$R=P/(f_x,f_y,f_z)$, a complete intersection of three forms of degree $N-1$
with socle in degree $3N-6$ and perfect pairings $R_j\times R_{3N-6-j}\to
R_{3N-6}$.  The tangent space to the family of branch curves at $f$ is
$H^1(\cT)$.

For the one-sided summands used below, the big Hodge space is represented by
$H^1(\cT(b-3))$, the small-side $H^{1,1}$ by $H^1(\cT(N-3-b))$, and the small
Hodge space by the numerators $P_{N-3-b}$ of the holomorphic forms of the
relevant character.  The Kodaira--Spencer maps are multiplication
(Lemma~\ref{lem:KS} below, which holds integrally and in every characteristic
$p\nmid r$, including $p=2$): for a small numerator $u$,
$\theta(u)(\delta)=u\delta$ in $H^1(\cT(N-3-b))$, up to sign; for a big vector
$v$, the obstruction $\theta(v)$, evaluated on the small numerator $u$ by
Serre duality on the cover, is, up to a nonzero constant independent of
$u$, $v$ and $\delta$, the functional
\begin{equation}\label{eq:obsfunctional}
 \delta\longmapsto\langle uv,\delta\rangle
\end{equation}
for the Serre pairing between $H^1(\cT)$ and its dual $H^1(\cT(N-6))$, since
$\det\cT=\cO(3-N)$.  The product $uv$ is represented in degree $2N-6$ and lies
in this dual space.  For $N=6$ the twist is zero.  The pairing is
nondegenerate also when $p=2$, and its use needs no division by two.  In
particular, when the tangent directions are all of $P_N$, $\rk\theta(v)$ is
the dimension of the span of the products $uv$ in $H^1(\cT(N-6))$, and $u$
lies in the kernel of~\eqref{eq:obsfunctional} exactly when
$uv\in fP_{N-6}+P_{N-5}\,\partial f$; for a family whose tangent space is a
subspace $L\subset P_N$ the same holds with the functionals restricted to
$L$ (Lemma~\ref{lem:KS}(c)); for the octic family, where $L=P_8^{(0)}$, the
kernel condition is again $uv\in(\partial f)$, because the socle $R_{18}$ has
$x$-weight two modulo four (Remark~\ref{rem:KSuses}(iv)).

\begin{lemma}\label{lem:hodgecyc}
Let $k'$ be an algebraically closed field of characteristic $p\nmid r$
($p=0$ allowed), and let $f\in k'[x,y,z]$ be a form of degree $N=rb$
defining a smooth curve $D$.  Then $H^0(\cT(e))=0$ for $-2\le e\le N-4$,
and the Hodge numbers of $X_f$ depend only on $r$ and $b$.  If $p>0$, then
for every form $\tilde f$ over $W(k')$ lifting $f$ the Hodge cohomology of
the cover $w^r=\tilde f$ over $W(k')$ is torsion free.
\end{lemma}

\begin{proof}
Write $P=k'[x,y,z]$, $P(m)$ for $P$ with degrees shifted by $m$, and
$I=(f_x,f_y,f_z)$.  As $H^0(T_{\PP^2}(-2))=0$, let $-1\le e\le N-4$.  By
the Euler sequence and~\eqref{eq:normal}, a section of $\cT(e)$ is the
class modulo $P_e\,{\rm Eu}$ of a vector field $U$ with coefficients in
$P_{e+1}$ and $U(f)=gf$ for some $g\in P_e$.  If $p\nmid N$, then
${\rm Eu}(f)=Nf$ and $U'=U-N^{-1}g\,{\rm Eu}$ kills $f$; by Euler's
relation and smoothness the partials have no common zero, so they form a
regular sequence, and $U'$ is a combination of the Koszul syzygies, whose
coefficients have degree $N-1>e+1$; so $U'=0$.  If $p\mid N$, then
${\rm Eu}(f)=0$.  The set $Z=V(I)$ is finite and disjoint from $D$, since
a point of $Z\cap D$ is singular on $D$ and a curve in $Z$ would meet $D$.
The module $\mathrm{Syz}\subset P(1-N)^3$ of syzygies of $f_x,f_y,f_z$ is
a second syzygy module, so it is $\Gamma_*$ of its sheaf $\mathcal S$,
which is reflexive of rank two and hence locally free on $\PP^2$.  The
section ${\rm Eu}\colon\cO(-N)\to\mathcal S$ vanishes nowhere.  From
$0\to\mathcal S\to\cO(1-N)^3\to\mathcal I_Z\to0$ we get
$c_1(\mathcal S)=3-3N$, so $\mathcal S/\cO(-N)\simeq\cO(3-2N)$, and the
extension splits since $H^1(\PP^2,\cO(m))=0$.  Hence
$\mathrm{Syz}=P(-N)\,{\rm Eu}\oplus P(3-2N)\,\sigma$ with $\sigma$ of
coefficient degree $N-2$.  So $P/I$ has projective dimension two and depth
one, its associated primes are those of the points of $Z$, and $f$, which
vanishes at no point of $Z$, is a nonzerodivisor on it.  Thus
$gf=U(f)\in I$ gives $g\in I_e=0$, and $U$ is a syzygy of coefficient
degree $e+1\le N-3<N-2$, so $U\in P_e\,{\rm Eu}$.  In both cases
$H^0(\cT(e))=0$.

Since $p\nmid r$, the tame description of the eigensheaves
\cite[Lemma~3.16(d)]{EV92} gives
$\pi_*\Omega^i_{X_f}=\Omega^i_{\PP^2}\oplus\bigoplus_{j=1}^{r-1}
\Omega^i_{\PP^2}(\log D)(-jb)$, with $\Omega^1_{\PP^2}(\log D)\simeq\cT(N-3)$
and $\Omega^2_{\PP^2}(\log D)=\cO(N-3)$.  The cohomology of the sheaves
$\Omega^i_{\PP^2}(m)$ is the same in every characteristic.  For
$e=N-3-jb$, $1\le j\le r-1$, Serre duality and $\cT^\vee\simeq\cT(N-3)$
give $h^2(\cT(e))=h^0(\cT(jb-3))$; both $e$ and $jb-3$ lie in
$[b-3,N-b-3]\subset[-2,N-4]$, so $h^0(\cT(e))=h^2(\cT(e))=0$, and
$h^1(\cT(e))=-\chi(\cT(e))$ depends only on $N$, $b$ and $j$.  So every
Hodge number of $X_f$ depends only on $r$ and $b$.  A lift
$\tilde X\colon w^r=\tilde f$ is proper and flat over $W(k')$ with smooth
special fibre $X_f$, hence smooth; its generic fibre is a smooth simple
cyclic cover of the same type in characteristic zero, with the same Hodge
numbers (by the first part, over an algebraic closure); the reduction
sequences
$0\to H^q(\tilde X,\Omega^i)/p\to H^q(X_f,\Omega^i)\to
H^{q+1}(\tilde X,\Omega^i)[p]\to0$ then force all torsion to vanish.
\end{proof}

We record how these pairings are computed on polynomials, for $N=6$; the
argument for general $N$ is in the proof of Lemma~\ref{lem:KS}.  Write
$\partial:H^0(\cO_D(6+e))\to H^1(\cT(e))$ for the connecting map
of~\eqref{eq:normal}; by~\eqref{eq:H1T} it is surjective on polynomials, with
kernel $fP_e+P_{e+1}\partial f$.  It commutes with multiplication by forms,
by~\eqref{eq:KSmult}, so $\partial(g)=g\cdot\partial(1)$ with $\partial(1)\in H^1(\cT(-6))$.  The
pairings $H^1(\cT(e))\times H^1(\cT(-e))\to H^2(\wedge^2\cT)=
H^2(\cO_{\PP^2}(-3))=k$ are the cup products followed by
$\wedge^2\cT\simeq\cO(-3)$.  Hence, for $g\in P_{6+e}$ and $h\in P_{6-e}$,
\begin{equation}\label{eq:Tfunctional}
\langle\partial g,\partial h\rangle=T(gh),\qquad
T(Q)=Q\cdot\langle\partial(1),\partial(1)\rangle ,
\end{equation}
where $\langle\partial(1),\partial(1)\rangle\in H^2(\cO(-15))$ and
multiplication by $Q\in P_{12}$ lands in $H^2(\cO(-3))=k$.  So $T$ is a linear
functional on $P_{12}$, and it vanishes on the degree-twelve part
$fP_6+P_7\partial f$ of the ideal generated by $f$ and its partials: every
element of it is a sum of products $gh$ with $g\in fP_e+P_{e+1}\partial f$, for
which $\partial g=0$.  In this notation the obstruction~\eqref{eq:obsfunctional}
is $\theta(v)(\delta)(u)=c\,T(uv\delta)$ with $c\ne0$ independent of $u$, $v$
and $\delta$ (Lemma~\ref{lem:KS}).

\subsection{Representatives and the connection}
\label{subsec:connection}

Let $\Omega=x\,dy\wedge dz-y\,dx\wedge dz+z\,dx\wedge dy=\iota_{\rm Eu}\,dV$,
where $dV=dx\wedge dy\wedge dz$ and ${\rm Eu}$ is the Euler field.  Work over a
ring $\Lambda'$ in which $r$ is invertible ($W(\kbar)$, its fraction field, or
a field of characteristic $p\nmid r$), let $X$ be the cover $w^r=f$, and let
$\mathsf R\subset X$ be the ramification curve $w=0$, which maps isomorphically
onto $D$.  For a homogeneous polynomial $A$ with $\deg A+3=jb$, the expression
$A\Omega/w^j$ is a rational $2$-form on $X$, regular away from $\mathsf R$.
Near a point of $\mathsf R$, after dehomogenizing, $(w,\tau)$ are local
coordinates on $X$ with $\tau$ a coordinate along $D$, the local equation of
$D$ is $f=w^r$, and the plane area form is $\epsilon\,df\wedge d\tau=\epsilon
rw^{r-1}dw\wedge d\tau$ with $\epsilon$ a unit.  In particular $\Omega/w$ is
regular along $\mathsf R$, since $r\ge 2$.

For a homogeneous vector field $U$ whose coefficients have degree $e$ and an
integer $j$ with $e+2=jb$, the form $\iota_U\Omega/w^j$ is a rational
$1$-form on $X$, and
\begin{equation}\label{eq:dUw}
d\Bigl(\frac{\iota_U\Omega}{w^j}\Bigr)=\frac{(\dv U)\,\Omega}{w^j}
-\frac jr\,\frac{U(f)\,\Omega}{w^{j+r}} .
\end{equation}
Indeed, by Cartan's formula $d(\iota_U\Omega)=(\dv U)\Omega-(e+2)\iota_U dV$,
and $df\wedge\iota_U\Omega=U(f)\Omega-Nf\,\iota_UdV$ because $df\wedge\Omega=Nf\,dV$;
on $X$ we have $dw=df/(rw^{r-1})$ and $f=w^r$, so the terms in $\iota_UdV$
carry the coefficient $-(e+2)+jN/r=-(e+2)+jb=0$.  The identity holds over
$\Z[1/r]$, as an identity of forms.

\emph{Step 1: the lower pole.}  Let $v$ be homogeneous of degree $N+b-3$.  On
an affine open cover $\{V_i\}$ of $\PP^2$ choose homogeneous local vector
fields $U_i$, with coefficients of degree $b-2$, and local forms $h_i$ with
$U_i(f)=v+fh_i$; they exist because $T_{\PP^2}(b-3)\to\cO_D(N+b-3)$
in~\eqref{eq:normal} is surjective.  By~\eqref{eq:dUw} with $j=1$, on
$V_i\setminus\mathsf R$
\begin{equation}\label{eq:lowerpole}
\frac{v\,\Omega}{w^{r+1}}=\omega_i+d\eta_i,\qquad
\omega_i=\bigl(r\dv U_i-h_i\bigr)\frac{\Omega}{w},\qquad
\eta_i=-r\,\frac{\iota_{U_i}\Omega}{w} ,
\end{equation}
and $\omega_i$ is a regular closed $2$-form on $V_i\cap X$.  On
$V_i\cap V_j$ the field $U_i-U_j$ is logarithmic, $(U_i-U_j)(f)\in(f)$, so
near $\mathsf R$ it is $\alpha\partial_\tau+\beta f\partial_f$, and
$\iota_{U_i-U_j}\Omega/w=\epsilon(-\alpha rw^{r-2}dw+\beta w^{r-1}d\tau)$ is
regular.  Hence $(\omega_i,\ \theta_{ij}=\eta_j-\eta_i,\ 0)$ is a
\v{C}ech--de Rham $2$-cocycle on $X$ with regular entries, defined over
$\Lambda'$; we write $s(v)\in H^2_\dR(X/\Lambda')$ for its class.  A change of
the choices changes the cocycle by a coboundary.  The class lies in $F^1$
(there is no component in $\cO_X$), and its image in
$\gr^1_F=H^1(X,\Omega^1_X)$ is the class of
$\theta_{ij}=r\,\iota_{U_i-U_j}\Omega/w$: up to the unit $r$, the image of $v$
under the connecting map of~\eqref{eq:normal}, followed by the identification
$U\mapsto\iota_U\Omega/w$ of $\cT(b-3)$ with the corresponding eigensheaf of
$\Omega^1_X$ (the tame description of the eigensheaves, valid over
$\Lambda'$ since $r$ is a unit in $\Lambda'$).  So, on a one-sided big character, where $F^2=0$, $s$ identifies
the quotient $H^1(\cT(b-3))$ of the space of numerators $v$ with the big Hodge
space, integrally.

\emph{Step 2: the upper pole with its prefactor.}  Let $H$ be homogeneous of
degree $2N+b-3$.  On $V_i$ choose $U_i$, with coefficients of degree
$(r+1)b-2$, and $g_i$ with $U_i(f)=H+fg_i$.  By~\eqref{eq:dUw} with $j=r+1$,
\begin{equation}\label{eq:upperpole}
(r+1)\frac{H\,\Omega}{w^{2r+1}}=-r\,d\Bigl(\frac{\iota_{U_i}\Omega}{w^{r+1}}\Bigr)
+\bigl(r\dv U_i-(r+1)g_i\bigr)\frac{\Omega}{w^{r+1}} ,
\end{equation}
and the last term is a lower-pole form with the local numerator
$v_i=r\dv U_i-(r+1)g_i$, to which the local construction of Step 1 applies.
So $(r+1)H\Omega/w^{2r+1}=\omega_i+d\zeta_i$ on $V_i\setminus\mathsf R$, with
$\omega_i$ regular.  On overlaps $\zeta_j-\zeta_i$ is a meromorphic $1$-form
with $d(\zeta_j-\zeta_i)=\omega_i-\omega_j$ regular.  Its polar terms are
those of $r\,\iota_{U_i-U_j}\Omega/w^{r+1}$, with $U_i-U_j$ logarithmic,
namely $\epsilon(-\alpha r^2w^{-2}dw+r\beta w^{-1}d\tau)$, and those of the
lower-pole primitives, which are multiples of $w^{-1}d\tau$; all coefficients
are functions of $(\tau,w^r)$.  Writing such a coefficient as
$c_0(\tau)+w^rc_1$, we have $c_0w^{-2}dw=-d(c_0w^{-1})+c_0'w^{-1}d\tau$, while
$w^{r-2}c_1\,dw$ is regular.  So $\zeta_j-\zeta_i=d\varphi_{ij}+g\,w^{-1}d\tau
+\theta_{ij}$ with $\theta_{ij}$ regular, $\varphi_{ij}$ a function with at
most a simple pole, and $g=g_0(\tau)+w^rg_1$.  Since
$d(gw^{-1}d\tau)=(-g_0w^{-2}+\text{regular})\,dw\wedge d\tau$ must be regular,
$g_0=0$, and the term $gw^{-1}d\tau$ is regular too.  On triple overlaps the
function $\varphi_{ij}+\varphi_{jk}+\varphi_{ki}$ has regular differential;
a function with polar part $c(\tau)w^{-1}$ has differential with polar term
$-cw^{-2}dw$, so $c=0$ and this function is regular.  The resulting regular
\v{C}ech--de Rham cocycle defines a class $c(H)\in H^2_\dR(X/\Lambda')$,
independent of the choices, and $c$ is linear and compatible with base change.
No division by $r+1$ occurs.

\emph{Step 3: two identities.}  (i) For $Q$ of degree $N+b-3$ we may take
$U_i=0$ and $g_i=-Q$ in Step 2, so $v_i=(r+1)Q$ and
\begin{equation}\label{eq:cfQ}
c(fQ)=(r+1)\,s(Q).
\end{equation}
(ii) For a global homogeneous vector field $U$ with coefficients of degree
$(r+1)b-2$ we may take $U_i=U$ and $g_i=0$; then the exact terms
of~\eqref{eq:upperpole} agree on overlaps, and
\begin{equation}\label{eq:cUf}
c\bigl(U(f)\bigr)=r\,s(\dv U).
\end{equation}

\begin{lemma}\label{lem:connection}
Let $k'$ be a field of characteristic $p\nmid r$ (possibly $p\mid r+1$), let
$f$ be a point over $k'$ of the family of smooth branch curves, and suppose
$uv=E(f)+af$ as polynomials, where $E$ is a linear vector field and $a\in
k'$.  Let $\delta=uQ$ be a deformation of $f$, of degree $N$.  Then, for the
Gauss--Manin connection of the family of covers,
\begin{equation}\label{eq:connection}
\nabla_\delta\, s(v)=-\,s\Bigl(\dv(QE)+\frac{r+1}{r}\,aQ\Bigr),
\end{equation}
where $v$ is held fixed; for a varying representative add $s(\delta v)$.
\end{lemma}

\begin{proof}
First, for polynomials $v$ of degree $N+b-3$ and $\delta$ of degree $N$ with
constant coefficients over $W(\kbar)$,
\begin{equation}\label{eq:nablac}
\nabla_\delta\,s(v)=-\frac1r\,c(v\delta)
\end{equation}
as sections over the parameter space $S$ over $W(\kbar)$.  Over the fraction
field, both sides restrict on $X\setminus\mathsf R$ to the class of the
meromorphic form $-\frac{r+1}{r}v\delta\Omega/w^{2r+1}$: differentiating
$w^r=f+\varepsilon\delta$ gives $\partial_\varepsilon w^{-(r+1)}=-\frac{r+1}{r}
\delta w^{-2r-1}$.  In characteristic zero, restriction to $X\setminus\mathsf R$
is injective on the nontrivial characters (the Gysin kernel is spanned by the
invariant class of $\mathsf R$, and algebraic de Rham cohomology of the open
surface is computed by logarithmic forms), so~\eqref{eq:nablac} holds over the
fraction field.  Both sides are sections of the de Rham bundle of the family,
which is locally free, with Hodge filtration by subbundles and compatible
with base change, by Lemma~\ref{lem:hodgecyc} (Step~0 of the proof of
Lemma~\ref{lem:KS}, which uses nothing from this lemma), over the
scheme $S$, which is flat over $W(\kbar)$; so~\eqref{eq:nablac} holds over
$W(\kbar)$, and by base change over $k'$, and then for polynomials with
coefficients in $k'$ by linearity in $\delta$ and the Leibniz rule in $v$.
Now, over $k'$, with $v\delta=QE(f)+afQ$ and $QE(f)=(QE)(f)$,
by~\eqref{eq:cUf} and~\eqref{eq:cfQ},
\[
\nabla_\delta s(v)=-\frac1r\Bigl(r\,s\bigl(\dv(QE)\bigr)+a(r+1)\,s(Q)\Bigr),
\]
which is~\eqref{eq:connection}.  When the hypotheses of
Lemma~\ref{lem:fixedprime} hold, as in Proposition~\ref{prop:reduction}, that
lemma makes this the Gauss--Manin derivative of the corresponding section of $H^1_\dR(\cA)$.
\end{proof}

The class $[U(f)\Omega/w^{2r+1}]$ alone need not be integral when $p\mid r+1$;
only $c(U(f))$, with its prefactor, enters.

At $p=2$, $r=3$ the coefficient $4/3$ in~\eqref{eq:connection} reduces to
zero, and the identity keeps its divergence term.

\begin{lemma}\label{lem:GMcup}
Let $T$ be a scheme, $S$ a smooth $T$-scheme, and $f:X\to S$ a smooth,
quasi-compact and separated morphism.  Let $\nabla$ be the Gauss--Manin
connection on $H^q=R^qf_*\Omega^\bullet_{X/S}$, defined as the differential
$d_1$ of the spectral sequence of the filtration of $\Omega^\bullet_{X/T}$ by
the subcomplexes
$F^i=\operatorname{im}\bigl(f^*\Omega^i_{S/T}\otimes\Omega^{\bullet-i}_{X/T}
\to\Omega^\bullet_{X/T}\bigr)$
\cite[(3.2.1)--(3.2.5), pp.~182--183]{Kat70} (recalling \cite{KO68}).  Then for
local sections $\alpha$ of $H^{q_1}$ and $\beta$ of $H^{q_2}$,
\[
\nabla(\alpha\cup\beta)=\nabla\alpha\cup\beta+\alpha\cup\nabla\beta
\quad\text{in }\Omega^1_{S/T}\otimes H^{q_1+q_2},
\]
where $(\omega\otimes\alpha')\cup\beta=\omega\otimes(\alpha'\cup\beta)$ and
$\alpha\cup(\omega\otimes\beta')=\omega\otimes(\alpha\cup\beta')$.  In
particular
$\nabla_\delta(\alpha\cup\beta)=\nabla_\delta\alpha\cup\beta+\alpha\cup\nabla_\delta\beta$
for every vector field $\delta$ on $S$.
\end{lemma}

\begin{proof}
The question is local on $S$, so let $S$ be affine, and fix a finite affine
open cover $\mathfrak U$ of $X$ and a total order on its index set; finite
intersections are affine since $X$ is separated.  The terms of
$\Omega^\bullet_{X/T}$, of the $F^i$ and of their graded pieces are
quasi-coherent, so the total \v{C}ech complexes of ordered cochains on
$\mathfrak U$ (indexed by strictly increasing tuples) compute the
hypercohomology of all these complexes and of their subquotients.  Let $C$ be
the ordered \v{C}ech complex of $\Omega^\bullet_{X/T}$ with the
Alexander--Whitney cup product induced by the wedge product.  Its
differential is a derivation for this product, with the Koszul sign.  Let
$F^iC$ be the \v{C}ech complex of $F^i$.  Since $F^i\wedge F^j\subset
F^{i+j}$, we have $F^iC\cup F^jC\subset F^{i+j}C$.

Put $B=F^0C/F^2C$, $A=F^1C/F^2C$ and $Q=B/A=F^0C/F^1C$.  Then $B$ is a
differential graded algebra and $A$ an ideal with $A\cup A=0$, so $A$ is a
bimodule over $Q$.  By \cite[(3.2.5)]{Kat70}, $H^n(Q)=\Gamma(S,H^n)$,
$H^{n+1}(A)=\Gamma(S,\Omega^1_{S/T}\otimes H^n)$, and $\nabla$ is the
connecting map $\partial$ of $0\to A\to B\to Q\to0$.  For cocycles $x,y$ of
$Q$ choose lifts $\tilde x,\tilde y$ in $B$; then $\tilde x\cup\tilde y$ lifts
$x\cup y$, and
\[
d(\tilde x\cup\tilde y)=d\tilde x\cup\tilde y+(-1)^{|x|}\,\tilde x\cup d\tilde y .
\]
Here $d\tilde x$ and $d\tilde y$ lie in $A$, on which $B$ acts through $Q$, so
$\partial[x\cup y]=\partial[x]\cup[y]+(-1)^{|x|}[x]\cup\partial[y]$.  Identify
$\gr^1$ with $f^*\Omega^1_{S/T}\otimes\Omega^{\bullet-1}_{X/S}$ by
$\omega\otimes\alpha'\mapsto f^*\omega\cup\alpha'$, the cup product with the
\v{C}ech $0$-cochain $f^*\omega$ of form degree one.  Under this
identification the right action of $Q$ on $A$ is
$(\omega\otimes\alpha')\cup\beta=\omega\otimes(\alpha'\cup\beta)$, and the left
action is
$\alpha\cup(\omega\otimes\beta')=(-1)^{|\alpha|}\omega\otimes(\alpha\cup\beta')$,
the sign coming from moving $f^*\omega$, of total degree one, past $\alpha$.
The two signs cancel, which gives the formula.  Contracting with $\delta$
gives the last assertion.
\end{proof}

\begin{lemma}[The Kodaira--Spencer maps]\label{lem:KS}
Let $r\ge2$, $b\ge1$ and $N=rb$.  Let $L\subset P_N$ be a linear subspace
spanned by monomials, let $S_L$ be the open subscheme of the affine space
$\mathbb A(L)$ over $\Z[1/r]$ over which the form defines a smooth plane
curve, and let $\cX\to S_L$ be the family of covers $w^r=f$ in
$\PP(1,1,1,b)$.  Let $k'$ be a field of characteristic $p\nmid r$, let
$f\in S_L(k')$, and put $X=\cX_f$.  If $p>0$, then for every closed
point of $S_L\otimes\kbar$ the Hodge cohomology
$H^j(\tilde X,\Omega^i_{\tilde X/W(\kbar)})$ of the fibre $\tilde X$ of $\cX$
over any $W(\kbar)$-point of $S_L$ lifting it is torsion free for all
$i,j$, by Lemma~\ref{lem:hodgecyc}.  Let $\chi_+$ and $\chi_-=\chi_+^{-1}$ be the characters by which
$\mu_r$ acts on $\Omega/w^{r-1}$ and on $\Omega/w^{r+1}$.  For
$u\in P_{N-3-b}$ put $s_+(u)=[u\,\Omega/w^{r-1}]\in F^2H^2_\dR(X/k')_{\chi_+}$;
for $v\in P_{N+b-3}$ let $s(v)\in F^1H^2_\dR(X/k')_{\chi_-}$ be the class of
Step~1 of Section~\ref{subsec:connection}; for $\delta\in L$ let
$\nabla_\delta$ be the Gauss--Manin derivative along the constant vector field
$\delta$ on $S_L$.  Write
\[
\iota_+\colon H^1(\cT(N-3-b))\xrightarrow{\ \sim\ }H^1(X,\Omega^1_X)_{\chi_+},
\qquad
\iota_-\colon H^1(\cT(b-3))\xrightarrow{\ \sim\ }H^1(X,\Omega^1_X)_{\chi_-}
\]
for the isomorphisms induced by $U\mapsto\iota_U\Omega/w^{r-1}$ and
$U\mapsto\iota_U\Omega/w$, and $\partial_e\colon P_{N+e}\to H^1(\cT(e))$ for
restriction to $D$ followed by the connecting map of~\eqref{eq:normal}; for
$e\ge-2$ it is the quotient map of~\eqref{eq:H1T}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Small side.)}  In
$\gr^1_FH^2_\dR(X/k')_{\chi_+}=H^1(X,\Omega^1_X)_{\chi_+}$,
\[
\nabla_\delta\, s_+(u)\equiv-\,\iota_+\,\partial_{N-3-b}(u\delta)\pmod{F^2}.
\]
\item \emph{(Big side.)}  For $e+e'=N-6$ let
$\langle\ ,\ \rangle\colon H^1(\cT(e))\times H^1(\cT(e'))\to
H^2(\PP^2,\wedge^2\cT(N-6))\simeq H^2(\PP^2,\cO(-3))\simeq k'$ be the cup
product followed by $\wedge^2\cT\simeq\cO(3-N)$.  It is perfect, and
$\langle\partial_eg,\partial_{e'}h\rangle$ depends only on $gh\in P_{3N-6}$.
There is $c\in k'^\times$, independent of $u$, $v$ and $\delta$, with
\[
\operatorname{tr}_X\bigl(\nabla_\delta s(v)\cup s_+(u)\bigr)
 =c\,\bigl\langle\partial_{N-6}(uv),\partial_0(\delta)\bigr\rangle
 =c\,\bigl\langle\partial_{b-3}(v),\partial_{N-3-b}(u\delta)\bigr\rangle .
\]
\item \emph{(Ranks and kernels.)}  Identify the tangent space of $S_L$ at $f$
with $L$, the small Hodge space $H^0(X,\Omega^2_X)_{\chi_+}$ with
$P_{N-3-b}$ by $s_+$, and $H^2(X,\cO_X)_{\chi_-}=(H^2_\dR/F^1)_{\chi_-}$ with
the dual of $P_{N-3-b}$ by
$\xi\mapsto\bigl(u\mapsto\operatorname{tr}_X(\xi\cup s_+(u))\bigr)$.  Then
$\theta(u)(\delta)=-\iota_+\partial_{N-3-b}(u\delta)$ and
$\theta(v)(\delta)(u)=c\,\langle uv,\delta\rangle$.  Hence $\rk\theta(u)$ is the
rank of multiplication by $u$ from $L$ to $H^1(\cT(N-3-b))
=P_{2N-3-b}/(fP_{N-3-b}+P_{N-2-b}\,\partial f)$, and $\rk\theta(v)$ is the
dimension of the image of $u\mapsto\langle uv,\cdot\rangle|_L$ in $L^\vee$.
If $L=P_N$ and $N\ge4$, then $\rk\theta(v)$ is the dimension of the span of the
classes $\partial_{N-6}(uv)$ in $H^1(\cT(N-6))$, and $\theta(v)(\cdot)(u)=0$
exactly when $uv\in fP_{N-6}+P_{N-5}\,\partial f$.
\item \emph{(The half-twist.)}  Assume moreover the hypotheses of
Lemma~\ref{lem:fixedprime}.  Let $e$ be an idempotent as in
Section~\ref{subsec:setting} acting on $\cX$ over $S_L$, and let $\cA$ be the
abelian scheme of Lemma~\ref{lem:fixedprime} over the level cover
$T'\to S_L$ (written $\cT$ in Section~\ref{subsec:extcomp}).  At every point
of $T'$, of characteristic $p$ or $0$, the maps $\theta$ defined before
Lemma~\ref{lem:horizontal} on the small and big Hodge spaces of $\cA$ are the
restrictions of the maps of \textup{(a)}--\textup{(c)} to the $e$-images,
tensored with a horizontal generator of the matching eigenline of
$H^1_\dR(B)$.  Their ranks and kernels are those of \textup{(c)}, restricted
to these subspaces.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 0: reduction to an integral identity.}  Suppose first $p>0$, put
$\Lambda'=W(\kbar)$ with fraction field $K'$, and write $S=S_L\otimes\Lambda'$.
At the closed points of the special fibre of $S$, the Hodge numbers of the
fibres are those of characteristic zero: the Hodge cohomology of a lift over
$W(\kbar)$ is torsion free, by Lemma~\ref{lem:hodgecyc}, and the universal coefficient
sequences then have no $\operatorname{Tor}$ terms.  At any other point of the
special fibre they are at most these, by upper semicontinuity at a closed
point of its closure, and at least these, by upper semicontinuity at a point
of characteristic zero specializing to it; such a point exists because $S$ is
flat over $\Lambda'$.  So the Hodge numbers are constant on the reduced
scheme $S$.  By Grauert's theorem the sheaves $R^jf_*\Omega^i_{\cX/S}$ are
locally free and commute with base change.  The differentials of the
relative Hodge--de Rham spectral sequence are then maps of locally free
sheaves.  They vanish on the dense generic fibre, where the spectral sequence
degenerates, so they vanish.  Hence the $H^n_\dR(\cX/S)$ are locally free,
commute with base change, and carry the Hodge filtration by subbundles whose
graded pieces are the Hodge sheaves; the spectral sequence of every fibre
degenerates.  The Gauss--Manin connection
\cite[(3.2.5), (3.4) and Theorem~(3.5)]{Kat70} (recalling \cite{KO68})
commutes with base change, with restriction to open subschemes of $\cX$ and
with the action of $\mu_r$, and it satisfies Griffiths transversality.  The
classes $s_+(u)$, $s(v)$ and the classes $t(g)$ of Step~2 below are defined
by cocycles over $\Lambda'$ and are compatible with base change; $\nabla$,
$\cup$, $\operatorname{tr}$ and $F^\bullet$ commute with base change.  Both
sides of (a) are linear in $u$ and $\delta$.  It therefore suffices to prove
(a) for $u,\delta$ with coefficients in $\Lambda'$, as an identity of
sections over $S$.  Since $W(\kbar)$ is faithfully flat over $\Z_{(p)}$ and all
the objects commute with flat base change, the identity then holds over
$S_L\otimes\Z_{(p)}$, and at every point $f$ of characteristic $p$, over any
field $k'$, by base change.  A section of a locally free sheaf on $S$ that
vanishes on $S\otimes K'$ is zero, since $S$ is flat over $\Lambda'$, so it
suffices to prove it over $S\otimes K'$.  When $p=0$ we work over
$S_L\otimes k'$ directly.  Statements (b) and (c), after~\eqref{eq:Leibniz},
are computations on the single fibre $X$ over $k'$.

\emph{Step 1: connecting maps and eigensheaves.}  For $g\in P_{N+e}$ choose,
on each standard affine open $V_i$ of $\PP^2$, a homogeneous vector field
$U_i$ with coefficients of degree $e+1$, representing a section of
$T_{\PP^2}(e)$, with $U_i(f)\equiv g\pmod f$.  These exist because
$T_{\PP^2}(e)\to\cO_D(N+e)$, $U\mapsto U(f)|_D$, is surjective and $V_i$ is
affine.  Then $U_i-U_j$ is logarithmic, and $\partial_e(g)$ is the class of
the \v{C}ech cocycle $(U_i-U_j)$ in $H^1(\cT(e))$; we fix this sign, which is
the one of Step~1 of Section~\ref{subsec:connection}.  For $h\in P_d$ the
fields $hU_i$ serve for $hg$, so
\begin{equation}\label{eq:KSmult}
\partial_{e+d}(hg)=h\cdot\partial_e(g).
\end{equation}
Equivalently, multiplication by $h$ maps the sequence~\eqref{eq:normal}
twisted by $e$ to the one twisted by $e+d$, and connecting maps commute with
it.  The maps $U\mapsto\iota_U\Omega/w^{r-1}$ and $U\mapsto\iota_U\Omega/w$
identify $\cT(N-3-b)$ and $\cT(b-3)$ with the $\chi_+$- and
$\chi_-$-eigensheaves of $\pi_*\Omega^1_X$, by the tame description of the
eigensheaves used in Step~1 of Section~\ref{subsec:connection}
\cite[Lemma~3.16(d)]{EV92}.  Since $\pi$ is finite, they induce $\iota_\pm$
on $H^1$.  The $\mu_r$-invariant part of $\pi_*\Omega^2_X$ is
$\Omega^2_{\PP^2}$: away from $D$ the cover is \'etale, and near a point of
$\mathsf R$ the invariant forms $h\,dw\wedge d\tau$ are those with
$h=w^{r-1}h_1(w^r,\tau)$, that is $r^{-1}h_1(f,\tau)\,df\wedge d\tau$.  So
$\pi^*\colon H^2(\PP^2,\Omega^2_{\PP^2})\to H^2(X,\Omega^2_X)$ is the inclusion
of a direct summand between one-dimensional spaces, hence an isomorphism,
and
\begin{equation}\label{eq:KStrace}
\operatorname{tr}_X\circ\pi^*=\lambda\operatorname{tr}_{\PP^2}
\qquad\text{for some }\lambda\in k'^\times .
\end{equation}
Finally $s_+$ is an isomorphism of $P_{N-3-b}$ onto
$H^0(X,\Omega^2_X)_{\chi_+}$, by the same tame description.

\emph{Step 2: the small side.}  Let $g\in P_{2N-3-b}$, and put
$e_+=N-3-b=(r-1)b-3$.  On $V_i$ choose $U_i$ as in Step~1 for
$\partial_{e_+}(g)$, with coefficients of degree $(r-1)b-2$, and let $g_i$ be
the local form, of degree $N-3-b$, with $g=U_i(f)+fg_i$.  Put
\[
\eta_i=\frac{\iota_{U_i}\Omega}{w^{r-1}},\qquad
\omega'_i=-\Bigl(\dv U_i+\frac{r-1}{r}\,g_i\Bigr)\frac{\Omega}{w^{r-1}} .
\]
By~\eqref{eq:dUw} with $j=r-1$, which applies since the coefficient degree
satisfies $((r-1)b-2)+2=(r-1)b$, and since $fg_i\Omega/w^{2r-1}=g_i\Omega/w^{r-1}$
on $X$, we have on $V_i\setminus\mathsf R$
\begin{equation}\label{eq:KSsmall}
-\frac{r-1}{r}\,\frac{g\,\Omega}{w^{2r-1}}=\omega'_i+d\eta_i .
\end{equation}
The form $\omega'_i$ is regular on $V_i\cap X$, because $\Omega/w^{r-1}$ is:
near $\mathsf R$, $\Omega=\epsilon\,r\,w^{r-1}dw\wedge d\tau$.  On overlaps
$\eta_j-\eta_i=\iota_{U_j-U_i}\Omega/w^{r-1}$, and $U_j-U_i$ is logarithmic.
Near $\mathsf R$ write it as $\alpha\partial_\tau+\beta f\partial_f$.  Then
$\iota_{U_j-U_i}\Omega=\epsilon(\beta f\,d\tau-\alpha\,df)$, so
$\iota_{U_j-U_i}\Omega/w^{r-1}=\epsilon(\beta w\,d\tau-r\alpha\,dw)$, which is
regular.  So $(\omega'_i,\ \eta_j-\eta_i,\ 0)$ is a \v{C}ech--de Rham
$2$-cocycle on $X$ with regular entries, defined over any $\Z[1/r]$-algebra;
we write $t(g)$ for its class.  Changing $U_i$ by a logarithmic field $W_i$
changes the cocycle by the total differential of the regular cochain
$(\iota_{W_i}\Omega/w^{r-1})$, by~\eqref{eq:KSsmall}, so $t(g)$ is independent
of the choices.  It lies in $F^1$, and its image in $\gr^1_F=H^1(X,\Omega^1_X)$
is the class of $(\eta_j-\eta_i)=(\iota_{U_j-U_i}\Omega/w^{r-1})$, that is,
\begin{equation}\label{eq:KSgr}
t(g)\equiv-\,\iota_+\partial_{e_+}(g)\pmod{F^2}.
\end{equation}
No division by $r-1$ has occurred.

We show $\nabla_\delta s_+(u)=t(u\delta)$ over $S\otimes K'$.  The closed
subscheme $\mathsf R=(w=0)$ is the support of a relatively ample divisor, so
$\cX\setminus\mathsf R$ is affine over $S\otimes K'$.  It is finite \'etale
over the open subset $(f\ne0)$ of $\PP^2\times S$, since $r$ is invertible.
The vector field on $\PP^2\times S$ that is zero along $\PP^2$ and equal to
the constant field $\delta$ on $S$ therefore lifts uniquely to a vector field
$\xi$ on $\cX\setminus\mathsf R$.  It kills the coordinates of $\PP^2$, and
applying it to $w^r=f$ gives $r\,w^{r-1}\xi(w)=\delta$ (in each affine chart,
after dehomogenizing).  The form $\tilde\omega=u\,\Omega/w^{r-1}$, written in
a chart as $u'\,dy'\wedge dz'/w'^{r-1}$, is an absolute $2$-form on
$\cX\setminus\mathsf R$ lifting the representative of $s_+(u)$, and
\[
L_\xi\tilde\omega=-(r-1)\,w^{-r}\xi(w)\,u\,\Omega
 =-\frac{r-1}{r}\,\frac{u\delta\,\Omega}{w^{2r-1}} .
\]
For a smooth affine morphism, a closed relative form $\sigma$ with an
absolute lift $\tilde\sigma$, and a lift $\xi$ of a vector field $\partial$ on
the base, the definition of the Gauss--Manin connection as a connecting map
\cite[(3.2.5)]{Kat70}, computed on the affine $\cX\setminus\mathsf R$ by
global forms, gives (cf.\ \cite[(3.5.3)]{Kat70}; the class
$[\iota_\xi d\tilde\sigma]$ does not depend on the lift $\xi$, since
$d\tilde\sigma\in F^1$ and a vertical field maps $F^1$ into $F^1$)
$\nabla_\partial[\sigma]=[\iota_\xi d\tilde\sigma]=[L_\xi\tilde\sigma]$ in
relative de Rham cohomology, since $d\iota_\xi\tilde\sigma$ is exact.  Let
$\rho$ be restriction to $\cX\setminus\mathsf R$; it commutes with $\nabla$.
Then $\rho\,\nabla_\delta s_+(u)$ is the class of the global closed form
$-\frac{r-1}{r}u\delta\,\Omega/w^{2r-1}$.  By~\eqref{eq:KSsmall} with
$g=u\delta$, this form differs from the cocycle defining $t(u\delta)$ by the
total differential of the cochain $(\eta_i)$, so
$\rho\,\nabla_\delta s_+(u)=\rho\,t(u\delta)$.  At the generic point of
$S\otimes K'$, a field of characteristic zero, $\rho$ is injective on the
$\chi_+$-part.  Indeed, by the Gysin sequence its kernel is spanned by the
class of the smooth connected curve $\mathsf R\simeq D$, which is
$\mu_r$-invariant, and $\chi_+\ne1$.  So the section
$\nabla_\delta s_+(u)-t(u\delta)$ of the locally free sheaf
$H^2_\dR(\cX/S\otimes K')$ vanishes at the generic point of the integral
scheme $S\otimes K'$, hence vanishes.  By Step~0,
$\nabla_\delta s_+(u)=t(u\delta)$ at every point, in every characteristic
$p\nmid r$, and~\eqref{eq:KSgr} gives (a).  The factor $\frac{r-1}{r}$ in
$L_\xi\tilde\omega$ is absorbed by the same factor in~\eqref{eq:dUw}.  This is
why (a) holds also when $p\mid r-1$, for example $r=3$, $p=2$.  There the
meromorphic representative reduces to zero, while the integral representative
$t(u\delta)$ does not.

\emph{Step 3: the big side.}  The scheme $S$ is smooth over $\Lambda'$, and
$\cX\to S$ is smooth and projective, so Lemma~\ref{lem:GMcup} applies.  For
sections $\xi_1,\xi_2$ of $H^2_\dR(\cX/S)$ with $\xi_1\cup\xi_2=0$ in
$H^4_\dR(\cX/S)$ it gives $\nabla_\delta\xi_1\cup\xi_2=-\,\xi_1\cup\nabla_\delta\xi_2$,
and so
\begin{equation}\label{eq:Leibniz}
\operatorname{tr}(\nabla_\delta\xi_1\cup\xi_2)
 =-\operatorname{tr}(\xi_1\cup\nabla_\delta\xi_2).
\end{equation}
This holds over $S$, and after every base change, in every characteristic.

Take $\xi_1=s(v)\in F^1$ and $\xi_2=s_+(u)\in F^2$.  The Hodge filtration is
multiplicative and $F^3H^4_\dR=0$ on surfaces, so $s(v)\cup s_+(u)=0$
identically, so~\eqref{eq:Leibniz} and Step~2 give, at the point $f$,
\[
\operatorname{tr}_X\bigl(\nabla_\delta s(v)\cup s_+(u)\bigr)
=-\operatorname{tr}_X\bigl(s(v)\cup t(u\delta)\bigr).
\]
Both classes on the right lie in $F^1$, and $F^1\cup F^2=0$, so the cup
product factors through $\gr^1_F\times\gr^1_F\to\gr^2_FH^4_\dR=H^2(X,\Omega^2_X)$,
which is the cup product of Hodge cohomology induced by the wedge product.
By Step~1 of Section~\ref{subsec:connection} and~\eqref{eq:KSgr},
$\gr^1s(v)=r\,\iota_-\partial_{b-3}(v)$ and
$\gr^1t(u\delta)=-\iota_+\partial_{N-3-b}(u\delta)$.  Hence
\begin{equation}\label{eq:KSbig1}
\operatorname{tr}_X\bigl(\nabla_\delta s(v)\cup s_+(u)\bigr)
 =r\,\operatorname{tr}_X\bigl(\iota_-\partial_{b-3}(v)\cup
 \iota_+\partial_{N-3-b}(u\delta)\bigr).
\end{equation}

\emph{The $c_0$ pairing for general $r$ and $b$.}  We extend the
identification of Section~\ref{sec:triple2} (there $r=3$, $b=2$).  For
homogeneous vector fields $U,U'$ on the cone one has
\[
\iota_U\Omega\wedge\iota_{U'}\Omega=\det({\rm Eu},U,U')\,\Omega,
\]
by expanding $\Omega=\iota_{\rm Eu}dV$ (in vector notation this is the
identity $(a\times b)\times(a\times c)=\det(a,b,c)\,a$).  Hence, for local
sections $U$ of $\cT(b-3)$ and $U'$ of $\cT(N-3-b)$,
\[
\frac{\iota_U\Omega}{w}\wedge\frac{\iota_{U'}\Omega}{w^{r-1}}
 =\frac{\det({\rm Eu},U,U')}{f}\,\Omega=:\psi(U\otimes U'),
\]
pulled back from $\PP^2$.  Since ${\rm Eu}(f)=Nf$ and $U(f),U'(f)\in(f)$, at
each point of $D$ the three vectors lie in the kernel of the nonzero covector
$df$, so $f$ divides the determinant, and $\psi(U\otimes U')$ is a regular
local section of $\Omega^2_{\PP^2}=\cO(-3)$.  Near $D$, in the frame
$\partial_\tau,\ f\partial_f$ of $\cT$, the local computation of Step~2 gives
$\psi(U\otimes U')=-\epsilon(\alpha\beta'-\alpha'\beta)\,\Omega$ for
$U=\alpha\partial_\tau+\beta f\partial_f$ and
$U'=\alpha'\partial_\tau+\beta'f\partial_f$, with $\epsilon$ the unit of
Step~2.  Away from $D$, $f$ is a unit and $\det({\rm Eu},U,U')$ is a unit for
a local frame $U,U'$ of $T_{\PP^2}$.  So $\psi=\mu\circ\wedge$ for an
isomorphism $\mu\colon\wedge^2\cT\otimes\cO(N-6)\to\cO(-3)$, and $\mu$ differs
from the isomorphism used to define $\langle\ ,\ \rangle$ by a constant
$\mu_0\in k'^\times$, as $H^0(\PP^2,\cO^\times)=k'^\times$.  On the affine covers
$\{V_i\}$ and $\{\pi^{-1}V_i\}$ the \v{C}ech cup product of the cocycles
$\iota_-(U_i-U_j)$ and $\iota_+(U'_j-U'_k)$ is therefore $\pi^*$ of the cocycle
$\psi\bigl((U_i-U_j)\otimes(U'_j-U'_k)\bigr)$.  By~\eqref{eq:KStrace},
\begin{equation}\label{eq:KSc0}
\operatorname{tr}_X\bigl(\iota_-\alpha\cup\iota_+\alpha'\bigr)=\lambda\mu_0\,
\langle\alpha,\alpha'\rangle
\qquad(\alpha\in H^1(\cT(b-3)),\ \alpha'\in H^1(\cT(N-3-b))).
\end{equation}
For $r=3$, $b=2$ this is the identification with the nonzero constant $c_0$
of Section~\ref{sec:triple2}.

\emph{The pairing on polynomials.}  The sheaf $\cT$ has rank two, so
$\wedge\colon\cT(e)\otimes\cT(e')\to\wedge^2\cT(e+e')$ is a perfect pairing of
vector bundles in every characteristic, and $\langle\ ,\ \rangle$ is Serre
duality on $\PP^2$ for $\cT(e)$ and
$\cT(e)^\vee\otimes\cO(-3)\simeq\cT(N-6-e)$; it is perfect.
By~\eqref{eq:KSmult}, $\partial_e(g)=g\cdot\partial_{-N}(1)$ for
$g\in P_{N+e}$, with $\partial_{-N}(1)\in H^1(\cT(-N))$, and the cup product
is bilinear over global sections, so
\[
\langle\partial_eg,\partial_{e'}h\rangle
=gh\cdot\langle\partial_{-N}(1),\partial_{-N}(1)\rangle=:T(gh),
\]
with $\langle\partial_{-N}(1),\partial_{-N}(1)\rangle\in H^2(\cO(3-3N))$ and
multiplication by $gh\in P_{3N-6}$ landing in $H^2(\cO(-3))=k'$.  This
is~\eqref{eq:Tfunctional} for general $N$.  With~\eqref{eq:KSbig1}
and~\eqref{eq:KSc0},
\[
\operatorname{tr}_X\bigl(\nabla_\delta s(v)\cup s_+(u)\bigr)
 =r\lambda\mu_0\,T(uv\delta)
 =c\,\langle\partial_{N-6}(uv),\partial_0(\delta)\rangle
 =c\,\langle\partial_{b-3}(v),\partial_{N-3-b}(u\delta)\rangle,
\]
with $c=r\lambda\mu_0\in k'^\times$, independent of $u$, $v$ and $\delta$.
This proves (b).

\emph{Step 4: ranks and kernels.}  The tangent space of $S_L$ at $f$ is $L$,
and Kodaira--Spencer maps are $\cO$-linear in the vector being
differentiated, since $\nabla(\phi x)=d\phi\otimes x+\phi\nabla x$ and
$d\phi\otimes x$ lies in the same step of the filtration as $x$.  So $\theta$
may be computed on the constant sections $s_+(u)$ and $s(v)$.  The cup
product pairs $(H^2_\dR/F^1)_{\chi_-}=H^2(X,\cO_X)_{\chi_-}$ perfectly with
$F^2_{\chi_+}=H^0(X,\Omega^2_X)_{\chi_+}$, by Serre duality on $X$, which
pairs the $\chi$-part with the $\chi^{-1}$-part; it vanishes on $F^1$, so the
identification in (c) is well defined and perfect.  Then (a) and (b) give
the two formulas in (c).  The rank of $\theta(v)$ is the rank of the bilinear
form $(\delta,u)\mapsto c\,\langle uv,\delta\rangle$ on $L\times P_{N-3-b}$.
If $L=P_N$, then $\partial_0\colon P_N\to H^1(\cT)$ is surjective
by~\eqref{eq:H1T}, and $\langle\ ,\ \rangle$ is perfect, so this rank is the
dimension of the span of the $\partial_{N-6}(uv)$, and
$\theta(v)(\cdot)(u)=0$ if and only if $\partial_{N-6}(uv)=0$.  For $N\ge4$
this means $uv\in fP_{N-6}+P_{N-5}\,\partial f$, by~\eqref{eq:H1T} with
$e=N-6\ge-2$.

\emph{Step 5: the half-twist.}  The idempotent $e$ acts on $\cX$ over $S_L$, so
it commutes with $\nabla$ and preserves $F^\bullet$, and (a)--(c) restrict to
$e$-images.  The level map $T'\to S_L$ is finite \'etale, so it identifies
tangent spaces, and the de Rham bundle of the pulled-back family, with its
connection, is the pullback.  By Lemma~\ref{lem:fixedprime},
$H^1_\dR(\cA)=P\bigl(eH^2_\dR(\cX)\otimes H^1_\dR(B)\bigr)$, compatibly with
filtrations and connections.  The curve $B$ is constant, so the two
eigenlines of $H^1_\dR(B)$ for $\cO_E\otimes\Lambda'$ are horizontal and free
of rank one; they split because $p$ is unramified in $E$.  With the twist
convention of Section~\ref{subsec:extcomp}, the small Hodge space is
$F^2(eH^2_\dR)_{\chi_+}\otimes\ell_+$ and $H^1(\cA)_+/F^1$ is
$\gr^1(eH^2_\dR)_{\chi_+}\otimes\ell_+$.  The big Hodge space is
$F^1(eH^2_\dR)_{\chi_-}\otimes\ell_-$, because $F^2=0$ on a one-sided big
character, and $H^1(\cA)_-/F^1$ is $\gr^0(eH^2_\dR)_{\chi_-}\otimes\ell_-$.
Here $\ell_\pm$ are the matching eigenlines.  For a horizontal generator $l$
of $\ell_\pm$ we have $\nabla_\delta(x\otimes l)=(\nabla_\delta x)\otimes l$,
which proves (d).  When the summand is cut out by a second group, as for the
octic family with $E=\Q(i)$, the signs $\pm$ refer to the embedding
components of $E$ and the same computation applies to the corresponding
eigen-subspaces of $s_+(P_{N-3-b})$ and $s(P_{N+b-3})$.  The constant $c$ is
immaterial: every use of the lemma concerns a rank, a kernel, or the
vanishing of a map.  For the double octic $X_2$ the covering group is
$\mu_2$, and (a)--(c) are applied with $r=2$, where $\chi_+=\chi_-$; the
order-four group of Section~\ref{subsec:setting} is generated by $\tau$, and
the summand is the $\tau^2$-anti-invariant part with its $\tau$-eigenspaces
$\pm i$ (Section~\ref{sec:octic}).
\end{proof}

\begin{remark}\label{rem:KSuses}
Lemma~\ref{lem:KS} is what the rank and kernel counts below use, in this form.
\begin{enumerate}[label=(\roman*)]
\item Triple planes, $p\ge5$ (Section~\ref{subsec:triple5}): $r=3$, $b=2$,
$L=P_6$; $\theta(u)\colon P_6\to R_7$ is $h\mapsto uh$, and
$\theta(v)\colon P_6\to R_{11}$ is $h\mapsto vh$.  For the latter: as $6$ is
invertible, $T$ vanishes on $fP_6+P_7\partial f=(\partial f)_{12}$, so it
factors through the one-dimensional socle $R_{12}$, and it is nonzero there
by perfectness; under the perfect pairing $R_{11}\times R_1\to R_{12}$ the
functional $u\mapsto c\,T(uvh)$ is $vh$.
\item Triple planes, $p=2$ (Section~\ref{sec:triple2}): the same with
$H^1(\cT(1))=P_7/(fP_1,P_2\partial f)$ and $H^1(\cT)=P_6/(f,P_1\partial f)$;
the kernel clause of (c) gives~\eqref{eq:Lv2}.  The constant $c$ is
$3\lambda\mu_0$, a unit at $2$.
\item Cyclic sextics (Section~\ref{sec:sextic}): $r=6$, $b=1$, $L=P_6$;
$\theta(u)\colon R_6\to R_8$, $\theta(v)\colon R_6\to R_{10}=R_2^\vee$, and
$K(v)=\{u:uv=0\text{ in }R_6\}$; when $\dim K(v)=1$, $\rk\theta(v)=6-1=5$.
\item Octics (Section~\ref{sec:octic}): $L=P_8^{(0)}$.  For $X_2$ ($r=2$,
$b=4$) the small-side targets are $H^1(\cT(1))=R_9$ and the dual space is
$H^1(\cT(2))=R_{10}$; for $X_4$ ($r=4$, $b=2$) the small-side target is
$H^1(\cT(3))=R_{11}$.  The functional $T$ on $P_{18}$ factors through the
socle $R_{18}$, as $8$ is invertible.  The socle has $x$-exponent $2$ modulo
four in every odd characteristic: in the grading by the $x$-exponent modulo
four the generators $f_x,f_y,f_z$ have weights $3,0,0$ and the variables
$1,0,0$, and the socle of a graded complete intersection has weight
$\sum\deg f_{x_i}-\sum\deg x_i$, by the Koszul resolution.  For
$\tau$-eigenvectors $u$, $v$ with $uv$ of $x$-exponent $2$ modulo four,
$T(uv\delta)=0$ for every $\delta$ of nonzero $x$-exponent modulo four.  So
the kernel condition $T(uv\delta)=0$ for all $\delta\in L$ is equivalent to
$uv\in(\partial f)$, as used in~\eqref{eq:octkernel}
and~\eqref{eq:rowkernel}.
\end{enumerate}
In every case the counts concern ranks of $\theta(u)$ or $\theta(v)$ on the
tangent space of the family actually used, or kernels
of~\eqref{eq:obsfunctional}, at closed points or at geometric generic points
of excessive loci.  The lemma holds at all field-valued points, and its
constants do not enter.
\end{remark}

\subsection{The trace identity}

\begin{proposition}\label{prop:trace}
Let $N=6$ and $r\in\{3,6\}$.  Let $Y$ be an excessive locus of codimension
$c$ (Lemma~\ref{lem:eqbound}), and let $v$ be a local section of a horizontal
line, or of a horizontal subbundle of rank $t$, of the big Hodge space along
$Y$ (Lemma~\ref{lem:horizontal}), on a separable cover of a smooth dense open
of $Y$.  Let $u\ne 0$ be a local section of the kernel of~\eqref{eq:obsfunctional},
and write
\begin{equation}\label{eq:uvEf}
uv=E(f)+af
\end{equation}
with $E$ a linear vector field and $a$ a scalar; when $6$ is invertible we may
take $a=0$.  Suppose that for every nonzero form $w$ of degree $\deg u$ the
map $Q\mapsto wQ$ from $P_{6-\deg u}$ to $H^1(\cT)$ has rank greater than
$c+t-1$.  Then
\begin{equation}\label{eq:traceid}
E(u)=\Bigl(\dv E+\frac ar\Bigr)u .
\end{equation}
\end{proposition}

\begin{proof}
For $N=6$ the degrees of the numerator $v$ of Step~1 in
Section~\ref{subsec:connection} and of the small numerator are
$(\deg v,\deg u)=(5,1)$ for $r=3$ and $(4,2)$ for $r=6$; in both cases $uv$
has degree six.  The kernel has constant dimension on a smooth dense open,
so the choices in~\eqref{eq:uvEf} can be made there.
Write $U$ for the rank-$t$ subbundle, identified with its space of
numerator classes.  Work at the generic point, first with $s(v)\ne0$.
For $\delta=uQ\in T_Y$ choose a complement to the line spanned by
$s(v)$ in $U$ and write
\[
 \nabla_\delta s(v)=\lambda s(v)+s(v_\delta),
\]
where $v_\delta$ represents the complementary component.  It can
be taken to be zero if $t=1$.  By Lemma~\ref{lem:connection},
in $H^1(\cT(b-3))$ we have
\[
 \delta v\equiv\dv(QE)+\frac{r+1}{r}aQ+\lambda v+v_\delta .
\]
Differentiate~\eqref{eq:uvEf} along $\delta$ and pass to
$H^1(\cT)=P_6/(P_0 f+P_1\partial f)$ over the field of the point.
The terms $(\delta E)(f)$, $(\delta a)f$ and $\lambda uv$ vanish
there, as do the relations on $v$ multiplied by $u$, by~\eqref{eq:H1T}.
Thus
\[
 (\delta u)v+u\Bigl(\dv(QE)+\frac{r+1}{r}aQ\Bigr)+u v_\delta
 \equiv E(uQ)+auQ .
\]
Expand $\dv(QE)=Q\dv E+E(Q)$ and $E(uQ)=E(u)Q+uE(Q)$.
Cancelling $uE(Q)$ gives
\begin{equation}\label{eq:traceproof}
 \Bigl(E(u)-\bigl(\dv E+\tfrac ar\bigr)u\Bigr)Q
 = (\delta u)v+u v_\delta\in vP_{\deg u}+uU
 \quad\text{in }H^1(\cT).
\end{equation}
The first image has dimension $r_v=\rk\theta(v)$ by
\eqref{eq:obsfunctional}, and the second has dimension at most
$t-1$ since $u$ kills the nonzero class of $v$.
In the affine tangent space $P_6$ the obstruction factors through
$H^1(\cT)$.  Its kernel contains $T_Y$ by horizontality and
contains every $uQ$ since $uv=0$ in $H^1(\cT)$.
Thus the condition $uQ\in T_Y$ costs at most $c-r_v$ dimensions
in the space of $Q$.  If $w=E(u)-(\dv E+a/r)u$ were nonzero,
the image of these $Q$ under multiplication by $w$ would have
dimension greater than $(c+t-1)-(c-r_v)=r_v+t-1$, a contradiction.

If $s(v)$ is identically zero, its covariant derivative is zero.
The calculation applies with $\lambda=0$ and $v_\delta=0$, and
$(\delta u)v$ also vanishes in the quotient.  Thus $wQ=0$ there
for $uQ\in T_Y$, a condition on $Q$ of codimension at most $c$.
Again the rank hypothesis gives $w=0$.  For a generically nonzero
section the identity extends across its zeros wherever the data
are regular, by reducedness.
\end{proof}

\begin{remark}\label{rem:ranks}
The rank hypothesis of Proposition~\ref{prop:trace} holds in the cases used.
For the triple plane at $p=2$, $H^1(\cT)=P_6/(f,P_1\partial f)$ has dimension
$19$ and the discarded subspace has dimension $9$ (Section~\ref{sec:triple2});
multiplication $P_5\to P_6$ by a nonzero linear form is injective, so the
rank is at least $21-9=12$, while $c\le 2$.  For the sextic with $6$
invertible, given a nonzero quadratic $w$ choose two general linear
combinations $g_1,g_2$ of the partial derivatives such that $w,g_1,g_2$ is a
regular sequence (possible since the gradient system has no base points); the
complete intersection $P/(w,g_1,g_2)$ of degrees $2,5,5$ has
$\dim(P/(w,g_1,g_2))_6=7$, so multiplication $P_4\to R_6$ by $w$ has rank at
least $19-7=12$, while $c\le 5$.
\end{remark}

The identity~\eqref{eq:traceid} says that the line or conic $u=0$ is
preserved by the linear vector field $E$, with a prescribed eigenvalue.
Restricting $E(f)=uv-af$ to $u=0$ then shows that the restriction of $f$ to
the auxiliary curve is a relative invariant of the induced binary vector
field.  This is the source of the finitely many types in the sections that
follow.

\section{Triple sextic planes}
\label{sec:triple}

Over $\CC$, the primitive piece of the triple plane is the piece with
exponents $2,4$ in the cyclic sextic surface.  Its eigenspaces and
half-twist are described in \cite[arXiv:math/0008170v1, \S 4.4, pp.~11--12]{vGI02} and
\cite[\S 4.5, case $d=6$]{MooFam17}.  At $p=2$ the argument below uses crystalline
Frobenius and the Cartier pairings to control special homomorphisms.

Let $S$ be the open subscheme of the affine space $\mathbb A^{28}$ of ternary
sextic forms over $\Z[1/3]$ where the plane curve is smooth, and let
$\cX\to S$ be the family of triple planes $w^3=f$.  The summand $\bV$ is the
primitive part, on which $\mu_3$ acts through its two nontrivial characters,
with $E=\Q(\zeta_3)$, $m=3$, $n=18$, $d=28$.  The Fermat member is dominated
by a product of Fermat curves, so Lemma~\ref{lem:calib} applies.  By
Lemma~\ref{lem:eqbound} an excessive locus has codimension $c\le 2$.  The
invariant part of $H^2(X_f)$ is $H^2(\PP^2)$ and is algebraic.  Hence
Theorem~\ref{thm:A} follows from Proposition~\ref{prop:reduction} and the
following theorem.

\begin{theorem}\label{thm:triple2}
Let $p=2$.  Then the hypothesis of Proposition~\ref{prop:reduction} holds at
every point of the triple-plane family in characteristic $2$.
\end{theorem}

We first prove the same statement for $p\ge 5$, where the argument is
simpler; its steps are used again for $p=2$.

\begin{proposition}\label{thm:triple5}
Let $p\ge 5$.  The hypothesis of Proposition~\ref{prop:reduction} holds at
every point of the triple-plane family in characteristic $p$.  Hence every
smooth triple sextic plane over a finite field of characteristic $p$
satisfies the Tate conjecture.
\end{proposition}

The conclusion for divisors is a special case of
\cite[Theorem~1.1]{OpenAITate}.

\subsection{Characteristic at least five}
\label{subsec:triple5}

\emph{Hodge data.}  Let $\Lambda'=W(\kbar)$, let $f\in\Lambda'[x,y,z]_6$ lift
a sextic defining a smooth curve over $\kbar$, and let $X'\subset\PP^3_{\Lambda'}$
be the sextic surface $F=U^6-f=0$, with $D'=X'$ as a divisor.  The triple
plane $X_f$ is the quotient of $X'$ by $\iota:U\mapsto -U$, with $w=U^2$.  We
show that the Hodge cohomology of $X_f$ over $\Lambda'$ is free, commutes with
base change and gives the Jacobian-ring formulas~\eqref{eq:triplehodge}.

(i) \emph{Smoothness.}  The partials of $F$ are $6U^5,-f_x,-f_y,-f_z$.  At a
common zero over a field of characteristic $\ne 2,3$ we get $U=0$ and
$f_x=f_y=f_z=0$, hence $6f=xf_x+yf_y+zf_z=0$ at a point of $\PP^2$, a singular
point of the curve $f=0$, which is impossible.  So $X'$ is smooth over
$\Lambda'$.

(ii) \emph{Hodge numbers of the fibres.}  Over each of the two fibres
(over $\kbar$ and over the fraction field) the sequence $0\to\cO(-6)\to\cO\to
\cO_{X'}\to 0$ gives $h^1(\cO)=0$, $h^2(\cO)=h^0(\cO_{\PP^3}(2))=10$; as
$K_{X'}=\cO_{X'}(2)$, also $h^0(\Omega^2)=10$, $h^1(\Omega^2)=0$,
$h^2(\Omega^2)=1$.  The conormal sequence $0\to\cO_{X'}(-6)\to
\Omega^1_{\PP^3}|_{X'}\to\Omega^1_{X'}\to 0$, with
$H^0(\Omega^1_{\PP^3}|_{X'})=0$ (from $0\to\Omega^1_{\PP^3}(-6)\to
\Omega^1_{\PP^3}\to\Omega^1_{\PP^3}|_{X'}\to 0$ and
$H^0(\Omega^1_{\PP^3})=H^1(\Omega^1_{\PP^3}(-6))=0$) and
$H^1(\cO_{X'}(-6))=0$, gives $h^0(\Omega^1)=0$, and Serre duality gives
$h^2(\Omega^1)=0$.  The cohomology of the sheaves $\Omega^j_{\PP^3}(m)$ used
here is free over $\Z$ and commutes with base change, so these numbers are the
same on both fibres; and $h^1(\Omega^1)=-\chi(\Omega^1_{X'})$, which is
constant in the flat family.

(iii) \emph{Freeness and degeneration.}  By (ii) and the theorem on
cohomology and base change, every $H^b(X',\Omega^a_{X'/\Lambda'})$ is free and
commutes with base change.  For each $n$, with $h^{a,b}$ the common Hodge
numbers,
\[
\textstyle\sum_{a+b=n}h^{a,b}\ \ge\ \dim_{\kbar}H^n_\dR(X'_{\kbar})\ \ge\
\rk H^n_\dR(X'/\Lambda')=\sum_{a+b=n}h^{a,b},
\]
the first inequality from the Hodge--de Rham spectral sequence of
$X'_{\kbar}$, the second from the universal coefficient sequence, and the
equality from degeneration in characteristic zero.  So the spectral sequence
of $X'_{\kbar}$ degenerates, the universal coefficient sequences have no
$\operatorname{Tor}$ terms, and every $H^n_\dR(X'/\Lambda')$, hence every
$H^n_\crys(X'_{\kbar}/W)$, is torsion free.

(iv) \emph{The quotient.}  Near a point of the ramification curve $U=0$, with a
coordinate $\tau$ along it, the $\iota$-invariant part of $\pi_*\Omega^1_{X'}$
is generated by $d\tau$ and $U\,dU=dw/2$, so $(\pi_*\Omega^a_{X'})^\iota=
\Omega^a_{X_f}$ for every $a$, since $2$ is a unit; and invariants are exact.
So $H^b(X_f,\Omega^a)=H^b(X',\Omega^a)^\iota$ is free and commutes with base
change, the Hodge--de Rham spectral sequence of $X_f$ degenerates, and
$H^*_\dR(X_f/\Lambda')=H^*_\dR(X'/\Lambda')^\iota$ is torsion free.  In
particular $H^1(\cO_{X_f})=H^0(\Omega^1_{X_f})=0$, the Hodge numbers on the
summand are those of characteristic zero, and the family is torsion free at
$p$ in the sense of Section~\ref{subsec:extcomp}.

(v) \emph{Residues.}  Let $K^\bullet$ be the complex
$\cO\to\Omega^1(D')\to\Omega^2(2D')\to\Omega^3(3D')$ on $\PP^3_{\Lambda'}$.
It contains $\Omega^\bullet_{\PP^3}(\log D')$, and the inclusion is a
quasi-isomorphism.  Indeed, locally let $t$ be an equation of $D'$ and
$(t,s_1,s_2)$ coordinates.  Modulo logarithmic forms every section of the
quotient is a sum of terms $t^{-a}\alpha$ and $t^{-a-1}dt\wedge\beta$ with
$a\ge 1$ and $\alpha,\beta$ forms in $ds_1,ds_2$; call $a$ the level.  The
differential does not raise the level, and on the graded piece of level $a$
it sends $t^{-a}\alpha$ to $-a\,t^{-a-1}dt\wedge\alpha$ plus a term of the same
tangential shape.  The graded complex of level $a$ is therefore the cone of
multiplication by $-a$ on a tangential de Rham complex, and it is acyclic
when $a$ is a unit.  Since a tangential form has degree at most two and the
pole order in degree $i$ is at most $i$, only the levels $a=1,2$ occur, and
$2$ is a unit.  Next, $H^q(\PP^3,\Omega^i(iD'))=0$ for $q>0$ and $i\ge 1$, and
$H^q(\PP^3,\cO)=0$ for $q>0$, so the hypercohomology $H^3(\PP^3,K^\bullet)$
is $\Gamma(\Omega^3(3D'))/d\,\Gamma(\Omega^2(2D'))$.  The residue sequence
$0\to\Omega^\bullet_{\PP^3}\to\Omega^\bullet_{\PP^3}(\log D')\to
\Omega^{\bullet-1}_{D'}\to 0$, with $H^*_\dR(\PP^3/\Lambda')$ free and
$H^3_\dR(\PP^3)=0$, identifies $H^3(\PP^3,\Omega^\bullet(\log D'))$ with the
primitive part $H^2_{\dR}(X'/\Lambda')_{\rm prim}$.  The global sections of
$\Omega^3(jD')$ are the forms $A\,\Omega_3/F^j$ with $\deg A=6j-4$, where
$\Omega_3$ is the contraction of $dU\wedge dx\wedge dy\wedge dz$ with the Euler
field.  For $j=2,3$ and $A=\sum_iB_i\,\partial F/\partial x_i$
with $x_0=U$, the pole reduction of Griffiths \cite{Gri69}
(see \cite[arXiv:1803.08068v2, \S 2.4, pp.~10--11]{Ser19}) gives
\[
\frac{A\,\Omega_3}{F^j}\equiv\frac1{j-1}\,
\frac{\bigl(\sum_i\partial B_i/\partial x_i\bigr)\Omega_3}{F^{j-1}}
\pmod{d\,\Gamma(\Omega^2((j-1)D'))} ,
\]
with $j-1\in\{1,2\}$ a unit.  Indeed, with $dV=dU\wedge dx\wedge dy\wedge dz$
and $B=\sum_iB_i\partial_{x_i}$, Cartan's formula gives the identity of forms
$d\bigl(\iota_{\rm Eu}\iota_B\,dV/F^{j-1}\bigr)=(j-1)A\,\Omega_3/F^j-\bigl(\sum_i
\partial B_i/\partial x_i\bigr)\Omega_3/F^{j-1}$ over $\Z$, so the congruence
holds over $\Lambda'$.  We use the residue theorems only over the
fraction field.  To apply the complex statements, work over
the finitely generated extension of $\Q$ given by the coefficients
of $F$ and choose an embedding of that field in $\CC$.
The residue map, its pole images, the Jacobian ring and the Hodge
filtration commute with extension of fields, so the identifications
can be checked over $\CC$.
So the graded pieces of the pole filtration $P_j$ (the image of
$\Gamma(\Omega^3(jD'))$) are quotients of the pieces $J_{6j-4}$ of
$J=\Lambda'[U,x,y,z]/(U^5,f_x,f_y,f_z)$, using $\partial F/\partial U=6U^5$.
Since $f_x,f_y,f_z$ have no common zero over $\kbar$, the sequence
$U^5,f_x,f_y,f_z$ is regular, so $J$ is free over $\Lambda'$ with a Hilbert
function independent of the characteristic.  In characteristic zero
the pole image $P_j$ is $F^{3-j}$ on primitive cohomology
by \cite[arXiv:1803.08068v2, Theorem~2.11]{Ser19}, whose increasing
index is $j-1$.  The corresponding Hodge piece has dimension
$\rk J_{6j-4}$ by
\cite[arXiv:alg-geom/9306011v1, Theorem~10.13 and Remark~10.14]{BC93}
with ambient dimension three and Hodge index $3-j$.
Thus $\sum_{j=1}^3\rk J_{6j-4}$ is the rank of the free module
$H^2_\dR(X')_{\rm prim}$.  Reducing modulo $p$, the
special fibre is filtered with graded pieces that are quotients of the
$J_{6j-4}\otimes\kbar$, whose dimensions add up to its dimension; so every
surjection $J_{6j-4}\to\gr^P_j$ is an isomorphism of free modules.  Finally
$P_j$ and $F^{3-j}$ on the primitive part agree over the fraction
field as above.  Both are saturated since their graded pieces are
free, so they agree over $\Lambda'$.  Differentiation in parameter
directions and the one-step pole reduction are identities in these modules.

(vi) \emph{Invariants.}  The involution $\iota$ fixes $F$ and changes the
sign of $\Omega_3$, so the classes of $X_f$ are those with $A$ odd in $U$; the
two nontrivial characters of $\mu_3$ on $X_f$ correspond to $A\in U\cdot P$
and $A\in U^3\cdot P$.  With $J=\bigoplus_{i<5}U^iR$, where
$R=P/(f_x,f_y,f_z)$,
\begin{equation}\label{eq:triplehodge}
\begin{array}{c|ccc}
 &H^{2,0}&H^{1,1}_{\rm prim}&H^{0,2}\\ \hline
\chi&R_1&R_7&0\\
\bar\chi&0&R_5&R_{11}
\end{array}
\qquad \dim R_1,R_5,R_6,R_7,R_{11}=3,18,19,18,3,
\end{equation}
with socle in degree $12$.  The small Hodge space is $R_1=P_1$ and the big
one is $R_5$; indeed $J_2=UR_1$, $J_8=UR_7\oplus U^3R_5$ and
$J_{14}=U^3R_{11}$, as $R_{13}=0$.

\emph{The excessive locus.}  Let $Y$ be excessive, of codimension
$c\le 2$, and let $\eta$ be the geometric generic point of a component $Z$
over it.  By Lemma~\ref{lem:saturate} with $t=1$, the saturated quotient of a
nonzero homomorphism is an elliptic curve $C$ isogenous to $B$, whose first
cohomology has rank one on each embedding.  For $0\ne u\in R_1$ the map
$\theta(u):P_6\to R_7$, $h\mapsto uh$, has rank at least $18-8=10$, since
$(R/(u))_7$ is a quotient of the eight-dimensional space of binary septics.
So Lemma~\ref{lem:horizontal} gives a nonzero $v\in R_5$ spanning a
horizontal line along $Y$, with $\theta(v)|_{T_Y}=0$.  The map
$\theta(v):P_6\to R_{11}$, $h\mapsto vh$, has rank $\dim vR_1$, by the
perfect pairing $R_6\times R_6\to R_{12}$.  That rank is at least two: if
two independent linear forms, say $x,y$, annihilated $v$, then the
functional $h\mapsto vh$ on $R_7$ would factor through $z^7$; choosing a
partial derivative that is nonzero at $[0:0:1]$ (by Euler's relation and
$6\ne 0$ one exists), $z^7$ is congruent modulo the Jacobian ideal to a
combination of multiples of $x$ and $y$, so the functional would vanish,
contradicting the perfect pairing $R_5\times R_7\to R_{12}$.  Since
$\rk\theta(v)\le c\le 2$, we get $c=2$ and, at a general point of $Y$,
\begin{equation}\label{eq:kernelL}
\dim vR_1=2,\qquad \ker\bigl(R_1\xrightarrow{\cdot v}R_6\bigr)=kL,\qquad
T_Y=\ker\theta(v) .
\end{equation}
In particular every direction $h=Lk_1$, $k_1\in P_5$, is tangent to $Y$.

\emph{The trace identity.}  Write $Lv=D_0f$ with $D_0=\sum a_i\partial_{x_i}$,
$a_i\in P_1$.  Multiplication $R_5\to R_6$ by a nonzero linear form has rank
at least $19-7=12>c$, as $(R/(w))_6$ is a quotient of the binary sextics, so
Proposition~\ref{prop:trace} (with $r=3$, $a=0$) gives
\begin{equation}\label{eq:trace3}
D_0L=(\dv D_0)L .
\end{equation}
Take $L=z$.  Then $D_0$ preserves $z=0$, and its restriction to the binary
coordinates of this line has trace zero.  The restriction is nonzero: if it
vanished, all coefficients of $D_0$ would be divisible by $z$, and $zv=D_0f$
would put $v$ in the Jacobian ideal.  Restricting $zv=D_0f$ to $z=0$ shows
that $f_0=f|_{z=0}$ is a binary sextic annihilated by a nonzero trace-zero
linear vector field.

\emph{Binary invariants.}  Over an algebraically closed field of odd
characteristic a nonzero traceless $2\times 2$ matrix is, up to a change of
coordinates and a scalar, semisimple or nilpotent.  For $x\partial_x-y\partial_y$
the degree-six invariants are the multiples of $x^3y^3$ (the weights $i-j$
of $x^iy^j$, $i+j=6$, are even of absolute value at most $6$, and vanish
modulo $p\ge 5$ only for $i=j$).  For $x\partial_y$ they are the multiples
of $x^6$ if $p\ge 7$, and the span of $x^6,xy^5$ if $p=5$.  Thus, apart from
cubes of quadratics, the case $p=5$ allows
\begin{equation}\label{eq:lm5}
f_0=\ell\, m^5,\qquad \ell,m\ \text{independent linear forms}.
\end{equation}

\emph{The case~\eqref{eq:lm5} at $p=5$.}  For fixed $L$ the forms
$\ell m^5$ form a three-dimensional family (decomposable tensors with the
second factor a fifth power); the line adds two parameters and the extension
of the restriction to a ternary sextic adds $21$.  The incidence is
irreducible of dimension $26=28-c$.  If it contained the generic point of
$Y$, then $Y$ would be the closure of its image, and tangent directions of the
incidence at a general point would lie in $T_Y$.  Normalize $f_0=xy^5$ and
write $f=xy^5+zf_1(x,y)+z^2(\cdots)$.  The induced field is a multiple of
$x\partial_y$, and since $\partial_y(xy^5)=5xy^4=0$ we have $f_y=zg$ with
$\deg g=4$; terms of $D_0$ divisible by $z$ only add elements of the Jacobian
ideal, so $v$ is a nonzero multiple of $xg$ in $R_5$.  Writing the
restrictions as $x(\alpha x^5+\beta y^5)$ and varying $\alpha$ shows that
$h=x^6$ is tangent to the incidence (one must use the reduced space of
fifth-power coefficients).  By~\eqref{eq:kernelL}, $vh=x^7g$ would vanish in
$R_{11}$.  Since $f_x,f_z,zg$ is a regular sequence, so is $f_x,f_z,g$, and
cancelling $g$ modulo $(f_x,f_z)$ gives $x^7\in(f_x,f_z,z)$, that is, on the
line,
\begin{equation}\label{eq:x7}
x^7\in\bigl(y^5,f_1(x,y)\bigr)\subset k[x,y].
\end{equation}
This fails for a general binary quintic $f_1$, which is unconstrained on the
incidence: for $f_1=x^5+x^2y^3$ one has $x^7=-x^4y^3\ne 0$ in the quotient,
which is free over $k[y]/(y^5)$ on $1,x,\dots,x^4$.  Nonmembership and
smoothness are open conditions, so this case cannot contain the generic point
of $Y$.

Therefore, throughout $p\ge 5$, every excessive locus lies generically in
the splitting-line incidence
\begin{equation}\label{eq:Wsplit}
W=\{(f,L,g):\ f|_L=g^3\},\qquad g\in H^0(L,\cO(2)) .
\end{equation}

\emph{One splitting line.}  For fixed $L$ the quadratic $g$ varies in
dimension three and the extensions of $g^3$ in dimension $21$, so $W$ is
irreducible of dimension $26$.  For two fixed distinct lines the sextics
with prescribed restrictions to both form a space of codimension $13$, the
two cubes must agree at the intersection point, leaving at most five
dimensions for the two quadratics, and the lines add four parameters; so the
locus with two splitting lines has dimension at most $4+5+15=24$.  The
locus where $g$ has a double root has dimension $25$.  Hence at the general
point of $Y$ there is exactly one splitting line, and we normalize $L=z$,
$g^3=x^3y^3$.  Then
\begin{equation}\label{eq:kerz}
\dim\ker\bigl(R_5\xrightarrow{\cdot z}R_6\bigr)=1 .
\end{equation}
Indeed, a relation $zv=\sum a_if_{x_i}$ gives on the line
$\alpha\,\partial_xf_0+\beta\,\partial_yf_0+\gamma f_1=0$ with linear binary
coefficients, where $f_1=f_z|_{z=0}$.  Smoothness makes $f_1$ nonzero at both
roots of $xy$, and evaluating there forces $\gamma$ to vanish at both roots,
so $\gamma=0$.  The remaining linear syzygy of $\partial_x(x^3y^3)$ and
$\partial_y(x^3y^3)$ is generated by $x\partial_x-y\partial_y$, as $3$ is
invertible.  Terms of the $a_i$ divisible by $z$ contribute nothing to $v$ in
$R_5$, and the syzygy found gives a nonzero class, since the three partial
derivatives have no linear syzygy.

\emph{The splitting divisor.}  The curve $\Gamma\subset X$ given by $w=g$
above $L$ satisfies, by adjunction and $K_X=h$ (the pullback of a line),
$\Gamma^2=-3$, $h\cdot\Gamma=1$, $h^2=3$, so its primitive projection
$\gamma=\Gamma-h/3$ is nonzero, with $\gamma^2=-10/3$.  It gives a nonzero
$\cO_E$-linear homomorphism $b:\cA_\eta\to B$, up to a denominator, whose
class under $\beta$ is algebraic: lift the splitting-line incidence and the
level point to an unramified trait of characteristic zero; there the Hodge
homomorphism given by $\gamma$ is algebraic by~\ref{S:hodge}; it extends over
the trait by good reduction, and its specialized \'etale class is $\gamma$, by
the calibrated comparison.

\emph{Excluding a second homomorphism.}  Suppose there were two
$E$-independent homomorphisms $\cA_\eta\to B$.  By
Lemma~\ref{lem:saturate} with $t=2$ we obtain a horizontal subbundle $U$ with
$U_\pm$ of rank two along the splitting-line locus.  If $F^1U_+\ne 0$, a
nonzero $u$ in it has $\rk\theta(u)\ge 10$, hence rank at least $8$ on the
locus, but horizontality puts $\theta(u)(T_Y)$ in $U_+/F^1U_+$, of dimension
at most one; so $F^1U_+=0$ and $F^1U_-=U_-$, and every vector of the
two-dimensional space $U_-$ has $\theta(\,\cdot\,)|_{T_Y}=0$.  The tangent
directions include all $zk_1$, $k_1\in P_5$.  If $v'\in R_5$ satisfies
$v'zk_1=0$ in $R_{11}$ for all $k_1$, multiplying further by linear forms
gives $v'zR_6=0$ in the socle, and the perfect pairing gives $v'z=0$ in
$R_6$.  By~\eqref{eq:kerz} this kernel is one-dimensional, a contradiction.
Hence
\begin{equation}\label{eq:homrank1}
\dim_E\Hom^0_{\cO_E}(\cA_\eta,B)=1,
\end{equation}
spanned by the algebraic homomorphism $b$.  No division by the norm of $b$,
and in particular no division by $5$, is needed.  This proves
Proposition~\ref{thm:triple5}.

\subsection{Characteristic two}
\label{sec:triple2}

\emph{The decomposition and the logarithmic tangent spaces.}  Over the perfect
field $\kbar$ every sextic can be written uniquely as
\begin{equation}\label{eq:f2}
f=A^2+xyB^2+xzC^2+yzD^2,
\end{equation}
with $A$ cubic and $B,C,D$ quadratic, and then
\begin{equation}\label{eq:partials2}
f_x=yB^2+zC^2,\qquad f_y=xB^2+zD^2,\qquad f_z=xC^2+yD^2 .
\end{equation}
The three partials are linearly independent: if, say, $f_z=0$ in suitable
coordinates, then $f=A^2+xyB^2$, whose partials all vanish where $A=B=0$ on
the curve, which is impossible for a smooth sextic; the cases $A=0$ or $B=0$
are also incompatible with smoothness.  The same argument shows that the
curve is not strange, that is, its tangent lines do not all pass through one
point.  By~\eqref{eq:H1T},
\begin{equation}\label{eq:T2}
H^1(\cT(-1))=P_5/\langle f_x,f_y,f_z\rangle,\quad
H^1(\cT)=P_6/(f,P_1\partial f),\quad
H^1(\cT(1))=P_7/(fP_1,P_2\partial f),
\end{equation}
of dimensions $18,19,18$.  For the middle one, the image of $H^0(T_{\PP^2})$
has dimension eight (a smooth curve of genus ten has no infinitesimal
automorphisms, and a linear vector field vanishing on the curve is zero in
the projective Lie algebra), and in characteristic two $f\notin P_1\partial f$,
while Euler's relation $xf_x+yf_y+zf_z=6f=0$ is a syzygy; the outer dimensions
follow from the normal sequence, the Euler sequence and Serre duality.  These
are the Hodge dimensions of characteristic zero.  The other Hodge groups
of $X_{\kbar}$ come from the tame decompositions $\pi_*\cO_X=\cO\oplus\cO(-2)
\oplus\cO(-4)$ and $\pi_*\Omega^1_X=\Omega^1_{\PP^2}\oplus\cT(1)\oplus\cT(-1)$:
$H^1(\cO_X)=0$ and $h^2(\cO_X)=h^2(\cO(-4))=3$; $H^0(\cT(-1))=0$, since a
constant field killing $f$ would be a linear relation among the partials; and
$H^0(\cT(1))=0$, since the normal sequence gives
$h^0(\cT(1))=h^0(T_{\PP^2}(1))-h^0(\cO_D(7))+h^1(\cT(1))=15-33+18$.  So
$H^0(\Omega^1_X)=0$, and $H^2(\Omega^1_X)=H^1(\Omega^2_X)=0$ by Serre duality.
In each degree the Hodge numbers of $X_{\kbar}$ therefore add up to the Betti
numbers $1,0,43,0,1$ of a lift, so by semicontinuity they equal the Hodge
numbers of the generic fibre of a lift over $W(\kbar)$, and step~(iii) of
Section~\ref{subsec:triple5} shows that the Hodge cohomology of a lift over
$W(\kbar)$ is free, that its Hodge--de Rham spectral sequence degenerates, and
that its crystalline cohomology is torsion free: the family is torsion free
at $2$.  In
particular $p_g=3$, $b_2=43$ (the topological Euler number is
$3(3+18)-18=45$ and $b_1=0$), and $h^{1,1}=43-6=37$, as in characteristic zero.  The
small Hodge space is $P_1$, and the big one is $P_5/\langle\partial f\rangle$.

\emph{The kernel line.}  Let $Y$ be excessive, $c\le 2$.  For $0\ne u\in P_1$
the evaluation $P_6\to H^1(\cT(1))$ has rank at least $28-18=10$, since
multiplication $P_6\to P_7$ by $u$ is injective, so as before
Lemma~\ref{lem:horizontal} gives a horizontal big line spanned by
$0\ne v\in P_5/\langle\partial f\rangle$, with $\rk\theta(v)\le 2$.  So there
is a nonzero linear form $L$ with
\begin{equation}\label{eq:Lv2}
Lv=E(f)+af ,
\end{equation}
and by Proposition~\ref{prop:trace} and Remark~\ref{rem:ranks},
$E(L)=(\dv E+a/3)L$.  Take $L=z$.  Adding to $E$ a multiple of the Euler
field (which kills $f$ in characteristic two) and changing the representative
of $v$ by partial derivatives (which changes $E$ by $z$ times a constant
field), we may take $E=M$, a binary linear vector field in $x,y$ with no
$z$-component and no $z$-dependent terms; the trace identity then says
\begin{equation}\label{eq:aTrM}
a=\tr M
\end{equation}
in characteristic two.  Modulo the binary Euler field, $M\ne 0$: if
$M=\mu(x\partial_x+y\partial_y)$, then $M(f)=\mu zf_z$ and $a=0$, so $zv=\mu
zf_z$ and $v=0$.  Restricting~\eqref{eq:Lv2} to $z=0$, with $F=f|_{z=0}$,
\begin{equation}\label{eq:binary2}
(M+\tr M)F=0 .
\end{equation}
A nonzero projective linear field in characteristic two is, up to scaling
and adding a scalar, either semisimple, conjugate to $y\partial_y$, or
nilpotent, conjugate to $x\partial_y$.  In the first case~\eqref{eq:binary2}
says that only odd powers of $y$ occur, so $F=xyB_0^2$ for a binary quadratic
$B_0$; in the second it says that only even exponents occur, so $F=A_0^2$.
In either case $F$ has a multiple root, and $L$ is tangent to the branch
curve.  If the kernel contained a pencil of lines, every line of the pencil
would be tangent to the curve, so the projection from its centre would be
inseparable and all tangent lines would pass through the centre, contrary to
the non-strangeness shown above.  So the kernel is one line, and
\begin{equation}\label{eq:TY2}
c=2,\qquad T_Y=\ker\theta(v),\qquad LQ\in T_Y\ \text{for all}\ Q\in P_5 .
\end{equation}
\emph{First-order constancy of the line and of the binary field.}  On a
separable cover of a smooth dense open of $Y$ choose local sections $v$ of
the horizontal line, $L$ of the kernel line, and $E$, $a$ with $Lv=E(f)+af$,
as in~\eqref{eq:Lv2}.  The field $E$ preserves the line $L=0$, by the trace
identity, so it induces a vector field $\bar M$ on the line, and $\bar M$ is
well defined up to the choice of $v$: changing $(E,a)$ by a solution of
$E'(f)+a'f=0$, or $v$ by a constant combination $\sum_in_if_{x_i}$ (which
changes $E$ by $L\sum_in_i\partial_{x_i}$), does not change $\bar M$.  Indeed a
linear field $E'$ with $E'(f)\in k f$ is tangent to the smooth curve $D$ of
genus ten, so it induces the zero field on $D$, and a projective linear
field vanishing on a curve of degree six is zero; so $E'$ is a multiple of the
Euler field, which induces the zero field on $\PP^2$, and $a'=0$ since the
Euler field kills $f$ in characteristic two; and
$L\sum_in_i\partial_{x_i}$ induces zero on $L=0$.  The projective class
$[\bar M]$ is the \emph{projective binary field} of the point.

Let $\delta=LQ\in T_Y$, $Q\in P_5$.  Differentiating~\eqref{eq:Lv2} gives
\[
(\delta L)v+L\,\delta v=(\delta E)(f)+E(LQ)+(\delta a)f+aLQ .
\]
Horizontality and Lemma~\ref{lem:connection}, in which $(r+1)/r=4/3$ is zero
in characteristic two, give $\delta v=\dv(QE)+\lambda v+\sum_in_if_{x_i}$ for a
scalar $\lambda$ and constants $n_i$.  Substituting, using
$\dv(QE)=Q\dv E+E(Q)$, $E(LQ)=E(L)Q+LE(Q)$, the trace identity
$E(L)=(\dv E+a)L$ (here $a/3=a$), and $\lambda Lv=\lambda E(f)+\lambda af$, all
terms in $LQ\dv E$, $LE(Q)$ and $aLQ$ cancel, and
\begin{equation}\label{eq:firstorder}
(\delta L)\,v=E'(f)+a'f,\qquad E'=\delta E-\lambda E-L\textstyle\sum_in_i
\partial_{x_i},\quad a'=\delta a-\lambda a .
\end{equation}
So $(\delta L)v\in(f,P_1\partial f)$, and by uniqueness of the kernel line
$\delta L=\mu L$ for a scalar $\mu$: the line is fixed to first order.  Then
$\mu Lv=\mu E(f)+\mu af$, and~\eqref{eq:firstorder} gives
$(E'-\mu E)(f)=(\mu a-a')f$; by the previous paragraph $E'-\mu E=c\,{\rm Eu}$
for a scalar $c$, that is,
\[
\delta E=(\lambda+\mu)E+c\,{\rm Eu}+L\textstyle\sum_in_i\partial_{x_i} .
\]
Since $L$ is fixed to first order, the induced field on the line changes by
the field induced by $\delta E$, which is $(\lambda+\mu)\bar M$ plus $c$ times
the Euler field of the line, zero as a projective field; so $[\bar M]$
is fixed to first order in every direction $LQ$.  This fixes the projective
field, not a choice of square roots of its coefficients.

\emph{The nilpotent case.}  At a geometric generic point take $L=z$ and
$M=x\partial_y$, so that
\begin{equation}\label{eq:nil}
F=f|_L=A_0^2,\qquad G=f_z|_L=xC_0^2+yD_0^2,\qquad (F,G)=1,
\end{equation}
the last by smoothness; here and below letters restricted to the line denote
binary forms.  Since $F=A_0^2+xyB_0^2$ is a square, $B_0=0$, so $B=zB_1$ with
$B_1$ linear, and~\eqref{eq:partials2} gives the polynomial identities
\begin{equation}\label{eq:nilids}
f_x=z\widetilde C,\quad f_y=z\widetilde D,\quad f_z=x\widetilde C+y\widetilde D,
\quad v=x\widetilde D,
\end{equation}
with $\widetilde C=C^2+yzB_1^2$ and $\widetilde D=D^2+xzB_1^2$, so that
$\widetilde C|_L=C_0^2$ and $\widetilde D|_L=D_0^2$; the last identity holds
because~\eqref{eq:Lv2} now reads $zv=x f_y$ (here $E=M=x\partial_y$ and
$a=\tr M=0$).  We claim that the restrictions
$H=\delta f|_L$ of the tangent directions $\delta\in T_Y$ are exactly
\begin{equation}\label{eq:tangentnil}
\bigl\{H\in k[x,y]_6:\ x^2H\equiv Fq\pmod G\ \text{for some}\ q\in
k[x,y]_2\bigr\}.
\end{equation}
To prove it, let $T$ be the functional~\eqref{eq:Tfunctional} and put
$\mu_C(Q)=T(\widetilde CQ)$ and $\mu_D(Q)=T(\widetilde DQ)$ for $Q\in P_8$.
Since $z\widetilde C=f_x$ and $z\widetilde D=f_y$, both vanish on $zP_7$, so
they factor through restriction to $L$ and define functionals on
$k[x,y]_8$.  Since $T$ vanishes on $fP_6+P_7\partial f$, they vanish on
$F\,k[x,y]_2+G\,k[x,y]_3$ (take $f$ and $f_z$ times binary forms), and the
relation $f_z=x\widetilde C+y\widetilde D$ gives
\begin{equation}\label{eq:muCmuD}
\mu_C(xQ')+\mu_D(yQ')=T(f_zQ')=0\qquad(Q'\in k[x,y]_7).
\end{equation}
Let $\delta\in P_6$ have restriction $H$ to $L$, and write $\delta=H+z\delta_1$
with $H\in k[x,y]_6\subset P_6$ and $\delta_1\in P_5$.  For $u\in P_1$, by
\eqref{eq:nilids},
\[
\theta(v)(\delta)(u)=T(uv\delta)=T(ux\widetilde D H)+T(ux\delta_1f_y)
=\mu_D(uxH),
\]
since $ux\delta_1f_y\in P_7\partial f$.  For $u=z$ this vanishes; for $u=x$
it is $\mu_D(x^2H)$; for $u=y$ it is $\mu_D(xyH)=\mu_C(x^2H)$,
by~\eqref{eq:muCmuD} with $Q'=xH$.  If $x^2H=Fq+GR$ with $q\in k[x,y]_2$ and
$R\in k[x,y]_3$, both values vanish.  So the inverse image
of~\eqref{eq:tangentnil} in $P_6$ lies in $\ker\theta(v)$.
For the dimension put $S=k[x,y]$, $A_j=(S/(G))_j$.  Both $A_6$
and $A_8$ have dimension five.  The map $S_2\to A_8$ sending $q$
to $Fq\bmod G$ is injective, since $(F,G)=1$ and $\deg q<\deg G$
for $q\ne0$.  Its composite with the projection to the cokernel of
$x^2:A_6\to A_8$ is surjective.  Indeed this cokernel is
$(S/(G,x^2))_8$.  Setting $y=1$ identifies it with
$k[x]/(G(x,1),x^2)$, since modulo $x^2$ both $S_8$ and the
multipliers $S_3$ of $G$ give all linear remainders.  Its dimension
is $e_0=\deg\gcd(G,x^2)$.  If $e_0>0$, $F(0,1)\ne0$, so $F(x,1)$
is a unit there and $S_2$ gives all remainders.  The kernel of
$x^2:A_6\to A_8$ also has dimension $e_0$.  Hence the inverse image
of $F S_2\bmod G$ in $A_6$ has dimension $e_0+(3-e_0)=3$.
Lifting back to $S_6$ adds $\dim G S_1=2$, giving dimension five
in~\eqref{eq:tangentnil}.
So~\eqref{eq:tangentnil} has codimension two in $k[x,y]_6$, as does its
inverse image in $P_6$.  By~\eqref{eq:TY2}, $\ker\theta(v)=T_Y$ has
codimension $c=2$ in $P_6$, so the inclusion just proved is an equality, which
is the claim.

On the other hand, staying in the locus of lines on which the restriction is
a square requires
\begin{equation}\label{eq:squarelocus}
H\in k[x^2,y^2]_6+G\,k[x,y]_1 ,
\end{equation}
the second term allowing the line to move.  The binary form $G$ is separable
at the generic point: the directions $zQ$ fix the line to first order and
vary $G$ arbitrarily, so $G$ cannot lie on the proper closed multiple-root
locus of binary quintics (this uses the separable parameter cover).  For
separable $G$ the map from even binary octics to the quotient modulo $G$ is
injective, since a nonzero square of degree eight cannot vanish at the five
distinct roots of $G$.

We next show that the fixed point $P=\{x=0\}$ of the nilpotent field is not a
zero of $G$.  Suppose $G(P)=0$.  Since $G$ is separable, $G=xG_1$ with
$G_1(P)\ne 0$.  For every $k_2\in k[x,y]_2$ the form $H=F+G_1k_2$ satisfies
$x^2H=Fx^2+G\cdot xk_2$, so it lies in~\eqref{eq:tangentnil} with $q=x^2$,
hence in~\eqref{eq:squarelocus}: $F+G_1k_2\in k[x^2,y^2]_6+xG_1\,k[x,y]_1$.
As $F=A_0^2$ is even, $G_1(k_2+x\ell)$ is even for some linear form $\ell$.
Take $k_2=y^2$ and $\ell=\alpha x+\beta y$, and write $G_1=g_e+g_o$ with $g_e$
even and $g_o$ in the span of $x^3y$ and $xy^3$.  The part of
$G_1(y^2+\alpha x^2+\beta xy)$ with odd exponents is $\beta xy\,g_e+(\alpha
x^2+y^2)g_o$, and it must vanish.  If $\beta=0$, then $g_o=0$ and $G_1=g_e$ is
a square.  If $\beta\ne 0$, then $g_o=xyh$ with $h$ an even quadratic, hence
the square of a linear form, $h\ne 0$ (otherwise $G_1=0$), and
$g_e=\beta^{-1}(\alpha x^2+y^2)h$, so that
$G_1=h\bigl(\beta^{-1}(\alpha x^2+y^2)+xy\bigr)$.  In either case $G$ has a
multiple root, contradicting its separability.  Hence $(x,G)=1$, and multiplication by $x^2$
gives an isomorphism $A_6\to A_8$ since $e_0=0$.  Thus for every $q\in k[x,y]_2$ there is an $H$ with $x^2H\equiv
Fq\pmod G$ in~\eqref{eq:tangentnil}.  Comparing~\eqref{eq:tangentnil}
and~\eqref{eq:squarelocus} now gives
\begin{equation}\label{eq:Fcontain}
F\cdot k[x,y]_2\subset x^2k[x^2,y^2]_6+(G).
\end{equation}
For $q=y^2$ both sides before reduction are even forms, and injectivity gives
$x^2\mid F$.  For $q=xy$ write $x^2H_0=xyF+GR_3$ with $H_0\in k[x^2,y^2]_6$;
since $x^2\mid F$ and $(x,G)=1$, we get $x^2\mid R_3$, and writing
$R_3=x^2\ell$ and comparing odd terms gives
\begin{equation}\label{eq:FCD}
F/x^2\in\langle C_0^2,D_0^2\rangle .
\end{equation}
We show that~\eqref{eq:FCD} is impossible on $Y$.  Shrink the
smooth dense open of $Y$ so that the separable cover used
for~\eqref{eq:firstorder} is \'etale, and work locally on that
cover.  In homogeneous coordinates $x,y$ on the line, let $M$ be
a linear representative of the induced field and put
\[
 R=xM(y)-yM(x).
\]
This quadratic cuts out the zero scheme of the field, since on
$x\ne0$ we have $M(y/x)=R/x^2$, and similarly on $y\ne0$.
Adding a multiple of the binary Euler field leaves $R$ unchanged.
A change of binary basis contributes its determinant, and rescaling
the field rescales $R$.  In the adapted coordinates at a geometric
point, $M=x\partial_y$ and $R=x^2$.  Thus we can use the double
zero throughout without choosing a linear form defining its support.

Write $\mathrm{Sq}=\langle x^4,x^2y^2,y^4\rangle$.  The two partials
$G_x,G_y$ belong to $\mathrm{Sq}$ and are independent.  Indeed,
otherwise a nonzero constant field would kill $G$, and in coordinates
where that field is $\partial_y$ we would have $G\in x\mathrm{Sq}$,
contrary to separability.  Their span is intrinsic by the chain rule.
Changing the transverse direction defining $G$ only rescales it,
since both tangential derivatives of $F$ vanish.  Consequently
\eqref{eq:FCD} at the geometric generic point gives, in our local frame,
\[
 F=R F_1,\qquad F_1\in\mathrm{Sq},\qquad
 \det(F_1,G_x,G_y)=0,
\]
where the determinant is taken in $\mathrm{Sq}$.  These are identities
on a dense open.  Indeed multiplication by $R\ne0$ from $\mathrm{Sq}$
to the binary sextics is injective on each fibre.  Inverting a
nonzero $3\times3$ minor recovers $F_1$ regularly from $F$, and the
identities then hold by generic equality on the reduced base.

Fix a general geometric point and adapt coordinates only at that point.
Use fixed ambient forms $x,y$ and normalize the local equation $z=L$
by fixing one nonzero coefficient.  For every $Q\in P_5$ the direction
$\delta f=zQ$ belongs to $T_Y$ by~\eqref{eq:TY2} and lifts to the
cover.  By~\eqref{eq:firstorder} and its consequences, $\delta z=0$
in this normalization, and in the fixed binary frame we have
$\delta M=\rho M+\nu(x\partial_x+y\partial_y)$ for scalars $\rho,\nu$.
Thus $\delta R=\rho R$.  In this frame
\[
 \delta G=\partial_z(zQ)|_L=Q|_L,\qquad
 0=(zQ)|_L=\delta F=R(\delta F_1+\rho F_1).
\]
Cancelling $R$ gives $\delta F_1=-\rho F_1$.

At this point write $F_1=\alpha G_x+\beta G_y$.  Here
$(\alpha,\beta)\ne(0,0)$, since the smooth sextic has no line
component.  Put $w(h)=\det(h,G_x,G_y)$, a nonzero linear form on
$\mathrm{Sq}$.  Differentiating the determinant identity, the
$\delta F_1$ term vanishes, and with $q=Q|_L$ we obtain
\[
 0=\det(F_1,q_x,G_y)+\det(F_1,G_x,q_y)
   =w(\alpha q_x+\beta q_y)
\]
in characteristic two.  But $q$ ranges over all binary quintics.
Choose linear coordinates $s,t$ in which the nonzero constant field
$\alpha\partial_x+\beta\partial_y$ becomes $\partial_s$.
The images of $st^4,s^3t^2,s^5$ are $t^4,s^2t^2,s^4$,
which span $\mathrm{Sq}$.
Thus $w=0$, a contradiction.  This excludes the nilpotent case.

\emph{An arithmetic condition from the elliptic quotient.}  In the semisimple
case the trace identity allows $F=xyB_0^2$ for every binary quadratic $B_0$;
the reduction prime itself now gives more.  Let $y$ be a general
$\kbar$-point of $Y$, over which the elliptic quotient $C$ of
Lemma~\ref{lem:saturate} (with $t=1$) is defined, lifted to $W=W(\kbar)$ as in
Lemma~\ref{lem:fixedprime}, and write $X=\cX_y$.

\emph{The surface side.}  Let $H=eH^2_\crys(X/W)$ be the primitive
order-three summand, \emph{without} Tate twist, with its $\sigma$-semilinear
Frobenius $\varphi$, and let $H=H_+\oplus H_-$ be its decomposition by the two
characters of $\mu_3$, so that $H_+$ and $H_-$ have Hodge numbers
$(h^{2,0},h^{1,1},h^{0,2})=(3,18,0)$ and $(0,18,3)$.  The element
$\zeta_3\in W$ acts on $H_+$ by $\zeta_3$ and on $H_-$ by
$\zeta_3^2=\sigma(\zeta_3)$, since $2$ is inert in $E$; as $\varphi$ commutes
with the $\mu_3$-action and is $\sigma$-semilinear, $\varphi(H_\pm)\subset
H_\mp$.  The family is torsion free at $2$ (see the beginning of this
section), so Mazur's theorem~\ref{S:cartier} applies (it applies to the
summand $eH^2$, as $e$ has coefficients in $\Z[1/3]$ and commutes with
$\varphi$ and the filtrations).
Since $h^{0,2}(H_+)=0$, $\Fil^1\bar H_+=\bar H_+$.
The condition $\varphi x\in2H$ separates by characters because
Frobenius interchanges them.  Thus $M^1\cap H_+$ surjects onto
$\bar H_+$ and contains $2H_+$, so equals $H_+$.
In particular $\varphi(H_+)\subset2H_-$.  On $\bar H_-$
the bottom conjugate step is $\varphi(H_+)\bmod 2=0$ and
the middle one is
\[
 K_{\rm con}=(\varphi/2)(H_+)\bmod 2 .
\]
The map induced by $\varphi/2$ on $\bar H_+$ is well defined
since $\varphi(H_+)\subset2H_-$.  By~\ref{S:cartier} its kernel
is precisely $\Fil^2\bar H_+$ and its image has dimension $18$.
The inverse of the induced graded isomorphism is the
$\sigma^{-1}$-semilinear Cartier map
\begin{equation}\label{eq:cartiermap}
 \mathcal C:K_{\rm con}\longrightarrow
 \gr^1_F\bar H_+\simeq H^1(\cT(1)).
\end{equation}
The big Hodge space is
$\Fil^1\bar H_-\simeq H^1(\cT(-1))$, through the map $s$ of
Section~\ref{subsec:connection}.

The cup product $\langle\ ,\ \rangle:H\times H\to H^4_\crys(X/W)=W$ is
perfect (the idempotent $e$ is self-adjoint with coefficients in $\Z[1/3]$),
it is $\mu_3$-invariant, so $H_+$ and $H_-$ are isotropic and paired
perfectly with each other, and $\langle\varphi x,\varphi y\rangle=
4\,\sigma\langle x,y\rangle$, since Frobenius acts on $H^4_\crys$ by $4$.
Modulo $2$ it is the cup product on $H^2_\dR(X/\kbar)$; there
$\Fil^1\bar H_-$ is orthogonal to $\Fil^2\bar H_+$, since $\Fil^1\cup\Fil^2
\subset\Fil^3H^4_\dR=0$, and on $\Fil^1\bar H_-\times\Fil^1\bar H_+$ the cup
product factors through $\gr^1_F\times\gr^1_F\to H^2(X,\Omega^2_X)=\kbar$,
which is Serre duality between the two eigenspaces of $H^1(X,\Omega^1_X)$.
Under the identification of the eigensheaves of $\Omega^1_X$ with $\cT(\mp1)$
of Section~\ref{sec:infinitesimal}, the wedge product of a $\chi$-form and a
$\bar\chi$-form corresponds to $\cT(-1)\otimes\cT(1)\to\wedge^2\cT\simeq
K_{\PP^2}$, and $H^2(X,\Omega^2_X)\simeq H^2(\PP^2,K_{\PP^2})$; so this pairing
is $c_0$ times the pairing $\langle\ ,\ \rangle$ of
Section~\ref{sec:infinitesimal} between $H^1(\cT(-1))$ and $H^1(\cT(1))$, for
a nonzero constant $c_0$.  Indeed, for homogeneous vector fields $U,U'$ as in
Section~\ref{subsec:connection},
$\iota_U\Omega\wedge\iota_{U'}\Omega=\pm\det({\rm Eu},U,U')\,\Omega$, so the
wedge of the eigenforms $\iota_U\Omega/w^2$ and $\iota_{U'}\Omega/w$ is
$\pm(\det({\rm Eu},U,U')/f)\,\Omega$, the contraction
$\cT(1)\otimes\cT(-1)\to\wedge^2\cT\simeq\cO(-3)$ followed by $\Omega$; and
$c_0\ne 0$ because both pairings are perfect.

\emph{The half-twist side.}  Let $M=H^1_\crys(B/W)=M_+\oplus M_-$, with
Frobenius $\varphi_B$.
The Hodge line modulo $2$ is $M_-/2M_-$.  The same
inverse-image argument, now in degree one, gives
$\varphi_B(M_-)\subset2M_+$.  Frobenius exchanges the two
rank-one factors and the determinant of its linearization has
valuation one, since on the top exterior power it is Frobenius
on $H^2_\crys(B/W)$, namely $2\sigma$.  The two nonnegative
valuations therefore sum to one, with the minus-source valuation
at least one.  Thus $\varphi_B(M_+)=M_-$ and
$\varphi_B(M_-)=2M_+$.
Choose a generator $m_+$ of
$M_+$ and put $m_-=\varphi_B(m_+)$, so that $\varphi_B(m_-)=2u_Bm_+$ with
$u_B\in W^\times$.  By Lemma~\ref{lem:fixedprime}, applied in degree three
as in~\eqref{eq:deg3}, $H^1_\crys(\cA_y/W)$ with its Frobenius $F_W$ is
$P(H\otimes M)=H_+\otimes M_+\oplus H_-\otimes M_-$ with the Frobenius
$(\varphi\otimes\varphi_B)/2$; this is the crystalline form of
$\bW=\bV\otimes_EH^1(B)$, where $\bV$ is the twisted summand
of~\eqref{eq:halftwist}.  Identifying $H_\pm$ with $H_\pm\otimes m_\pm$,
\begin{equation}\label{eq:FW}
F_W=\varphi/2:\ H_+\to H_-,\qquad F_W=u_B\,\varphi:\ H_-\to H_+ .
\end{equation}

\emph{The elliptic quotient.}  The image of $H^1_\crys(C_y/W)$ in
$H^1_\crys(\cA_y/W)$ under pullback is a saturated $F_W$-stable
submodule $N=N_+\oplus N_-$.
Indeed reduction of the pullback is injective by the smooth
connected kernel in Lemma~\ref{lem:saturate}, which implies
saturation over $W$.  The two summands have rank one and the
Hodge line modulo $2$ is $N_-/2N_-$ by strictness and
Lemma~\ref{lem:horizontal}.  Apply the degree-one argument
to $C_y$ itself, which admits a smooth elliptic lift to $W$
by lifting a Weierstrass equation of unit discriminant.
Its Hodge groups are free, as are its crystalline groups,
and Frobenius exchanges the characters on the special-fibre
crystal.  Hence $F_W(N_+)=N_-$ and $F_W(N_-)=2N_+$.
Choose a
generator $e_+$ of $N_+$ and put $v=(\varphi/2)(e_+)$, a generator of $N_-$;
then $\varphi(v)=2u\,e_+$ with $u\in W^\times$, by~\eqref{eq:FW}.  The class
$\bar v$ spans the big Hodge line of $C$, that is, the horizontal line used in
the trace identity, and $\bar v\in K_{\rm con}$ with $\mathcal C(\bar v)$ the
class of $\bar e_+$ in $\gr^1_F\bar H_+$.

\emph{The reciprocity law.}  Let $t\in K_{\rm con}\cap\Fil^1\bar H_-$.  Choose
$\tilde t\in H_+$ with $(\varphi/2)(\tilde t)\equiv t\pmod 2$, and put
$t'=(\varphi/2)(\tilde t)$, a lift of $t$; then $\mathcal C(t)$ is the class
of $\bar{\tilde t}$.  Applying the Frobenius identity of the pairing to
$\tilde t$ and $v$,
\[
4u\,\langle t',e_+\rangle=\langle 2t',2u\,e_+\rangle
=\langle\varphi\tilde t,\varphi v\rangle=4\,\sigma\langle\tilde t,v\rangle .
\]
Dividing by $4$ and reducing modulo $2$, where $\sigma$ is squaring,
$\bar u\,\langle t,\bar e_+\rangle=\langle\bar{\tilde t},\bar v\rangle^2$.
Since $t$ and $\bar v$ lie in $\Fil^1\bar H_-$, which is orthogonal to
$\Fil^2\bar H_+$, both pairings depend only on the classes of $\bar e_+$
and $\bar{\tilde t}$ in $\gr^1_F\bar H_+$, that is, on
$\mathcal C(\bar v)$ and $\mathcal C(t)$.  They are $c_0$ times the
pairings of Section~\ref{sec:infinitesimal}.  Hence
\begin{equation}\label{eq:reciprocity}
\langle t,\mathcal C(\bar v)\rangle
 =\gamma\,\langle\bar v,\mathcal C(t)\rangle^2,
 \qquad \gamma=c_0\,\bar u^{-1}\ne 0,
\end{equation}
for every $t\in K_{\rm con}\cap\Fil^1\bar H_-$, with $\gamma$ independent of
$t$ (it depends only on the choices of $e_+$, $m_+$ and of the
identifications).  This relation comes from the two directions of the
integral Frobenius on the quotient.

In the rest of this section $v$ denotes the quintic representative
in~\eqref{eq:v2} below.  We choose $e_+$ so that the reduction
$\bar v$ of the crystalline generator above equals $s(v)$.
Indeed these classes span the same line, and multiplying $e_+$ by
$a\in W^\times$ multiplies the reduction by $\bar a^2$, which can
be any nonzero scalar over $\kbar$.  We use~\eqref{eq:reciprocity}
with the constant for this choice and identify a numerator with its
class under $s$ when applying $\mathcal C$ or a pairing.

\emph{The middle Cartier map.}  In the coordinates of the semisimple case
write the sextic as
\begin{equation}\label{eq:f2ss}
f=z^2E_0^2+xyB^2+xzC^2+yzD^2
\end{equation}
with $E_0,B,C,D$ quadratic, so that $B|_{z=0}=B_0$.  The normalized field
$y\partial_y$ has trace one, and~\eqref{eq:Lv2} gives
\begin{equation}\label{eq:v2}
v=\frac{yf_y+f}{z}=xC^2+zE_0^2 .
\end{equation}
For every
\begin{equation}\label{eq:t2}
t=xU^2+yV^2+zW^2,\qquad U,V,W\in P_2,
\end{equation}
the class $s(t)$ lies in $K_{\rm con}\cap\Fil^1\bar H_-$, as we now show, and
we compute its middle Cartier image.

\emph{A rational primitive.}  In characteristic two put
\[
\psi=\frac{xyU^2(x\,dz+z\,dx)+xyV^2(y\,dz+z\,dy)+zyW^2(x\,dz+z\,dx)}{w^4}
\]
(for the middle term the variables $x,y$ are exchanged in the first).  The
numerator has degree eight and is basic, since $\iota_{\rm Eu}(x\,dz+z\,dx)=2xz=0$,
so $\psi$ is a rational $1$-form on $X$.  Since $U^2$ and $w^4$ are squares,
$d(xyU^2(x\,dz+z\,dx))=xU^2\Omega$, and similarly for the other terms, so
\begin{equation}\label{eq:primitive}
\frac{t\,\Omega}{w^4}=d\psi .
\end{equation}

\emph{The conjugate filtration.}  By the Cartier isomorphism~\ref{S:cartier},
the conjugate filtration of $H^2_\dR(X/\kbar)$ has top quotient
$H^0(X',\Omega^2_{X'})$, given by applying the Cartier operator $\mathcal C$ to
the $2$-form components of a \v{C}ech--de Rham representative, and middle
quotient $H^1(X',\Omega^1_{X'})$, given, for a representative whose $2$-form
components vanish, by applying $\mathcal C$ to its closed $1$-form components;
here $X'$ is the Frobenius twist.  Let $(\omega_i,\theta_{ij},0)$ be the cocycle
of Step 1 of Section~\ref{subsec:connection} for $s(t)$, so that
$\omega_i=t\Omega/w^4-d\eta_i=d(\psi-\eta_i)$ on $V_i\setminus\mathsf R$
and $\theta_{ij}=\eta_j-\eta_i$.  Since $\mathcal C$ kills exact forms, also
meromorphic ones, $\mathcal C(\omega_i)=0$: the top Cartier image vanishes.
Hence $s(t)$ lies in the middle step of the conjugate filtration, which on the
minus character is $K_{\rm con}$ (the bottom piece being zero), and it lies in
$\Fil^1$ by Step~1 of Section~\ref{subsec:connection}.
So each regular closed form $\omega_i$ is locally exact, $\omega_i=d\lambda_i$
with $\lambda_i$ regular (after refining the cover), and
$\kappa_i=\psi-\eta_i-\lambda_i$ is a closed meromorphic $1$-form on
$V_i\setminus\mathsf R$ with the same polar part as $\psi-\eta_i$.  Subtracting
the coboundary of $(\lambda_i)$ gives the representative $(0,\ \theta'_{ij},\
0)$ with
\[
\theta'_{ij}=\theta_{ij}-\lambda_i+\lambda_j=\kappa_i-\kappa_j ,
\]
in which $\eta$ and $\psi$ cancel.  So the middle Cartier image of $s(t)$ is the
class of the \v{C}ech cocycle $\mathcal C(\kappa_i)-\mathcal C(\kappa_j)$ of
regular forms, that is, the image of the global section of
$\Omega^1_{X'}(*\mathsf R')/\Omega^1_{X'}$ given by the polar parts of the
$\mathcal C(\kappa_i)$ under the connecting map to $H^1(X',\Omega^1_{X'})$.

\emph{The polar part.}  Near $\mathsf R$, in the coordinates $(w,\tau)$, write
the plane numerator $\tilde\eta$ of $\psi$ as $A\,d\tau+B\,df$, with $A,B$
functions of $(\tau,f)=(\tau,w^3)$, and use $df=3w^2dw=w^2dw$.  Expanding
$A=A_0(\tau)+w^3A_1+\cdots$ and $B=B_0(\tau)+w^3B_1+\cdots$,
\[
\psi=A_0w^{-4}d\tau+A_1w^{-1}d\tau+B_0w^{-2}dw+\text{regular},\qquad
B_0w^{-2}dw=d(B_0w^{-1})+B_0'w^{-1}d\tau
\]
(signs are immaterial in characteristic two).  By Step 1, $\eta_i$ has at most
a simple pole, of the form $\beta w^{-1}d\tau$.  So
\[
\psi-\eta_i=A_0w^{-4}d\tau+d(B_0w^{-1})+c\,w^{-1}d\tau+\text{regular}
\]
with $c=c(\tau)$.  The form $A_0w^{-4}d\tau$ is closed ($w^{-4}$ is a square
and $A_0$ depends on $\tau$ only), and $d(\psi-\eta_i)=\omega_i$ is regular,
so $d(c\,w^{-1}d\tau)=c\,w^{-2}dw\wedge d\tau$ is regular, and $c=0$.  Hence the
closed form $\kappa_i$ has polar part $A_0w^{-4}d\tau+d(B_0w^{-1})$, and by
semilinearity, $\mathcal C(g^2\omega)=g\,\mathcal C(\omega)$, and
$\mathcal C(d(\cdot))=0$, the polar part of $\mathcal C(\kappa_i)$ is
\begin{equation}\label{eq:polarC}
w^{-2}\,\mathcal C_D\bigl(\tilde\eta|_D\bigr),
\end{equation}
where $\tilde\eta|_D=A_0\,d\tau$ is the restriction of the plane numerator to
$D$ (on which $df=0$) and $\mathcal C_D$ is the Cartier operator of the
curve.  On the plane, the bundle allowing this polar part on the relevant
character is $\Omega^1(4)\simeq T_{\PP^2}(1)$, and its quotient by the regular
eigensheaf is $\Omega^1_D(4)=\cO_D(7)$, since $K_D=\cO_D(3)$; under the same
identification of eigensheaves as in Step 1, the connecting map becomes the
boundary $H^0(\cO_D(7))\to H^1(\cT(1))$ of~\eqref{eq:normal} with $e=1$, which
on polynomials is the quotient map onto the last space of~\eqref{eq:T2}.

\emph{The curve Cartier operator.}  In the chart $z=1$ on the
smooth plane sextic $D$, $f_y$ is nonzero in the function field
by~\eqref{eq:partials2}, since it is a nonzero form of degree five.
With the adjunction differential $dx/f_y$, the St\"ohr--Voloch
formula \cite{SV87} for rational differentials, as stated in
\cite[arXiv:1603.03604v1, Theorem~2.3, (1), and Remark~2.4]{MS16},
gives in characteristic two
\begin{equation}\label{eq:SV}
\mathcal C_D\Bigl(h\,\frac{dx}{f_y}\Bigr)=\bigl(\partial_x\partial_y(hf)\bigr)^{1/2}
\frac{dx}{f_y},
\end{equation}
that is, the square root of the part of $hf$ with both exponents odd, after
dividing by $xy$.  For the term $xU^2$ of $t$ the restriction of the numerator
is $xyU^2\,dx=xyU^2f_y\,(dx/f_y)$, and for $zW^2$ it is $yW^2f_y\,(dx/f_y)$.
In the affine chart
\begin{equation}\label{eq:yfyf}
yf_yf=xyB^2E_0^2+x^2y^2B^4+x^2yB^2C^2+yD^2E_0^2+xyC^2D^2+y^2D^4,
\end{equation}
by expansion (two terms $xy^2B^2D^2$ cancel).  The odd--odd part of
$x\cdot yf_yf$ is $xy(x^2B^2C^2+D^2E_0^2)$, and that of $yf_yf$ is
$xy(B^2E_0^2+C^2D^2)$; with the factors $U^2$ and $W^2$ and after
homogenizing, the square roots give the first and third terms of
\begin{equation}\label{eq:cartierformula}
\mathcal C(t)=\kappa\bigl(U(xBC+zDE_0)+V(yBD+zCE_0)+Wz(BE_0+CD)\bigr),
\end{equation}
where $\kappa\ne0$ is the common normalization scalar and the
second term follows by exchanging $x$ and $y$.
Taking $U=C$, $V=0$, $W=E_0$ as in~\eqref{eq:v2} gives
\begin{equation}\label{eq:CvBv}
\mathcal C(\bar v)=\kappa(xBC^2+zCDE_0+zBE_0^2+zCDE_0)
 =\kappa Bv\quad\text{in}\ H^1(\cT(1)).
\end{equation}

\emph{A binary residue test.}  Put $G=f_z|_{z=0}=xC_0^2+yD_0^2$, with
$C_0,D_0$ the restrictions; then $(B_0,G)=1$, since every root of $B_0$ is a
zero of $F=xyB_0^2$ at which both tangential partials vanish, and smoothness
requires $G\ne 0$ there.  The functional $Q\mapsto\langle v,Q\rangle$ on
$P_7$ factors through restriction to $L$, since $zv=0$ in the tangent
quotient, and on the line it kills $(B_0^2,G)$; the binary complete
intersection of degrees $4$ and $5$ has socle degree seven, and by
nondegeneracy and $v\ne 0$ the functional is nonzero on its one-dimensional
degree-seven part.  Multiplying its argument by $B_0$ gives, up to a scalar,
the socle functional
\begin{equation}\label{eq:socle5}
\lambda:\bigl(k[x,y]/(B_0,G)\bigr)_5\to k,\qquad
\lambda(H)=c\sum_{B_0(\tau)=0}\operatorname{res}_\tau\frac{H(\tau)}
{B_0(\tau)G(\tau)}\,d\tau ,
\end{equation}
where the residue formula, in an affine chart containing the roots of $B_0$,
holds because it vanishes on the multiples of $B_0$ and $G$ of the right
degrees (sum of residues on the line) and is nonzero; it includes multiple
roots.  Applying~\eqref{eq:reciprocity} to~\eqref{eq:t2} with $W=0$,
using~\eqref{eq:cartierformula} and~\eqref{eq:CvBv} and restricting to the
line, gives
\begin{equation}\label{eq:residuetest}
\lambda(xU^2+yV^2)=\gamma'\,\lambda(xC_0U+yD_0V)^2\qquad
(U,V\in k[x,y]_2),\qquad\gamma'\ne 0 .
\end{equation}
In detail, write $\lambda(H)=c_1\langle\bar v,B_0H\rangle$ with
$c_1\ne0$.  For $t=xU^2+yV^2$, equations~\eqref{eq:cartierformula}
and~\eqref{eq:CvBv} give the pairings
$\langle t,\mathcal C(\bar v)\rangle=\kappa\,T(vBt)$ and
$\langle\bar v,\mathcal C(t)\rangle
 =\kappa\,T\bigl(v\,(U(xBC+zDE_0)+V(yBD+zCE_0))\bigr)$
in the notation of~\eqref{eq:Tfunctional}.  Restricted to the line,
$Bt$ becomes $B_0(xU^2+yV^2)$ and the second polynomial becomes
$B_0(xC_0U+yD_0V)$, so~\eqref{eq:reciprocity} reads
$\kappa c_1^{-1}\lambda(xU^2+yV^2)=\gamma\kappa^2c_1^{-2}\lambda(xC_0U+yD_0V)^2$,
which is~\eqref{eq:residuetest} with $\gamma'=\gamma\kappa c_1^{-1}\ne 0$.
Suppose $B_0$ has two distinct roots, and let $P$ be one of them with
$x(P)y(P)\ne 0$.  Choosing $U$ with prescribed value at $P$ and zero at the
other root, and $V=0$, and then $U=0$ and $V$ likewise,
\eqref{eq:residuetest} gives $1=\gamma'c\,x(P)C_0(P)^2/(B_0'G)(P)$ and
$1=\gamma'c\,y(P)D_0(P)^2/(B_0'G)(P)$, the residue weight at $P$ being the
same in both tests.  Hence $x(P)C_0(P)^2=y(P)D_0(P)^2$, that is, $G(P)=0$ in
characteristic two, contradicting $(B_0,G)=1$.  So every simple root of $B_0$
is a coordinate point.  If $B_0$ has a repeated root $P$, work in a local
coordinate $\tau$ at $P$: the residue in~\eqref{eq:socle5} of a numerator
divisible by $(\tau-\tau(P))^2$ is zero; choosing $U,V$ vanishing at $P$ with
free first derivatives, the left side of~\eqref{eq:residuetest} vanishes
while the residue before squaring on the right detects
$x(P)C_0(P)U'(P)+y(P)D_0(P)V'(P)$, which can be made nonzero because $G(P)\ne
0$; this applies also at a coordinate point, in the other chart.  Therefore
$B_0$ is a constant multiple of $xy$, and
\begin{equation}\label{eq:cube2}
f|_L=\text{const}\cdot x^3y^3 .
\end{equation}
For example $xy(x^2+xy+y^2)^2$ satisfies the trace identity but
fails~\eqref{eq:residuetest}.

\emph{Completion.}  The line $L$ in~\eqref{eq:cube2} is a splitting line: its
inverse image is three rational curves, given after extending constants by
the cube roots of the restriction.  The pairs $(f,L)$ of this kind form a
locus of codimension two (for fixed $L$, binary sextics that are cubes of
quadratics form a three-dimensional cone in a seven-dimensional space, and
$L$ adds two parameters).  Each component $\Gamma$ of the inverse image is a
rational curve with $h\cdot\Gamma=1$, and $K_X=h$, so $\Gamma^2=-3$; the curves
of this numerical type on a fixed surface do not move, so a fixed member has
finitely many splitting lines.  The splitting-line locus is irreducible of
codimension two, and by~\eqref{eq:TY2} and~\eqref{eq:cube2} it contains $Y$,
which has codimension at most two; so $Y$ is generically the splitting-line
locus, and the splitting components give a nonzero order-three divisor
submodule of rank one over $E$, with an algebraic homomorphism, as
in Section~\ref{subsec:triple5}.  If there were a second $E$-independent
homomorphism at the generic point, Lemma~\ref{lem:saturate} with $t=2$ and
the small-side bound would give a two-dimensional horizontal big subbundle,
each of whose vectors $v'$ annihilates $T_Y\supset zP_5$; as the products of
the linear small numerators with $P_5$ span $P_6$, the perfect pairing
of~\eqref{eq:T2} gives
\begin{equation}\label{eq:zv2}
zv'=0\quad\text{in}\ H^1(\cT).
\end{equation}
At the generic splitting line the solutions form a line: writing
$zv'=D'(f)+a'f$ and restricting to $z=0$ with $F=x^3y^3$ gives
$B_0^2Q_2+\ell G=0$ for a binary quadratic $Q_2$ and a linear form $\ell$
(the tangential derivatives of $F$ are divisible by $B_0^2=x^2y^2$), so
coprimality with $G$ forces $\ell=0$, and the remaining binary relation is the
diagonal relative invariance, one-dimensional modulo the scalar; terms of the
field divisible by $z$ change $v'$ only by gradients, and the Euler ambiguity
changes nothing.  So a horizontal subbundle of rank two is impossible, the
homomorphism space at the generic point has rank one over $E$, and it is
spanned by the algebraic homomorphism.  This proves
Theorem~\ref{thm:triple2}, and with it Theorem~\ref{thm:A}.

\section{Cyclic sextic surfaces}
\label{sec:sextic}

Van Geemen and Izadi \cite[arXiv:math/0008170v1, \S 4.4, pp.~11--12]{vGI02} describe the complex eigenspaces
with exponents $1,5$, and Moonen \cite[\S 4.5, case $d=6$]{MooFam17} uses their half-twist
in the decomposition by character order.  The calculation below bounds
the excessive homomorphism loci at a fixed prime and describes the closed
set excluded by the argument at $29$.

Let $S$ be the smooth-curve locus in the affine space of sextic forms over
$\Z_{(p)}$, $p\ge 7$, and $\cX\to S$ the family $w^6=f$, which is the sextic
surface in $\PP^3$.  The summand $\bV$ is the primitive order-six part, with
$E=\Q(\zeta_6)=\Q(\zeta_3)$.  With $R=P/(f_x,f_y,f_z)$, a complete
intersection of three quintics with socle in degree $12$ since $6$ is
invertible, steps (i)--(v) of Section~\ref{subsec:triple5}, applied to the
sextic surface $X\subset\PP^3$ itself, give a free Jacobian-ring description
of its primitive cohomology, in which a class $A\Omega_3/F^j$ with $A\in w^iP$
has $\mu_6$-character $\zeta^{i+1}$; the characters of exact order six are
those with $i=0$ and $i=4$, with Hodge pieces $R_2,R_8,0$ and
$0,w^4R_4,w^4R_{10}$, so that
\[
\text{small Hodge space}=R_2=P_2,\qquad \text{big Hodge space}=R_4=P_4,
\qquad \text{tangent space}=R_6,
\]
of dimensions $6,15,19$, and $m=6$, $n=15$, $d=28$; so an excessive locus has
codimension $c\le 5$.  The family is torsion free at $p$, as in
Section~\ref{subsec:triple5}, and the Fermat member gives
Lemma~\ref{lem:calib}.  The invariant, order-two and order-three summands of
$H^2(X)$ are the pullbacks of $H^2(\PP^2)$, of the primitive cohomology of the
K3 double sextic $w'^2=f$, and of the primitive cohomology of the triple plane
$w''^3=f$.  Indeed, the maps $(x,y,z,w)\mapsto(x,y,z)$, $(x,y,z,w^3)$ and
$(x,y,z,w^2)$ to $\PP^2$, to the double sextic in $\PP(1,1,1,3)$ and to the
triple plane in $\PP(1,1,1,2)$ are finite and surjective, and their fibres
are the orbits of $\mu_6$, $\mu_3$ and $\mu_2$; the characters of $\mu_6$
trivial on $\mu_3$ are those of order dividing two, and those trivial on
$\mu_2$ have order dividing three; so~\eqref{eq:transfer} gives the three
identifications.  Since the pullbacks are injective, commute with Frobenius
and carry divisor classes to divisor classes, these summands satisfy the
Tate conjecture when the K3 double sextic and the triple plane do, which
holds by~\ref{S:K3} and Proposition~\ref{thm:triple5}.  They are not needed
for Theorem~\ref{thm:B}, which follows from Proposition~\ref{prop:reduction}
and the following theorem.

\begin{theorem}\label{thm:sextic}
Let $p\ge 7$.
If $p\ne 29$, the hypothesis of Proposition~\ref{prop:reduction} holds at
every point of the family.  If $p=29$, it holds at every point outside the
closed set $\Sigma_{29}$ of Theorem~\ref{thm:B}, and $\Sigma_{29}$ has
codimension at least five.
\end{theorem}

\subsection{The kernel of an excessive class}

For every nonzero quadratic $u$, the map $\theta(u):R_6\to R_8$ has rank at
least $15-3=12$: choose two general linear combinations $g_1,g_2$ of the
partials making $u,g_1,g_2$ a regular sequence; the complete intersection
of degrees $2,5,5$ has $\dim(P/(u,g_1,g_2))_8=3$.  Since $12\ge c+t$ for
$t\le 7$, Lemma~\ref{lem:horizontal} excludes small Hodge vectors in
saturated quotients of rank one and two on every excessive locus.  So an
excessive $Y$ carries a nonzero horizontal big vector $v\in P_4$, on a
separable cover of a smooth dense open of $Y$, with $c\le 5$.  Since
$\theta(v):R_6\to R_{10}=R_2^\vee$ has rank at most $c<6$,
\begin{equation}\label{eq:Kv}
K(v)=\{u\in P_2:\ uv=0\ \text{in}\ R_6\}\ne 0 .
\end{equation}
For $0\ne u\in K(v)$, Proposition~\ref{prop:trace} and
Remark~\ref{rem:ranks} give
\begin{equation}\label{eq:uvE6}
uv=E(f),\qquad E(u)=\tr(E)\,u
\end{equation}
for a linear vector field $E$.  There is no $f$-term: if it is absorbed by
adding $(a/6)$ times the Euler field, the change on a quadratic is $a/3$ and
the change of divergence is $a/2$, whose difference is exactly the
correction $a/6$ in~\eqref{eq:traceid}.  The field $E$ is unique, since the
three partials, a regular sequence of quintics, have no syzygy with linear
coefficients.  The same holds for every vector of a horizontal big subbundle
of rank two, by Proposition~\ref{prop:trace}.

\begin{lemma}\label{lem:multkernel}
Either $K(v)$ is a line, or there are a linear form $L$ and a nonzero
constant vector field $D$ with
\begin{equation}\label{eq:LvDf}
K(v)=LP_1,\qquad Lv=D(f),\qquad D(L)=0 .
\end{equation}
\end{lemma}

\begin{proof}
Let $u_1,u_2\in K(v)$ be independent, with fields $E_1,E_2$.  Then
$(u_1E_2-u_2E_1)(f)=u_1u_2v-u_2u_1v=0$, and the field $u_1E_2-u_2E_1$ has
coefficients of degree three, so it is zero, the gradient ideal having no
nonzero syzygies of that coefficient degree:
\begin{equation}\label{eq:u1E2}
u_1E_2=u_2E_1 .
\end{equation}
If $u_1,u_2$ are coprime, then $u_1$ divides the linear coefficients of
$E_1$, so $E_1=0$ and $u_1v=0$ as a polynomial, which is impossible.  So
$u_i=Ll_i$ with a common linear factor, and~\eqref{eq:u1E2} gives
$l_1E_2=l_2E_1$, whence $E_i=l_iD$ for a common constant field $D$.
Cancelling $l_i$ gives $Lv=D(f)$, hence $LP_1\subset K(v)$.  A further
quadratic not divisible by $L$ would be coprime to a suitable member of
$LP_1$, which is excluded by the coprime case.  Finally the trace identity for
$u=Ll$, $E=lD$, with $\tr(lD)=D(l)$, reads $l^2D(L)+lLD(l)=D(l)Ll$, so
$D(L)=0$.
\end{proof}

In characteristic $p\ge 7$, the binary sextics killed by a nonzero constant
field are the pure sixth powers.  Since $D(f)=Lv$ vanishes on $L$ and $D$ is
tangent to $L$, the second alternative of Lemma~\ref{lem:multkernel} makes
$L$ a \emph{splitting line}: $f|_L=\ell^6$, and the cover splits into six
components over $L$.

In the remaining case $\dim K(v)=1$, the obstruction has rank exactly five,
so
\begin{equation}\label{eq:c5}
c=5,\qquad T_Y=\ker\theta(v),\qquad uP_4\subset T_Y .
\end{equation}
The kernel vector $u$ lies in the projective space of conics, and a
geometric conic is smooth, a pair of distinct lines, or a double line.

\subsection{Smooth conics}

Choose coordinates with $u=xz-y^2$, parametrized by $(x,y,z)=(s^2,st,t^2)$.
A linear field $E$ with $E(u)=\tr(E)u$ is an infinitesimal similitude of a
nondegenerate quadratic form with multiplier $\tr E$; taking the trace of
the matrix identity gives $2\tr E=3\tr E$, so $\tr E=0$, and $E$ restricts
to an element of the $\mathfrak{sl}_2$ acting on the parametrizing line.
Since $E(f)=uv$ vanishes on the conic, the binary form
$F(s,t)=f(s^2,st,t^2)$ of degree twelve is killed by a nonzero element of
$\mathfrak{sl}_2$.  For a semisimple element the monomial weights are, up to
a common factor, $12-2j$, $0\le j\le 12$, and for $p\ge 7$ the only zero is
$j=6$, since $2$ is invertible and $|6-j|\le 6$; so
\begin{equation}\label{eq:st6}
F=\text{const}\cdot(st)^6 .
\end{equation}
For a nilpotent element, normalized to $s\partial_t$, the allowed exponents
of $t$ are the multiples of $p$; for $p\ge 13$ this gives a pure twelfth power,
and for $p=7,11$ it allows
\begin{equation}\label{eq:nil711}
F=s^{12-p}(\alpha s^p+\beta t^p).
\end{equation}
A sixth power on the conic, as in~\eqref{eq:st6} or $F=s^{12}$, is exactly a
\emph{splitting conic}.  It remains to exclude~\eqref{eq:nil711} with
$\beta\ne 0$.

\emph{The case~\eqref{eq:nil711}, $\beta\ne 0$, at $p=7,11$.}  After a change
of the coordinate $t$ and rescaling, $F=s^{12-p}t^p$.  The locus of smooth
conics with a nilpotent projective field and such an invariant restriction
has dimension at most $5+1+2+15=23$ (the conic, the field, the
two-dimensional space of restrictions, and the extensions by $uP_4$), which
is $28-c$; so $Y$ is generically the image of the whole incidence, and its
tangent space contains the direction whose restriction to the conic is
$s^{12}$ (differentiating a family in the incidence at a general smooth
point of the image gives tangent directions of the image; no \'etaleness is
needed).  Put
\begin{equation}\label{eq:gH}
g=f_x|_u,\qquad f_y|_u=-2tH,\qquad f_z|_u=sH ;
\end{equation}
the last two follow from $xf_y+2yf_z=E(f)=0$ on the conic, $E=x\partial_y+2y\partial_z$
being the nilpotent field.  Here $\deg g=10$, $\deg H=9$, they have no common
zero by smoothness, and Euler's relation on the conic gives
\begin{equation}\label{eq:sg}
sg=t^2H+6s^{11-p}t^p .
\end{equation}
The fields $(0,x,2y)$ and $(0,y,2z)$ both preserve $u$ up to a scalar and
kill $f$ on the conic, so they give polynomial classes
\begin{equation}\label{eq:vvprime}
v=\frac{xf_y+2yf_z}{u},\qquad v'=\frac{yf_y+2zf_z}{u}\quad\text{in}\ P_4,
\end{equation}
the first being our big vector, and, since
$u(yv-xv')=y(xf_y+2yf_z)-x(yf_y+2zf_z)=-2uf_z$ and
$u(zv-yv')=(xz-y^2)f_y=uf_y$,
\begin{equation}\label{eq:vvrel}
yv-xv'=-2f_z,\qquad zv-yv'=f_y .
\end{equation}
The functional $h\mapsto vh$ from $P_8$ to the socle $R_{12}$ factors through
restriction to the conic, because $uv=0$ in $R_6$; it kills $g$ and the
products of $H$ with $s$ and $t$ in the relevant degrees, so on degree $16$
of the binary complete intersection $k[s,t]/(g,H)$, whose socle is in degree
$17$, it is multiplication by a linear form followed by the socle functional.
The same holds for $v'$.  Since multiplication by $y,x,z$ corresponds to
multiplication by $st,s^2,t^2$, the relations~\eqref{eq:vvrel} and the
perfect binary pairing show that the linear forms for $v,v'$ are proportional
to $s,t$, with a common nonzero scalar since $v\ne 0$.  Since the restriction
of $P_2$ to the conic is all of $k[s,t]_4$, the obstruction of $v$ vanishes
on a deformation with restriction $H_{12}$ only if
\begin{equation}\label{eq:sH12}
sH_{12}=0\quad\text{in}\quad \bigl(k[s,t]/(g,H)\bigr)_{13} .
\end{equation}
For $H_{12}=s^{12}$ this requires $s^{13}=gA_3+HB_4$ with binary forms of the
indicated degrees.  Multiplying by $s$ and using~\eqref{eq:sg},
\begin{equation}\label{eq:Hdivides}
H\ \big|\ s^{14}-6s^{11-p}t^pA_3 ,
\end{equation}
a nonzero form, since every monomial of the second term has positive degree
in $t$.  For each $A_3$ there are finitely many degree-nine divisors up to a
scalar, so the possible projective classes of $H$ form a set of dimension at
most four.  But on the incidence $H$ varies in projective dimension at least
eight: varying $f$ by $uQ_4$ changes $f_z|_u$ by $s^2Q_4|_u$, hence $H$ by $s$
times an arbitrary binary octic.  This contradicts the genericity of $Y$ in
the incidence, and excludes~\eqref{eq:nil711} with $\beta\ne 0$ at $p=7$ and
$p=11$.

\subsection{Two lines}

Take $u=xy$.  From $E(xy)=\tr(E)xy$ we get $x\mid Ex$ and $y\mid Ey$, and the
trace condition kills the $z$-coefficient of $Ez$:
\begin{equation}\label{eq:twolines}
Ex=ax,\qquad Ey=by,\qquad Ez=cx+dy .
\end{equation}
On $x=0$ the induced field is $y(b\partial_y+d\partial_z)$, and on $y=0$ it is
$x(a\partial_x+c\partial_z)$.  Neither vanishes in the case $\dim K(v)=1$:
otherwise $E$ has a common linear factor and Lemma~\ref{lem:multkernel}
applies.  So both binary restrictions of $f$ are killed by nonzero constant
fields and are pure sixth powers, and they cannot vanish at the intersection
point of the lines, since the curve would be singular there.  For two fixed
lines the restriction space has dimension $13$, and pairs of sixth powers
agreeing (nonzero) at the intersection point form a family of dimension
three, so the condition has codimension ten; the pair of lines adds four
parameters, and the locus has codimension at least six, while $c\le 5$.  This
excludes the pair of lines.

\subsection{Double lines and the prime \texorpdfstring{$29$}{29}}

Let $u=x^2$ and write
\begin{equation}\label{eq:dl}
f=F(y,z)+xG(y,z)+x^2Q_4(x,y,z).
\end{equation}
Then~\eqref{eq:uvE6} gives $Ex=ax$ and $E|_{\langle y,z\rangle}=M+xD$ with
$M$ a binary linear field, $D$ a binary constant field and $\tr M=a$.
Divisibility of $E(f)$ by $x^2$ is equivalent to
\begin{equation}\label{eq:dleq}
MF=0,\qquad (M+a)G+DF=0 ,
\end{equation}
and smoothness requires $G$ to be nonzero at every multiple root of $F$.  If
$M=0$, then $a=0$ and $E=xD$, and Lemma~\ref{lem:multkernel} applies, contrary
to $\dim K(v)=1$.  If $M$ is not diagonalizable, its nilpotent part is
normalized to $y\partial_z$ and its scalar part vanishes (the scalar acts by
$6$ times itself on sextics, and a nilpotent operator has no nonzero
eigenvalue); then $F$ is a multiple of $y^6$, and the second equation makes
$G$ a combination of $y^5$ and $y^4z$, both vanishing at the multiple root of
$F$, which is impossible.  A nonzero scalar $M$ is impossible by the first
equation.  It remains to take $M=\lambda y\partial_y+\mu z\partial_z$ with
$\lambda\ne\mu$.  The weights $j\lambda+(6-j)\mu$ of $y^jz^{6-j}$ are
distinct for $p\ge 7$, so
\begin{equation}\label{eq:Fmono}
F=\text{const}\cdot y^jz^{6-j},\qquad j\lambda+(6-j)\mu=0 .
\end{equation}
If $j=0$ or $j=6$, one eigenvalue vanishes, and the second equation
of~\eqref{eq:dleq} cannot supply the degree-five monomial that is nonzero at
the multiple root, since its coefficient is $6$ times the nonzero eigenvalue
and the derivatives of $F$ do not contain that monomial.  For $0<j<6$ both
eigenvalues are nonzero, and adding multiples of $x$ to $y$ and $z$ removes
$D$ (possible since $a-\lambda=\mu\ne 0$ and $a-\mu=\lambda\ne 0$); then $G$
lies in the kernel of $M+a$ on binary quintics, where the weight of
$y^iz^{5-i}$ is
\begin{equation}\label{eq:Gweights}
(i+1)\lambda+(6-i)\mu ,
\end{equation}
distinct for $0\le i\le 5$; so $G$ is a single monomial.  For $j=2,3,4$, $F$
has two distinct multiple roots, and a monomial $G$ cannot be nonzero at
both.  For $j=1$ the monomial must be $y^5$, and the two conditions
\begin{equation}\label{eq:29}
\lambda+5\mu=0,\qquad 6\lambda+\mu=0
\end{equation}
give $\mu=-6\lambda$ and $(1-30)\lambda=0$, that is, $29=0$; the case $j=5$ is
the exchange.  Thus for $p\ge 7$ the only remaining double-line case is
$p=29$, with normalized jet
\begin{equation}\label{eq:jet29}
F=yz^5,\qquad G=y^5 .
\end{equation}
This calculation uses both the restriction and the first normal derivative.

For fixed $L$ the exceptional binary monomial has a choice of two roots and a
scalar, giving dimension three for $F$; the freedom in $G$ is the two shears
and the scalar of the fifth-power monomial, of dimension at most three; with
the two parameters of the line and the fifteen of $Q_4$, the exceptional
incidence has dimension at most
\begin{equation}\label{eq:dim29}
2+3+3+15=23 .
\end{equation}
Its image is dominated by the projective coordinate changes and scalings of
the family $yz^5+xy^5+x^2Q_4$, so its closure is the set $\Sigma_{29}$ of
Theorem~\ref{thm:B}, of codimension at least five.

\subsection{Completion}

Let $p\ge 7$, and let $x$ be a point of the family, with $x\notin\Sigma_{29}$
if $p=29$.  Let $Y$ be an excessive locus through $x$.  By the preceding
subsections, the geometric generic point of $Y$ does not lie in the
double-line incidence (when $p=29$, because that incidence has closure
$\Sigma_{29}$, which would then contain $Y$ and $x$), and every possible
horizontal big vector there comes from a splitting line as
in~\eqref{eq:LvDf} or from a splitting smooth conic as in~\eqref{eq:st6} or
its pure-power counterpart.

A fixed surface has only finitely many splitting lines and splitting smooth
conics: a component $\Gamma$ of the inverse image is a rational curve of
plane degree $1$ or $2$, and since $K_X=2h$, adjunction gives $\Gamma^2=-4$
or $-6$, so such curves do not move.  For a fixed splitting line the constant
tangential field killing its binary restriction is unique up to a scalar; for
a fixed splitting conic so is the $\mathfrak{sl}_2$ field killing its binary
form (by the diagonal calculation for $(st)^6$, and by the nilpotent one,
with $12\ne 0$, for $s^{12}$).  Since $E$ is unique and determines $v$ by
$uv=E(f)$, only finitely many projective classes of horizontal big vectors
occur at the generic point.

If there were a second $E$-independent homomorphism at the generic point,
Lemmas~\ref{lem:saturate} and~\ref{lem:horizontal} would give a horizontal
big subbundle of rank two, every vector of which satisfies~\eqref{eq:uvE6} and
hence lies in the finite set just described; a projective line is not
contained in a finite set.  So the homomorphism space at the generic point
has rank at most one over $E$.
On the other hand, let $C$ be the splitting line or smooth conic
and write $f|_C=h_C^6$ with $0\ne h_C\in H^0(C,\cO_C(1))$.
The six components $\Gamma_\zeta$ are the graphs
$w=\zeta h_C$ for $\zeta\in\mu_6$, permuted regularly by the
deck group.  For $\zeta\ne\zeta'$ their scheme-theoretic
intersection on $X$ is the zero scheme of $h_C$ on $C$.
Indeed, subtracting the two graph equations gives
$(\zeta-\zeta')h_C=0$ with $\zeta-\zeta'$ a unit.
Thus the intersection number is the length $\deg\cO_C(1)$,
equal to $1$ for a line and $2$ for a conic.  In particular
$s^{12}$ gives a single zero of length two for the root $s^2$.
Since the diagonal entries are respectively $-4$ and $-6$,
the Gram matrix acts on every nontrivial character by
$-4-1=-5$ or $-6-2=-8$.  Thus the map from the permutation
module to divisor classes is injective on the primitive
order-six part, which has rank one over $E$.
The corresponding homomorphism is algebraic, as in Section~\ref{subsec:triple5}
(or by Tate's theorem over the finitely generated field of the generic point,
\ref{S:tate}).  So the hypothesis of Proposition~\ref{prop:reduction} holds
at $x$.  This proves Theorem~\ref{thm:sextic}, and with it
Theorem~\ref{thm:B}.

\section{Octics with a projective symmetry of order four}
\label{sec:octic}

\subsection{The family}
Let $p$ be odd and
\begin{equation}\label{eq:octic}
f=ax^8+x^4b_4(y,z)+c_8(y,z).
\end{equation}
If $f$ defines a smooth octic then $a\ne 0$ (otherwise $[1:0:0]$ is
singular) and $c_8$ is square-free (since $f_x$ vanishes on $x=0$).  The
equation~\eqref{eq:octic} is invariant under $\tau:x\mapsto ix$, a projective
homology of order four, and every smooth octic with such a symmetry takes this
form after a finite extension of $k$ and a change of coordinates.  Here a
\emph{homology} is a projective linear transformation of $\PP^2$ that fixes a
line pointwise (its axis) and a point off that line (its centre).

\emph{Proof of the normal form.}  Let $C=(g=0)\subset\PP^2_{\kbar}$ be a
smooth octic and $h$ a homology of order four with $h(C)=C$; $h$ is defined
over a finite extension $k'$ of $k$, and we enlarge $k'$ so that it contains
$i$.  Lift $h$ to a matrix $H\in\GL_3(k')$.  Every vector of the plane
$W\subset k'^3$ over the axis is an eigenvector of $H$, so
$H|_W=\mu\cdot\mathrm{id}$, and a vector $e\notin W$ over the centre is an
eigenvector, $He=\lambda e$.  In the basis $(e,w_1,w_2)$, with $(w_1,w_2)$ a
basis of $W$, and after rescaling $H$,
\[
H=\operatorname{diag}(\lambda/\mu,1,1).
\]
Since $h$ has order four in $\mathrm{PGL}_3$, $(\lambda/\mu)^4=1$ and
$(\lambda/\mu)^2\ne 1$; as $p$ is odd, $\lambda/\mu=\pm i$, and replacing $h$
by $h^{-1}$ (which generates the same group) we may take $\lambda/\mu=i$.  In
the corresponding coordinates $x,y,z$ write
\[
g=\sum_{j=0}^{8}x^j g_j(y,z),\qquad \deg g_j=8-j .
\]
Invariance of $C$ gives $g(ix,y,z)=c\,g(x,y,z)$ for some $c\in k'^\times$,
that is, $i^jg_j=c\,g_j$ for every $j$.  Hence all $j$ with $g_j\ne0$ lie in a
single residue class $j_0$ modulo $4$.  If $j_0\in\{1,2,3\}$ then $g_0=0$ and
$x$ divides $g$, so $C$ contains the line $x=0$ and is reducible; its two
components meet, by B\'ezout's theorem, and a point where they meet is
singular on $C$, which is impossible.  So $j_0=0$, and
\[
g=g_8\,x^8+x^4g_4(y,z)+g_0(y,z),\qquad g_8\in k',
\]
which is~\eqref{eq:octic} with $a=g_8$, $b_4=g_4$ and $c_8=g_0$; smoothness
then forces $a\ne0$ and $c_8$ square-free, as noted above.  Conversely every
form~\eqref{eq:octic} is fixed by $x\mapsto ix$, a homology with axis $x=0$
and centre $[1:0:0]$, of order four since $i^2=-1\ne1$.  \qed

  Let
$X_2:w^2=f$ and $X_4:w^4=f$; $\tau$ lifts to both, by $(x,y,z,w)\mapsto
(ix,y,z,w)$.  The parameters are $a$ and the binary forms $b_4,c_8$, of
dimensions $1,5,9$; the effective deformation space is the
$\tau$-invariant part $R_8^{(0)}$ of $R_8$, of dimension ten, where
$R=P/(f_x,f_y,f_z)$ (with $N=8$ prime to $p$, socle degree $18$) and a
superscript $(j)$ denotes the exponent of $x$ modulo four in the numerator
ring.  The volume form $\Omega$ contributes one further unit of
$\tau$-character, since $\tau^*\Omega=i\Omega$.  The Fermat member
$x^8+y^8+z^8$ belongs to the family.  We use $E=\Q(i)$ and the curve
$Y^2=X^3-X$, which has good reduction at odd $p$.

\emph{Torsion freeness.}  Lift $f$ to $\Lambda'=W(\kbar)$.  The octic surface
$X'\colon U^8=f$ in $\PP^3_{\Lambda'}$ is smooth over $\Lambda'$, since $8$ is a
unit, and steps (ii) and (iii) of Section~\ref{subsec:triple5}, with
$\cO(-6)$ replaced by $\cO(-8)$, show that its Hodge cohomology is free and
commutes with base change and that its de Rham and crystalline cohomology are
torsion free.  The surfaces $X_4$ and $X_2$ are the quotients of $X'$ by
$U\mapsto -U$ and by $U\mapsto iU$, with $w=U^2$ and $w=U^4$, groups of order
prime to $p$; as in step (iv), the invariants of $\pi_*\Omega^a_{X'}$ are the
sheaves $\Omega^a$ of the quotients (along the ramification curve $U=0$ the
invariant $1$-forms are generated by the differential of a coordinate along
the curve and by $U\,dU=dw/2$, respectively $U^3dU=dw/4$).  So the Hodge
cohomology
of $X_2$ and $X_4$ over $\Lambda'$ is free, their de Rham and crystalline
cohomology are torsion free, and their Hodge numbers are those of
characteristic zero: the family is torsion free at $p$ in the sense of
Section~\ref{subsec:extcomp}.  Steps (v) and (vi), with $U^7$ in place of
$U^5$ and levels $1,2$ (units since $p$ is odd), give the Jacobian-ring
description of the Hodge pieces used below in characteristic $p$.

For $X_2$ the holomorphic forms are $u\Omega/w$ with $u\in P_1$, so $p_g=3$,
with $\tau$-characters $-1,i,i$ for $u=x,y,z$.  For $X_4$ one has
$p_g=h^0(\cO_{\PP^2}(1))+h^0(\cO_{\PP^2}(3))=3+10=13$, the primitive
order-four part contributing the ten forms with numerators in $P_3$.

\begin{theorem}\label{thm:octic}
Let $p$ be odd.  Then Theorem~\ref{thm:C} holds.
\end{theorem}

The divisor conclusions also follow from \cite[Theorem~1.1]{OpenAITate}.

\subsection{The double octic: the order-two quotient}
The involution $\tau^2:x\mapsto -x$ of $X_2$ has quotient the weighted
surface
\begin{equation}\label{eq:k3quot}
w^2=as^4+s^2b_4(y,z)+c_8(y,z),\qquad s=x^2,
\end{equation}
in $\PP(2,1,1,4)$.  Its minimal resolution is a K3 surface: $X_2$ is smooth
with $K_{X_2}$ the pullback of $\cO(1)$ and irregularity zero; the involution
fixes the curve over $x=0$ and the two points over the centre $[1:0:0]$ of
the homology; along the fixed curve the quotient is smooth, at the two
isolated points it has ordinary double points (tame, $p$ odd), which are
rational double points, each resolved by one curve $C_i\simeq\PP^1$ with
$C_i^2=-2$.  The canonical class of the resolution is trivial.  Indeed the
holomorphic form $x\Omega/w$ on $X_2$ is $\tau^2$-invariant, since
$\tau^{2*}\Omega=-\Omega$, and its divisor is the pullback of $x=0$, which is
the ramification divisor of $X_2$ over the smooth part of the quotient.  By
the Hurwitz formula for this tame double cover, it descends to a
nowhere-vanishing $2$-form $\eta$ on the smooth part of the quotient.  On the
resolution the divisor of $\eta$ is $m_1C_1+m_2C_2$; adjunction gives
$K\cdot C_i=-2-C_i^2=0$, while $K\cdot C_i=m_iC_i^2=-2m_i$, so $m_1=m_2=0$.
The quotient has irregularity zero, by the trace and the rationality of its
singularities.  So the $\tau^2$-invariant part
of $H^2(X_2)$ satisfies the Tate conjecture, by~\ref{S:K3} and pull-push, the
exceptional classes of the resolution being algebraic.

\subsection{The double octic: the pair \texorpdfstring{$i,-i$}{i, -i}}
On the $\tau^2$-anti-invariant part, $\tau$ acts with eigenvalues $\pm i$, and
the summand is one-sided: the small Hodge space is $k[y,z]_1$ and
\begin{equation}\label{eq:octicmn}
m=2,\qquad n=\dim R_9^{(0)}=10 .
\end{equation}
The big Hodge vectors are represented by $R_9^{(2)}$, dual to $R_9^{(0)}$.
With $s=x^4$, the numerators in $R_9^{(0)}$ are $k[y,z]_9+s\,k[y,z]_5+s^2k[y,z]_1$
modulo the two binary derivatives times binary quadratics and $xf_x$ times
binary linear forms; the gradient complete intersection has no syzygies in
these degrees, and the dimension is $18-8=10$.  Multiplication by a nonzero
binary linear form from $R_8^{(0)}$ has cokernel of dimension at most two in
this space (modulo the form, the three summands are one-dimensional and at
least the leading $xf_x$ relation is nonzero), so the small-side evaluated
rank is at least eight.  An excessive component has codimension $c\le 1$, so
Lemma~\ref{lem:horizontal} excludes small vectors, and an excessive component
would carry a horizontal big vector $v$ and a nonzero binary linear $L$ in the
kernel of its obstruction.

Write $v=x^2V$ with $V$ invariant in the numerator character.  The kernel
relation is
\begin{equation}\label{eq:octkernel}
LV=(\alpha x\partial_x+D)f ,
\end{equation}
with $D$ a binary linear field: the allowed coefficients of the three
gradient terms are $\alpha x^3$ and $x^2$ times binary linear forms, and the
common $x^2$ has been cancelled.  The coefficient of $x^8$ forces $\alpha=0$,
since $L$ has positive binary degree and $8a\ne 0$.  So $Lv=E(f)$ with
$E=x^2D$, a homogeneous field whose coefficients have degree three, and we
show
\begin{equation}\label{eq:octtrace}
D(L)=(\tr D)L .
\end{equation}
This is the argument of Proposition~\ref{prop:trace}, with the field $E$ in
place of a linear one.  Work at the generic point of $Y$, on a separable
cover of a smooth dense open, with $v$ a local generator of the horizontal
line, so that $\nabla_\delta s(v)=\lambda(\delta)s(v)$ for $\delta\in T_Y$.
Let $Q$ be a form of degree seven whose $x$-exponents are divisible by four,
with $\delta=LQ\in T_Y$.  Then $v\delta=Q\,E(f)=(QE)(f)$, and $QE$ has
coefficients of degree $10=(r+1)b-2$.  By~\eqref{eq:nablac}
and~\eqref{eq:cUf}, with $v$ held fixed,
$\nabla_\delta s(v)=-\frac12c\bigl((QE)(f)\bigr)=-s\bigl(\dv(QE)\bigr)$.  As
$s$ is injective on $H^1(\cT(1))$ (Step~1 of
Section~\ref{subsec:connection}), this gives $\delta v\equiv\dv(QE)+\lambda v$
in $H^1(\cT(1))$, where $\delta v$ is the derivative of the varying
representative.  Differentiate $Lv=E(f)$ along $\delta$ and pass to
$H^1(\cT(2))=P_{10}/(fP_2+P_3\,\partial f)=R_{10}$: the terms $(\delta E)(f)$
and $\lambda Lv=\lambda E(f)$ vanish there, as do the relations on $v$
multiplied by $L$.  Since $\dv(QE)=Q\dv E+E(Q)$ and $E(LQ)=E(L)Q+LE(Q)$, we
get
\[
\bigl(E(L)-(\dv E)L\bigr)Q\equiv(\delta L)\,v\qquad\text{in }R_{10}.
\]
Here $E(L)-(\dv E)L=x^2M$ with $M=D(L)-(\tr D)L$ a binary linear form, since
$\dv(x^2D)=x^2\tr D$.  The right side lies in the image of $v\,k[y,z]_1$ in
$R_{10}^{(2)}$, which has dimension $r_v=\rk\theta(v)$, by
Lemma~\ref{lem:KS}(c),(d) and Remark~\ref{rem:KSuses}(iv).  Every $LQ$ lies in
the kernel of $\theta(v)$, since $Lv\in(\partial f)$, and so does $T_Y$, which
has codimension $c$ in the tangent space; so the condition $LQ\in T_Y$ has
codimension at most $c-r_v$ in the space of such $Q$.  If $M\ne0$, the map
$Q\mapsto x^2MQ$ to $R_{10}^{(2)}$ has rank at least eight: every class of
$R_{10}^{(2)}$ is represented by $x^2(U'+sV')$ with $U',V'$ binary of degrees
$8$ and $4$ (the relation $x^3f_x=8ax^{10}+4x^6b_4$ removes $x^{10}$), the
image consists of the classes of the pairs with $M\mid U'$ and $M\mid V'$,
of codimension two among all pairs, and $R_{10}^{(2)}$, of dimension ten, is
a quotient of the space of pairs.  So the admissible $Q$ would give a
subspace of dimension at least $8-(c-r_v)>r_v$, as $c\le1$, inside a space
of dimension $r_v$.  Hence $M=0$, which is~\eqref{eq:octtrace}.  Take $L=y$.
Preservation of $L$ makes the first row of $D$ equal to $(d,0)$, and the
trace condition makes the other diagonal entry zero, so both coefficients of
$D$ are divisible by $y$, and~\eqref{eq:octkernel} makes $V$ a constant
combination of $f_y,f_z$, contrary to $v\ne 0$.  So there is no excessive
component on the pair $i,-i$, and Proposition~\ref{prop:reduction} applies.
With the previous subsection and the algebraic invariant part this proves
part~(1) of Theorem~\ref{thm:C}.  The prime $3$ is included: the covers are
tame, and Lemma~\ref{lem:connection} uses the multiplied upper pole, not an
inversion of the factor $3$ in the coefficient $3/2$.

\subsection{The fourth cover}
\label{subsec:fourth}
The order-two quotient of $X_4$ is $X_2$, treated above.  The primitive
order-four part is one-sided, and $\tau$ decomposes it into four rational
conjugate pairs indexed by the exponent $a_0$ of $x$ in the small numerator,
\begin{equation}\label{eq:rows}
F_{a_0}=x^{a_0}k[y,z]_{3-a_0},\qquad 0\le a_0\le 3,
\end{equation}
each defined over $E=\Q(i)$ with its two embeddings (the base character
includes that of the volume form, and the pair includes the inverse covering
character).  With target $R_{11}^{(a_0)}$, the data are
\begin{equation}\label{eq:rowtable}
\begin{array}{c|c|c|c|c}
a_0& d_0=3-a_0& m& n& \text{small-side evaluated rank}\ \ge\\ \hline
0&3&4&8&5\\
1&2&3&10&6\\
2&1&2&10&8\\
3&0&1&5&5
\end{array}
\end{equation}
Here $s=x^4$.  The values of $n$ are the dimensions of the targets: for
example $R_{11}^{(0)}$ is spanned by the $12+8+4=24$ monomials of
$k[y,z]_{11}+s\,k[y,z]_7+s^2k[y,z]_3$, modulo
$J_{11}^{(0)}=f_x\,P_4^{(1)}+f_y\,P_4^{(0)}+f_z\,P_4^{(0)}$, of dimension
$4+6+6=16$ (there are no syzygies in this degree), so $n=8$; and the four
rows give $2\sum(m+n)=86=b_2(X_4)-b_2(X_2)$.  For the rows $a_0=1,2$ every
representative of the target can be taken with two summands
$x^{a_0}(U+sV)$, and reducing modulo a nonzero binary form of degree $d_0$
loses at most $2d_0$ dimensions.  For $a_0=0$ the target $R_{11}^{(0)}$ has
dimension $8$.  The relation $xf_x=8ax^8+4x^4b_4$, with $8a\ne 0$, removes
the terms in $s^2=x^8$, so every class of $R_{11}^{(0)}$ is represented by
$U+sV$ with $U\in k[y,z]_{11}$ and $V\in k[y,z]_7$, and the remaining
relations are generated by $qf_y$ and $qf_z$ with $q\in k[y,z]_4$ and by
$sf_y$, $sf_z$; the latter reduce, by the same relation, to classes $sV$ with
no $U$-component; here $f_y=s\,\partial_yb_4+\partial_yc_8$ and
$f_z=s\,\partial_zb_4+\partial_zc_8$.  Let $u\in k[y,z]_3$ be nonzero, with
zero scheme $Z_u\subset\PP^1$ of length three.  Modulo the multiples
$(uU',uV')$, which make up $uR_8^{(0)}$ (in which
$us^2\equiv-(2a)^{-1}usb_4$), the pairs $(U,V)$ form the space
$\cO(Z_u)\oplus\cO(Z_u)$ of pairs of functions on $Z_u$, of dimension six, as
$k[y,z]_d/u\,k[y,z]_{d-3}\simeq\cO(Z_u)$ for $d\ge 2$.  The relation $qf_y$
gives the class of $q\,(\partial_yc_8,\partial_yb_4)$ and $qf_z$ that of
$q\,(\partial_zc_8,\partial_zb_4)$.  Since $c_8$ is square-free and $8$ is a
unit, $\partial_yc_8$ and $\partial_zc_8$ have no common zero on $\PP^1$
(by Euler's relation a common zero would be a multiple root of $c_8$), so at
each point of $Z_u$ one of them generates $\cO_{\PP^1}(7)$ on the local scheme
of $Z_u$ at that point; and as $q$ runs
over $k[y,z]_4$ its image in $\cO(Z_u)$ is arbitrary.  Hence the first
components of the classes of $qf_y+q'f_z$, $q,q'\in k[y,z]_4$, fill
$\cO(Z_u)$, and the relations span at least three dimensions of the
six-dimensional space.  So the cokernel of multiplication by $u$ from
$R_8^{(0)}$ to $R_{11}^{(0)}$ has dimension at most three, and the small-side
evaluated rank in the row $a_0=0$ is at least $8-3=5$.  For the last row the
target consists of $x^3$ times invariant forms, and the map from invariant
degree eight is surjective.  For $a_0=0$ the bound $5\ge c+1$ (with $c\le m-1=3$ by
Lemma~\ref{lem:eqbound}(c))
excludes a small horizontal line, which is all that row needs; the other rows allow the
higher-rank quotients used below.  The row $a_0=3$ has no excessive
component: $m=1$ would require $c=0$, but the obstruction of every nonzero
vector is nonzero, by surjectivity and the perfect pairing.

In the first three rows a kernel vector is $x^{a_0}L$ with $L$ binary of
degree $d_0$, a big vector is $v=x^{2-a_0}V$ of degree seven, and the kernel
relation becomes
\begin{equation}\label{eq:rowkernel}
LV=(\alpha x\partial_x+D)f,\qquad\alpha=0,
\end{equation}
the last by the $x^8$ term.  So $Lv=E(f)$ with $E=x^{2-a_0}D$, whose
coefficients have degree $3-a_0$.  In the directions $\delta=LQ$, $Q$
invariant of degree $8-d_0$, the computation for the double octic applies
with these data.  Now $r=4$ and $b=2$, the product $v\delta=(QE)(f)$ has $QE$
with coefficients of degree $8=(r+1)b-2$, and~\eqref{eq:nablac}
and~\eqref{eq:cUf} give $\delta v\equiv\dv(QE)+\lambda v+v_\delta$ in
$H^1(\cT(-1))=R_7$, with $v_\delta$ in a complement of the line of $v$ in the
horizontal subbundle $U$ of rank $t$ ($v_\delta=0$ if $t=1$).
Differentiating $Lv=E(f)$ and passing to $H^1(\cT(2-a_0))$ gives
$x^{2-a_0}MQ\equiv(\delta L)v+Lv_\delta$ with $M=D(L)-(\tr D)L$.  Multiplying
by $x^{a_0}$ and writing $u=x^{a_0}L$ for the kernel vector, we get in
$R_{10}^{(2)}$
\[
x^2MQ\equiv(x^{a_0}\delta L)\,v+u\,v_\delta .
\]
The first term on the right lies in the image of $v$ times the small
numerators of the row, of dimension $r_v=\rk\theta(v)$
(Lemma~\ref{lem:KS}(c),(d) and Remark~\ref{rem:KSuses}(iv)), and the second
in $uU$, of dimension at most $t-1$ since $uv\equiv0$.  The condition
$LQ\in T_Y$ costs at most $c-r_v$ dimensions, as before.  If $M\ne0$, the map
$Q\mapsto x^2MQ$ to $R_{10}^{(2)}$ has rank at least $10-2d_0$, by the
description of $R_{10}^{(2)}$ by pairs $(U',V')$ used for the double octic,
now with the conditions $M\mid U'$ and $M\mid V'$ of codimension $2d_0$.
Since $10-2d_0>c+t-1$ in each row ($c\le m-1$, with $t=1$ in the first and
third rows and $t\le3$ in the middle row), this is impossible, and
\begin{equation}\label{eq:rowtrace}
D(L)=(\tr D)L
\end{equation}
for a line in the first and third rows, and for every vector of a horizontal
subbundle of rank up to three in the middle row.  The case $d_0=1$ is
excluded exactly as for the double octic.

\emph{Binary quadratics ($d_0=2$).}  If $L=yz$, preservation of its zero set
gives $D=\lambda y\partial_y+\mu z\partial_z$, and~\eqref{eq:rowkernel} gives
\begin{equation}\label{eq:Vyz}
V=\lambda f_y/z+\mu f_z/y ;
\end{equation}
for each nonzero coefficient the quotient is a polynomial, and restricting
$D(f)$ to the corresponding line shows that $b_4$ and $c_8$ both vanish at the
corresponding point of $\PP^1$ (the coefficients $4$ and $8$ being units).  If
$L=y^2$, the trace equation makes the two diagonal entries of $D$ equal; a
nonzero common scalar $\lambda$ would force $c_8$ and its first derivative to
vanish at the root (the value term of $D(c_8)$ is $8\lambda c_8$, and once it
vanishes the first derivative of the scalar term is $8\lambda c_8'$, while the
nilpotent part contributes no cancelling term), contrary to square-freeness;
so $D$ is a multiple of $y\partial_z$ and $V$ a multiple of $f_z/y$, again with
$b_4,c_8$ vanishing at the point.  Hence all potential horizontal vectors lie
in the span of the contributions of the common roots of $b_4$ and $c_8$.  Let
$e$ be the number of distinct common roots at the generic point of $Y$; each
imposes two conditions and contributes one parameter, so $e\le c\le 2$ (the
case $b_4=0$ has codimension five).  Each common root gives a line through the
centre on which $f=ax^8$, a splitting line, over which $w^4=ax^8$ splits into
the four graphs $w=\eta x^2$.  Since $\tau$ acts on them as the square of the
deck transformation, their primitive order-four parts have base character
$-1$, the character of the row $a_0=1$.  With $K_{X_4}=3h$, adjunction gives
self-intersection $-5$ for a graph; two graphs over the same line meet with
multiplicity two (at $x=0$), and graphs over different lines meet only above
the centre, the matching ones once and transversally.  So the Gram matrix of
the primitive-character combinations has diagonal $-5+2\cdot(-1)=-7$ and
off-diagonal entries of absolute value at most one, and it is nondegenerate
for $e\le 2$.  If the homomorphism rank exceeded $e$, a saturated quotient of
rank $e+1\le 3$ would have no small Hodge vector (the bound $6\ge c+e+1$ of
the table), and every big vector of it would satisfy~\eqref{eq:rowtrace}, hence
lie in a space of dimension at most $e$.  So the splitting divisors exhaust the
homomorphisms.  The homomorphisms attached to the splitting divisors are
algebraic, as in Section~\ref{subsec:triple5}, by lifting the incidence of
octics with marked common roots of $b_4$ and $c_8$, with the level point, to
an unramified trait of characteristic zero (or by Tate's theorem over the
finitely generated field of the generic point,~\ref{S:tate}).  So the row
$a_0=1$ has no bad component.

\emph{Binary cubics ($d_0=3$), $p\ge 5$.}  If $D$ is diagonalizable with
distinct eigenvalues $\lambda,\mu$, the weights of $y^jz^{3-j}$ are distinct
because $p>3$, so
\begin{equation}\label{eq:cubicmono}
L=y^jz^{3-j},\qquad (j-1)\lambda+(2-j)\mu=0 ;
\end{equation}
a nonzero scalar field cannot satisfy~\eqref{eq:rowtrace} on a cubic.  For
$j=1$, $L=yz^2$ and $\mu=0$, and divisibility of $D(c_8)$ by $z^2$ forces the
coefficients of $y^8$ and $y^7z$ in $c_8$ to vanish (weights $8,7$), except
possibly when $p=7$; since $c_8$ is square-free this is impossible outside
$7$, and at $7$ the coefficients of $y^4$ and $y^3z$ in $b_4$ must vanish, so
$b_4$ has a multiple root at a zero of $c_8$.  The case $j=2$ is the exchange.

For $j=0$ we have $L=z^3$ and $\lambda=2\mu$.  The first
three weights on $c_8$, divided by $\mu$, are $16,15,14$.
Thus the $y^8$ coefficient vanishes and the $y^7z$ coefficient
must be nonzero by square-freeness, leaving only $p=5$.
Then the $y^6z^2$ coefficient vanishes in the eigenbasis, and
the weights $8,7,6$ on $b_4$ give $z^3\mid b_4$.
In coordinates fixing just the root, the shear $y\mapsto y+hz$
changes the $y^6z^2$ coefficient by $7h$ times the nonzero
$y^7z$ coefficient.  Thus its vanishing fixes the second axis.
There are only four conditions at a fixed root, three on $b_4$
and one on $c_8$, hence codimension three with the root moving
(the choices of root are finite).  The case $j=3$ is obtained
by exchanging $y,z$.

For a nondiagonalizable $D=\lambda I+N$, the scalar weight
on cubics is $3\lambda$, whereas \eqref{eq:rowtrace} requires
$2\lambda$, so $\lambda=0$.  Taking $D=z\partial_y$ gives
$L=z^3$ since $p>3$.  The first two coefficients of $D(c_8)/z$
have weights $8,7$, so square-freeness excludes this case
except at $7$, where the first two coefficients of $b_4$ vanish.

\emph{The cubic at the split prime $5$.}
Suppose this diagonal case occurs on an excessive component
at $p=5$.  The universal homomorphism is generically nonzero,
since the zero section is closed and the component contains
a nonzero map.  Take its elliptic quotient $C$ from
Lemma~\ref{lem:saturate}.  By the bound $5\ge c+1$ and
Lemma~\ref{lem:horizontal}, its minus line is in the big Hodge
space.  Work at a general $\kbar$-point of the cover carrying
this quotient, where the smooth kernel, the line and the kernel
relation persist.  Indeed, the data and the relation at the
geometric generic point spread out after a finite extension
and shrinking, with nonvanishing an open condition.  We need
the eigenbasis only at this point, after the tangent argument.
Up to scaling the generator and exchanging $y,z$, we now have
\[
 D=2y\partial_y+z\partial_z,\qquad
 M=D(c_8)/z^3,\quad N=D(b_4)/z^3,\qquad
 v=x^2M+x^6N .
\]
Here $M,N$ are polynomials of degrees $5,1$, respectively,
and $s(v)\ne0$ spans the resulting surface line by
\eqref{eq:rowkernel} and Step~1 of Section~\ref{subsec:connection}.

Put $X=X_4$, $\mathsf R=(w=0)$ and
$X^\circ=X\setminus(\mathsf R\cap\{z=0\})$.
We first show that $s(v)$ restricts to zero on $X^\circ$.
The homogeneous numerator in
\[
 \psi=\frac{(x^3 M/3+x^7 N/7)(z\,dy-y\,dz)}{w^5}
\]
is basic of degree ten.  Thus $\psi$ is regular on
$U=X\setminus\mathsf R$, including at $z=0$, and
$d\psi=v\Omega/w^5$ as is seen on $z=1$, since $d(w^5)=0$.
On $V=(z\ne0)$ use $z=1$, writing $b=b_4(y,1)$,
$c_*=c_8(y,1)$ and
\[
 P_0=a x^{11}/11+x^7 b/7+x^3 c_*/3 .
\]
Then $(P_0)_x=x^2 f$ and
\[
 (x^3M/3+x^7N/7)\,dy=d(yP_0)-x^2 f\,d(xy).
\]
Indeed the $dy$ coefficient on the right is
$P_0+y(P_0)_y-x^3f$.
The $x^{11}$ term cancels, and the other terms agree by
$M=8c_*+y\partial_y c_*$ and $N=4b+y\partial_y b$
in characteristic five.

In \eqref{eq:lowerpole} take the zero field on $U$, with
$h_U=-v/f$, giving $(\omega_U,\eta_U)=(d\psi,0)$.  On $V$
take the field $-x^3\partial_x+x^2y\partial_y$ in the chart
$z=1$ (homogeneous lift with coefficients
$-x^3/z^3,x^2y/z^3,0$).
It sends $f$ to $v-8x^2 f$ by Euler's relation and has
divergence $-2x^2$.  Thus
$(\omega_V,\eta_V)=(0,-x^2d(xy)/w)$ by \eqref{eq:lowerpole}.
On $U\cap V$ the displayed identity gives
$\psi-\eta_V=d(yP_0/w^5)$.  After subtracting the local
primitives $\psi,0$, the remaining overlap form is
$\eta_V-\psi=-d(yP_0/w^5)$.  Its primitive is regular on
$U\cap V$ and there is no triple overlap of distinct opens,
so this is a \v{C}ech--de Rham coboundary on $X^\circ$.

It follows that $s(v)$ belongs to the bottom conjugate step
$C_0H^2_\dR(X)$.  Indeed the omitted set is finite, since
$f|_{z=0}=ax^8$.  In the conjugate spectral sequence
\[
 E_2^{i,j}=H^i(X^{(1)},\Omega^j_{X^{(1)}})
 \ \Longrightarrow\ H^{i+j}_\dR(X)
\]
given by Cartier, and likewise on $X^\circ$, no differential
enters $(0,2)$ or $(1,1)$ from page two onwards.  Thus their
limit terms are subspaces of their page-two terms.  Restriction
is injective on both page-two terms, by local freeness and
depth two at the omitted points of the smooth Frobenius twist
(the local cohomology in degrees zero and one vanishes).
It is therefore injective on the two corresponding graded
pieces above $C_0$.  This proves the assertion without any
degeneration assumption on the open surface.

Now put $W=W(\kbar)$ and let $H_-$ be the minus factor of the
untwisted crystalline $eH^2_\crys(X/W)$ for this row, with
Frobenius $\varphi$.  Since $5$ splits in $\Q(i)$, Frobenius
preserves both factors.  For each of $B$ and $C$ the minus
line of crystalline $H^1$ reduces to the Hodge line, for $C$
by strictness and Lemma~\ref{lem:horizontal}.  Its Frobenius
is therefore $5$ times a unit in a basis, by~\ref{S:cartier}
in degree one and the determinant of valuation one on $H^1$.
Here the elliptic curves lift over $W$ by lifting smooth
Weierstrass equations.  Write $5u_B,5u_C$ for the two
Frobenius coefficients.  In Lemma~\ref{lem:fixedprime} the
minus factor of $H^1_\crys(\cA/W)$ is
$H_-\otimes H^1_\crys(B/W)_-$ with Frobenius
$(\varphi\otimes F_B)/5$.  The pullback from $C$ is injective
modulo $5$ by the smooth connected kernel.  Writing the image
of a minus generator as $q\otimes m_-$ for a basis $m_-$ of
the minus line of $B$, we obtain
\[
 0\ne\bar q\in\kbar\,s(v),\qquad
 \varphi(q)=5u q,\qquad u=u_C/u_B\in W^\times .
\]
Indeed the two Frobenius images of the generator give
$u_B\varphi(q)\otimes m_-=5u_C q\otimes m_-$.
By~\ref{S:cartier}, $C_0$ on this factor is the image of
$\varphi$ modulo $5$.  Thus there is $t\in H_-$ with
$\varphi(t)\equiv u q\bmod 5$, since the residue field is
perfect.  Then $\varphi(q-5t)\in25H_-$, so again
by~\ref{S:cartier} we have
$\bar q\in\Fil^2(H_-/5H_-)=0$ by \eqref{eq:onesided}.
This contradiction excludes both cubic endpoints at $5$.

Hence the row $a_0=0$ has no bad component for $p=5$ or $p\ge 11$, and for
$p=7$ a bad component lies in the closed locus where $b_4$ has a multiple root
at a zero of $c_8$.

Together with the treatment of $X_2$ and of the other rows, and the algebraic
invariant part, this proves parts~(2) and~(3) of Theorem~\ref{thm:C}.

\subsection{Double octics with sign symmetries}

\begin{proposition}\label{prop:sign}
Let $p$ be odd and let $g_4$ be a ternary quartic such that
$w^2=g_4(x^2,y^2,z^2)$ is a smooth double octic $X$.  Then $X$ satisfies the
Tate conjecture in all codimensions.
\end{proposition}

The codimension-one assertion is a special case of
\cite[Theorem~1.1]{OpenAITate}.

\begin{proof}
Over $\kbar$ put $X_0=x^2$, $Y_0=y^2$, $Z_0=z^2$.  Smoothness of the octic
implies, by the derivative formula and its restriction to the axes, that the
quartic $g_4=0$ is smooth, meets each coordinate line transversally, and
avoids the coordinate vertices.  The sign changes of the coordinates modulo a
simultaneous sign, together with the sign of $w$, give a group $(\Z/2)^3$
acting over the quotient plane, and its seven nontrivial characters give
seven double covers of that plane, with branch equations, up to square
factors,
\[
X_0Y_0,\ Y_0Z_0,\ Z_0X_0\ \text{(rational)},\qquad g_4\ \text{(a rational
double quartic)},\qquad X_0Y_0g_4,\ Y_0Z_0g_4,\ Z_0X_0g_4 .
\]
The last three have reduced branch curves with ordinary transverse
crossings, by the conditions just stated, and their minimal resolutions are
K3 surfaces; the others are rational.  All of these satisfy the Tate
conjecture by~\ref{S:K3}.  The orthogonal idempotents of the rational group
algebra decompose $H^2(X)$ into character parts.  Two points of $X$ with the
same image $[X_0:Y_0:Z_0]$ differ by an element of the group, so the
invariant part is pulled back from the quotient plane, by~\eqref{eq:transfer}.
For a nontrivial character $\chi$, with kernel $H_\chi$, let $v_\chi$ be the
one of $xy,yz,zx,w,xyw,yzw,zxw$ on which the group acts through $\chi$, and
$Y_\chi$ the double cover $v^2=v_\chi^2$ of the quotient plane, with
$v_\chi^2$ written in $X_0,Y_0,Z_0$ and $g_4$; it is the corresponding cover
listed above.  The map $\Phi_\chi=(X_0,Y_0,Z_0,v_\chi):X\to Y_\chi$ is finite,
being proper with finite fibres, and surjective, its image being closed of
dimension two; its fibres are $H_\chi$-orbits: two points $P$, $P'$ with
the same image satisfy $P'=gP$ for an element $g$ of the group, and
$v_\chi(gP)=\chi(g)v_\chi(P)$; when $v_\chi(P)=0$, a coordinate dividing
$v_\chi$ vanishes at $P$, and the corresponding sign change, on which $\chi$
is $-1$, fixes $P$.  By~\eqref{eq:transfer}, $\Phi_\chi^*$ maps $H^2(Y_\chi)$
isomorphically onto $H^2(X)^{H_\chi}$, the sum of the invariant part and the
$\chi$-part.  Let $\xi$ be a periodic class in the $\chi$-part and
$\xi=\Phi_\chi^*\eta$; then $\eta$ is periodic.  Let
$\rho:\tilde Y_\chi\to Y_\chi$ be the minimal resolution, a K3 surface or a
rational surface as above.  By the Tate conjecture for $\tilde Y_\chi$,
$\rho^*\eta$ is a $\Ql$-combination of classes of divisors $D_i$.  Resolve
the rational map $\rho^{-1}\circ\Phi_\chi$ by point blow-ups
$\beta:X'\to X$ and a morphism $\gamma:X'\to\tilde Y_\chi$ with
$\rho\gamma=\Phi_\chi\beta$~\ref{S:lef}.  Then
$\beta^*\xi=\gamma^*\rho^*\eta$ is a combination of the classes of the
divisors $\gamma^*D_i$, and $\xi=\beta_*\beta^*\xi$ is a combination of the
classes of the divisors $\beta_*\gamma^*D_i$, since on a blow-up every divisor
is linearly equivalent to the pullback of its image plus a combination of
exceptional curves \cite[Lecture~2, Example~8.5]{Ulm11}.  This
proves~\eqref{eq:tate}, and Remark~\ref{rem:basic}(b) gives all
codimensions.
\end{proof}

Over $\CC$ the smooth double octics $w^2=g_4(x^2,y^2,z^2)$ occur
in Laterveer's construction
\cite[Proposition~3.8(i), Remarks~3.9 and~3.14]{Lat19}.
The quotients by the three individual coordinate sign changes
are birational to K3 surfaces.  The quotient correspondences
identify the direct sum of the transcendental rational $H^2$ of
these K3 surfaces with that of the double octic
\cite[Definition~3.1 and Remark~3.2]{Lat19}.
Proposition~\ref{prop:sign} uses the character decomposition over
finite fields of odd characteristic.

\section{A family of geometric genus 144}
\label{sec:144}

\subsection{K3-type summands with nonconstant period}
For the characteristic-zero antecedent, Moonen
\cite[arXiv:1504.05406v2, \S 6.1 and Theorem~6.2]{Moo17}
proves the Tate and Mumford--Tate conjectures for a submotive
$M\subset H^2(X)$ with $h^{2,0}(M)=1$ under the following
hypotheses.  The smooth complex projective $d$-fold $X$ is a fibre
of a smooth projective family with connected fibres over a smooth
connected complex algebraic base.  The projector cutting out $M$
is invariant under monodromy and has the form
$\pi_2\circ\operatorname{cl}(\gamma)\circ\pi_2$ for a rational
codimension-$d$ cycle $\gamma$ on $X\times X$, with $\pi_2$ the
degree-two projector.  The induced variation of $M$ is
non-isotrivial.  Here we study divisor classes on reductions of
K3-type summands at a fixed prime.

Let $S$ be smooth and geometrically connected over a number field, let
$\cX\to S$ be a smooth projective family of surfaces, and let
$\bV\subset R^2f_*\Q$ be a primitive rational polarized subvariation, cut
out by algebraic correspondences, with Hodge numbers $(1,n,1)$ and
nonconstant period.  Choose a $\pi_1$-stable integral lattice in $\bV(1)$,
change the sign of its form so that it has signature $(n,2)$, where $n\ge1$
since the period is nonconstant, and localize at an odd prime $p$ at which
the lattice is self-dual (any odd $p$ prime to its discriminant; in
Theorem~\ref{thm:orth}, the prime of that theorem, where self-duality is
assumed).  This gives a self-dual quadratic space $L$ over $\Z_{(p)}$ of
signature $(n,2)$, with quadratic form $Q(x)=\tfrac12(x,x)$, which is
$\Z_{(p)}$-valued since $p$ is odd.  Let $G$ and $G_0$ be the smooth
$\Z_{(p)}$-group schemes of \cite[arXiv:1212.1243v6, (2.5)]{MP16}; as $L$ is
self-dual, $G=\mathrm{GSpin}(L)$ and $G_0=\mathrm{SO}(L)$
\cite[arXiv:1212.1243v6, Lemma~2.6]{MP16}.  Take $K_p=G(\Z_p)$ and a
sufficiently small $K^p$ with image $K_0^p$, and let
$\mathrm{Sh}_K\to\mathrm{Sh}_{K_0}$ be the corresponding finite \'etale
Galois cover of Shimura varieties over $\Q$.  Then
$\mathrm{Sh}_{K_0,\CC}^{\rm an}=G_0(\Z_{(p)})\backslash X_L\times
G_0(\mathbb A_f^p)/K_0^p$, where $X_L$ is the space of oriented negative
definite planes in $L_{\mathbb R}$, and each algebraic representation $U$ of
$G_0$ gives an algebraic variation $V_\CC(U)$ of $\Z_{(p)}$-Hodge structures
on it \cite[arXiv:1212.1243v6, \S\S 3.1--3.3 and~(3.2.2)]{MP16}.  After
replacing $S$ by a finite \'etale level cover of level prime to $p$, and by
an orientation cover of degree at most two, the monodromy
$\rho:\pi_1(S_\CC,t_0)\to G_0(\Z_{(p)})$ lands in $K_0^p$.  Let $h_t\in X_L$ be
the Hodge structure of $\bV(1)_t$, transported to $t_0$ along a path.
Changing the path by a loop $c$ changes $h_t$ by $\rho(c)$, and
$[\rho(c)h_t,1]=[h_t,\rho(c)^{-1}]=[h_t,1]$.  So $t\mapsto[h_t,1]$ is a
well-defined holomorphic map $S_\CC\to\mathrm{Sh}_{K_0,\CC}$, algebraic by
Borel's theorem \cite[Theorem~3.14, p.~39]{MilSV}, as in~\ref{S:hodge}, and
by the construction of $V_\CC$ it pulls $V_\CC(L)$ back to $\bV(1)$ with its
lattice and Hodge filtration.  Over the pullback of $\mathrm{Sh}_K$, a finite
\'etale cover of $S_\CC$, the Kuga--Satake abelian scheme $\cA_{\rm KS}$ has
$H^1(\cA_{\rm KS})=V_\CC(H)$, where $H=C(L)$ with $G$ acting by left
multiplication, and the idempotent $\pi$ of
\cite[arXiv:1212.1243v6, Lemma~1.4]{MP16} cuts $V_\CC(L)$ out of
$V_\CC(H^{(1,1)})=\End(V_\CC(H))$
\cite[arXiv:1212.1243v6, \S\S 3.4 and~3.10]{MP16}.  Pulling back gives a
rational Hodge isometry
\begin{equation}\label{eq:KS}
\gamma:\bV(1)\xrightarrow{\ \sim\ }\boldsymbol{L}\subset
\End\bigl(H^1(\cA_{\rm KS})\bigr)
\end{equation}
onto the special subvariation.  No condition on $L$ beyond its signature and
self-duality at $p$ is needed here; in particular $L$ need not contain a
hyperbolic plane.  The issue is to make~\eqref{eq:KS} arithmetic.

\begin{lemma}\label{lem:sweep}
In the rational space of a reference fibre, the vectors that become of type
$(1,1)$ at some point of the base after local transport contain the rational
vectors of a nonempty real open set.  In particular finitely many of them
span the whole rational space.
\end{lemma}

\begin{proof}
Choose a point where the differential of the period map is nonzero and a disk
through it on which it stays nonzero, a flat frame, and a nonvanishing local
period vector $\omega(t)$.  The derivative of the period line has a nonzero
$(1,1)$ component, and nondegeneracy of the polarization on the real
$(1,1)$-space gives a real $v_0$ of type $(1,1)$ with $(v_0,\omega'(0))\ne 0$.
The derivative of $(v,\omega(t))$ in $t$ at $(v_0,0)$ is then an isomorphism of
real two-dimensional spaces, and the implicit function theorem gives a real
open neighbourhood of $v_0$ in the real fibre such that each $v$ in it has
$(v,\omega(t(v)))=0$ for some nearby $t(v)$; since $v$ is real this is the
$(1,1)$ condition.  Rational vectors are dense, and a nonempty open set is not
contained in a proper rational subspace.
\end{proof}

The lemma uses a single nonconstant disk, not dominance of the period map.
Choose a rational basis $v_i$ as in Lemma~\ref{lem:sweep}, represented by
transported vectors at points $s_i$; at $s_i$ the vector $v_i$ is a rational Hodge
class of type $(1,1)$, hence a rational combination of divisor classes by the
Lefschetz theorem, and $\gamma(v_i)$ is a rational Hodge endomorphism of the
Kuga--Satake abelian variety.  Multiplying all the $v_i$ by one nonzero
integer, we may assume that each $v_i$ is integral and the class of a
divisor, and that each $\gamma(v_i)$ is integral, hence an actual
endomorphism by~\ref{S:hodge}.  Over a
finitely generated field containing all these data, an arithmetic conjugate of
the geometric $\ell$-adic comparison carries each specified divisor class to
the specified endomorphism class at $s_i$, and both comparisons are maps of
geometric local systems; transporting back along the chosen paths shows they
agree on every $v_i$, hence agree.  For fixed-prime applications we need the
period map over an unramified arithmetic base, and the following descent
gives it.

\begin{proposition}\label{prop:descent}
Suppose in addition that the integral lattice in $\bV(1)$ is preserved
arithmetically at all primes in characteristic zero, that it carries a
compatible orientation and prime-to-$p$ level used to define the orthogonal
period map, and that the complex comparison is an integral isometry.  Then the
marked orthogonal period map and its integral \'etale comparisons descend to
the field $K$ of these data.
\end{proposition}

\begin{proof}
Let $\sigma\in\Aut(\CC/K)$ and conjugate the period map and its \'etale
comparisons.  At each conjugate point $s_i^\sigma$ the conjugate comparison
sends the rational divisor vector $v_i^\sigma$ to a rational endomorphism
vector of the conjugate Kuga--Satake fibre, which lies in the rational special
subspace because its \'etale realization does.  The conjugates of the chosen
paths are \'etale paths $\gamma_i^\sigma$ from the conjugate base point to
$s_i^\sigma$, not necessarily topological ones, and the $\ell$-adic
transports of the $v_i^\sigma$ along them span the reference $\ell$-adic
space, being the conjugates of a spanning set.  Fix an auxiliary prime $\ell$
and an integral lattice; the $v_i$ are integral by the choice made before the
proposition, so a determinant of these transports is a nonzero $\ell$-adic
integer, hence nonzero modulo $\ell^n$ for some $n$.  Transport modulo $\ell^n$ along an \'etale path
depends only on its image in the finite groupoid of a finite \'etale cover
trivializing the lattice modulo $\ell^n$.  By the comparison of the
topological and \'etale fundamental groupoids (Riemann existence), every such
image is the image of a topological path; so there are topological paths
$\delta_i$ from the base point to $s_i^\sigma$ inducing the same transports
modulo $\ell^n$.  The Betti transports of the integral vectors $v_i^\sigma$
along the $\delta_i$ are integral vectors whose determinant is nonzero
modulo $\ell^n$, hence nonzero.  These transported vectors are then
rational Betti vectors forming a basis, their images on the special side
are rational, and the comparison on this basis is the same at every auxiliary
prime.  This gives one rational flat Betti isometry for the conjugate period
map, integral because all its finite-prime lattice maps are.  It is Hodge: the
flat maps form a Hodge structure by the theorem of the fixed part; at each
$s_i^\sigma$ the value on $v_i^\sigma$ has type zero, as does the input, so
every component of nonzero Hodge type kills the transported inputs, which
span, and vanishes.  So the conjugate comparison is an integral Hodge
isometry with the prescribed level and orientation, and the description of
the marked period map by its Hodge line and level identifies the conjugate
period map with the original.  The orientation can be imposed by a finite
\'etale double cover if needed; in the projector examples below the
determinant characters at the auxiliary primes agree, by the common
characteristic polynomial of the action on the projected cohomology.
\end{proof}

This descent does not use the absolute irreducibility of the monodromy, and
is designed for summands whose monodromy has a large centralizer.

\begin{lemma}\label{lem:spin}
At a point over a finite field of the integral spin Shimura variety, the
multiplicity of roots of unity among the eigenvalues of Frobenius on the
standard special representation is the same for every realization prime,
including the crystalline one.
\end{lemma}

\begin{proof}
The abelian variety has one rational characteristic polynomial of Frobenius
on first \'etale and crystalline cohomology \cite[Theorem~1, p.~74]{KM74},
where in the crystalline case Frobenius means the linear power
$\Phi=\varphi^a$ of the semilinear Frobenius $\varphi$, with $p^a$ the order of
the field of definition; $\Phi$ is the crystalline realization of the
Frobenius endomorphism $\pi$.  Frobenius is semisimple on the rational
cohomology in every realization, since $\Q[\pi]$ is a product of fields
\cite[\S 2, p.~138, and Theorem~2(a)]{Tate66} and each realization of $\pi$
satisfies its minimal polynomial.  The special representation and the
Clifford tensors are Frobenius-stable.  Let $L$ have rank $N$ and $r=\lfloor N/2\rfloor$.  In a
split maximal torus, the eigenvalues on the standard representation have the
form $t_1^{\pm1},\dots,t_r^{\pm1}$, together with $1$ if $N$ is odd, and the
weights on the Clifford realization are, up to a common scalar $\lambda$ and a
common multiplicity $c$, the products $\lambda\prod_{i\in I}t_i$,
$I\subset\{1,\dots,r\}$.  So all $t_i$ lie in the group $\Gamma$ generated by
the abelian eigenvalues.  After raising Frobenius to a power killing the
torsion of $\Gamma$, the group is free of finite rank; fix a translation
invariant total order and replace each $t_i$ by $t_i^{-1}$ if necessary so that
$t_i\ge 1$.  If $s$ of the $t_i$ equal $1$, the multiplicity of the least
abelian eigenvalue is $c\,2^s$, since a subset product with a strictly positive
factor is not the identity.  So the abelian characteristic polynomial
determines $s$, and the invariant dimension on the standard representation is
$2s+(N\bmod 2)$, the same in every realization.  In the crystalline
realization this applies to $\Phi$, and a vector is fixed by a power of
$\varphi$ exactly when it is fixed by a power of $\Phi$.
\end{proof}

\begin{theorem}\label{thm:orth}
Let $p\ge 5$ and assume Hypothesis~\ref{hyp:shimura} at $p$.  Let
$\cX\to\mathcal S$ be a smooth projective family of surfaces over a smooth
geometrically connected base over an unramified discrete valuation ring of
mixed characteristic $(0,p)$ coming from a number field, and let $\bV$ be a
primitive polarized K3-type summand with nonconstant period, cut out by
algebraic correspondences.  Suppose:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\bV$ has an arithmetic integral lattice with coherent orientation and
level as in Proposition~\ref{prop:descent}, self-dual at $p$, whose
prime-to-$p$ realizations extend as lisse lattices over $\mathcal S$;
\item under identification at a base point, the geometric monodromy of the
special fibre has no finite-orbit vectors outside the finite-orbit subspace
of the characteristic-zero geometric monodromy.
\end{enumerate}
Then at every point of the special fibre over a finite field, the periodic
classes in the summand $\bV$ are classes of divisors.
\end{theorem}

The divisor assertion on the finite-field fibres also follows from
\cite[Theorem~1.1]{OpenAITate} by applying the algebraic projector.

\begin{proof}
Proposition~\ref{prop:descent} gives the orthogonal period map over the
generic fibre, at the finite prime-to-$p$ level of that proposition.  To
extend it, let $\bar s$ be a geometric point over a closed point of the
special fibre of $\mathcal S$ (\'etale neighbourhoods of these, with the
generic fibre, cover $\mathcal S$, as the special fibre is Jacobson) and
let $R$ be the strict henselization of $\mathcal S$ at $\bar s$.  Over $R$ the prime-to-$p$ lattices, which are lisse by~(i), are
constant, so they are trivialized compatibly, and the generic period map over
$\Spec R[1/p]$ lifts to the whole prime-to-$p$ level tower, the levels being
frames of the standard lattice.  The ring $R$ is regular, of dimension at least two since the period is
nonconstant, and faithfully flat over $\Z_{(p)}$, being a domain in whose
maximal ideal $p\neq0$ lies.  The ring $R/pR$ is regular, and so are its
localizations and their completions.  Hence for every point $x$ of
$\Spec R/pR$ of codimension at least two in $\Spec R$, the complete local
ring $\widehat{\cO}_x$ is regular, of dimension at least two, faithfully
flat over $\Z_{(p)}$, and $p\notin\widehat{\mathfrak m}_x^2$, so a fortiori
$p\notin\widehat{\mathfrak m}_x^{\,p}$.  By
\cite[arXiv:1212.1243v6, Theorem~2.14(2)]{MP16} each such
$\widehat{\cO}_x$ is quasi-healthy, so $\Spec R$ is locally healthy in the
sense of \cite[arXiv:1212.1243v6, Definition~2.12]{MP16}.  The integral
canonical models of Hypothesis~\ref{hyp:shimura}(a), for a self-dual
lattice, are smooth integral canonical models of the prime-to-$p$ towers
\cite[arXiv:1212.1243v6, Theorem~4.4]{MP16}; by definition they have the
extension property for regular, locally healthy $\Z_{(p)}$-schemes
\cite[arXiv:1212.1243v6, Definitions~4.2 and~4.3]{MP16}, so the lifted map
extends over $\Spec R$.  Project
it to the finite level.  The integral model at finite level is of finite
presentation, so the projected map is defined over some \'etale
neighbourhood of $\bar s$, on which it extends the generic period map.  These
extensions are unique, since the model is separated and $\mathcal S$ is flat
over the discrete valuation ring with dense generic fibre; so they agree on
overlaps and descend and glue to an extension over $\mathcal S$.  Pulling
back the integral spin cover gives the integral Kuga--Satake realization
with its \'etale comparisons.

Let $a$ be a nonzero special endomorphism at a point of the special fibre
of the spin base, of relative dimension $d$; the zero endomorphism has zero
class.  Its norm is positive
\cite[arXiv:1212.1243v6, Lemma~5.12]{MP16}, in particular nonzero, so
Hypothesis~\ref{hyp:shimura}(b) applies: the completed local ring of its
deformation locus is the quotient of that of the base, a regular local ring
of dimension $d+1$, by an ideal generated by at most one element.  By
Krull's principal ideal theorem every minimal prime over that ideal has
height at most one, so every irreducible component has dimension at least
$d$.  If the special-fibre locus has dimension at most $d-1$ at $a$,
the argument of Lemma~\ref{lem:eqbound}(b) with $m=1$ gives a characteristic
zero generization, where $a$ maps under~\eqref{eq:KS} to a rational class of
type $(1,1)$, a divisor, whose specialization is algebraic.  Otherwise $a$
lies on a component of dimension $d$ of the special-fibre locus, which then
dominates the base, and at its geometric generic point the special class has
a finite orbit under geometric monodromy.  Let $\bV_0$ be the finite-orbit
part of the characteristic-zero summand; after a finite level it is a Hodge
subvariation, of type $(1,1)$ because a summand containing the holomorphic line
would make the period constant.  By hypothesis~(ii) the class lies in $\bV_0$.
This subspace is arithmetic, being the maximal finite geometric-orbit subspace
and hence preserved by the arithmetic group normalizing geometric monodromy,
so it gives a lisse subspace over the mixed-characteristic base.  Its values
in characteristic zero fibres are Hodge classes of type $(1,1)$, hence
algebraic; at a closed point of the special fibre, lift to a characteristic
zero trait (by smoothness, after a residue extension), on whose generic fibre
the subspace is algebraic, and specialize.  So every special endomorphism has
an algebraic class.  By Lemma~\ref{lem:spin}, Hypothesis~\ref{hyp:shimura}(c)
applies, so special endomorphisms span the periodic part; averaging removes
the finite extension.
\end{proof}

\begin{lemma}\label{lem:pencil}
Condition~\textup{(ii)} of Theorem~\ref{thm:orth} holds if there is a pencil
$\mathcal C=\PP^1_\cO\setminus\mathcal D\to\mathcal S$, with $\mathcal D$
finite \'etale with disjoint geometric sections after an unramified
extension, such that the complex monodromy of the pencil is the whole
geometric monodromy of the parameter space and the local monodromies of the
prime-to-$p$ lattice at the punctures have order prime to $p$.
\end{lemma}

\begin{proof}
Take a finite quotient of the lattice and its covering of $\mathcal C$, which is
\'etale over the open mixed-characteristic curve.  At a boundary point the
inertia has order prime to $p$; after the corresponding prime-to-$p$ root
cover of a local boundary coordinate the normalization is unramified in
codimension one, hence \'etale by purity, so the compactified covering is
smooth over the discrete valuation ring with relatively \'etale boundary,
locally of the form $t=u^e$ with $p\nmid e$ (the tame form of Abhyankar's
lemma).  The sets of connected components of the geometric generic and
special fibres of this smooth proper compactification agree, and removing the
boundary does not disconnect a geometric curve component, so the monodromy
orbits on each finite covering agree on the two fibres.  Applying this to frame
coverings and passing to the limit gives the assertion.
\end{proof}

\subsection{Double covers of a ruled surface over an elliptic curve}
Let $E_0$ be an elliptic curve with origin $O$, $p\ge 5$, $M=\cO_{E_0}(O)$,
$R=\PP^1\times E_0$, $L=\cO_{\PP^1}(2)\boxtimes M$, and $s\in H^0(R,L^2)$ with
smooth zero divisor; let $X\to R$ be the double cover $w^2=s$, and
\begin{equation}\label{eq:X6}
X_6=X\times_{E_0,[6]}E_0 ,
\end{equation}
a smooth double cover of $R$ with defining bundle
$L_6=\cO_{\PP^1}(2)\boxtimes[6]^*M$, the base change being \'etale of degree
$36$.

\begin{theorem}\label{thm:ruled2}
Assume Hypothesis~\ref{hyp:shimura} at $p\ge 5$.  Then $X_6$ satisfies the
Tate conjecture, and so do $X$ and the intermediate pullbacks by subgroups of
$E_0[6]$.  Moreover $p_g(X_6)=36$.
\end{theorem}

The divisor assertions are special cases of \cite[Theorem~1.1]{OpenAITate}.

\begin{proof}
\emph{Decomposition.}  Lift $E_0$ and $O$ to a good model over an unramified
local ring of a number field, extended unramifiedly so that the six-torsion
is rational, and work on the space of sections with smooth zero divisor with
this curve fixed.  The group $G=E_0[6]\simeq(\Z/6)^2$ acts on $X_6$ by
translation on the source of $[6]$, and inversion on $E_0$ lifts, since $M$
is symmetric and every section of $M^2=\cO(2O)$ is inversion invariant;
conjugation by it inverts $G$, giving an action of $G\rtimes\langle\iota\rangle$,
besides the covering involution.  The holomorphic two-forms of $X_6$ are
anti-invariant for the covering involution and form
\begin{equation}\label{eq:pg36}
H^0\bigl(E_0,\omega_{E_0}\otimes[6]^*M\bigr),
\end{equation}
of dimension $\deg[6]^*M=36$, and each character of $G$ occurs exactly once,
by the decomposition of $[6]_*\cO_{E_0}$ into the degree-zero line bundles
$P$ and $h^0(M\otimes P)=1$.  For a real character the rational idempotent
has $h^{2,0}=1$.  A nonreal character $\chi$ has order three or six, so its
rational orbit is $\{\chi,\bar\chi\}$, with rational idempotent
$e_{\{\chi,\bar\chi\}}$; the involution $\iota$ exchanges the two holomorphic
lines, so the projectors
\begin{equation}\label{eq:dihedral}
e_{\{\chi,\bar\chi\}}\tfrac{1+\iota^*}{2},\qquad
e_{\{\chi,\bar\chi\}}\tfrac{1-\iota^*}{2}
\end{equation}
each have $h^{2,0}=1$.  These projectors are self-adjoint with denominators
supported on $2$ and $3$, so on the unimodular lattice modulo torsion they
give orthogonal summands that are self-dual at $p\ge 5$.  The invariant part
of the covering involution is pulled back from $R$ and is algebraic.  So the
complement is a sum of primitive polarized K3-type summands.

\emph{Nonconstancy.}  Choose a basis $a,b$ of $H^0(E_0,M^2)$ with disjoint
simple zeros, and consider over $\CC$ the member $s_0=ax^4+by^4$, which is
smooth (along a zero of one coefficient the derivative in the elliptic
direction is nonzero at the possible multiple point of the binary quartic, and
elsewhere the quartic has simple roots), and the deformation $h=ax^2y^2$.
For a smooth double cover $\pi:Z\to R'$ of a smooth
projective complex surface, write $D=(s=0)$ for the smooth branch divisor,
$L^{\otimes2}=\cO_{R'}(D)$ for the defining square and
$A=K_{R'}\otimes L$.  The anti-invariant pieces of types
$(2,0)$ and $(1,1)$ are
\[
 H^0(R',A),\qquad
 H^1(R',\Omega^1_{R'}(\log D)\otimes L^{-1})
\]
by \cite[Lemma~3.16(d)]{EV92}.  Consider the sequence
\[
 0\longrightarrow T_{R'}(-\log D)\longrightarrow T_{R'}
   \longrightarrow\cO_D(D)\longrightarrow0 .
\]
The last arrow differentiates a local equation modulo that
equation.  For $s+\varepsilon h$, $\varepsilon^2=0$, choose
local vector fields $\xi_i$ with $\xi_i(s)=h\bmod s$, possible
by smoothness.  In a local frame the change of base coordinates
by $\varepsilon\xi_i$ and the change
$w\mapsto w(1+\varepsilon(\xi_i(s)-h)/(2s))$ identify the
perturbed cover with the original one.  On overlaps the
infinitesimal differences are invariant lifts of the logarithmic
fields $\xi_i-\xi_j$, up to the choice of boundary sign.
Indeed, for $s=u$ and $u=w^2$ the invariant lift sends
$u\partial_u$ to $(w/2)\partial_w$ and fixes the tangential
coordinate field.  This gives the boundary of $h|_D$ as the
Kodaira--Spencer class in the invariant part
(see also \cite[\S 2, (2.1) and Propositions~2.1--2.2]{CvS03}).

Infinitesimal variation is cup product and contraction with this
class \cite[Proposition~1.2 and (3.1)--(3.2)]{Par98}.
In coordinates $u,v$ the anti-invariant top form is locally
a multiple of $w(du/u)\wedge dv$.  Thus contraction by the
invariant lift is precisely logarithmic contraction downstairs,
\[
 T_{R'}(-\log D)\otimes A
   \simeq\Omega^1_{R'}(\log D)\otimes L^{-1},
 \qquad A=\det\Omega^1_{R'}(\log D)\otimes L^{-1}.
\]
Multiplication by $\alpha\in H^0(R',A)$ carries the normal
sequence to its tensor product with $A$.  By naturality of the
boundary, variation evaluated at $\alpha$ is therefore the
boundary of $\alpha h|_D$ in that tensor product, up to sign.

Apply this to the pullback $R'=\PP^1\times E_0$ on the source
of $[6]$.  Put $N=[6]^*M$, $a'=[6]^*a$, $b'=[6]^*b$,
$s'_0=a'x^4+b'y^4$ and $h'=a'x^2y^2$.  Here $D=(s'_0=0)$ and,
after choosing an invariant differential on $E_0$,
$A=K_{R'}\otimes L_6\simeq\cO_{\PP^1}\boxtimes N$.
Suppose the boundary of $\alpha h'|_D$ vanishes for some
$0\ne\alpha\in H^0(E_0,N)$.  Exactness gives a section
$\xi\in H^0(R',T_{R'}\otimes A)$ with normal image $\alpha h'|_D$.

Work over $K=\CC(E_0)$ in a rational frame of $N$.  The whole
generic branch fibre lies in the chart $z=x/y$ and has equation
$f=a'z^4+b'=0$, with $a'b'\ne0$.  By the product splitting of
$T_{R'}$ and regularity on $\PP^1_K$, the two components of $\xi$
in this frame are $P(z)\partial_z$ and $\beta\partial_e$, where
$\deg P\le2$, $\beta\in K$ and $\partial_e$ is a nonzero invariant
vector field on $E_0$ acting on coefficients.  The normal equality
in $K[z]/(f)$ reads
\[
 \alpha a'z^2 =
 4a'z^3P(z)+\beta\bigl((\partial_e a')z^4+\partial_e b'\bigr).
\]
Indeed, differentiating a change of frame contributes a multiple of
$f$ in addition to the change of frame of the normal section.
Since $z^4=-b'/a'$, the right side belongs to the span of
$1,z,z^3$.  The four powers $1,z,z^2,z^3$ form a basis and
$\alpha a'\ne0$, a contradiction.  Thus this one deformation acts
injectively on the holomorphic two-forms.  The flat projectors
commute with infinitesimal variation, so the period of every
indicated K3-type summand is nonconstant.

\emph{The pencil.}  Work first over either algebraically closed
fibre.  Write $\lambda:E_0\to\PP^1$ for the map of $|2O|$ and
choose coordinates $\mu=a/b$ on its target with $\infty$ outside
the four branch values $B$.  Write $s=q_1a+q_2b$, with $q_i$
binary quartics.  The divisor is pulled back from the curve
$\Gamma$ of bidegree $(4,1)$ given in this chart by
$q_1(t)\mu+q_2(t)=0$.  With no common root this is a graph,
and its pullback is smooth precisely when every
$q_\beta=\beta q_1+q_2$, $\beta\in B$, has simple roots.
A common linear factor gives a vertical line meeting the residual
curve, or a multiple line, hence a singular pullback.  Thus the bad
set in the affine coefficient space has reduced support given by
\[
 \operatorname{Res}(q_1,q_2)\prod_{\beta\in B}
                      \operatorname{Disc}(q_\beta)=0.
\]
Each factor has irreducible zero set.  Indeed, marking a common
root, or a double root of $q_\beta$, imposes two independent
linear conditions for each marked point of $\PP^1$.  These
incidences are vector bundles over $\PP^1$ with closed images
under projection, generically with a unique marked point as
seen below.

At a general resultant point write $q_i=l g_i$ with $l$ linear
vanishing at $t_0$.  The cubics $g_i$ are coprime and nonzero
at $t_0$, $q_1$ is squarefree, and each $\beta g_1+g_2$ is
squarefree and nonzero at $t_0$.  These are simultaneous dense
open conditions since each combination ranges over all cubics.
The residual graph meets $t=t_0$ transversely at
$\mu_0=-g_2(t_0)/g_1(t_0)\notin B$.  Its pullback is smooth, and
the crossing lifts \'{e}tale locally to exactly two nodes on $R$.
In local coordinates the equation at either is a unit times $uv$,
where $u=t-t_0$ and $v$ cuts out the residual graph.  Varying
$q_2$ by $\varepsilon r$ with $r(t_0)\ne0$ adds a nonzero
constant modulo $(u,v)$ to first order at each node.
The product formula for the resultant over the simple roots of
$q_1$ shows that precisely one factor vanishes and has nonzero
derivative in this direction.

At a general point of the $\beta$-discriminant take $q_\beta$
with one double root $t_0$ and two other simple roots.  Choose
$q_1$ general and coprime to $q_\beta$.  Each
$q_\gamma=q_\beta+(\gamma-\beta)q_1$ for $\gamma\ne\beta$ is
then squarefree, since it ranges over all quartics.  In completed
local coordinates $\mu-\beta=\nu^2$ at the ramification point,
the pullback has equation
\[
 \nu^2=-q_\beta(t)/q_1(t)=u^2 c(u),\qquad
 u=t-t_0,\quad c(0)\ne0 .
\]
This is its only node.  The variation above changes the right
side at $u=0$ to first order by $-r(t_0)/q_1(t_0)\ne0$.
To see simplicity of the discriminant, factor off the two
simple roots by Hensel's lemma in the deformation parameter,
using a chart with all roots finite.  The remaining monic factor
$u^2+A_1u+A_0$ has both coefficients zero initially and
$A_0$ has nonzero derivative.  Its discriminant $A_1^2-4A_0$
therefore has a simple zero, and the other discriminant and
resultant factors are units.

The five hypersurfaces are thus distinct and generically reduced.
At each node the first-order smoothing functional vanishes on
the tangent space of its hypersurface.  Indeed, the marked simple
common root moves by solving $q_1(t)=0$, or the marked double
root moves by solving $q_\beta'(t)=0$ in a local chart, and the
node persists along that hypersurface.  The nonzero functional
computed above therefore detects every transverse direction.
The same parameter smooths each node transversely, with no claim
of independent parameters.  Pullback by $[6]$ is \'{e}tale of
degree $36$ for $p\ge5$, giving respectively $72$ and $36$
disjoint nodes.

The excluded closed subsets and the pairwise intersections have
codimension at least two in coefficient space.  A general affine
line avoids them, is transverse on the smooth loci and has smooth
direction at infinity.  Indeed, lines meeting a codimension-two
set form a family of smaller dimension, as do lines through a
smooth boundary point in a tangent direction when that point
varies.  Choose such a line over a finite residue extension.
After unramified extension choose coordinates and lift the line
with general characteristic-zero fibre, possible since lifts of
the coefficients in their residue classes are Zariski dense.
The four branch values lift disjointly by \'{e}taleness of the
two-torsion.  The displayed product restricted to the line has
unit leading coefficient by the choice of direction and squarefree
reduction by transversality.  Its zeros therefore form a finite
\'{e}tale divisor disjoint from infinity.

By the theorem of Zariski in the form of Hamm and L\^e
\cite[(0.1.2), Th\'eor\`eme~(0.2.1)(a) and (0.3)]{HL73}, applied to the
complement in projective space of the closure of the bad set together with
the hyperplane at infinity, for a line in a nonempty Zariski open set of
lines the fundamental group of the line minus the bad set surjects onto that
of the complement of the bad set in the affine coefficient space; so the
punctured complement of our line has the whole complex monodromy of the
parameter space.  At the punctures the smoothing of a node on the branch curve
is the smoothing of an ordinary double point of the surface, with
Picard--Lefschetz reflection; the nodes in each degeneration are disjoint, so
the local monodromy has order at most two, and at infinity there is at most
the scalar twist of the double cover, also of order two.  The punctures stay
distinct modulo $p$ by transversality, so the puncture divisor with infinity is
relatively \'etale, and all inertia orders are prime to $p\ge 5$.
Lemma~\ref{lem:pencil} gives hypothesis~(ii) of Theorem~\ref{thm:orth}.

\emph{Completion.}  Condition~(i) holds: the projectors and self-duality were
shown above, the prime-to-$p$ lattices extend over the smooth family, and the
determinant characters agree across realization primes because the traces of
Frobenius powers on the images of the self-adjoint rational group-algebra
projectors are given by the ordinary trace formulas with the projector
inserted.  The common orientation and the level of
Proposition~\ref{prop:descent} are imposed by passing to a finite \'etale
cover of the parameter space after the pencil comparison; this does not
affect hypothesis~(ii), since a vector has a finite orbit under a group
exactly when it has one under a subgroup of finite index.
Theorem~\ref{thm:orth} applies to each K3-type summand, and the
invariant part is algebraic, so $X_6$ satisfies the Tate conjecture.  For an
intermediate pullback, and for $X$ itself, the map from $X_6$ is generically
finite after a constant extension, and pull-push gives the Tate conjecture
there.  Finally $p_g(X_6)=36$ by~\eqref{eq:pg36}.
\end{proof}

\subsection{Cyclic covers of ruled surfaces with potentially constant primitive Jacobian}

\begin{proposition}\label{prop:constant}
Over a finite field $k$, let $f:X\to C$ be a fibration of a
smooth projective surface over a smooth projective curve.  Let $e$
be a rational fibrewise projector on the smooth generic part,
zero on $H^0$ and $H^2$ of the fibre.  Suppose that after a
finite extension of $k(C)$ the corresponding Jacobian factor
is isogenous to an abelian variety $B$ over $\kbar$.
On a nonempty affine open $V\subset C$ where $f$ is smooth put
$\mathcal L=R^1f_*\Ql|_V$ and $\mathcal L_e=e\mathcal L$,
shrinking so that the projector is defined there.
Use geometric cohomology.  Every $\xi\in H_X^{\per}$ such that
\[
 \xi|_{X_V}\in H^1(V,\mathcal L_e)(1)
       \ \subset\ H^2(X_V,\Ql(1))
\]
via Leray is algebraic.  In particular every global rational
projector on $X$ compatible on $V$ with the fibrewise action
on Leray satisfies the Tate conjecture on its image.
\end{proposition}

On the indicated projector summand the divisor assertion also follows from
\cite[Theorem~1.1]{OpenAITate}.

\begin{proof}
All data may be taken over a finite extension of the constants,
which preserves periodicity.  Since the geometric affine curve
$V$ has $\ell$-cohomological dimension at most one, Leray gives
\[
 0\longrightarrow H^1(V,\mathcal L)(1)
 \longrightarrow H^2(X_V,\Ql(1))
 \longrightarrow H^0(V,R^2f_*\Ql)(1)\longrightarrow0 .
\]
The inclusion of $\mathcal L_e$ splits by $e$.  Compatibility
means that restriction intertwines the actions and that the
action over $V$ preserves this sequence and induces the
fibrewise actions on the two ends.  A periodic vector fixed
by such a global projector has zero image
on the right, and in the left term it is fixed by $e$.
This proves the last assertion from the first.

Choose a finite extension of $k(C)$ giving the isogeny and a
base point of the generic curve, and write $C'\to C$ for the
corresponding map of smooth projective curves.  Desingularize the reduced projective surface components
of $X\times_C C'$ dominating $C'$ \cite[p.~151 and \S~1]{Lip78}.
They are excellent surfaces over a perfect field, so normalization
and point blowups give projective resolutions $X'$ that are
unchanged over a smaller smooth open.  Composition with the
projection gives the generically finite morphism $g:X'\to X$.
Over a smaller affine open $U\subset C'$ above $V$ this is
the smooth base change of the family, denoted $f':X'_U\to U$.
In case of several geometric components take the extension
to separate them, choose a point on each, and use the product
of their Jacobians and the disjoint union of models.

Composing Abel--Jacobi with a homomorphism to $B$ gives,
after shrinking $U$, a map $h:X'_U\to B$ whose pullback
identifies the constant sheaf $H^1(B,\Ql)$ with the pullback
of $\mathcal L_e$ inside $R^1f'_*\Ql$.  Indeed under the
Abel--Jacobi identification take the idempotent on the
Jacobian acting by pullback as $e$ on $H^1$.  Project to its
image in the isogeny category, compose with an isogeny to $B$
and clear denominators.  Equivalently, for a factor given
as an inclusion on $\Pic^0$, dualize that inclusion and use
a polarization.  The identification on the geometric generic
stalk gives the assertion for lisse sheaves.

By functoriality of Leray, $g^*\xi|_{X'_U}$ is the pullback
under $(f',h)$ of a unique mixed class
\[
 \gamma\in H^1(U,\Ql)\otimes H^1(B,\Ql)(1).
\]
Indeed the map on this term is the split inclusion just
described followed by the Leray injection.  Thus $\gamma$
is periodic.  Localization embeds $H^1(U)/H^1(C')$ into
$\bigoplus_{s\in C'\setminus U}\Ql(-1)$ over $\kbar$.
After tensoring with $H^1(B)(1)$ this boundary term has
weight one, hence no periodic vector.  Consequently
$\gamma$ comes from a periodic class in
$H^1(C')\otimes H^1(B)(1)$.  By~\ref{S:tate} over a finite
extension fixing the class, it is a $\Ql$-linear combination
of mixed divisor classes on $C'\times B$.  Explicitly the
mixed space identifies with
$\Hom(V_\ell\operatorname{Jac}(C'),V_\ell B^\vee)$ by
duality, and the homomorphisms give divisors by pulling
back the normalized Poincar\'e bundle on $B^\vee\times B$
along the product of $C'\to\operatorname{Jac}(C')\to B^\vee$
and $1_B$.  Choose the Abel--Jacobi base point after a finite
constant extension.  Normalization at the two origins removes
the pure K\"unneth components.

Pull these line bundles back to $X'_U$ and close representing
divisors on $X'$.  The difference from $g^*\xi$ restricts to
zero, hence is a combination of the components of excluded
fibres by localization and purity.  Indeed one can first
remove their finitely many singular and intersection points,
which have no degree-two cohomology with support, and then
apply divisor purity to the disjoint smooth parts of the
reduced components.  Finally $g_*g^*\xi=(\deg g)\xi$
by~\ref{S:lef}, also for inseparable degree, so $\xi$ is
algebraic.  For a global algebraic projector one may project
the resulting divisor classes as well.

More generally, the closure in $X\times_C X$ of a relative
correspondence inducing $e$ takes periodic classes to algebraic
classes.  Its action restricts to the relative action over
$V$ by proper base change, and on the Leray terms it acts by
the indicated fibre maps, by functoriality of pullback, cup
product with the relative cycle class and proper pushforward.
Given a periodic class, first subtract a divisor class with
the same fibre degrees.  Indeed the right term of the exact
sequence consists of degrees constant on each monodromy orbit
of geometric fibre components.  Each orbit gives an open and
closed part of the smooth family by the finite \'etale scheme
of connected components.  On that part a relatively ample
divisor has constant positive degree on the orbit.  Closing
these divisors on $X_{\kbar}$ and taking $\Ql$-linear
combinations gives the required correction, itself periodic.
The corrected class lies on restriction in the left term, so
its image restricts into $H^1(V,\mathcal L_e)(1)$ and the
first assertion applies.  The correspondence preserves the
divisor span.  No idempotence of the closure is needed.
\end{proof}

\begin{theorem}\label{thm:constantJ}
Let $R\to C$ be a geometrically ruled surface over a finite field, let
$r\in\{3,4,6\}$ with $p\nmid r$, and let $X$ be a smooth cyclic cover of $R$
of degree $r$ given by a line bundle $L$ of degree one on a ruling fibre and a
section of $L^r$ with smooth zero divisor.  Then the primitive order-$r$
summand of $H^2(X)$ satisfies the Tate conjecture.  For $r=3$ so does $X$.
\end{theorem}

The divisor assertions for the summands and for the whole degree-three
cover also follow from \cite[Theorem~1.1]{OpenAITate}.

\begin{proof}
Choose a generator $\delta:w\mapsto\zeta_r w$ of the deck
group over $\kbar$ in a local trivialization of $L$.
On the complete surface use the rational correspondence
\[
 e_r=\prod_{\substack{q\mid r\\q\ {\rm prime}}}
 \left(1-\frac1q\sum_{j=0}^{q-1}
                (\delta^{jr/q})^*\right).
\]
Each average projects to invariants of the unique subgroup
of order $q$.  The averages commute.  On a character with
exponent $m$ the $q$-factor is zero if $q\mid m$ and one
otherwise, so the product selects exactly the characters
of order $r$.  Thus $e_r$ is an
idempotent independent of the generator, and Frobenius
preserves it.  The graphs defining it are over $C$, so its
action commutes with restriction and with Leray.  On smooth
geometrically connected fibres it kills $H^0$ and $H^2$,
and on $H^1$ it gives the primitive Jacobian projector.
In particular $e_4=(1-(\delta^2)^*)/2$.

First suppose that the generic branch divisor is geometrically
reduced.  After a finite extension of the function field and a
choice of coordinate it consists of $r$ distinct finite points
of a projective line, and the generic fibre has equation
$w^r=\prod_{i=1}^r(x-a_i)$.  The simple zeros give full
inertia, hence geometric connectedness. On its primitive characters,
with exponents $1$ and $r-1$, the holomorphic eigenforms $x^i\,dx/w^j$ give
dimensions $0$ and $r-2$: one embedding of the imaginary quadratic field is
entirely of type $(1,0)$ and its conjugate entirely of type $(0,1)$.  So over
the complex configuration space the primitive variation has constant Hodge
filtration in the flat splitting, its integral monodromy preserves a definite
form and is finite, and the polarized primitive factor of the Jacobian is
constant up to finite monodromy.  To use this in every tame characteristic,
note that the relative Jacobian of the universal smooth cyclic curve carries
the projector $e_r$; an integer multiple supported on $r$ defines the
primitive factor as an abelian scheme up to an isogeny of degree prime to $p$.
Take the configuration of this particular generic fibre over
$K=\overline{k(C)}$ and a fixed configuration over $\kbar$
viewed over $K$.  Lift both over $W(K)$, keeping the points
distinct.  Over an algebraic closure of the fraction field the
two primitive factors are isogenous by the characteristic-zero
constancy just proved.  Indeed descend both configurations
to a finitely generated field and embed it in $\CC$.  For a
complex isogeny and an inverse up to an integer $n$, the two
graph polynomials and the equations for the composites to
equal $[n]$ define a nonempty finite-type parameter scheme
over that field, as in Lemma~\ref{lem:eqbound}(c).  A closed
point gives such maps over an algebraic extension.
Over a finite extension the isogeny and an inverse up to an
integer extend across the good-reduction trait by the extension
argument of Lemma~\ref{lem:eqbound}(c).  Their compositions
remain multiplication by that integer, so specialization gives
an isogeny over $K$.  It descends to a finite extension of
$k(C)$ by finite presentation.  Thus
Proposition~\ref{prop:constant} applies to the global $e_r$.

If the generic branch divisor is not geometrically reduced, let $Q$ be a
component of it, a closed point of the generic ruling fibre, whose residue
field is not separable over $k(C)$; its inseparable degree is a power
$p^e>1$, so $p\le\deg Q\le r$.  As $p\nmid r$ and $r\in\{3,4,6\}$, this forces
$(r,p)=(3,2)$, $(4,3)$ or $(6,5)$, so $p=r-1$ and $2p>r$; hence $\deg Q=p$, the
residue field of $Q$ is purely inseparable of degree $p$, and the branch
divisor is $Q+Q'$ with $Q'$ a rational point.  Let $K'$ be a finite extension
of $k(C)$ containing the residue field of $Q$.  Over $K'$ the branch divisor
is $pP_1+P_2$ with $P_1\ne P_2$ rational, and in a coordinate $x$ on the
ruling fibre with $P_1=0$ and $P_2=\infty$ the generic fibre of the cover has
the equation $w^r=cx^p$, $c\in K'^\times$.  Choose integers $\alpha,\beta$
with $\alpha p+\beta r=1$ and put $t=w^\alpha x^\beta$.  Then $t^r=c^\alpha x$
and $t^p=c^{-\beta}w$, so the function field of the cover over $K'$ is
$K'(t)$.  Thus the function field of $X$ embeds in that of $C'\times\PP^1$,
where $C'$ is the smooth projective curve with function field $K'$, and $X$
admits a dominant rational map from $C'\times\PP^1$.  Over the field of
constants of $K'$, $X$ therefore satisfies the Tate conjecture
by~\ref{S:K3} and Remark~\ref{rem:basic}(c), and so does its primitive
summand, $e_r$ being a combination of graphs of automorphisms.  In either case, for $r=3$ the
invariant part of $H^2(X)$ is pulled back from the ruled surface,
by~\eqref{eq:transfer}, and there is no other nontrivial rational
character.
\end{proof}

For four distinct complex branch points, moving one to infinity gives
the Clover family.  Torres-Teigell and Zachhuber
\cite[arXiv:1502.05381v2, Theorem~1.2, p.~3, and \S 3, pp.~9--10]{TTZ18}
identify its Prym for the involution $\delta^2$ up to isogeny with
the square of the elliptic curve of $j$-invariant $1728$.
For six distinct complex branch points, Elkies
\cite[arXiv:math/9905195v1, (11)--(12) and the remark on p.~16]{Elk99}
removes the double and triple quotient factors and identifies the
remaining factor up to isogeny with four copies of an elliptic curve
of $j$-invariant zero.  For a geometrically reduced generic branch divisor,
the argument above specializes the primitive factor, obtains potential
constancy over the function field, and applies the projector on the complete
surface.  For a geometrically nonreduced generic branch divisor, the proof
shows that the cover is dominated by a product of a curve and $\PP^1$.

For a constant abelian variety over a function field in one
variable with finite field of constants, Milne
\cite[Theorem~3 and pp.~101--102]{Mil68} proved finiteness of
$\Sha$ and the Birch--Swinnerton-Dyer formula.  He also deduced
finiteness of $\Sha$ for an abelian variety becoming constant over
a finite Galois extension
\cite[\S 4, Remark~(2), p.~103]{Mil68}.
For a geometrically reduced generic branch divisor, the argument above
applies Proposition~\ref{prop:constant} once the indicated Jacobian
factor becomes isogenous to a constant abelian variety
after a finite extension.  The proof uses Tate's homomorphism
theorem on the constant factor and the Jacobian of the covering
curve.  For $r=3$ with a geometrically reduced generic branch divisor,
this gives the isotrivial case.  For $r=4,6$
the other characters can belong to a non-isotrivial fibration.

\subsection{The family of geometric genus 144, and BSD}
On $E_0$, $[6]^*\cO(O)\simeq\cO(36\,O)$ as symmetric line bundles, after a
finite constant extension if necessary, since $\cO(O)$ is symmetric
\cite[Corollary~5.4]{MilAV}.  Put
$L'=\cO_{\PP^1}(1)\boxtimes\cO_{E_0}(18\,O)$, so that $L'^2=L_6$, and let $Y$
be the cyclic fourth cover
\begin{equation}\label{eq:Y144}
Y:\quad z^4=[6]^*s
\end{equation}
formed with $L'$, whose branch divisor is smooth.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Part (1) is Theorem~\ref{thm:ruled2}.  For part (2), the order-two quotient
of $Y$ is $X_6$, which satisfies the conjecture by Theorem~\ref{thm:ruled2};
the primitive order-four summand satisfies it by Theorem~\ref{thm:constantJ},
since $L'$ has degree one on a ruling fibre; and the invariant part is pulled
back from the ruled surface.  The geometric genus of a simple cyclic cover is
$\sum_{j=0}^{3}h^0(R,K_R\otimes L'^j)$, and with
$K_R=\cO_{\PP^1}(-2)\boxtimes\cO_{E_0}$,
\begin{equation}\label{eq:pg144}
p_g(Y)=0+0+h^0(\cO_{E_0}(36\,O))+2\,h^0(\cO_{E_0}(54\,O))=0+0+36+2\cdot54=144 .
\end{equation}
For part (3), the generic fibre of $X\to E_0$ is a smooth genus-one curve, the
double cover of a projective line at four points; it need not have a section,
but its degree-two map to the line gives a rational divisor $D$ of degree two,
and $P\mapsto[2P-D]$ is a map of degree four to its Jacobian, separable for
$p\ge 5$.  It induces a generically finite rational map from $X$ to the smooth
projective Jacobian elliptic surface; resolving it and using pull-push, the
Tate conjecture descends from $X$ to that surface, and~\ref{S:BSD} gives the
conjecture of Birch and Swinnerton-Dyer for the Jacobian over $k(E_0)$, and,
the Tate conjecture being geometric, over $k'(E_0)$ for every finite extension
$k'$.  The same holds for $X_6$.
\end{proof}

The statement concerns the displayed family: an arbitrary smooth member of
$|L'^4|$ is not a pullback $[6]^*s$, and its order-two quotient is not in
general a surface of Theorem~\ref{thm:ruled2}.

\section{BSD on an open set of a family with \texorpdfstring{$p_g=2$}{pg = 2}}
\label{sec:bsd}

\subsection{A structural theorem for unitary summands}
Let $L_0$ be a number field, $S/L_0$ a smooth geometrically connected
quasi-projective variety of dimension $m$, and $f:\cX\to S$ a smooth
projective family of surfaces.  Let $\bV\subset R^2f_*\Q(1)$ be a rational
direct summand cut out by algebraic correspondences, with an action of an imaginary quadratic field $F$ on the rational
variation of Hodge structure.  The projector correspondences descend as cycles over
a finite extension of $L_0$.  For the split auxiliary prime $\ell$, the
induced action on the $\ell$-adic sheaf descends after a finite extension
by Lemma~\ref{lem:Uarith}.  Suppose the polarization on $\bV$ has adjoint
involution equal to complex conjugation on $F$.  Write
$n=\dim_F\bV$, and consider:
\begin{enumerate}[label=(U\arabic*)]
\item\label{U1} for one embedding $\tau$ of $F$, the Hodge types of $\bV$ are
\[
\begin{array}{c|ccc}
 & (-1,1) & (0,0) & (1,-1)\\ \hline
\bV_\tau & a & b & 0\\
\bV_{\bar\tau} & 0 & b & a
\end{array}\qquad a,b\ge 1,\ a+b=n;
\]
\item\label{U2} the connected complex algebraic monodromy group on
$\bV_\tau$ is $\SL_n$;
\item\label{U3} the generic rank $r$ of the period map of $\bV$ satisfies
$r\ge a$.
\end{enumerate}

\begin{theorem}\label{thm:U}
Assume \ref{U1}--\ref{U3}.  After spreading out, there is a nonempty Zariski
open subscheme of a model of $S$ over a localization of the ring of integers
of $L_0$ with the following property.  For every point $x$ of that open over a
finite field of sufficiently large characteristic $p$, and one fixed auxiliary
prime $\ell\ne p$, the eventually Frobenius-invariant classes in
$\bV_{\ell,\bar x}$ lie in the $\Ql$-span of divisor classes on
$\cX_{\bar x}$, provided either
$p$ splits in $F$ or $b\ge a$.  In particular, if $b\ge a$ no splitting
condition on $p$ is needed.
\end{theorem}

The assertion for periodic divisor classes on these finite-field fibres
also follows from \cite[Theorem~1.1]{OpenAITate} by projection.

The proof occupies Sections~\ref{subsec:Uweight} to~\ref{subsec:Ulift}.

\subsection{Change of weight and arithmetic comparison}
\label{subsec:Uweight}
Choose, after enlarging $L_0$, a CM elliptic curve $A$ with an $\cO_F$-action
of type $\tau$, so that $H^1(A)_\tau=H^1(A)_\tau^{1,0}$.  The half-twist
$\bW=\bV\otimes_FH^1(A)$, a rational Hodge summand of the ordinary tensor
product, is polarizable of weight one, with types $(0,1)^a,(1,0)^b$ on
$\tau$ and $(1,0)^a,(0,1)^b$ on $\bar\tau$.  Choose a monodromy-stable integral
lattice, made $\cO_F$-stable.  By~\ref{S:hodge}, after a finite \'etale base
change there are an abelian scheme $\mathcal B$ of relative dimension $n$ with
$\cO_F$-action of signature $(b,a)$ and an isomorphism of rational variations
\begin{equation}\label{eq:Ucomp}
\bV\simeq\Hom_F\bigl(H^1(A),H^1(\mathcal B)\bigr).
\end{equation}
If $\cH=H^1_\dR(\mathcal B/S)$, then $\rk\cH_\tau=\rk\cH_{\bar\tau}=n$,
$\rk\Fil^1\cH_\tau=b$ and $\rk\Fil^1\cH_{\bar\tau}=a$.
So an $\cO_F$-linear homomorphism $\mathcal B\to A$ must map the distinguished line $H^1(A)_\tau$ into a
subspace of codimension $a$: the number $a=h^{1,-1}(\bV)$ has become a
number of equations.  The isomorphism~\eqref{eq:Ucomp} is so far only an isomorphism
of variations of Hodge structure; we do not assume it is induced by an
algebraic correspondence.

\begin{lemma}\label{lem:Uarith}
After a finite extension of $L_0$, $\mathcal B$ and the data are defined over
a number field, and the $\ell$-adic form of~\eqref{eq:Ucomp},
\begin{equation}\label{eq:Ucompl}
\alpha_\ell:\bV_\ell\xrightarrow{\ \sim\ }
\Hom_{F\otimes\Ql}\bigl(H^1_\ell(A),H^1_\ell(\mathcal B)\bigr),
\end{equation}
is an isomorphism of lisse sheaves on $S$, for a prime $\ell$ split in $F$;
it extends over an open of an arithmetic model.
\end{lemma}

\begin{proof}
We work on a connected component of the finite \'etale cover used
above, still denoted by $S$.  To see that it has a model over a
finite extension of $L_0$, spread the cover over the product of the
original base with a smooth connected parameter variety over
$\bar\Q$.  Its restrictions at the original complex parameter and
at a $\bar\Q$-point are isomorphic over $\CC$ by path transport
and Riemann existence.  The latter cover descends by finite
presentation.

Spread $\mathcal B$ with its polarization and $\cO_F$-action over $S\times T$
for a smooth connected variety $T/\bar\Q$, choose a $\bar\Q$-point of $T$, and
transport along a path from the original complex parameter.  By~\ref{U2},
the space of $F$-linear monodromy intertwiners in~\eqref{eq:Ucomp} is
one-dimensional over $F$; by the theorem of the fixed part it is a rational
Hodge structure; on each embedding every nonzero intertwiner is an
isomorphism between structures with the same Hodge numbers, and an
isomorphism homogeneous of nonzero bidegree would translate the finite set of
Hodge bidegrees, which is impossible.  So the intertwiners have type $(0,0)$
and the transported isomorphism is a Hodge isomorphism.

In particular the transport on $H^1(\mathcal B)$ is Hodge,
by tensoring back with $H^1(A)$ over $F$.  It preserves the
integral lattice and polarization.  With a fine level structure
transported as well, the two families thus have the same moduli
map over $\CC$, so we may use the number-field model just obtained.

We give the arithmetic argument for the inverse comparison, viewed
as a map into the entire surface cohomology.  Put
\[
 M=\Hom_F(H^1(A),H^1(\mathcal B)),\qquad
 \beta:M\longrightarrow R^2f_*\Q(1)
\]
for the inverse of~\eqref{eq:Ucomp} followed by inclusion.  We use
the complex incidence bound of Lemma~\ref{lem:AS} below, whose proof
uses only the complex variation and~\ref{U1}--\ref{U3}.

On a simply connected coordinate ball use a flat frame and a
generator of $H^1(A)_\tau$ to identify the real fibre of $M$ with
$\CC^n$ by evaluation on the $\tau$-factor.  Indeed the other factor
is determined by conjugation.  A real map has type $(0,0)$ precisely
when its value belongs to $\Fil^1\cH_\tau$, since the source on
$\tau$ has type $(1,0)$.  Project the total space of
$\Fil^1\cH_\tau$ minus the zero section in this frame to $\CC^n$.
Its open locus of maximal rank $\rho$ projects onto a nonempty open
in the ball under the bundle projection, so meets a fibre over a
very general $x$.  There the constant rank theorem and
\eqref{eq:incbounds} give, at such a point $(x,v)$,
\[
 m+b-\rho=\dim_x Z_\tau(v)\le m-a .
\]
Thus $\rho=n$ and the image contains a nonempty open set.  This
open set contains a $\Q$-basis of the rational fibre of $M$, since rational
vectors are dense and at each step we may avoid the real span of
the vectors already chosen.

As in the argument following Lemma~\ref{lem:sweep}, transport these
basis vectors to points $s_j$ where they have type $(0,0)$.
After clearing denominators each is represented there by an
$\cO_F$-linear homomorphism and its image by a divisor,
by~\ref{S:hodge} and~\ref{S:lef}.  For the former assertion the
$F$-linearity of the map on cohomology gives commutation with
$\cO_F$ by faithfulness on first homology.  Betti--\'etale comparison
gives a geometric map of lisse sheaves $\beta_\ell$ respecting
these pairs.  Indeed the topological fundamental group has dense
image in the geometric \'etale group by Riemann existence and
geometric connectedness of connected finite \'etale covers over
an algebraically closed field.  Over a finitely generated field
$K\subset\CC$ defining the families, abelian actions, points,
homomorphisms and divisors, every Galois conjugate of $\beta_\ell$ has the same
values on these vectors at the $s_j$.  Both maps are geometric
maps of local systems.  Transporting the equalities back along the
same paths gives equality on a basis, so $\beta_\ell$ is defined
over $K$.

Here the families and actions on $A,\mathcal B$ already have a
common number field of definition $L\subset K$.  The image of
$\Gal(\bar K/K)$ in $\Gal(\bar L/L)$ is the subgroup fixing the
relative algebraic closure of $L$ in $K$, a finite extension of $L$,
since $K$ is regular over this closure.  Thus $\beta_\ell$ descends
after a finite extension of $L$.  Its image is $\bV_\ell$, as may
be checked geometrically, giving~\eqref{eq:Ucompl}.  Transport through
$\beta_\ell$ gives the induced $F$-action on $\bV_\ell$ from the action
on the Hom sheaf.  After spreading out the map extends wherever the two sheaves extend on a connected
normal model, since the fundamental group of its generic fibre
surjects onto that of the model.  Indeed a connected finite \'etale
cover is integral and remains connected on the generic fibre.
\end{proof}

\subsection{Incidence bounds in characteristic zero and finite jets}
For a filtered vector bundle with flat connection on a
quasi-projective scheme over a $\Z[1/r!]$-algebra that is an
integral domain, Urbanik
\cite[arXiv:2206.11389v2, Theorem~1.14]{Urb22} constructs the
order-$r$ jet map to a quotient stack.  Urbanik and Yang
\cite[arXiv:2610.08382v2, Proposition~3.5 and Theorem~3.11]{UY26Curves}
use jets to control intersections with Shimura subvarieties.
They assume a smooth arithmetic base quasi-finite over a Hodge-type
Shimura variety, full derived monodromy, compatible admissible
levels and a factor-transversal type of nonnegative expected
dimension.  Here
the incidence is that of a horizontal vector or plane in the varying
filtration, and the period map may have rank smaller than the dimension
of the base.

Let $\cF_\tau=\Fil^1\cH_\tau$ and $\cF_{\bar\tau}=\Fil^1\cH_{\bar\tau}$.  For
$x\in S(\CC)$ and $0\ne v\in\cF_{\tau,x}$, let $Z_\tau(v)$ be the germ at $x$ of
the locus where the flat continuation of $v$ stays in $\cF_\tau$, and
similarly for $\bar\tau$.  On the embedding $\tau$ the compact dual of the
period domain is the Grassmannian of $b$-planes in an $n$-dimensional space,
and the condition that a fixed nonzero vector lie in the varying $b$-plane has
codimension $a$; containing a fixed $t$-plane has codimension $ta$.  On
$\bar\tau$ the one-vector condition has codimension $b$.

\begin{lemma}\label{lem:AS}
Assume~\ref{U1}--\ref{U3}, and let $x$ be a very general complex point.
Then for every nonzero complex vector $v$,
\begin{equation}\label{eq:incbounds}
\dim Z_\tau(v)\le m-a\quad(v\in\cF_{\tau,x}),\qquad
\dim Z_{\bar\tau}(v)\le m-a\quad(v\in\cF_{\bar\tau,x},\ \text{if}\ b\ge a),
\end{equation}
and the first bound holds with $ta$ in place of $a$ for a $t$-plane when
$ta\le r$.
\end{lemma}

\begin{proof}
We use the Ax--Schanuel theorem for variations of Hodge structure of Bakker
and Tsimerman \cite[\S 1.2 and Theorem~1.1]{BT19} (for Shimura varieties, of
Mok, Pila and Tsimerman \cite[Theorem~1.1]{MPT19}):
 if $W\subset S\times\check D$ is algebraic, $\check D$
the compact dual of the monodromy domain (here also the Mumford--Tate domain
of the generic Mumford--Tate group, the Grassmannian of $b$-planes described
before the lemma; Step~2 below), and $U$ is an irreducible analytic
component of $W\cap\operatorname{graph}(\tilde\varphi)$ with
$\operatorname{codim}U<\operatorname{codim}W+\dim\check D$, then the
projection of $U$ to $S$ lies in a proper weak Mumford--Tate subvariety
\cite[\S 1.2]{BT19}.  By Steps~1--4 below, if this projection contains the
very general point $x$, it lies in the fibre of the period map through $x$,
and its dimension is at most $m-r\le m-a$, by~\ref{U3}.  Take
$W=S\times\{\Lambda:v\in\Lambda\}$ in a flat frame, of codimension $a$ (or
$ta$, or $b$ on $\bar\tau$).  A germ $Z_\tau(v)$ of dimension greater than
$m-a$ gives $U$ with $\operatorname{codim}U<a+\dim\check D$, so its
projection lies in a fibre of the period map, of dimension at most $m-a$, a
contradiction.  The same applies on $\bar\tau$ when the codimension $b$ is at
least $a$, and to $t$-planes when $ta\le r$.  The vectors need not be
rational.

\emph{Preliminaries.}  The assertion concerns germs at $x$, so we may replace
$S$ by a connected finite \'etale cover on which the Zariski closure of the
monodromy group of $\bV$ is connected.  The cover exists by Riemann's
existence theorem: the closure has finitely many components, and the inverse
image of the identity component is a subgroup of finite index of $\pi_1$.
This changes neither $m$, $a$, $b$ nor $r$, and a very general point lies over
a very general point.  Let $\psi$ be the polarization of $\bV$.  It is a
morphism of Hodge structures $\bV\otimes\bV\to\Q$, since $\bV$ has weight
zero, and it is flat.  Its adjoint involution is complex conjugation on $F$,
so $\psi(\bV_\tau,\bV_\tau)=0$ and $\psi$ identifies $\bV_{\bar\tau}$ with the
dual of $\bV_\tau$.

\emph{Step 1: the groups.}  Let $\mathbf U=U_F(\bV,\psi)$ be the unitary
group, over $\Q$, of $F$-linear automorphisms preserving $\psi$.  Then
$\mathbf U_\CC\simeq\GL(\bV_\tau)$, acting on $\bV_{\bar\tau}$
contragrediently.  Its derived group $\mathbf{SU}=\mathbf U^{\rm der}$ is a
$\Q$-form of $\SL_n$, absolutely almost simple since $n=a+b\ge2$.  Let $H$ be
the identity component of the Zariski closure of the monodromy, which is the
whole closure on our cover.  Let $G$ be the Mumford--Tate group of $\bV$ at a
Hodge-generic point.  The action of $F$ and the form $\psi$ are flat and
consist of Hodge classes, so $H,G\subset\mathbf U$, and
$G^{\rm der}\subset\mathbf{SU}$.  By~\ref{U2}, $H_\CC$ acts on $\bV_\tau$ as
$\SL(\bV_\tau)$, so $H=\mathbf{SU}$.  By Andr\'e's theorem
\cite[\S 5, Theorem~1, p.~10]{And92}, $H$ is a normal subgroup of
$G^{\rm der}$: for a polarizable variation of Hodge structure on a smooth
connected complex algebraic variety, the identity component of the Zariski
closure of the monodromy group at a Hodge-generic point $s$ is a normal
subgroup of the derived group of the Mumford--Tate group of the fibre at $s$.
Hence
\[
\mathbf{SU}=H\subset G^{\rm der}\subset\mathbf{SU},
\qquad\text{so}\qquad G^{\rm der}=H=\mathbf{SU}.
\]
In particular $G^{\rm ad}$ is absolutely simple, hence $\Q$-simple.

\emph{Step 2: the domain.}  The centre of $G$ commutes with
$G^{\rm der}=\mathbf{SU}$, so it lies in the centre of $\mathbf U$, which acts
on $\bV_\tau$ by scalars and hence trivially on Hodge filtrations.  The
Mumford--Tate domain $D=G(\mathbb R)^+\cdot h$ is therefore
$G^{\rm der}(\mathbb R)^+\cdot h=H(\mathbb R)^+\cdot h$, the monodromy domain.
A point of $D$ is determined by $F^0\bV_\tau$, a $b$-plane in the
$n$-dimensional space $\bV_\tau$, because
$F^1\bV_{\bar\tau}=(F^0\bV_\tau)^\perp$ under $\psi$.  So
$\check D=G(\CC)/P$ is the Grassmannian of $b$-planes in $\bV_\tau$, as used
before the lemma, and the conditions defining $W$ have the stated
codimensions in $\check D$.  This is the domain of
\cite[Theorem~1.1]{BT19}.

\emph{Step 3: weak Mumford--Tate subvarieties through $x$.}  The point $x$
is very general, so it is Hodge-generic: the points at which the
Mumford--Tate group is smaller than $G$ are those where some rational tensor
in some $T^{i,j}(\bV)$ that is not Hodge everywhere becomes of type $(0,0)$
\cite[Lemma~4]{And92}, and for each such tensor, scaled to be integral, this
locus is a proper closed algebraic subvariety of $S$
\cite[arXiv:alg-geom/9402009v1, Corollary~1.3]{CDK95}; there are countably
many.  Thus $G=\mathrm{MT}_{h_x}$ for a lift $h_x$ of $\varphi(x)$.  By
\cite[\S 1.2]{BT19}, a weak Mumford--Tate subdomain is
$D'=M'(\mathbb R)\cdot h'$ with $h'\in D$ and $M'$ a normal $\Q$-algebraic
subgroup of $\mathrm{MT}_{h'}$, and \cite[Theorem~1.1]{BT19} concludes that
the projection of $U$ to $S$ lies in $\varphi^{-1}\pi(D')$ for such a $D'$ with
$\varphi^{-1}\pi(D')\ne S$; in particular $D'\ne D$.  This projection contains
$x$, so we may take $h_x\in D'$, that is $h_x=mh'm^{-1}$ with
$m\in M'(\mathbb R)$, and $D'=M'(\mathbb R)\cdot h_x$.  As $h'(\mathbb S)$ and
$m$ normalize $M'_{\mathbb R}$, so does $h_x(\mathbb S)$; the normalizer of $M'$
is a $\Q$-group, so $G=\mathrm{MT}_{h_x}$ normalizes $M'$.  Also
$M'\subset\mathrm{MT}_{h'}\subset G$, since $h'\in D=H(\mathbb R)\cdot h_x$ with
$H(\mathbb R)\subset G(\mathbb R)$ and $G$ is defined over $\Q$.  Hence
$M'^{\circ}$ is a connected normal subgroup of the reductive group $G$, so it
is reductive, and $M'^{\circ}\cap G^{\rm der}$ is normal in the almost simple
group $G^{\rm der}=\mathbf{SU}$.  If it is infinite, then $M'\supset\mathbf{SU}$
and $D'\supset\mathbf{SU}(\mathbb R)\cdot h_x=D$ (Step~2), which is excluded.
Otherwise the derived group of $M'^{\circ}$, which is connected and lies in
$M'^{\circ}\cap G^{\rm der}$, is trivial, so $M'^{\circ}$ is a torus; being
normal in the connected group $G$ it is central, and it acts trivially on
$D$ (Step~2).  Since $M'(\mathbb R)/M'^{\circ}(\mathbb R)$ is finite, $D'$ is
finite, and $\varphi^{-1}\pi(D')$ is a finite union of fibres of the period
map.  The projection of $U$ is irreducible and contains $x$, so it lies in the
fibre through $x$.

\emph{Step 4: the dimension of the fibre.}  The differential of the period map
is the Kodaira--Spencer map of $\cH_\tau$, a map of algebraic vector bundles
by Griffiths transversality.  So the locus $A\subset S$ where its rank is less
than the generic rank $r$ is a proper Zariski-closed subset.  At points of
$S\setminus A$ the period map has constant rank $r$, so by the constant rank
theorem its fibres there are locally submanifolds of dimension $m-r$.  The
very general point $x$ lies outside $A$.  The projection of $U$ is
irreducible, contains $x$ and lies in the fibre through $x$, by Step~3, so
its dimension is its dimension at $x$, at most $m-r\le m-a$, by~\ref{U3}.
\end{proof}

\begin{lemma}\label{lem:jets}
Let $(\cH,\nabla)$ be a vector bundle with integrable algebraic connection on
a smooth variety $S$ of dimension $m$ in characteristic zero, and
$\cF\subset\cH$ a subbundle.  Suppose that at some complex point $x$ every
nonzero $v\in\cF_x$ has flat-incidence germ of dimension at most $m-d$.  Then,
after passing to a nonempty Zariski open and spreading out, the following
holds in all sufficiently large characteristics: if $g:Y\to S_k$ is
unramified on a dense smooth open of a reduced irreducible variety $Y$ and
$g^*\cH$ has a horizontal section that is generically nonzero and lies in
$g^*\cF$, then $\dim Y\le m-d$.  The same holds for a horizontal family of $t$
sections with independent values, under the analogous hypothesis on
$t$-planes.
\end{lemma}

\begin{proof}
In \'etale coordinates near a point $y$, for a line $[v]\in\PP(\cF_y)$, take
the horizontal Taylor polynomial of $v$ to order $h$, project it to
$\cH/\cF$, and let
\[
L_h(y,[v])=\dim\cO_{S,y}\big/\bigl(\mathfrak m_y^{h+1}+(\text{coordinates of
the projected Taylor polynomial})\bigr),
\]
which does not depend on the representative of the line; in characteristic
zero it is the truncated Hilbert--Samuel length of the incidence germ.  For
fixed $[v]$ over $x$ the hypothesis gives $L_h(x,[v])=O(h^{m-d})$, so for some
$h=h(v)$
\begin{equation}\label{eq:jetineq}
L_h(x,[v])<\binom{h+m-d+1}{m-d+1}.
\end{equation}
For fixed $h$ this strict inequality is an algebraic open condition in
$(y,[v])$, the length being the corank of a finite matrix of Taylor
coefficients whose only universal denominators divide a power of $h!$.  By
quasi-compactness of $\PP(\cF_x)$, finitely many orders $h_1,\dots,h_j$ cover
it; the union of the corresponding opens is open in $\PP(\cF)$, its complement
has closed image in $S$ by properness, and removing that image gives a nonempty
open $S^\circ$ on which every line satisfies~\eqref{eq:jetineq} for one of
these orders.  Spread these finitely many conditions over an arithmetic model
and invert the primes up to $\max h_i$ and the other denominators.
Suppose in a remaining characteristic that $e=\dim Y>m-d$.
Base change both schemes to the same algebraic closure $\Omega$
of the ground field.  In the smooth open of $Y_\Omega$ where
$g$ is unramified and the section is nonzero choose a closed point
$y'$ of local dimension $e$.  Its image $y$ is closed and both
residue fields are $\Omega$.  Let $v$ be the value of the section
at $y'$ and take one of the selected orders $h$ for $(y,[v])$.
Since $h<p$, the pulled-back horizontal Taylor polynomial and
the given section agree modulo $\mathfrak m_{y'}^{h+1}$.
Indeed, in smooth coordinates their difference has zero constant
term, and the differential equation determines each coefficient
of positive total degree at most $h$ from lower degrees by dividing
by a nonzero exponent less than $p$.  Since the section lies in
$g^*\cF$, the projected Taylor polynomial pulls back to zero on
this truncated germ.

At these points the map
$\widehat{\cO}_{S_\Omega,y}\to\widehat{\cO}_{Y_\Omega,y'}$
is surjective.  Unramifiedness gives surjectivity on cotangent
spaces over the common residue field, hence on each graded piece
of the maximal ideal filtration since the graded algebras are
generated in degree one.  Successive lifting and completeness give
the assertion.  Thus the quotient defining $L_h(y,[v])$ surjects
onto $\cO_{Y_\Omega,y'}/\mathfrak m_{y'}^{h+1}$.  Smoothness gives
\[
 L_h(y,[v])\ge\binom{h+e}{e}
 \ge\binom{h+m-d+1}{m-d+1},
\]
contrary to~\eqref{eq:jetineq}.  For $t$ independent sections
choose the point where they remain independent and use the
Grassmann bundle, imposing all their projected Taylor coefficients.
\end{proof}

Combining Lemmas~\ref{lem:AS} and~\ref{lem:jets}, on an arithmetic open
independent of the characteristic,
\begin{equation}\label{eq:transferred}
\begin{aligned}
&\dim Y\le m-a &&\text{for a nonzero horizontal vector in}\ \cF_\tau,\\
&\dim Y\le m-a &&\text{for one in}\ \cF_{\bar\tau},\ \text{if}\ b\ge a,\\
&\dim Y\le m-ta &&\text{for $t$ independent horizontal vectors in}\
\cF_\tau,\ \text{if}\ ta\le r.
\end{aligned}
\end{equation}  Only
finitely many Taylor coefficients in characteristic zero are used; this is
not an Ax--Schanuel statement in characteristic $p$.

\subsection{Lifting special homomorphisms}
\label{subsec:Ulift}
Urbanik and Yang
\cite[Theorem~1.1.1, Definition~1.1.2 and \S 1.3]{UY26Line}
compare deformation dimensions with bounds from jets for polarized
smooth projective families with geometrically connected fibres over
a smooth quasi-projective base over $\cO_L[1/N]$, with $L$ a number
field and the complex base connected.  Under their full special
orthogonal monodromy hypothesis on transcendental $H^2$ and a
generic period rank of at least $h^{0,2}$, there is a proper
closed subset of the base outside which every line bundle
on a fibre over an algebraically closed field of positive
characteristic lifts to characteristic zero, allowing a finite
extension of the fraction field of the Witt vectors.  Here
the starting point is an $\cO_F$-linear homomorphism.  The comparison
of dimensions is made after normalization by $F^\times$, including
at inert primes, and the lift is used to obtain algebraicity of the
surface class.

Spread $\mathcal B$, $A$ and the actions over the good arithmetic open, and
let $\mathcal J$ be the scheme of $\cO_F$-linear homomorphisms $\mathcal B\to A$.
Fix a point $x$ over a finite field $k$ of characteristic $p>2$ and an
$\cO_F$-linear $u:\mathcal B_x\to A_x$, both defined over $k$ after an
extension; let $R_0=W(k)[[x_1,\dots,x_m]]$ be the completed local ring of the
base and $R=R_0/J$ that of $\mathcal J$ at $u$.

\begin{lemma}\label{lem:Ueq}
$J$ is generated by at most $a$ elements, so $\dim R\ge m+1-a$.  For $t$
homomorphisms there are at most $ta$ equations.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:obsequi}, applied to $\mathcal B$, $A$ and $\cO_F$ in place
of $\cA$, $B$ and $\cO_E$, the obstruction to lifting $u$ across a small
extension with kernel $I$ lies in $W\otimes I$, where
$W\subset H^1(\mathcal B_x,\cO)\otimes\Lie(A_x)$ is the subspace on which the
two $\cO_F$-actions agree.  After extending scalars to $\kbar$, which does
not change its dimension, $W$ is $H^1(\mathcal B_x,\cO)_\tau\otimes\Lie(A_x)$,
because $\cO_F$ acts on the line $\Lie(A_x)=(\Fil^1H^1_\dR(A_x))^\vee$ through
$\tau$.  Here
$H^1(\mathcal B_x,\cO)_\tau=\bigl(H^1_\dR(\mathcal B_x)/\Fil^1\bigr)_\tau$ has
rank $a$ and $\Lie(A_x)$ is a line, so $\dim W=a$; the $\bar\tau$-part
contributes nothing, since $\Lie(A_x)_{\bar\tau}=0$.  A lift is unique and
$\cO_F$-linear by Lemma~\ref{lem:obsequi}(a).  The commutative algebra
converting this into a bound on generators is that of
Lemma~\ref{lem:eqbound}(a), and Krull's theorem gives the dimension.
\end{proof}

A nonzero homomorphism can have zero de Rham realization modulo $p$
(multiplication by $p$ is an example), so we normalize.  For an abelian
variety $X$ over a perfect field of characteristic $p$, contravariant
Dieudonn\'e theory gives an isomorphism of Dieudonn\'e modules
$M(X[p])\simeq H^1_\dR(X)$ under which the kernel of $F$, which equals the
image of $V$, maps onto $H^0(X,\Omega^1_X)=\Fil^1$
\cite[Corollary~5.11]{Oda69}; and $M(X[p])$ is the reduction modulo $p$ of
the Dieudonn\'e module of the $p$-divisible group (apply the exact functor
$M$ to multiplication by $p$ on the $p$-divisible group).  A homomorphism
killing the $p$-torsion group scheme factors through multiplication by $p$,
since $[p]$ is an isogeny with kernel $X[p]$ \cite[Theorem~7.2]{MilAV}.

\begin{lemma}\label{lem:normalize}
Every nonzero $\cO_F$-linear $u:\mathcal B_x\to A_x$ has an $F^\times$-multiple
$u'$, still a homomorphism, such that either $(u')^*_\tau\bmod p\ne 0$, or $p$
is inert in $F$ and the image of $(u')^*_{\bar\tau}\bmod p$ is nonzero and lies
in $\Fil^1$.
\end{lemma}

\begin{proof}
If $p$ splits, the idempotents of $\cO_F\otimes\Z_p$ separate the
$p$-divisible groups, and the $\tau$-component of the CM curve is of
multiplicative type of height one; the corresponding component of $u$ is
nonzero up to isogeny (for instance $uu^\dagger$ is a nonzero scalar in the
centralizer).  If the $\tau$-component of $u^*$ vanishes modulo $p$, multiply
$u$ by an element of $\cO_F$ that is a unit at the $\tau$-prime and divisible
by $p$ at the other; the result kills the $p$-torsion and can be divided by
$p$.  This terminates because a nonzero map of $p$-divisible groups is not
infinitely divisible in the integral Hom lattice.  If $p$ is inert, divide $u$
by the largest power of $p$ in the finitely generated free group
$\Hom(\mathcal B_x,A_x)$; the resulting $u'$ has nonzero de Rham realization.
If $(u')^*_\tau=0$ modulo $p$, then for $w$ in the $\bar\tau$-component,
$F_{\mathcal B}((u')^*w)=(u')^*(F_Aw)=0$, because Frobenius exchanges the two
components at an inert prime and $F_Aw$ lies in the $\tau$-component; so the
image lies in the kernel of Frobenius, which is $\Fil^1$.
\end{proof}

\begin{proposition}\label{prop:Ulift}
Under the hypotheses of Theorem~\ref{thm:U}, on the open of
\eqref{eq:transferred} and for $p$ in the allowed range, every nonzero
$\cO_F$-linear $u:\mathcal B_x\to A_x$ has an $F^\times$-multiple $u'$ that
lifts, together with $x$, to characteristic zero.
\end{proposition}

\begin{proof}
Normalize as in Lemma~\ref{lem:normalize} and let $Y$ be the reduction of an
irreducible component of the special fibre of $\mathcal J$ through $u'$; then
$Y\to S_k$ is unramified, and on its smooth dense open the universal
homomorphism induces a horizontal map of first de Rham cohomology.  If the
$\tau$-component of that map is generically nonzero, a nonzero vector of the
constant $H^1_\dR(A)_\tau$ gives a generically nonzero horizontal section,
lying in $\cF_\tau$ by functoriality of the Hodge filtration, and the first
bound of~\eqref{eq:transferred} gives $\dim Y\le m-a$.  At split primes this
covers every component through $u'$.  At an inert prime with $b\ge a$, if the
$\tau$-component vanishes identically on $Y$, the $\bar\tau$-component is
generically nonzero and, by the Frobenius argument of
Lemma~\ref{lem:normalize} at the geometric points of the reduced $Y$, lies in
$\cF_{\bar\tau}$; the second bound gives $\dim Y\le m-a$ again.  So
$\dim R/pR\le m-a$, while $\dim R\ge m+1-a$ by Lemma~\ref{lem:Ueq}.  If every
component of $\Spec R$ were vertical, $p$ would be nilpotent in $R$ and the two
dimensions would agree; so there is a characteristic-zero component through
$u'$, and a mixed-characteristic trait through it carries the lifted point and
homomorphism, as in Lemma~\ref{lem:eqbound}(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:U}]
Fix a split auxiliary prime $\ell$ as in Lemma~\ref{lem:Uarith}.
Work first on the common finite \'etale cover and over the enlarged
number field, excluding $\ell$, the ramified primes and the finitely
many primes discarded in spreading out.  Take a finite residue
extension defining the data and fixing the given periodic class
$\xi\in\bV_{\ell,\bar x}$.  By~\eqref{eq:Ucompl} and~\ref{S:tate},
$\alpha_\ell(\xi)$ is a $\Ql$-linear combination of pullbacks $u_i^*$
for nonzero $\cO_F$-linear homomorphisms
$u_i:\mathcal B_{\bar x}\to A_{\bar x}$.  Indeed equivariance is the
kernel of the commutation equations for generators of $\cO_F$, and
taking this kernel commutes with scalar extension.

For each $i$ separately, Proposition~\ref{prop:Ulift} lifts
$u_i'=c_i u_i$, with $c_i\in F^\times$, to a homomorphism
$\widetilde u_i'$ over a mixed-characteristic trait.  Here $F$
acts on rational homomorphisms by postcomposition on $A$.
Choose an integer $N_i>0$ with $d_i=N_i c_i^{-1}\in\cO_F$.
The CM action on $A$ is defined over the trait, so
\[
 \widetilde v_i=[d_i]_A\circ\widetilde u_i'
 \quad\hbox{specializes to}\quad [N_i]_A\circ u_i .
\]
The equality holds for actual homomorphisms since their group is
torsion free.  On a complex realization of the geometric generic
fibre, $\beta(\widetilde v_i^*)$ is a rational Hodge class of type
$(0,0)$, hence a rational divisor class by~\ref{S:lef}.  Such a
divisor may be taken over the geometric generic field.  After clearing
denominators spread the line bundle over a connected variety over
that algebraically closed field and take a closed point, since its
\'etale Chern class in the constant family is locally constant.
After a finite extension of the trait the divisor specializes.
By~\ref{S:lef} and the lisse comparison of Lemma~\ref{lem:Uarith}
its special class is
$\beta_\ell(([N_i]_A\circ u_i)^*)=N_i\beta_\ell(u_i^*)$.
Dividing by $N_i$ in $\Ql$ and summing proves the assertion.

After shrinking, the auxiliary base changes form a finite \'etale
surjection of models.  Remove downstairs the image of the closed
complement of the good open upstairs.  This leaves a nonempty open,
since we used a connected cover dominating the base.  Geometric points
lift after finite residue extension, which changes neither periodicity
nor the geometric divisor span.
\end{proof}

\begin{corollary}\label{cor:UBSD}
Consider a characteristic-zero algebraic family of elliptic surfaces
with section.  Suppose that the rational variation $H^2(1)$ is the
direct sum of a part spanned by divisor classes and finitely many
summands with imaginary quadratic actions satisfying
\ref{U1}--\ref{U3}, with data $F_j,a_j,b_j$ for the $j$th summand.
On a nonempty Zariski open of an arithmetic model of the family,
every good specialization over a finite field of sufficiently large
characteristic $p$ satisfies the conjecture of Birch and Swinnerton-Dyer
over the function field of its base curve and after every finite
extension of the constants, provided $p$ splits in each $F_j$ for
which $b_j<a_j$.  Here we spread out over a finitely generated
$\Z$-algebra of definition.
\end{corollary}

For these specializations and their finite constant extensions the
Birch--Swinnerton-Dyer assertion is a special case of
\cite[Theorem~1.2]{OpenAITate}.

\begin{proof}
Fix one auxiliary prime $\ell$ splitting completely in the compositum
of the finitely many $F_j$ (by Chebotarev), and exclude it from the
residue characteristics.  In the number-field setup of
Theorem~\ref{thm:U}, with each variable summand cut out as there,
apply that theorem to each on the intersection of the good opens.
At a complex realization of the geometric generic point take
rational divisors giving a basis of the complementary part.  As in the proof
of Theorem~\ref{thm:U} their classes are represented over the
geometric generic field.  Spread finitely many such divisors over
a finite cover after shrinking.  The map from the constant space
on these classes plus the variable summands to the full cohomology
is an isomorphism of lisse sheaves, since it is so on one stalk.
Thus a periodic vector has periodic components.  This is the
case used below.

We give the argument also when only the decomposition of variations
is given.  Work on a smooth connected quasi-projective open over
$\CC$.  Each summand inherits a polarization $q$.  If
$F_j=\Q(\theta)$ with $\theta^2=-d$, $d>0$, then
$q(x,y)+d^{-1}q(\theta x,\theta y)$ is a polarization for which
$\theta$ is skew-adjoint.  The divisor part has finite monodromy,
since it preserves a positive definite form and the lattice obtained
by intersection with integral cohomology modulo torsion.
Trivialize it and make all the half-twists on one connected finite
\'etale cover, using~\ref{S:hodge} as in Section~\ref{subsec:Uweight}.
Connected monodromy and generic period ranks are unchanged.
With $M_j$ as in the proof of Lemma~\ref{lem:Uarith}
we have a rational Hodge isomorphism
\[
 \beta:\Q^h\oplus\bigoplus_j M_j \xrightarrow{\ \sim\ } R^2f_*\Q(1),
\]
where $h$ is the rank of the divisor part.  In the descent argument
of that lemma use the pairs for each $M_j$ and a basis of $\Q^h$
paired with rational divisors at one point.  This defines the entire
$\beta_\ell$ over a finitely generated $K\subset\CC$, without any
prior arithmetic decomposition of the target.

Include in $K$ number fields defining the fixed CM curves
and their actions.  Let $L$ be the algebraic closure of $\Q$ in $K$.  Spread the
geometric data over a smooth geometrically connected $L$-model $T$
of $K$, shrinking so that the total parameter space $S'$ is smooth
over $T$ with geometrically connected fibres, and then spread over a
localization of $\cO_L$.  We spread the fixed CM curves and their actions over the
constants.  We may use quasi-projective opens throughout.
The lisse isomorphism extends by the same fundamental group argument
as in Lemma~\ref{lem:Uarith}.  Over $\CC$ the original base is the
fibre over the complex point of $T$ given by $K\hookrightarrow\CC$.
At a point of this fibre the comparison is rational Betti and Hodge.
It is rational Betti on all of $S'_\CC$, since transport on both
sides is rational and the $\ell$-adic map intertwines transport.
It is Hodge everywhere by the fixed part assertion of~\ref{S:hodge}.

Put $q_0=\dim T$ and $m'=\dim S'=m+q_0$, with $m$ the original
base dimension.  At a very general point of the original fibre,
each nonzero vector incidence germ on $S'_\CC$ cuts out the original
germ on imposing the $q_0$ base parameters.  Each component through
the point loses at most $q_0$ dimensions on this cut.  Thus
Lemma~\ref{lem:AS} on the original fibre bounds the total germ by
$m'-a_j$ on $\tau_j$, and also on $\bar\tau_j$ when $b_j\ge a_j$.
Apply Lemma~\ref{lem:jets} on $S'$ and intersect the finitely many
opens.  The proof of Proposition~\ref{prop:Ulift} now applies with
$m'$ in place of $m$.  The equation bound is still $a_j$, and the
normalization and the two one-vector bounds are unchanged.
The proof of Theorem~\ref{thm:U}, using $\beta$ into the whole
cohomology, therefore gives divisors for all periodic classes from
each $M_j$.  For $\Q^h$ the same specialization argument works along
any lift of the point to a Witt trait, which exists by smoothness.

The isomorphism is arithmetic, so after a finite residue extension
the components of a periodic vector are periodic.  This proves
\eqref{eq:tate} upstairs.  It descends to the original family.
The cover is finite \'etale after shrinking, and if parameters of
definition have been enlarged, the maps of models may be taken
smooth on dense opens by generic smoothness in characteristic zero
and spreading out.  Their open image contains a nonempty open, and
a point there over a finite field has a lift over a finite extension
by taking a closed point of its fibre.  The surface at such a lift
is just the base change of the given surface.  By
Remark~\ref{rem:basic}(c) we have arithmetic divisor Tate over every
finite constant extension.  Apply~\ref{S:BSD} over each one, passing
to the regular relatively minimal elliptic model if necessary
(contracting exceptional curves discards only divisor classes).
\end{proof}

\subsection{The family}\label{subsec:Ufamily}
In characteristic zero let $D=z(z-1)$ and $E_0:y^2=x^3+D^2x+D^2$ over
$\Q(z)$.  Then
\begin{equation}\label{eq:Delta}
\Delta=-16D^4(4D^2+27),\qquad j=1728\,\frac{4D^2}{4D^2+27},
\end{equation}
so $E_0$ is non-isotrivial.  Its minimal Weierstrass model with line bundle
$\cO_{\PP^1}(1)$ has $\chi(\cO)=1$: a rational elliptic surface with fibres of
type IV at the zeros of $D$, type $I_1$ at the four zeros of $4D^2+27$, and a
smooth fibre at infinity, by Kodaira's classification as tabulated in
\cite[arXiv:0907.0298v3, \S 4.1 and \S 4.5, Table~1, p.~14]{SS10}.  For
distinct $s,t$ avoiding
these six points and infinity, let $\rho:C_{s,t}\to\PP^1$ be the smooth
projective cyclic cover
\begin{equation}\label{eq:Cst}
u^3=D^2(z-s)(z-t),
\end{equation}
totally ramified at four points and unramified over infinity, so
$2g-2=3(-2)+4\cdot 2=2$ and $g(C_{s,t})=2$.  Let $X_{s,t}$ be the minimal
elliptic surface of the base change.  At each type IV fibre the cubic base
change makes the valuations of the coefficients $6,6$, and dividing the
Weierstrass coordinates by the square and cube of a local parameter gives a
smooth fibre; the other four singular fibres pull back to twelve fibres of type
$I_1$.  The fundamental line bundle is $\rho^*\cO(1)(-P_0-P_1)$, of degree
one, where $P_0,P_1$ lie over the type IV fibres, so
\begin{equation}\label{eq:Xstinv}
\chi(\cO_X)=1,\quad q(X)=2,\quad p_g(X)=2,\quad e(X)=12,\quad
b_2(X)=12-2+2b_1=18 .
\end{equation}
These describe a smooth projective family after shrinking the open of the
$(s,t)$-plane.

Over a field containing $\zeta_3$ let $\gamma$ be induced by $u\mapsto\zeta_3u$,
let $e=1-(1+\gamma+\gamma^2)/3$, and $\bV=eH^2(X,\Q)(1)$, a module over
$F=\Q(\zeta_3)$.  The holomorphic two-forms
\begin{equation}\label{eq:omegaf}
\omega_f=\frac{f(z)\,u}{D(z)(z-s)(z-t)}\,dz\wedge\frac{dx}{y},\qquad
f\in\langle 1,z\rangle,
\end{equation}
are regular: at $P_0,P_1$ the orders of $u,D,dz$ are $2,3,2$ and the relative
invariant differential acquires a pole of order one in the minimalization,
for a total $2-3+2-1=0$; at the other two ramification points the total is
$1-3+2=0$; at infinity the degree bound on $f$ gives regularity, and at the
nodal fibres the invariant differential generates the relative dualizing
sheaf.  They span $H^{2,0}$ by~\eqref{eq:Xstinv}, and both transform by the
same nontrivial character of $\gamma$.

For an elliptic surface $\pi\colon X\to C$ with a section $O$, write
$j\colon U\to C$ for the inclusion of the locus of smooth fibres, $\cL_0$
for the local system $R^1\pi_*\Q|_U$, and $[\Phi]$ for the class of a
fibre.  Suppose that $\pi$ is not isotrivial and that its singular fibres
are of types $I_1$ and $IV$, the only ones occurring here.  Then
$R^1\pi_*\Q=j_*\cL_0$.  Proper base change identifies the stalk at a
singular fibre $F_v$ with $H^1(F_v,\Q)$, and the map to the local
invariants is dual to $H_1(F_t,\Q)\to H_1(F_v,\Q)$ for a nearby fibre
$F_t$.  For type $IV$ both sides vanish: $F_v$ is three rational curves
through one point, and the local monodromy has eigenvalues
$\omega,\omega^2$.  For type $I_1$ both sides are one-dimensional, and the
map is injective: with $X_D=\pi^{-1}(D_v)$ for a small disc $D_v$ and
$X_D^*=X_D\setminus F_v$, excision gives $H^1(X_D,X_D^*;\Q)\simeq
H^1(X,X\setminus F_v;\Q)$, which is dual to $H_1(X,X\setminus F_v;\Q)$, and
this vanishes, since $H_1(X,X\setminus F_v;\Z)\simeq H^3(F_v;\Z)=0$ by
duality for the compact, locally contractible subspace $F_v$ (a $2$-sphere
with two points identified) of the closed
oriented $4$-manifold $X$ \cite[Theorem~3.44]{Hat02}; so
$H^1(X_D,\Q)\to H^1(X_D^*,\Q)$ is injective; the kernel of
$H^1(X_D^*,\Q)\to H^1(F_t,\Q)$ is $\pi^*H^1(D_v\setminus\{v\},\Q)$, which meets
the image of $H^1(X_D,\Q)$ only in $0$, since pulling back along the section
$D_v\to X_D$ sends that image to $H^1(D_v,\Q)=0$ and is injective on
$\pi^*H^1(D_v\setminus\{v\},\Q)$.  As $\pi$ is not isotrivial, the
monodromy of $\cL_0$ has finite index in $\SL_2(\Z)$ (a nonconstant map
to the modular curve) and so has no nonzero invariants; hence
$H^0(C,R^1\pi_*\Q)=H^0(U,\cL_0)=0$, and $H^2(C,R^1\pi_*\Q)=0$ by duality,
as $\cL_0^\vee\simeq\cL_0(1)$.  So the Leray spectral sequence of $\pi$
degenerates in total degree two (cf.\
\cite[arXiv:alg-geom/9202011, pp.~4--5]{Sti92}), and gives a filtration
$\Q[\Phi]=\mathrm L^2\subset\mathrm L^1\subset H^2(X,\Q)$ with
$\mathrm L^1/\mathrm L^2=H^1(C,j_*\cL_0)$ and
$H^2(X,\Q)/\mathrm L^1=H^0(C,R^2\pi_*\Q)$.  A global section of
$R^2\pi_*\Q$ is a constant $c$ on $U$ together with, at each singular
fibre $F_v$, with components $C_{v,0},\dots,C_{v,m_v-1}$ of multiplicities
$\mu_{v,i}$ and $C_{v,0}$ the one meeting $O$, a vector
$(a_i)\in\Q^{m_v}$ with $\sum_i\mu_{v,i}a_i=c$; so $H^0(C,R^2\pi_*\Q)$ has
dimension $1+\sum_v(m_v-1)$.  The section restricts to $c=1$, the
$C_{v,i}$ with $i\ge1$ restrict to $c=0$, and their intersection matrix
in each fibre is negative definite, so these classes restrict to a basis.
Hence a combination of the classes of the fibre, the section and the
fibre components that lies in $\mathrm L^1$ is a multiple of $[\Phi]$, and
$H^2(X,\Q)$ modulo these classes is the parabolic cohomology
$H^1(C,j_*\cL_0)$, compatibly with every automorphism of $X$ that
preserves $O$ and lies over an automorphism of $C$.

For a cyclic cover $\rho\colon C'\to C$ of degree three with deck group
$G$, let $U_0\subset U$ be the complement of the branch points of $\rho$,
with inclusions $j_0\colon U_0\to C$ and $j'_0\colon\rho^{-1}(U_0)\to C'$,
and let $\rho_0$ be the restriction of $\rho$ to $\rho^{-1}(U_0)$.  Let
$X'\to C'$ be the minimal elliptic surface of the base change, on which
$G$ acts, and $j'\colon U'\to C'$ the inclusion of its locus of smooth
fibres.  Over $\rho^{-1}(U_0)$ the surface $X'$ is the fibre product, so
its local system of first cohomology, a local system on $U'$, extends
$\rho_0^*\cL_0$, and its $j'_*$ is $j'_{0*}\rho_0^*\cL_0$.  With
coefficients in $F=\Q(\zeta_3)$ write
$\rho_{0*}F=\bigoplus_\chi\mathcal K_\chi$ on $U_0$ for the decomposition
by the characters $\chi$ of $G$.  As $\rho\circ j'_0=j_0\circ\rho_0$ and
$\rho$ is finite,
$H^1(C',j'_{0*}\rho_0^*\cL_0\otimes F)=\bigoplus_\chi
H^1\bigl(C,j_{0*}(\cL_0\otimes\mathcal K_\chi)\bigr)$, the $\chi$-summand
being the $\chi$-isotypic part for $G$.  If the fibres of $X'$ are all of
type $I_1$, the preceding paragraph applies to $X'$, which is not
isotrivial since $\pi$ is not; $G$ preserves the section of $X'$ and fixes
the classes of its fibre and section, so the nontrivial deck sectors of
$H^2(X',F)$ are the groups $H^1(C,j_{0*}(\cL_0\otimes\mathcal K_\chi))$,
$\chi\neq1$.
The rank-two system $\cL_0$ is irreducible (a nonconstant map to the modular
curve has finite-index monodromy).  Fix a nontrivial cubic character $\chi$, so
that $\mathcal K(D^2(z-s)(z-t))=\mathcal K_\chi$ above, with
value $\lambda$ chosen so that the monodromy around $s,t$ is $\lambda$.  For
an irreducible rank-two system on $\PP^1$, the dimension of
\begin{equation}\label{eq:parabolic}
H^1\bigl(\PP^1,j_{0*}(\cL_0\otimes\mathcal K(D^2(z-s)(z-t)))\bigr)
\end{equation}
is $\sum_v\rk(T_v-1)-2\cdot 2$.  The local contributions are $1$ at each of the
four $I_1$ points (Jordan block $J_2(1)$), $1$ at each type IV point (the
eigenvalues $\omega,\omega^2$ of order three, twisted by $\lambda^2$, become
$1$ and $\lambda$), $2$ at each of $s,t$ (eigenvalues $\lambda,\lambda$), and
$0$ at infinity.  So the dimension is $4+2+4-4=6$, and with the conjugate
character
\begin{equation}\label{eq:ab}
\dim_\Q\bV=12,\qquad\dim_F\bV=6,\qquad a=2,\quad b=4 .
\end{equation}
The complementary six-dimensional summand of $H^2$ is spanned by divisors:
the rational elliptic surface has N\'eron--Severi rank $10$ and trivial lattice
of rank $2+2+2=6$, so its Mordell--Weil rank is four by Shioda--Tate
\cite[Theorem~6.3 and Proposition~6.6]{SS10}; the four
sections stay independent after the finite base change, and with the section
and fibre classes they give six independent invariant divisor classes.

\subsection{Monodromy and rank of the period map}

\begin{lemma}\label{lem:pseudo}
Let $\Gamma\subset\GL(U)$, $\dim U\ge 2$, be an infinite irreducible complex
linear group generated by finite-order scalars and pseudoreflections of order
three, with finite determinant image.  Then the identity component of its
Zariski closure is $\SL(U)$.
\end{lemma}

\begin{proof}
Let $G$ be the Zariski closure.  The unipotent radical of $G^\circ$ has a
nonzero fixed space, which is $G$-stable, hence all of $U$; so $G^\circ$ is
reductive.  $G$ permutes the isotypic components of $U$ for $G^\circ$; an
order-three pseudoreflection cannot permute them nontrivially (a three-cycle
on summands forces $\rk(g-1)\ge 2$), and scalars preserve them, so by
irreducibility there is one isotypic component, $U=U_0\otimes M$ with
$G^\circ$ irreducible on $U_0$.
For an order-three pseudoreflection $R$ in the generating set,
normality of $G^\circ$ implies that $R$ normalizes
$\End(U_0)\otimes1$, the algebra spanned by $G^\circ$ by
Burnside's theorem.  Every automorphism of this matrix algebra
is inner, so after removing a factor $A\otimes1$ the operator
centralizes it and lies in $1\otimes\GL(M)$.  Thus $R=A\otimes B$.
As $R^3=1$, $A^3$ and $B^3$ are nonzero scalars and both
factors are semisimple.  If $\dim U_0,\dim M\ge2$, such an
$R$ cannot be a pseudoreflection,
since all but one of the products $\alpha_i\beta_j$ of eigenvalues would equal
one, which is impossible in a rectangular array with both sides at least two.
If $\dim U_0=1$, $G^\circ$ acts by scalars and, by finiteness of the
determinant, trivially, so $\Gamma$ would be finite.  Thus $G^\circ$ is
irreducible on $U$, and $\mathfrak g=\Lie G^\circ\subset\mathfrak{sl}(U)$.  For a
pseudoreflection $R$ with $U=L\oplus H$ (exceptional line and fixed
hyperplane), conjugation by $R$ has three distinct eigenvalues on the
diagonal blocks, $\Hom(L,H)$ and $\Hom(H,L)$, so the block projections of
elements of $\mathfrak g$ lie in $\mathfrak g$.  Let $D\subset H$ be the columns
$L\to H$ occurring; the diagonal part preserves $D$, so $L\oplus D$ is
$\mathfrak g$-invariant and $D=H$.  Dually every row $H\to L$ occurs, and rows,
columns and their brackets generate $\mathfrak{sl}(U)$.
\end{proof}

Fix general $t$ away from the six finite singularities of
$\cL_0$ and put $U=\mathbb A^1_\CC$ minus those six points
and $t$.  On the punctured $z$-line we have
\[
 \cL_0\otimes\mathcal K(D^2(z-s)(z-t))
   =\mathcal G\otimes\mathcal K(z-s),\qquad
 \mathcal G=\cL_0\otimes\mathcal K(D^2(z-t)).
\]
The image of compactly supported in ordinary first cohomology
is the parabolic group in~\eqref{eq:parabolic}.  In families this
is the middle image for projection to the $s$-line, hence the
additive middle convolution $\mathcal H=MC_\lambda(\mathcal G)$
on $U$ \cite[\S\S 5.1.6--5.1.7, 5.10.1--5.10.2]{Katz96}.
Reversing $s-z$ contributes only a constant Kummer factor.
If our parameter open removes further points, restriction to
that smaller open has the same monodromy image, since loops
can be moved off a finite set.

The rank-two system $\mathcal G$ is irreducible as a rank-one
twist of $\cL_0$.  Its four $I_1$ monodromies are already
nontrivial.  All local eigenvalues belong to $\mu_3$, and
$\lambda\in\mu_3$ is nontrivial.  Thus
\cite[\S 5.10.1 and Theorem~5.10.2]{Katz96} gives
irreducibility of $\mathcal H$ and the local rules of
\cite[Corollary~3.3.6]{Katz96}.  At each finite puncture,
with $I$ denoting local inertia, part~(1) gives
\[
 \mathcal H_{\rm loc}/\mathcal H_{\rm loc}^{I}
  \simeq(\mathcal G_{\rm loc}/\mathcal G_{\rm loc}^{I})
             \otimes\mathcal K_{\lambda,{\rm loc}},
\]
where the last character takes a positive loop to $\lambda$.
At an $I_1$ point the input block $J_2(1)$ leaves one trivial
character in the quotient.  At a type IV point the input is
$1\oplus\lambda$ after the twist by $\lambda^2$, leaving
$\lambda$.  At $t$ the input is $\lambda I_2$ with no invariants.
Consequently the three output quotients are respectively
$\lambda$, $\lambda^2$ and two copies of $\lambda^2$.
They are semisimple with no eigenvalue $1$, so no nontrivial
unipotent block at $1$ can occur in the output.  Since the
rank is six by~\eqref{eq:ab}, the missing eigenvalues are
respectively five, five and four copies of $1$.  In particular
the first six punctures give order-three pseudoreflections.
For an explicit form of Katz's middle convolution on tuples of
matrices, see also Dettweiler and Reiter \cite{DR00}.

At infinity $\cL_0$ is unramified and $D^2(z-t)$ has pole
order five, so $\mathcal G_\infty=\lambda^{-5}I_2=\lambda I_2$.
By parts~(2) and~(4) of the same corollary there is a local
representation $M$ of dimension $4+2+2=8$, the sum of the
finite input quotient dimensions, with
\[
 \mathcal G_\infty=M/M^I,\qquad
 \mathcal H_\infty=(M\otimes\lambda^{-1})/
                         (M\otimes\lambda^{-1})^I .
\]
The inverse occurs because the Kummer loop at infinity is
inverse to the loop at zero.  The first quotient has no
eigenvalue $1$, so $M$ is the sum of six trivial characters
and two copies of $\lambda$.  Hence
$\mathcal H_\infty=\lambda^{-1}I_6$.

The product relation eliminates the loop at $t$.  Thus the
slice group $\Gamma$ is irreducible, generated by the six
pseudoreflections and a finite-order scalar, and has finite
determinant image.  It preserves a Hermitian form of signature
$(2,4)$ by polarization.  Were it finite, averaging would give
a positive definite invariant form, proportional to the given
one by irreducibility, an impossibility.  Lemma~\ref{lem:pseudo}
therefore gives connected group $\SL_6$ on the slice.
The full two-parameter group contains this connected group.
Its monodromy preserves the lattice obtained by intersecting
the rational summand with integral cohomology modulo torsion
and is $F$-linear.  The $F$-determinant and its inverse are
algebraic integers, being products of eigenvalues of integral
automorphisms.  They belong to the finite unit group of the
imaginary quadratic field $F$.  The full connected group is
therefore contained in $\SL_6$ as well, proving~\ref{U2}.

On the open $z$-line avoiding the branch and singular points, differentiating
\eqref{eq:omegaf} with $z,x,y$ fixed and $u$ varying by $3u^2\partial_su=-D^2(z-t)$
gives
\begin{equation}\label{eq:GM}
\nabla_{\partial_s}\omega_f=\frac{2}{3(z-s)}\,\omega_f,\qquad
\nabla_{\partial_t}\omega_f=\frac{2}{3(z-t)}\,\omega_f .
\end{equation}
This suffices for the compact classes: the kernel of restriction from
compact $H^2$ to the open complement of the removed fibres is spanned by their
components, which are irreducible and lie in the invariant sector, so
restriction is injective on $\bV$.  At $(s_0,t_0)$, taking $f=z-s_0$ in the
first equation gives $\frac23\omega_1$, still holomorphic, so the
infinitesimal period operator in the $s$-direction kills the line
$\CC(z-s_0)$, and similarly in the $t$-direction it kills $\CC(z-t_0)$.  Both
operators are nonzero at a general point, since otherwise a one-parameter
polarized variation would have constant period and finite monodromy,
contradicting the infinitude of $\Gamma$; having distinct kernel lines when
$s_0\ne t_0$, they are linearly independent.  So the period map has generic
rank $r=2=a$, which is~\ref{U3}.

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:E}}{Proof of Theorem E}}
The variable summand has $(a,b,n,r)=(2,4,6,2)$, so $b\ge a$ and both split and
inert primes are allowed, and the complementary summand is spanned by
divisors.  Corollary~\ref{cor:UBSD} gives the conjecture of Birch and
Swinnerton-Dyer on a nonempty arithmetic open of the $(s,t)$-parameter space,
for all sufficiently large $p$.  The finite extensions and finite \'etale
covers used impose no rationality condition on $(s,t)$: a geometric point lifts
to the auxiliary cover, algebraicity of geometric divisor classes can be
checked after a finite residue extension, and the complement of the open can
be removed downstairs by taking the image of the closed bad locus under a
finite cover.  Since the equations have rational coefficients, intersecting
finitely many conjugate opens gives an open over a localization of $\Z$, which
contains a principal open $P(s,t)\ne 0$ after excluding finitely many primes.
The conjecture of Birch and Swinnerton-Dyer gives the finiteness of $\Sha$,
hence $T_p\Sha(E/K)=0$.  The surface invariants in characteristic $p$ are
proved below.  In~\eqref{eq:ab} the Betti image of
$e=1-(1+\gamma+\gamma^2)/3$ has dimension $12$ over $\Q$.
Betti--\'etale comparison and smooth proper base change~\ref{S:lef}
commute with the deck action, so the
image of $e$ on $H^2_\et(X_{\kbar},\Ql(1))$ (here $X$ is the fibre of the
smooth family $\mathcal Y$, as shown below) has dimension $12$
over $\Ql$.  The projector is unchanged on replacing $\gamma$
by $\gamma^{-1}$.  The geometric Mordell--Weil rank is at least
four, as shown below.

\emph{The surface in characteristic $p$.}  We may take $p_0\ge109$, since
$p_0$ is only asserted to exist.  Let $\mathcal S$ be the arithmetic open of
the proof, an open subscheme of the affine $(s,t)$-plane over a localization
of $\Z$ whose generic fibre lies in the open of Section~\ref{subsec:Ufamily}
(as constructed there and in the proof of Corollary~\ref{cor:UBSD}: over
$\mathcal S$ the minimal elliptic surfaces of the base changes form a smooth
projective family $\mathcal Y\to\mathcal S$, fibred over the family of curves
$C_{s,t}$ with generic fibre $E$, and the divisors $O,\Phi,P_1,\dots,P_4$
below spread over a connected finite \'etale cover
$\mathcal S'\to\mathcal S$); for $p>p_0$ every $(s,t)\in k^2$ with
$P(s,t)\ne0$ is a point of $\mathcal S$.  Every point of $\mathcal S$, in any
characteristic, satisfies
\[
\textup{(N)}\qquad s\ne t,\qquad s,t\notin\{0,1\},\qquad
4D(s)^2+27\ne0\ne4D(t)^2+27 .
\]
Indeed each of the polynomials $s-t$, $D(s)$, $D(t)$, $4D(s)^2+27$ and
$4D(t)^2+27$ has content one, so every irreducible component of its zero
locus in the plane over $\Z$ is flat over $\Z$, with generic point in
characteristic zero.  If a point of $\mathcal S$ lay on such a component, the
open subset of the component cut out by $\mathcal S$ would be nonempty, hence
would contain the generic point of the component; but the generic fibre of
$\mathcal S$ meets none of these loci.

Now let $p>p_0$ and $(s,t)$ be as in Theorem~\ref{thm:E}; we work over
$\kbar$.  The form $h=D^2(z-s)(z-t)$ has zeros of orders $2,2,1,1$ at the
distinct points $0,1,s,t$ and degree six.  So $u^3=h$ defines a tame cyclic
cover $\rho\colon C\to\PP^1$, $p\ne3$, that is geometrically irreducible,
totally ramified over $0,1,s,t$ and unramified elsewhere, including over
infinity.  The tame Riemann--Hurwitz formula gives $2g(C)-2=3(-2)+4\cdot2$, so
$g(C)=2$.

The factor $4D^2+27$ of the discriminant $\Delta=-16D^4(4D^2+27)$ of $E_0$ has
four distinct roots, none a root of $D$, since $p\nmid2\cdot3\cdot109$ (the
discriminant of $4D^2+27$ is $2^{12}3^6\cdot109$).  Write
$4D^2+27=4(D-c)(D+c)$ with $c^2=-27/4$.  Then $D-c$ and $D+c$ are coprime
because $c\ne0$, and $z^2-z\mp c$ has a double root only if $1\pm4c=0$, while
$(1+4c)(1-4c)=1+108=109$.  At a root, $D^2=-27/4\ne0$.  Hence the reduction of
$E=E_0\otimes K$ at a place $w$ of $C$ over $z_0\in\PP^1$ is as follows.
\begin{enumerate}[label=(\roman*)]
\item If $4D(z_0)^2+27=0$, then $z_0\ne s,t$ by (N), so $\rho$ is unramified at
$w$.  There $v_w(\Delta)=1$ and $v_w(c_4)=v_w(-48D^2)=0$: the reduction is
multiplicative of type $I_1$.  There are twelve such places.
\item If $z_0\in\{0,1\}$, then $w$ is the unique point over $z_0$,
$v_w(D)=3$, and $v_w(D^2)=6$.  The substitution $x=\pi^2x'$, $y=\pi^3y'$, with
$\pi$ a uniformizer at $w$, gives coefficients of valuations $2$ and $0$ and
discriminant of valuation $12-12=0$: good reduction.
\item At $z_0=\infty$ the model with line bundle $\cO_{\PP^1}(1)$ has
coefficients $(1-z')^2$ and $z'^2(1-z')^2$ in $z'=1/z$, with discriminant
$-64\ne0$ at $z'=0$: good reduction.  In all other cases $\Delta(z_0)\ne0$:
good reduction.
\end{enumerate}
At good places and at places with $v(\Delta)=1$ the minimal Weierstrass model
is regular and its special fibre is an integral cubic (Tate's algorithm).  So
the minimal regular model $\pi\colon X\to C$ of $E/K$, the surface
$X=X_{s,t}$ of Theorem~\ref{thm:E}, is the global minimal Weierstrass model.
It is a smooth projective surface, and $\pi$ is flat with a section $O$.
Every fibre is a smooth or nodal integral plane cubic, and there are exactly
twelve singular fibres.

\emph{The invariants.}  Let $Y$ be the fibre of $\mathcal Y$ at $(s,t)$.  It is
a smooth projective surface fibred over $C$ with generic fibre $E$, so the
birational map from $Y$ to the minimal regular model $X$ over $C$ is a
morphism, a composition of blow-ups of points.  The Euler characteristic
$\chi(\cO)$ is a birational invariant of smooth projective surfaces and is
locally constant in flat projective families, and $\mathcal S$ is connected.
So $\chi(\cO_X)=\chi(\cO_Y)=1$, by~\eqref{eq:Xstinv}.  Every fibre $X_c$ is an
integral plane cubic, so $h^0(\cO_{X_c})=h^1(\cO_{X_c})=1$ for every $c\in C$.
By Grauert's theorem, $\pi_*\cO_X$ and $M=R^1\pi_*\cO_X$ are line bundles, and
$\pi_*\cO_X=\cO_C$.  The Leray spectral sequence on the curve $C$ gives
\[
\chi(\cO_X)=\chi(\cO_C)-\chi(M)=-\deg M,\qquad
0\to H^1(C,\cO_C)\to H^1(X,\cO_X)\to H^0(C,M)\to0 .
\]
So $\deg M=-1$, $H^0(C,M)=0$, and $q(X)=g(C)=2$; then
$p_g(X)=\chi(\cO_X)-1+q(X)=2$.

Moreover $Y=X$.  Each fibre $X_c$ is a plane cubic, with trivial dualizing
sheaf, so $\omega_{X/C}\simeq\pi^*\pi_*\omega_{X/C}$ and $K_X$ is the pullback
of a divisor on $C$; hence $K_X^2=0$.  Noether's formula then gives
$e(X)=12$.  We have $b_1(X)=b_1(Y)=4$, by birational invariance and smooth
proper base change, so $b_2(X)=e(X)-2+2b_1(X)=18=b_2(Y)$.  Each blow-up raises
$b_2$ by one, so $Y\to X$ is an isomorphism.

\emph{The four sections.}  In the proof of Corollary~\ref{cor:UBSD}, take the
rational divisors giving a basis of the complementary part to be
$O,\Phi,P_1,\dots,P_4$: the zero section, a fibre, and the pullbacks of the
four sections of the rational elliptic surface
(Section~\ref{subsec:Ufamily}).  They are then relative divisors over the
connected finite \'etale cover $\mathcal S'$ of the arithmetic open, and
their $\ell$-adic cycle classes are six global sections of the lisse sheaf
$R^2f_*\Ql(1)$ on $\mathcal S'$.  These sections are linearly independent at
a geometric point of characteristic zero, by Section~\ref{subsec:Ufamily}.
The map from the constant sheaf $\Ql^6$ that they define is a morphism of
lisse sheaves on a connected scheme, so it has constant rank, and the six
classes are independent at every geometric point.  This is the isomorphism
of lisse sheaves in the proof of Corollary~\ref{cor:UBSD}.  Let $\bar s$ be a
geometric point of $\mathcal S'$ over $(s,t)$; one exists after a finite
extension of $k$, which does not change geometric ranks.  Let
$O_{\bar s},\Phi_{\bar s},P_{1,\bar s},\dots,P_{4,\bar s}$ be the specialized
divisors on the fibre $Y=X$.  Intersection numbers are constant in flat
families, so $P_{i,\bar s}\cdot\Phi_{\bar s}=O_{\bar s}\cdot\Phi_{\bar s}=1$.
Hence $P_{i,\bar s}=\bar Q_i+V_i$ with $\bar Q_i$ the closure of a point
$Q_i\in E(\kbar(C))$ and $V_i$ vertical; similarly $O_{\bar s}=\bar O+V_0$.
Every fibre of $\pi$ is integral, so every vertical divisor is $\pi^*$ of a
divisor on $C$, algebraically equivalent to a multiple of a fibre; its
$\ell$-adic class is therefore an integral multiple of
$[\Phi_{\bar s}]$.  The map $E(\kbar(C))\to\Pic(X)/\{\text{vertical}\}$,
$Q\mapsto[\bar Q]-[\bar O]$, is a homomorphism: it is $Q\mapsto(Q)-(O)$ into
$\Pic^0$ of the generic fibre, followed by the inverse of the restriction
isomorphism $\Pic(X)/\{\text{vertical}\}\simeq\Pic(E_{\kbar(C)})$.  So if
$\sum n_iQ_i=0$ in $E(\kbar(C))$, then $\sum n_i([\bar Q_i]-[\bar O])$ is the
class of a vertical divisor, and since $[P_{i,\bar s}]-[\bar Q_i]$ and
$[O_{\bar s}]-[\bar O]$ are classes of vertical divisors too,
$\sum n_i[P_{i,\bar s}]-(\sum n_i)[O_{\bar s}]$ lies in
$\Z[\Phi_{\bar s}]$.  That is a linear relation among the six independent
classes, so all $n_i=0$.  Hence $Q_1,\dots,Q_4$ are independent, and the
geometric Mordell--Weil rank of $E/K$ is at least four.

For the last assertion, work on a small simply connected complex open in the
good locus, at a point where the two period operators are nonzero with distinct
kernel lines.  On the embedding $\tau$ of the half-twist let $\cF_\tau$ be the
rank-four filtration subbundle of the flat rank-six bundle; in a flat
trivialization its total space maps holomorphically to $\CC^6$, from a source
of dimension $2+4=6$.  At a very general base point the incidence through each
nonzero vector has dimension zero, by~\eqref{eq:incbounds} with $a=m=2$, so the
map has isolated fibres there and its image contains a nonempty open set.
Vectors with coordinates in $F$ in an $F$-basis are dense in $\CC^6$; a nonzero
such vector in the image is, in $\bV$, a rational class satisfying the
filtration condition on $\tau$ and its conjugate on $\bar\tau$, hence of type
$(0,0)$ at the corresponding point, hence a divisor class.  With the action of
$F$ this gives a two-dimensional rational space of divisor classes
independent of the invariant sector.  The surface and these divisors spread
over finite-type data over $\bar\Q$, and nonvanishing of the classes and of the
determinant of their pairing persist under specialization after shrinking, so
a closed point gives a number-field example; since there are no reducible
fibres, Shioda--Tate \cite[Theorem~6.3 and Proposition~6.6]{SS10} gives
geometric Mordell--Weil rank at least six, and good
reduction gives examples in arbitrarily large characteristic.
\qed

\section{Related work}
\label{sec:related}

Tate formulated the conjecture and proved the divisor case for abelian
varieties over finite fields \cite{Tate66,Tate66b}.
For an elliptic surface with section, the comparison of Artin and
Tate relates arithmetic divisor Tate over a fixed finite field to
finiteness of the prime-to-characteristic $\ell$-primary part of
the Tate--Shafarevich group of the generic fibre
\cite[Theorems~3.1 and~5.2]{Tate66b}.  See also
\cite[Theorems~4.1 and~6.1]{Mil75} in odd characteristic.
Kato and Trihan \cite[Introduction, p.~537]{KT03} deduce full BSD
from finiteness of one primary part.  For~\eqref{eq:tate} we apply
these statements over every finite extension of the constants.
Early work on K3 surfaces includes the study of elliptic pencils by
Artin and Swinnerton-Dyer \cite{ASD73}, of supersingular surfaces by
Artin \cite{Art74}, of ordinary surfaces over finite fields by
Nygaard \cite{Nyg83}, and of surfaces of finite height by Nygaard
and Ogus \cite{NO85}.  The work of Maulik \cite{Mau14} and Charles \cite{Cha13}
was followed by Madapusi Pera's proof in odd characteristic
\cite[Theorem~1]{MP15}.  The later arguments of Madapusi Pera and of
Kim and Madapusi Pera use the Kuga--Satake construction and integral
models of orthogonal Shimura varieties \cite{Kis10,MP16}.  In characteristic
two, the erratum \cite[p.~1]{MP20} to \cite[Appendix~A]{KMP16} credits
the first complete proof to Ito, Ito and Koshikawa
\cite[Remark~1.12, Proposition~6.5 and Remarks~6.9--6.10]{IIK21}.
Fermat surfaces and
their quotients are dominated by products of Fermat curves, by Shioda and
Katsura \cite{SK79}, which gives the conjecture for them.
For computations of Picard numbers of complex elliptic Delsarte
surfaces using Fermat covers, see Shioda \cite{Shi86} and the
account in \cite[arXiv:0907.0298v3, \S 14.4, p.~85]{SS10}.
Fallucca, Penegini and Ulivi \cite{FPU26} prove the Tate and
Mumford--Tate conjectures for the elementary abelian Galois covers of
the projective plane with simple normal crossing branch locus whose
intermediate quotients of prime index all have geometric genus zero or
one, with at least one of genus one.

Moonen \cite[arXiv:1504.05406v2, Main Theorem]{Moo17} proved
divisor Tate and the Mumford--Tate conjecture in degree two for a
smooth complete complex variety with $h^{2,0}=1$ occurring in a
smooth projective family over a nonsingular irreducible base with
non-isotrivial variation in degree two.  Hamacher, Yang and Zhao
\cite[arXiv:2207.11904v4, Theorems~A and~B]{HYZ} obtain divisor Tate
under the family hypotheses and prime bound of Section~1.1.
For elliptic curves of height one over a global function field of
genus one they prove the BSD rank equality for $p\ge5$ when all
geometric fibres of the minimal elliptic surface are irreducible.
Guo and Yang \cite[arXiv:2501.18541v2, Theorem~1.1]{GY25}
prove BSD for every such height-one curve when $p\ge11$,
allowing reducible fibres.  Our fixed-prime arguments for cyclic
planes treat the
ranges and exceptions in Theorems~\ref{thm:A}--\ref{thm:C}.
For the K3-type summands of Section~\ref{sec:144} the argument
uses the sweep by divisors of Lemma~\ref{lem:sweep} and the
special-fibre monodromy condition of Theorem~\ref{thm:orth},
under Hypothesis~\ref{hyp:shimura}.  For a geometrically reduced generic
branch divisor, the proof of Theorem~\ref{thm:constantJ} reduces to Tate's
theorem for a constant abelian factor after a finite extension of the function
field.  For a geometrically nonreduced generic branch divisor it shows
that the cover is dominated by a product of a curve and $\PP^1$.

The half-twist is due to van Geemen \cite{vG01}.  Its use on the
complex sextic pieces in Sections~\ref{sec:triple} and~\ref{sec:sextic}
goes back to van Geemen and Izadi \cite[arXiv:math/0008170v1, \S 4.4, pp.~11--12]{vGI02} and Moonen
\cite[\S 4.5, case $d=6$]{MooFam17}.  The functional transcendence used in
Section~\ref{sec:bsd} is the Ax--Schanuel theorem of Bakker and Tsimerman
\cite{BT19} and of Mok, Pila and Tsimerman \cite{MPT19}.  For the use of
finite jets in mixed characteristic and the comparison with deformation
dimensions, see Urbanik
\cite[arXiv:2206.11389v2, Theorem~1.14]{Urb22} and Urbanik and Yang
\cite[\S 1.3]{UY26Line},
\cite[arXiv:2610.08382v2, Proposition~3.5 and Theorem~3.11]{UY26Curves}.
Helm, Tian and Xiao \cite{HTX17} studied Tate classes on special
fibres of certain unitary Shimura varieties.  Ulmer \cite{Ulm02,Ulm11}
and Berger \cite{Ber08} constructed elliptic curves of arbitrarily
large rank over function fields with finite constant field for which
BSD holds.  Berger's construction uses towers of surfaces dominated
by products of curves.
The proof of Theorem~\ref{thm:E} uses the unitary criterion of
Theorem~\ref{thm:U} and applies on a Zariski open set of parameters.
Yun and Zhang \cite{YZ17,YZ19} related central derivatives of
$L$-functions and products of such derivatives to intersections of
Heegner--Drinfeld cycles on moduli stacks of shtukas.  Feng, Yun
and Zhang \cite{FYZ25} constructed higher theta series for unitary
groups over function fields.  The special homomorphisms of
Section~\ref{sec:bsd} are close in spirit to those special cycles.
We use no result of \cite{YZ17,YZ19,FYZ25}.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}